\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\newcommand{\papertitle}{The chart law and the adelic Brascamp--Lieb constant}
\hypersetup{
  pdftitle={\papertitle},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Preprint v6},
  pdfkeywords={Arakelov degree, heights, entropy, Brascamp--Lieb, theta functions, abc triples, hexagonal lattice, Zhang--Zagier height, second minimum}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\OK}{\mathcal{O}_K}

\newcommand{\capa}{\operatorname{cap}}

\newcommand{\ch}{\mathcal{B}}
\newcommand{\cl}{\mathcal{C}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\DS}{\mathrm{DS}}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cV}{\mathcal V}
\newcommand{\Dv}{\mathscr D}
\newcommand{\KL}{\mathrm D}
\theoremstyle{plain}
\newtheorem*{theoremA}{Theorem A}
\makeatletter
\newenvironment{abstractflow}{
  \par\vskip20\p@\relax
  \normalfont\Small
  \list{}{\labelwidth\z@
    \leftmargin3pc \rightmargin\leftmargin
    \listparindent\normalparindent \itemindent\z@
    \parsep\z@ \@plus\p@
    }
  \item[\hskip\labelsep\scshape\abstractname.]
}{\endlist}
\makeatother

\title{\papertitle}
\author{Dakota Charles Baker}

\begin{document}

\maketitle

\begin{abstractflow}
Let $W_1,\dots,W_M$ be subspaces of $K^d$, $K$ a number field, spanned by the columns of matrices $Z_i$, with weights $m_i>0$ such that $\sum_im_i\dim W_i=d$ and $\sum_im_i\dim(W_i\cap U)\le\dim U$ for every subspace $U$.  We show that the Brascamp--Lieb constant of the maps $x\mapsto Z_i^{\mathsf T}x$ on the adeles of $K$ is the product of the local ones and equals $\exp(-[K:\mathbb Q]\capa)$, where the capacity $\capa$ is the infimum over norms at all places of the joint price $\deg K^d-\sum_im_i\deg W_i$ (normalized Arakelov degrees).  For lines spanning $K^n$ with weights in the base polytope the capacity is at least half the entropy defect of the matroid, with an explicit gap above this floor; over a field with a product formula and archimedean mass $A>0$ the floor and the gap are multiplied by $A$, and the floor is attained exactly when the torus-invariant monomials of the active bases are roots of unity.  For $0<s\le\infty$ we determine the second smallest value of the height of the cross-ratio of four lines with $\ell^s$-means at the infinite places: it is attained exactly at the cross-ratios with $j$-invariant $256$ if $s\le s_*$ and $-256$ if $s\ge s_*$ (both at $s=s_*$), where $s_*\in(6.465872076,6.465872082)$.  We also show that weights of bases given by a density on simplices of squared successive distances give Lorentzian polynomials for all lists exactly when they are $c|\det|^\beta$ ($\beta\le2$ at infinite places); that the chart polynomial of $k\ge4$ distinct real points of the projective line is not Lorentzian below temperature $\frac12$; and that the closed points of $\mathbb P^1_{\mathbb Q}$ of degree at most $N$, weighted by $\exp(-\gamma N^2(ch+\int f\,d\mu))$ for their height $h$ and orbit measure $\mu$, with $c>0$, $f$ continuous and $\gamma c>1$, satisfy a large deviation principle at speed $N^2$.

Earlier versions prove the chart law at every place, the equality criterion for the floor, a sharp three-subspace inequality for lattices, the least value of the four-line height, and theta-function, Vandermonde, Mahler and Krylov results.
\end{abstractflow}

\begin{center}
\small Version 6, December 31, 2026
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{The question}
Given two subspaces of a vector space there is a basis adapted to both, that
is, a basis containing bases of the two subspaces (extend a basis of their
intersection).  Given three or more, no single basis serves in general.  For
lattices even two saturated sublattices need not have an adapted basis: no
$\mathbb Z$-basis of $\mathbb Z^2$ contains generators of both
$\mathbb Z(1,0)$ and $\mathbb Z(1,2)$, since
$\det\bigl(\begin{smallmatrix}1&0\\1&2\end{smallmatrix}\bigr)=2$, and an
index of this kind appears in Theorem~\ref{thm:diamond}.  This paper measures
the failure.  For lines $\ell_1,\dots,\ell_M$ in $V=K^n$ ($K$ a number field)
and weights $m_i>0$ with $\sum m_i=n$, let
\[
J_g \;=\; \sum_i m_i\,\Delta_g(\ell_i)\;-\;\Delta_g(V),
\]
where $\Delta_g$ is minus the normalized Arakelov degree in a choice $g$ of
norms at all places (Euclidean or Hermitian at infinite places, ultrametric at
finite places).  The \emph{capacity} $\capa(\ell;m)$ is the infimum of $J_g$ over
all $g$.

\subsection{Results}
\label{subsec:results}
A \emph{chart} is a basis $B\subseteq\{1,\dots,M\}$ of the matroid of the
configuration, with volume $d_B=\det(z_i:i\in B)$, and a \emph{chart law} is a
probability law $c$ on charts whose marginals $\Pr_c(i\in B)$ equal $m_i$.  We write $\cl(m)$ for the set of chart laws, $x_v=(\log|d_B|_v)_B$, $\ip c{x_v}=\sum_Bc_B\log|d_B|_v$ and $H(c)=-\sum_Bc_B\log c_B$.

The two temperatures of Theorem~\ref{thm:chart} below are the two kinds of extremizer of Brascamp--Lieb inequalities: at an infinite place the constant is computed by Gaussian inputs, whose covariance determinant expands by the Cauchy--Binet formula into squared chart volumes, which gives the temperature $\frac12$; at a finite place it is computed by indicator functions of lattices, whose volumes are maxima of minors, which gives the temperature $0$.  The following theorem assembles the local constants into one adelic constant.  Let $K$ be a number field, $V=K^d$, and $W_1,\dots,W_M\subseteq V$ non-zero subspaces of dimensions $r_i$, whose bases are the columns of matrices $Z_i\in K^{d\times r_i}$, with weights $m_i>0$ such that
\[
\sum_im_ir_i=d\qquad\text{and}\qquad\sum_im_i\dim(W_i\cap U)\le\dim U\quad\text{for every subspace }U\subseteq V ;
\]
call $U$ \emph{tight} if equality holds.  For $F=K_v$ or for the ring of adeles $F=\mathbb A_K$, let $C_F$ be the best constant in
\[
\int_{F^d}\prod_if_i(Z_i^{\mathsf T}x)^{m_i}\,dx\ \le\ C_F\prod_i\Bigl(\int_{F^{r_i}}f_i\Bigr)^{m_i}
\]
for measurable $f_i\ge0$, where $K_v$ carries Lebesgue measure if $K_v=\mathbb R$, Lebesgue measure on $\mathbb C=\mathbb R^2$ if $K_v=\mathbb C$, and the Haar measure with $\operatorname{vol}(\mathcal O_v)=1$ if $v$ is finite, and $K_v^k$ and $\mathbb A_K^k$, for every $k\ge1$, carry the product measures; write $C_v=C_{K_v}$ and $C_{\mathbb A}=C_{\mathbb A_K}$.  Let $\Phi_v(g)=\sum_im_i\log\|\omega_i\|_g-\log\|e_1\wedge\dots\wedge e_d\|_g$ for a norm $g$ on $K_v^d$, with $\omega_i$ the wedge of the columns of $Z_i$ and the determinant norms of~\S\ref{subsec:positions} and~\S\ref{sec:DVF}, and let $\capa(W;m)$ be the infimum over all positions of the joint price $\sum_vn_v\Phi_v$ (\S\ref{subsec:visC}).

\begin{theoremA}[Adelic Brascamp--Lieb constant]
In this setting:
\begin{enumerate}[label=(\arabic*)]
\item For every place $v$, $C_v=\exp\bigl(-[K_v:\mathbb Q_v]\inf_g\Phi_v(g)\bigr)$, the infimum over the Euclidean or Hermitian norms on $K_v^d$ if $v\mid\infty$ and over the ultrametric norms if $v\nmid\infty$.  In particular $0<C_v<\infty$, and $C_v=1$ for all but finitely many $v$.  At a finite place there is an $\mathcal O_v$-lattice $\Lambda\subset K_v^d$ such that the indicator functions of the lattices $Z_i^{\mathsf T}\Lambda$ attain $C_v$ and the lattice norm of $\Lambda^\vee=\{x:x^{\mathsf T}\Lambda\subseteq\mathcal O_v\}$ attains $\inf_g\Phi_v(g)$.
\item $C_{\mathbb A}=\prod_vC_v=\exp\bigl(-[K:\mathbb Q]\capa(W;m)\bigr)$; equivalently $\sum_vn_v\log C_v^{-1/[K_v:\mathbb Q_v]}=\capa(W;m)$, and $\capa(W;m)=\sum_vn_v\inf_g\Phi_v(g)$.  The constant $C_{\mathbb A}$ does not depend on the bases $Z_i$ or on the coordinates of $V$.
\item $C_{\mathbb A}\le1$, with equality if and only if $\capa(W;m)=0$, and if and only if $V$ has a complete flag of tight subspaces.  If $C_{\mathbb A}<1$ and $D\ge1$ is an integer with $Dm_i\in\mathbb Z$ for all $i$, then $C_{\mathbb A}\le\exp\bigl(-[K:\mathbb Q]/(16Dd^{d+7})\bigr)$.
\item For lines, where the hypotheses say that the $z_i=Z_i$ span $K^d$ and that $m$ lies in the base polytope, $-\log C_v=[K_v:\mathbb Q_v]\max_{c\in\cl(m)}\ip c{x_v}$ at a finite place and $-\log C_v=[K_v:\mathbb R]\bigl(\max_{c\in\cl(m)}[\ip c{x_v}+\frac12H(c)]+\frac12\sum_im_i\log m_i\bigr)$ at an infinite place, in the notation of Theorem~\ref{thm:chart}; and $C_{\mathbb A}\le\exp(-[K:\mathbb Q]\frac12\beta(m))$, with $\beta(m)$ the entropy defect of Theorem~\ref{thm:floor}, with equality if and only if every torus-invariant monomial of active charts (Proposition~\ref{prop:visB}) is a root of unity.
\end{enumerate}
\end{theoremA}

Theorem~A is Theorem~\ref{thm:adelicBL}, proved in Section~\ref{sec:adelicBL}.  Parts~(3) and~(4) are Theorem~\ref{thm:visC} and Theorems~\ref{thm:chart} and~\ref{thm:floor} with Proposition~\ref{prop:visB}(3), read through~(1) and~(2).  The root $C_v^{-1/[K_v:\mathbb Q_v]}$ cannot be dropped: for the lines $Ke_1,Ke_2,K(e_1+e_2)$ with the weights $\frac23$ over $K=\mathbb Q(\mathrm i)$, $C_{\mathbb A}=\frac34$ while $\exp(-\capa)=\frac{\sqrt3}2$; and the bound in~(4) is not attained in general: for the lines spanned by $(1,0),(0,1),(1,1),(a,-b)$ over $\mathbb Q$, with $a,b$ coprime positive integers and the weights $\frac12$, $C_{\mathbb A}=(a+b)^{-1/2}$, which tends to $0$ (Example~\ref{ex:adelicBL}).  The proof also gives the decomposition $\capa(W;m)=\sum_vn_v\inf\Phi_v$ in every rank (Lemma~\ref{lem:localglobal}) and shows that at a finite place the local infimum is attained by a lattice norm over $K_v$ itself, for real weights (Lemma~\ref{lem:finiteBL}).

\begin{itemize}[leftmargin=1.5em]
\item \textbf{Theorems~\ref{thm:rankchart} and~\ref{thm:rankreal}.}  In the setting of Theorem~A the charts in every rank are the non-zero coefficients $A_{a,\alpha}(Z)$ of the auxiliary determinants $\det[Z_1\otimes T_1\mid\dots\mid Z_M\otimes T_M]$, with $T_i$ an $N\times a_i$ matrix of variables and $\sum_ir_ia_i=dN$.  For rational weights and $a=Nm$, the local infimum at a finite place is $\frac1N\max_\alpha\log|A_{a,\alpha}(Z)|_v$ as soon as $D\mid N$ and $N\ge D\min\{\lfloor d^2/4\rfloor,\sum_i\lfloor r_i^2/4\rfloor\}$, with $D$ a common denominator of the weights, and at an infinite place it is the limit as $N\to\infty$ of $\frac1{2N}\log(\sum_\alpha\alpha!|A_{a,\alpha}|_v^2/L_{d,N})$, with $L_{d,N}=\prod_{j<d}(N+j)!/j!$; each term is a lower bound.  For real weights the same holds for a variational formula over laws on the charts of all degrees with barycentre $Nm$, with half the entropy at the infinite places; at the finite places it is exact at every sufficiently divisible level.  For lines and $N=1$ these are the formulas of Theorem~\ref{thm:chart}.
\item \textbf{Theorems~\ref{thm:descrank} and~\ref{thm:intsum}.}  For a law $c$ on the direct-sum charts $B$ ($V=\bigoplus_{i\in B}W_i$) with marginals $m_i$, the capacity is at least $\frac12(\mathcal H(c)+\sum_ir_im_i\log m_i)$, where $\mathcal H(c)=\sum_{\ell\ge1}H(B\cap\{i:r_i\ge\ell\})$ adds the entropies at every rank level; at each place the corresponding local bound holds, the coefficients $\frac12$ of the rank-level entropies can be replaced by $\gamma_\ell$ for all configurations of ranks at most $L$ exactly when $\sum_{\ell\le r}\gamma_\ell\le r/2$ for $r\le L$, and the global bound is attained exactly when the cross-ratios of the active direct-sum determinants are roots of unity and the local bounds are exact.  Replacing pairs $W_i,W_j$ by $W_i\cap W_j$ and $W_i+W_j$, which applies also when there are no direct-sum charts, gives, for configurations without tight subspaces over an algebraic closure of $K$, a lower bound by the capacity of the new configuration plus an entropy term in the weights and the dimensions of the pairwise intersections, which comes from the principal angles at the infinite places; it is attained for four planes in dimension three, whose capacity is $\frac14\log\frac{27}{16}$ (Example~\ref{ex:rankfloor}).
\item \textbf{Theorem~\ref{thm:transition}.}  For $0<s\le\infty$ let $G_s$ be the height of the cross-ratio $\lambda$ of four lines with the $\ell^s$-mean of the three normalized side lengths of the triangle $0,1,\lambda$ at the infinite places and their maximum at the finite places, so that $G_1=\hat h_4-\log\frac32$ and $G_\infty$ is the Weil height of $(1:-\lambda:\lambda-1)$.  For every algebraic $\lambda\ne0,1$ that is not a primitive sixth root of unity, $G_s(\lambda)\ge\gamma_s=\min(A_s,B_s)$, with explicit $A_s,B_s$~\eqref{eq:ABs}; equality holds exactly when $\cJ(\lambda)=1$ and $s\le s_*$, or $\cJ(\lambda)=-1$ and $s\ge s_*$, where $s_*$ is the unique solution of $A_s=B_s$ and $6.465872076<s_*<6.465872082$; and $\gamma_s$ is isolated among the values of $G_s$.  For $6<s<8$ the proof uses finite inequalities verified by interval arithmetic.  At $s=1$ this is Theorem~\ref{thm:second}, and at $s=\infty$ Zagier's theorem.
\item \textbf{Theorems~\ref{thm:pff} and~\ref{thm:additive}.}  Over a field with a product formula in the sense of Chen and Moriwaki, with archimedean absolute values $|\sigma_\omega(\cdot)|^{\varepsilon_\omega}$ and archimedean mass $A=\int\varepsilon_\omega\,d\nu$, define the capacity of lines spanning $K^n$, with weights $m$ in the base polytope, as the integral of the local infima.  Then $\capa_{\mathscr S}=\frac A2\beta(m)+\int D_\omega\,d\nu$ with $D_\omega\ge0$; if $A>0$, the integral vanishes exactly when the torus-invariant monomials of active charts are roots of unity, and otherwise $\capa_{\mathscr S}-\frac A2\beta(m)\ge3Ap_{\min}\gamma$.  For marked monomials $c_jf^{b_j}$ in elements $f_i\in K^\times$, additive relations $M_1+M_2=M_3$ with coefficients of absolute value $1$ give a fractional packing lower bound for the defect by heights of their ratios ($G_s$ for number fields); if $A>0$, the coefficients are roots of unity and the exponent differences span the balanced characters, the defect vanishes exactly when these characters are roots of unity, and Remark~\ref{rem:additivecounter} shows that coefficients of absolute value $1$ do not suffice.  Remark~\ref{rem:literaltorsion} records an $\SL_2$-example with equal norm functions and invariant ratios $1$ and $t$.
\item \textbf{Theorem~\ref{thm:degree}.}  For a continuous conjugation-invariant $g$ on $\mathbb C$ with $g(z)=\log|z|+c+o(1)$, an auxiliary minimum $E_g$ defined by integral polynomials, and distinct primitive irreducible $P\in\mathbb Z[X]$ of total degree $N$, $\sum d_P(E_g-h_g(P))\le N\omega_g(r)+\log(1/r)$ for $0<r\le1$, with $\omega_g$ the modulus of continuity of $g$; for $G_s$ the right side is $O(\log N)$, and $E_g$ is at most the essential minimum.
\item \textbf{Proposition~\ref{prop:realLorentz} and Theorem~\ref{thm:rigidity}.}  At an infinite place and $0<T<\frac12$, the chart polynomial of every configuration of $k\ge4$ pairwise independent real vectors of the plane has at least two positive eigenvalues.  For weights $W(Z)$ of ordered bases defined by a density $g$ on the region $\sum_iy_i/l_i(Z)<1$, $l_i$ the squared successive distances, the polynomials $\sum_EW(\mathbf z_E)u^E$ are Lorentzian for all lists exactly when their quadratic contractions on lists of $q+2$ vectors have at most one positive eigenvalue, exactly when $W(Z)=c|\det Z|^\beta$ ($\beta\le2$ at infinity); at infinity this forces $g=c'\prod_iy_i^{\beta/2-1}$, and a quantitative form bounds $|\log W(Z)-\log W(\mathrm I)-\beta\log|\det Z||$.
\item \textbf{Theorems~\ref{thm:ldpline}--\ref{thm:shapeldp}, Proposition~\ref{prop:strongcooling}.}  Closed points of $\mathbb P^1_{\mathbb Q}$ of degree at most $N$, weighted by $e^{-\gamma N^2E}$ for $E=ch+\int f\,d\mu$ with $\gamma c>1$, satisfy a large deviation principle at speed $N^2$ for their orbit measure and height, with an arithmetic domain and an explicit rate (Theorem~\ref{thm:ldpline}).  For four lines this gives an isolated floor, a corner of the pressure at $T=\frac12$ for the coefficient $\gamma_*=4.4959192193\ldots$, and the equilibrium measure at $\gamma_*$, uniform outside six octahedral caps on a degree-four cover (Theorem~\ref{thm:quartet}); for two regular $q$-gons, $q$ with at least two distinct prime factors, the minimum chart free energy switches at $T=1/(2j)$, $1\le j\le q-1$ (Theorem~\ref{thm:polygons}); at the torsion minimum, cooling at speed $N^{2-\mathsf a}$, $0<\mathsf a<1$, has the rate $(\sqrt{\mathsf e}-1/\sqrt6)^2$ (Theorem~\ref{thm:cooling}); for $M$ distinct points the infimum of the capacity over all number fields tends to $\frac12$ (over a fixed number field it tends to infinity), and, for $\gamma>\frac12$ and joint degree at most $N_M\ge M!$, shape and capacity satisfy a large deviation principle with rate $c-\frac12$ (Theorems~\ref{thm:distinct} and~\ref{thm:shapeldp}); and, conditionally on a cited approximation theorem, a strong-cooling principle holds in every rank (Proposition~\ref{prop:strongcooling}).
\item \textbf{Theorem~\ref{thm:second}.}  The height $\hat h_4$ of four lines of Theorem~\ref{thm:four} below has second minimum $\log\frac{2+\tau}{2\tau^{1/3}}=0.42604909\ldots$, with $\tau>1$ the real number with $(\tau^2-1)^3=\tau^2$: for every algebraic $\lambda\ne0,1$ other than the primitive sixth roots of unity, $\hat h_4(\lambda)$ is at least this number, with equality exactly at the six roots of $\lambda^6-3\lambda^5+5\lambda^4-5\lambda^3+5\lambda^2-3\lambda+1$, the $\lambda$ for which $y^2=x(x-1)(x-\lambda)$ has $j$-invariant $256$, and the value is isolated.  The proof follows Zagier's auxiliary-function method; Remark~\ref{rem:second} compares the result with his theorem for the Weil height on the line $x+y+z=0$.  The same orbit and the number $\tau$ give the least non-zero value of the height $h(\alpha)+h(1/(1-\alpha))+h(1-1/\alpha)$ of Dresden and van Ittersum (\S\ref{subsec:credit}).
\item \textbf{Theorem~\ref{thm:packing}.}  If $\capa(\ell;m)>\frac12\beta(m)$, where $\beta$ is the entropy defect of Theorem~\ref{thm:floor}, then $\capa(\ell;m)-\frac12\beta(m)\ge3p_{\min}\gamma$, where $\gamma=\log\frac{2+\tau}{3\tau^{1/3}}$ and $p_{\min}$ is the least positive probability of the maximum-entropy chart law; equality holds exactly when the active matroid, whose bases are the active charts (the charts on the smallest face of the base polytope containing $m$), is a uniform matroid of rank $2$ on four elements plus coloops, with weights $\frac12$ and $1$ and cross-ratio a root of the sextic.  More generally the excess is bounded below by a fractional packing of four-line configurations among the active charts.  The proof uses a six-chart test (Proposition~\ref{prop:sixtest}), which bounds the distance of the logarithmic chart volumes from the chart-affine functions by the spreads of the four-line cross-ratios.
\item \textbf{Propositions~\ref{prop:visA} and~\ref{prop:visB}, Theorem~\ref{thm:visC}.}  Section~\ref{sec:vis} rewrites the identity in the proof of Theorem~\ref{thm:floor}: each local term of the excess $\capa-\frac12\beta$ is the minimum, over displacements $a\in\mathbb R^M$, which replace $\log|d_B|_v$ by $\log|d_B|_v+\sum_{i\in B}a_i$, of an integral of kernel--hull defects, of plane polygons at the infinite places and of unions of cosets of lattices at the finite places (Proposition~\ref{prop:trace}).  For subspaces $W_i$ of arbitrary rank of a $K$-vector space $V$ of dimension $d$, with weights $m_i>0$, $\sum_im_i\dim W_i=d$ and $\sum_im_i\dim(W_i\cap U)\le\dim U$ for all $K$-subspaces $U$, Theorem~\ref{thm:visC} writes the joint price as a positive combination of spectral visibility heights of addition maps, characterizes $\capa=0$ by complete flags of tight subspaces (the subspaces $U$ with equality) and the attainment of $0$ by common coordinate bases, and proves $\capa\ge1/(16Dd^{d+7})$ when $D\ge1$ is an integer with $Dm_i\in\mathbb Z$ and $\capa>0$, a bound that depends only on $D$ and $d$, not on $K$ or on the subspaces; the order $1/D$ cannot be improved, already for three lines.
\item \textbf{Theorem~\ref{thm:chart}.}  For $m$ in the base polytope, at a finite place the infimum of the local term is $\max_c\sum_B c_B\log|d_B|_v$.  At an infinite place it is
  $\max_c\bigl[\sum_B c_B\log|d_B|_v+\tfrac12H(c)\bigr]+\tfrac12\sum m_i\log m_i$,
  with $H$ the Shannon entropy.  In the language of soft-maxima, the local price
  is a soft-maximum over charts at temperature $0$ at finite places and at
  temperature $\tfrac12$ at infinite places; the same two temperatures occur in the direct-sum rule of the local
  tensor functionals of OpenAI~\cite[Thm.~A.1(2)]{OpenAIAC}
  (see~\S\ref{subsec:credit}).
\item \textbf{Theorem~\ref{thm:floor}.}  Using one chart law at all places gives
  $\capa\ge\tfrac12\beta$, where $\beta$ is the entropy defect of the weighted
  matroid.  For weights in the relative interior of the base polytope, equality
  holds exactly when every cross-ratio of the configuration is a root of unity.
\item \textbf{Theorem~\ref{thm:diamond}.}  For three saturated sublattices of a
  Euclidean lattice, a combination $D$ of covolumes of the sublattices and of
  their joins and meets equals an explicit index term plus an archimedean angle
  term, and $D\ge3hT$ with $h=\tfrac14\log\tfrac43$; equality holds exactly
  when the associated quotient triple is $L\otimes E$ for a Euclidean lattice $L$,
  the hexagonal lattice $E$ and its three minimal lines.  The same holds over every ring of integers
  (Theorem~\ref{thm:diamondK}).
\item \textbf{Theorem~\ref{thm:four}.}  For four lines in a plane with
  cross-ratio $\lambda$, the capacity
  $\capa_4=2\capa(\ell;\tfrac12,\tfrac12,\tfrac12,\tfrac12)$ of
  Section~\ref{sec:four} is a height $\hat h_4(\lambda)$ whose
  archimedean term is the logarithm of the half-perimeter of the triangle with
  vertices $0,1,\lambda$.  Its minimum is $\log\frac32$, attained at the
  primitive sixth roots of unity, and for a coprime abc triple $a+b=c$ it equals
  $\log c$.
\item \textbf{Theorem~\ref{thm:GS}.}  For the saturated span $W_S$ of a set
  $S$ of tensor products of the two vectors $e_0\pm e_1$ in $E^{\otimes n}$ the
  price is
  $h\sum_{u\in S}(n-2|u|)+\tau(S)$ with $\tau(S)\ge0$ a $2$-adic quantity that
  vanishes exactly when $S$ is a down-set.
\item \textbf{Theorems~\ref{thm:limits}--\ref{thm:subquot}.}  A theta-function
  version $J_t$ of the joint price interpolates between $J$ ($t\to0$) and $0$
  ($t\to\infty$); Poisson summation writes $J_t=J-D_{1/t}$, where $J_t$ is a
  statement about sublattices and $D_s$ a statement about projections of the
  dual lattice; and both $J_t\ge0$ and $D_s\ge0$.
\item \textbf{Theorem~\ref{thm:onelaw}.}  For $k\ge3$ distinct points of $\mathbb P^1$ with equal weights, among the lower bounds of the form~\eqref{eq:onelawbound} below (one chart law at every
  place, uniform in the configuration) the best is
  $\tfrac12\log\tfrac{2(k-1)}{k}+E_\infty(k)$, where $E_\infty(k)$ is a minimal
  archimedean energy; it is attained by the uniform law.
\item \textbf{Proposition~\ref{prop:temp}.}  The chart polynomial of $k$ points
  of $\mathbb P^1(K_v)$ at temperature $T$ has exactly one positive eigenvalue
  for all configurations if and only if $T\ge\tfrac12$ at an infinite place
  (for $k\ge4$; for $k=3$ it always has exactly one), and for every $T>0$ at a
  finite place.  By Remark~\ref{rem:Lorentz-n}, at a finite place the chart polynomial is Lorentzian for every $T>0$ in every dimension, a consequence of a theorem of Br\"and\'en and Huh, but for $n\ge3$ it need not be real stable.
\item \textbf{Theorem~\ref{thm:Einf}.}  $E_\infty(k)=\mathcal E_{\log}(S^2,k)/(k(k-1))+\frac12\log\frac{2k}{k-1}$, where $\mathcal E_{\log}(S^2,k)$ is the minimal logarithmic energy of $k$ points of the unit sphere; $E_\infty(3)=E_\infty(4)=0$ and $E_\infty(k)>0$ for $k\ge5$.  So the bound of Theorem~\ref{thm:onelaw} exceeds that of Theorem~\ref{thm:floor} exactly for $k\ge5$.
\item \textbf{Theorems~\ref{thm:stab-angle} and~\ref{thm:stab-diamondK}.}  The angle defect of Proposition~\ref{prop:angle} satisfies $\Phi-3hT\ge\frac3{32}(2R-1+e^{-2R})$, with $R$ the Riemannian distance of the Gram matrix to the hexagonal locus, for every $T\ge1$ over $\mathbb R$ and $\mathbb C$, and the constant $\frac3{16}$ of the quadratic regime is sharp; Remark~\ref{rem:stab-large} improves this to $\Phi-3hT\ge\frac18(\sqrt3R-1+e^{-\sqrt3R})$, with the same quadratic term.  In the setting of Theorem~\ref{thm:diamondK}, $D-3hT<\log2/(2d)$ forces all indices $i_{jk}$ to be $1$; in general the commensurability index of $M_\Lambda$ and the hexagonal lattice based at $X_1$ is at most $i_{12}i_{13}i_{23}$, and the distances $R_v$ at the infinite places are bounded in terms of $D-3hT$.
\item \textbf{Theorems~\ref{thm:residue} and~\ref{thm:DS}.}  Over a complete discretely valued field $F$ (for instance $K_v$, $\mathbb F_q(\!(t)\!)$ or $\mathbb C(\!(t)\!)$), a lattice norm minimizes the local term of a configuration of subspaces $W_i\subseteq F^n$ with positive weights $m_i$, $\sum_im_i\dim W_i=n$, if and only if the reduced configuration satisfies the dimension condition of Brascamp--Lieb type over the residue field.  For $M$-tuples of $r$-dimensional subspaces of $F^{kr}$, the local infimum equals the direct-sum linear programme for all configurations and all weights in their direct-sum polytopes exactly when the two corresponding polytopes coincide over the residue field, and otherwise the gap can be made at least a fixed multiple of $\ell=-\log|\varpi|$; for $r=1$ the polytopes coincide, so Theorem~\ref{thm:chart}(a) holds over $F$.
\item \textbf{Theorems~\ref{thm:mahler} and~\ref{thm:krylov}.}  The local infimum of Vandermonde matrices over a non-archimedean local field, for weights in the base polytope, is $-\log q\sum_{k,D}\psi(m(D))$, a sum over the residue classes $D$ of an explicit convex function $\psi$ of their weights, and for normalized Mahler matrices it vanishes exactly under a balance condition on these weights.  For a cyclic vector of $\varphi\in\GL_n(K)$ the normalized capacity of the Krylov matrices converges to an adelic Newton-polygon area, which vanishes exactly when the eigenvalue ratios are roots of unity.
\item \textbf{Theorem~\ref{thm:clifford}.}  For $M$ pairwise complementary $r$-dimensional subspaces of $\mathbb K^{2r}$, $\mathbb K\in\{\mathbb R,\mathbb C\}$, with equal weights, the archimedean energy vanishes exactly when $M\le\rho_{\mathbb K}(r)+2$, with $\rho_{\mathbb K}$ the Hurwitz--Radon numbers; this recovers a result of Iverson and O~\cite{IversonO}.
\end{itemize}

\subsection{Relation to earlier work}
\label{subsec:credit}
For rational weights $m_i$ the capacity is, up to normalization, the Arakelov height of a point of the geometric invariant theory
quotient $(\mathbb P^{n-1})^M/\!/\mathrm{SL}_n$ in the sense of Burnol and
Maculan~\cite{Burnol,Maculan,MaculanMem}, whose formula~\cite[Thm.~1.6, Cor.~1.7]{Maculan} expresses such a height as a sum
of local instability terms at all places; see also Zhang~\cite{ZhangGIT}.
For rational weights the GIT height of a zero-cycle is a positive multiple of
the capacity (the Chow metric of a zero-cycle is the product of Fubini--Study
metrics~\cite[Prop.~3.1]{RabindranathSawin}, and the term of an invariant
section vanishes by the product formula, and at each place the infimum over
$\mathrm{SL}_n(\bar K_v)$ equals the infimum over norms on $V\otimes K_v$), and the bound
$\capa\ge0$ is due to
Rabindranath and
Sawin~\cite[Thm.~3.5]{RabindranathSawin}, by the route that our proof of
Theorem~\ref{thm:floor} also takes: a basis has height
zero~\cite[Thm.~3.2]{RabindranathSawin}, the height is superadditive place by
place~\cite[Prop.~3.3]{RabindranathSawin}, and a semistable configuration is a
non-negative rational combination of bases (proof
of~\cite[Thm.~3.5]{RabindranathSawin}), which after normalization is a chart
law.  Their local bound at an infinite place is Hadamard's inequality, chart by
chart; in Theorem~\ref{thm:floor} it is instead the formula of
Theorem~\ref{thm:chart}(b), which brings in the entropy term.  Rabindranath and
Sawin also prove strict positivity for stable
zero-cycles~\cite[Thm.~3.6]{RabindranathSawin}.  For binary forms, a comparison of
the GIT height with weighted heights of invariants is in Shaska and
Shaska~\cite[Thm.~5]{ShaskaShaska}.  The archimedean term in
Theorem~\ref{thm:chart}(b) is Barthe's variational formula for rank-one
Brascamp--Lieb constants~\cite[\S2.2, Cor.~1, Props.~3 and~6]{Barthe}, written in the maximum-entropy form of
Singh--Vishnoi and Straszak--Vishnoi~\cite{SinghVishnoi}, \cite[\S8.3, (19)]{StraszakVishnoi}.
The hypothesis that $m$ lie in the base polytope is, at a real place, the finiteness condition for the rank-one
Brascamp--Lieb datum $(z_i)$ with exponents $m_i$, due to Barthe; for general data finiteness
is characterized by Bennett, Carbery, Christ and Tao~\cite[Thms.~1.13
and~1.15; Example~1.7]{BCCT}.  For the related capacity of completely positive
operators and its relation to Brascamp--Lieb constants,
see~\cite[Def.~2.6 and Lemma~4.4]{GGOW}.  The
roof-function formalism of Burgos Gil, Philippon and Sombra~\cite[Thms.~4.1.6 and~4.2.5]{BGPS}
likewise expresses heights through Legendre--Fenchel duals of local metric
functions; Remark~\ref{rem:roof} compares it with the product-formula form of the chart law in Section~\ref{sec:vis}.  The
identification of the infimum over norms at a finite place with $\max_{c\in\cl(m)}\ip c{x_v}$ (Theorem~\ref{thm:chart}(a)), the entropy term in the bound from a common law across places
(Theorem~\ref{thm:floor}), the optimality of the uniform law
(Theorem~\ref{thm:onelaw}) and the equality criterion of
Theorem~\ref{thm:floor} do not appear in these
sources to our knowledge.  The matroid-theoretic side of the equality
criterion is due to Pendavingh and van
Zwam~\cite[Thm.~2.27 and Cor.~2.28]{PendavinghvanZwam}: a matrix over a
partial field can be scaled, by rows and columns, so that all its non-zero
subdeterminants lie in a sub-partial field $\mathbb P'$ if and only if all its
cross ratios lie in $\mathbb P'$.  For $\mathbb P'=(K,\mu(K))$ this gives the
reformulation in the remark following Theorem~\ref{thm:floor}, up to a common
factor of the chart volumes.  The soft maximum
$\operatorname{soft}_w(a)=w\log\sum_je^{a_j/w}$, with
$\operatorname{soft}_0=\max$, is used for tensors by OpenAI: a direct sum on
a finite set $S$ of points of the plane combines the values of the summands
by $\operatorname{soft}_{W(S)}$, where $W(S)$ is the normalized mean width
of~$S$~\cite[\S A1 and Thm.~A.1(1)]{OpenAIAC}, \cite[\S1.1 and
Def.~1.2(iii)]{OpenAISAC}.  For the local tensor functionals $P_v$
of~\cite[Thm.~A.1(2)]{OpenAIAC}, which take the value $\lambda\log|c|_v$ on a
scalar~$c$, the direct-sum rule is $\operatorname{soft}_{W(S)+\lambda/2}$ at
the infinite places and $\operatorname{soft}_{W(S)}$ at the finite places.
For a direct sum at a single point, where $W(S)=0$, and after division
by~$\lambda$, these are the temperatures $\tfrac12$ at every infinite place
and $0$ at every finite place.  In Theorem~\ref{thm:chart} the same two
temperatures occur for a different quantity, the infimum of the local term
over norms, in the variational form $\max_c[\ip{c}{x_v}+T\,H(c)]$ of a soft
maximum, with $c$ restricted to chart laws, up to an additive constant.  The
archimedean term of the height $\hat h_4$ of Theorem~\ref{thm:four} is the
logarithm of the mean width of $\{0,1,\lambda\}\subset\mathbb C$, normalized to
give a segment its length (half the perimeter of the triangle, counting a
segment twice); in~\cite[Thm.~1.1(1) and Fig.~1]{OpenAIEG} this mean width is
the price of a bit shared by three sites (see also~\cite[\S\S1.1--1.2]{OpenAISAC}).
For Theorem~\ref{thm:diamond}
the two-subspace inequality $H(\langle Z,Y\rangle)H(Z\cap Y)\le H(Z)H(Y)$ is due
to Schmidt and to Struppeck--Vaaler~\cite{Schmidt,StruppeckVaaler}; the sharp
Gaussian constants behind the archimedean bound are those of Brascamp--Lieb,
Lieb and Beckner~\cite{BrascampLieb,Lieb,Beckner}; and the hexagonal lattice
is the Hermite extremal lattice in dimension two (every positive binary
quadratic form is equivalent to a reduced form $ax^2+2bxy+cy^2$ with
$0<a\le c$ and $2|b|\le a$, which has minimum $a$, since it is at least
$a\bigl((|x|-|y|)^2+|xy|\bigr)$, and determinant $ac-b^2\ge\tfrac34a^2$, with
equality only for $a=c=2|b|$).  Slopes of tensor products
of lattices are studied in~\cite{CoulangeonNebe,Andre}.  The height
$\hat h_4$ of Theorem~\ref{thm:four} is a variant of the Zhang--Zagier heights
on $\mathbb P^1\smallsetminus\{0,1,\infty\}$~\cite{Zagier}; the real local term
is $-2\log$ of the Brascamp--Lieb constant of the four vectors $(1,0),(0,1),(1,1),(1,\lambda)$ of the plane with exponents $\tfrac12$
(\cite[\S4, (8)]{BBCF}).  This height is not the height pairing that the cross-ratio itself gives: if the four points of $\mathbb P^1(\mathbb Q)$, taken in a suitable order $p_1,\dots,p_4$, have cross-ratio $\lambda$, then the augmented height pairing of $p_1-p_2$ and $p_3-p_4$ is $\lambda$, with local pairings $\log|\lambda|_v$ whose sum over all places is zero (a classical fact; see Bakker and Sert\"oz~\cite[Thm.~A and (1.4), (1.5)]{BakkerSertoz}, who treat it for linear subspaces of $\mathbb P^n$; for these, the archimedean pairing as the logarithm of the absolute value of the cross-ratio, and its lift to $\mathbb C^\times\otimes\mathbb Q$, were also obtained by Goncharov~\cite[Thms.~1.3 and~1.6]{Goncharov}), whereas $\hat h_4(\lambda)$ is obtained from an infimum over norms and is at least $\log\frac32$.
The theta inequalities of Section~\ref{sec:theta} are
related to Gaussian lattice-coset inequalities~\cite{RegevSD} and to the theta
invariants of Bost~\cite{BostTheta}.  Section~\ref{sec:onelaw} uses
negative type and generalized roundness~\cite{Schoenberg,Enflo,LTW,Faver},
Lorentzian polynomials~\cite{BrandenHuh}, and compares with adelic capacity
theory~\cite{Cantor,Rumely,BakerRumely}.

For the sections added in Version~3: the extremal configurations for the logarithmic energy on the sphere that are known for small $k$, which by Theorem~\ref{thm:Einf} are those of $E_\infty(k)$, are due to Dragnev, Legg and Townsend, Kolushov and Yudin, Andreev, and Cohn and Kumar, and the asymptotics of the minimal energy to Bétermin and Sandier, following a conjecture of Rakhmanov, Saff and Zhou (Remark~\ref{rem:Einf}); the energy itself is the discrete energy of Fili, Petsche and Pritsker~\cite{FPP}.  The Lorentzian property in Remark~\ref{rem:Lorentz-n} is a consequence of~\cite[Thm.~3.14]{BrandenHuh}.  Theorem~\ref{thm:residue} is a form of the principle that minima of local heights occur at points with semistable reduction (Burnol, Zhang, Maculan; Remark~\ref{rem:DVF-credit}), and the threshold of Theorem~\ref{thm:clifford} is that of Iverson and O~\cite{IversonO}.  For Vandermonde matrices with point masses, Theorem~\ref{thm:mahler} gives the classical lower bound of Amice and Bhargava~\cite{Amice,Bhargava}.

For the sections added in Version~4: Theorem~\ref{thm:second} is the analogue, for $\hat h_4$, of Zagier's determination of the least non-zero value of the Weil height on the line $x+y+z=0$ in $\mathbb P^2$~\cite[\S3B, Thm.~1$'$, p.~490]{Zagier} (Remark~\ref{rem:second}(iii)): Zagier uses the maximum norm at every place, $\hat h_4$ the $\ell^1$-norm at the infinite places, and his extremal points have $\cJ=-1$, ours $\cJ=1$, where $\cJ(\lambda)=(\lambda^2-\lambda+1)^3/(\lambda^2(1-\lambda)^2)$, so that $256\,\cJ(\lambda)$ is the $j$-invariant of $y^2=x(x-1)(x-\lambda)$ (Section~\ref{sec:second}).  The proof follows Zagier's auxiliary-function method~\cite[Lemma, p.~487]{Zagier}, with the single auxiliary function $\log|\cJ|$, and Zagier also shows that his least values are isolated~\cite[\S3A, pp.~488--489, and p.~490]{Zagier}.  The orbit $\cJ(\lambda)=1$ and the number $\tau$ already occur for a different height.  Dresden proved that the two smallest values of $h(\alpha)+h(1/(1-\alpha))+h(1-1/\alpha)$ for algebraic integers $\alpha$ are $0$ and $0.4218\ldots$~\cite{Dresden98}; in the table of van Ittersum, whose method generalizes the proofs of Zagier and Dresden and applies to all algebraic $\alpha$, this value is $0.42180\ldots$, with equality at a root of $(z^2-z+1)^3-(z^2-z)^2$~\cite[\S5 and Table~1]{vanIttersum}, which is the polynomial~\eqref{eq:sextic}.  His heights are sums of Weil heights over an orbit, with the maximum norm at every place, whereas $\hat h_4$ has the $\ell^1$-norm at the infinite places (Remark~\ref{rem:second}(iii)); the archimedean step of the proof, Lemma~\ref{lem:archmin}, minimizes a mean rather than a maximum at fixed $|\cJ|$.  At each conjugate of a root $\alpha$ of~\eqref{eq:sextic} exactly one of the three terms $\log^+|\alpha|$, $\log^+|1/(1-\alpha)|$, $\log^+|1-1/\alpha|$ is non-zero, and it is $\log\tau$, by Remark~\ref{rem:second}(ii); as $\alpha$ and $1-\alpha$ are units, $h(\alpha)+h(1/(1-\alpha))+h(1-1/\alpha)=\log\tau=0.42180\ldots$ at these roots.  For the height $h(\alpha)+h(1-\alpha)$ of Zagier's Theorem~1, Doche obtained a gap to the right of its least value and studied the limit points of its spectrum~\cite{DocheMC,DocheJTNB}; see the survey of Smyth~\cite[\S6.5]{SmythSurvey}.  The statement of Theorem~\ref{thm:second}, its value $\log\frac32+\gamma$ for $\hat h_4$, and Theorem~\ref{thm:packing} do not appear in these sources to our knowledge.  In Section~\ref{sec:vis} the kernel--hull defects are those of~\cite{BakerC1,BakerVC}, and Remark~\ref{rem:roof} compares Proposition~\ref{prop:visA} with the toric height formalism of Burgos Gil, Philippon and Sombra~\cite{BPSminima}.

For the sections added in Version~5: at a real place, Theorem~\ref{thm:adelicBL}(1) rests on Lieb's theorem that centred Gaussian inputs determine the Brascamp--Lieb constant~\cite{Lieb}, in the form of~\cite[Thm.~1.9]{BCCT}, and for rational exponents and real data the capacity of the associated completely positive operator of Garg, Gurvits, Oliveira and Wigderson is $C_v^{-2}$~\cite[Def.~2.6 and Lemma~4.4]{GGOW} (see also~\cite{ChindrisDerksen}).  At a finite place, Johnsrude proved that, for data whose kernels have trivial intersection, as ours do, a finite Brascamp--Lieb constant over a non-discrete non-archimedean local field is attained by indicator functions of the images of one lattice~\cite[Thm.~1.6 and Cor.~4.17]{Johnsrude}; our proof uses instead Christ's theorem for finite abelian groups~\cite[Thm.~1.1]{Christ}.  For locally compact abelian groups, Bennett and Cowling factor the Brascamp--Lieb constant into a vector-group part and a totally disconnected part, among others~\cite[Thm.~1.4]{BennettCowling}, and their Example~2.6 is the ring of adeles of $\mathbb Q$~\cite[Ex.~2.6]{BennettCowling}; they do not compute the totally disconnected factor as a product over the primes or relate the constant to a height.  For Young's inequality, the datum $(x,y)\mapsto(x,y,x-y)$, Wu and Yang computed the sharp constant on every second countable locally compact group~\cite[Thm.~1.1]{WuYang}; on a product of $\mathbb R^n$ with a totally disconnected group it is the Euclidean constant to the power $n$~\cite[\S10]{WuYang}, and $\mathbb A_K=\prod_{v\mid\infty}K_v\times\mathbb A_{K,f}$ with $\prod_{v\mid\infty}K_v\cong\mathbb R^{[K:\mathbb Q]}$; this is the Young case of Theorem~\ref{thm:adelicBL}, in which every finite factor is~$1$ (Example~\ref{ex:adelicBL}).  For rational weights, Lemma~\ref{lem:localglobal} has the shape of Maculan's fundamental formula~\cite[Thm.~1.6 and Cor.~1.7]{Maculan}, after Burnol~\cite{Burnol} and Zhang~\cite{ZhangGIT}, for the point $(W_i)_i$ of a product of Grassmannians in their Pl\"ucker embeddings, with the norms induced by those in the definition of $\Phi_v$, up to the division by a common denominator of the weights.  Up to constants independent of the data, Gressman characterized Brascamp--Lieb constants by invariant polynomials that are determinants of block matrices whose blocks are scalar multiples of the data maps~\cite[\S3, Lemmas~2 and~3]{Gressman}; the charts of Theorems~\ref{thm:rankchart} and~\ref{thm:rankreal} are the coefficients of the generic such determinant, and those theorems are exact.  At real places a compact-frame formula for the Brascamp--Lieb constant in every rank is due to Bennett, Bez, Cowling and Flock~\cite[Thm.~3.1]{BBCF}, and Bez, Gauvan and Tsuji read it as a geometric programme followed by a minimization over orthogonal groups~\cite[Prop.~4.1]{BezGauvanTsuji}.  The limit in Theorem~\ref{thm:rankchart}(b) can also be obtained from the theorem of Franks and Walter on invariant projections of tensor powers~\cite[Thm.~1.1]{FranksWalter}, which is stated with $\limsup$, together with the supermultiplicativity used in the proof; they note that it can be deduced from work of Zhang~\cite{ZhangAR}.

For the sections added in Version~6: at $s=\infty$, Theorem~\ref{thm:transition} is Zagier's theorem for the Weil height on the line $x+y+z=0$~\cite[\S3B, Thm.~1$'$]{Zagier}, and the proof for the other exponents follows his auxiliary-function method, as in Theorem~\ref{thm:second}.  The fields with a product formula of Section~\ref{sec:pff} are the proper adelic curves of Chen and Moriwaki~\cite[\S3.1, (3.1)]{ChenMoriwaki}; the conditions at the archimedean places in Section~\ref{sec:pff} hold for every such curve~\cite[Props.~3.1.1 and~3.1.2]{ChenMoriwaki}, and the notion goes back to Gubler's $M$-fields~\cite[Defs.~2.1 and~2.3]{GublerM}.  Lemma~\ref{lem:sixcomplete} is the field case of the confinement theorem of Pendavingh and van Zwam~\cite[Cor.~2.28]{PendavinghvanZwam}; the four-label criterion used for Proposition~\ref{prop:realLorentz} is~\cite[Prop.~3.3]{BHKL}; and at real places the sufficiency in Theorem~\ref{thm:rigidity} and in Proposition~\ref{prop:temp} also follows from a theorem of Anari, Liu, Oveis Gharan and Vinzant~\cite{ALOV}.  For the essential minimum of heights $h_g$ on the line, Burgos Gil, Menares, Qu and Sombra prove a duality formula~\cite{BMQS}, which Remark~\ref{rem:BMQS} uses to read Theorem~\ref{thm:degree}, and for the stable Faltings height of elliptic curves Burgos Gil, Menares and Rivera-Letelier proved that at least two values lie below the essential minimum, which they computed to five decimal places~\cite{BMRL}.  Theorem~\ref{thm:rigidity} uses the characterization of Lorentzian polynomials by quadratic derivatives of Br\"and\'en and Huh~\cite{BrandenHuh}, and its implication from~(2) to~(3) is the sufficiency half of Proposition~\ref{prop:temp}.  In Section~\ref{sec:ldp}, the covering argument of Lemma~\ref{lem:covering} is, on $\mathbb P^1$, Zhang's argument for arithmetic ampleness~\cite[\S4]{ZhangPositive}; the count of algebraic integers whose conjugates follow a prescribed distribution, with the logarithmic energy as exponent, is due to Orloski and Sardari~\cite[Thm.~1.13]{OrloskiSardari}, and the criterion by integral polynomials that the conditions~\eqref{eq:moving} extend by a height is due to Smith~\cite[Thm.~1.5]{Smith} for subsets of $\mathbb R$ and to Orloski and Sardari~\cite[Def.~1.2]{OrloskiSardari} and~\cite{OrloskiSardariLimit} for subsets of $\mathbb C$, and Theorem~\ref{thm:ldpline} adds the height, the Gibbs weight and the large deviation form; the equilibrium measure in Theorem~\ref{thm:quartet}(4) is of the type found by Brauchart, Dragnev, Saff and Womersley for several sources on the sphere~\cite{BDSW}; Proposition~\ref{prop:strongcooling} is stated conditionally on a theorem of Szachniewicz~\cite[Thm.~2.10.3]{Szachniewicz}, which it uses as printed; and the lower half of Theorem~\ref{thm:distinct}(2) is Theorem~\ref{thm:onelaw} with Theorem~\ref{thm:Einf}.

\emph{Later and earlier work.}  The first version of this paper was posted on 16 December 2026.  Afterwards, Rodgers~\cite{Rodgers2}, in a preprint dated 18 December 2026, proved for pair-clean triples, in his terminology, of rank-$k$ sublattices $U_1,U_2,U_3$ of $\mathbb Z^{2k}$ with $U_i\oplus U_j=\mathbb Z^{2k}$ for $i\ne j$, and every unimodular metric, the bound $\frac14\log\frac43$ for the normalized mean logarithmic covolume, attained by $A_2^{\oplus k}$~\cite[appendix, theorem on product-metric tensor-power shadows, part~(ii)]{Rodgers2}, which is a special case of Theorem~\ref{thm:diamond}.  Duchet-Annez~\cite{DA1,DA2}, in the second versions, of 29 December 2026, of preprints first posted on 20 December 2026, treated $k$ pairwise complementary sublattices of rank $r$ of a unimodular Euclidean lattice of rank $2r$: a mean floor $\frac r4\log\frac{2(k-1)}k$ plus half the mean logarithm of the pairwise indices, which is a lattice form of the bound of Theorem~\ref{thm:floor} at the uniform weights (for $r=1$, that is for $k$ points of the projective line, Theorem~\ref{thm:onelaw} improves the bound of Theorem~\ref{thm:floor} by $E_\infty(k)$, which is positive for $k\ge5$), and, for $k=3$, the sharp bound $\frac r4\log\frac43$ with equality exactly for tensor products with the triangular lattice, which is the unimodular case of Theorem~\ref{thm:diamond}.  Earlier, Rodgers posted three related works.  On 15 December 2026~\cite{Rodgers1} he constructed a system of measured subspaces in which one matrix of weights $w$ on the entries of an integral matrix $V$, with row sums one and prescribed column sums, bounds the losses at all primes by $\sum w_{ji}\log|V_{ji}|+\frac12\sum w_{ji}\log(1/w_{ji})$, and showed that the coefficients $1$ and $\frac12$ cannot be lowered~\cite[Thm.~6.1 and \S6.8]{Rodgers1}; the maximum of the right side over such $w$ is the infimum, over rescalings of the columns, of the sum of the logarithms of the Euclidean norms of the rows less the rescaling paired with the column sums, and for square matrices the estimate is Hadamard's inequality~\cite[Prop.~8.1 and \S8.1]{Rodgers1}.  On 16 December 2026, hours before the first version of this paper, he defined for a rational matrix $V$ with columns $z_i$ the scalar capacity $c_\infty(x)=\max\bigl[\sum_Bc_B\log|\det V_B|+\frac12H(c)\bigr]$, the maximum over probability laws $c$ on column bases with marginals $x$, and proved $c_\infty(x)=\inf_{t\in\mathbb R^M}\bigl[\frac12\log\det\bigl(\sum_ie^{2t_i}z_iz_i^{\mathsf T}\bigr)-\langle x,t\rangle\bigr]$ by the Cauchy--Binet formula and convex duality~\cite[(8.1) and Lemma~8.1]{RodgersTS}; after steps~(1) and~(2) of the proof of Theorem~\ref{thm:chart}(b), that theorem at a real place is this identity.  He compared it with a linear programme over grouped minors at each prime~\cite[Thm.~8.3]{RodgersTS}, which for lines has the value of the right side of Theorem~\ref{thm:chart}(a) but is not identified there with the infimum over norms, and he restated the identity in~\cite[Thm.~8.1]{Rodgers2}.  The same capacity is~(5.6) of a monograph that he posted later on 16 December 2026, also before the first version of this paper, where it is used in Main Theorem~C~\cite[(5.6) and Main Thm.~C]{RodgersAG}.  To our knowledge the two preprints~\cite{Rodgers1,RodgersTS} contain neither the entropy floor of Theorem~\ref{thm:floor} nor its equality criterion, nor Theorem~\ref{thm:onelaw}.

\subsection{Conventions}
Throughout, $K$ is a number field, $v$ runs over its places, $|\cdot|_v$ is the
absolute value extending the usual absolute value of $\mathbb Q_p$
($p\le\infty$), so that $|\cdot|_v$ is the ordinary absolute value at complex
places, and $n_v=[K_v:\mathbb Q_v]/[K:\mathbb Q]$.  Then
$\sum_v n_v\log|x|_v=0$ for $x\in K^\times$ and $\sum_{v\mid\infty}n_v=1$.
For a finite set of probability weights $c$ we write $H(c)=-\sum c_B\log c_B$.

Version~2 writes out the proofs of several facts that Version~1 used
without proof: the dual of a quotient norm, the minimal polynomial form of
the height $\hat h_4$ of Section~\ref{sec:four}, the index of a sublattice in
its saturation, the converse half of the equivalence in Theorem~\ref{thm:four}(4),
and the case $k=3$ of Proposition~\ref{prop:temp}.  It gives
exact references for the existence of orthogonal bases, Sion's minimax
theorem and Kronecker's theorem, adds locators to several other references,
describes the computation in the last part of
Example~\ref{ex:diamond} and proves that the inequality there is strict, and
writes out the example of
Remark~\ref{rem:nonfree}.  It also corrects several sentences of Version~1.
The abstract gave the joint price with the wrong sign: it is $\deg V$ minus
$\sum_im_i\deg\ell_i$.  The abstract and the bullet for
Theorem~\ref{thm:four} in \S\ref{subsec:results} misstated the capacity of
four lines by a factor of $2$: it is
$\capa_4=2\capa(\ell;\frac12,\frac12,\frac12,\frac12)$ that equals
$\hat h_4(\lambda)$, with minimum $\log\frac32$, and $\log c$ for an abc
triple.  The abstract called the vectors of Theorem~\ref{thm:GS} minimal
vectors, but $e_0+e_1$ is not a minimal vector, and the abstract and the
bullet for Theorem~\ref{thm:GS} now say saturated span, as the theorem does.
The first paragraph of the introduction asserted the existence of a basis
adapted to two subspaces of a lattice, which holds for vector spaces but not
for lattices.  In \S\ref{subsec:credit} the identification of the capacity
with a height on a quotient is now stated for rational weights and up to
normalization, and the real local term of $\hat h_4$ is $-2\log$ of a
Brascamp--Lieb constant, not the constant itself.  After
Theorem~\ref{thm:onelaw} the term $E_\infty(k)$ is no longer called an
improvement, since Version~2 proves only $E_\infty(k)\ge0$.  The credit in
\S\ref{subsec:credit} to the manuscripts of OpenAI is corrected: the two
manuscripts cited there~\cite{OpenAIEG,OpenAISAC} do not attach a temperature
to each place.  The introduction now also cites Bennett,
Carbery, Christ and Tao, Garg, Gurvits, Oliveira and Wigderson, Shaska and
Shaska, Bakker and Sert\"oz, and Goncharov, and credits the bound $\capa\ge0$ for rational weights to Rabindranath
and Sawin; accordingly the sentence of \S\ref{subsec:credit} on what does not
appear in these sources now names the entropy term in the bound from a common
law across places, not the common law itself.  Remark~\ref{rem:adelic} credits the fixed-$N$ form of its principle to Baker
and Rumely, and cites the fixed-$N$ energy formula of Fili, Petsche and
Pritsker for the Arakelov height.  The statements of the theorems, propositions, lemmas and
corollary, and the numbering, are as in Version~1.

Version~3 adds Remark~\ref{rem:Lorentz-n} and \S\ref{subsec:Einf} to Section~\ref{sec:onelaw}, and Sections~\ref{sec:stab}--\ref{sec:clifford}: the identification of $E_\infty(k)$ with the minimal logarithmic energy on the sphere and its positivity for $k\ge5$ (Theorem~\ref{thm:Einf}); the stability of the three-subspace inequality (Theorems~\ref{thm:stab-angle} and~\ref{thm:stab-diamondK}); the residue criterion and the comparison of polytopes over complete discretely valued fields, with Theorem~\ref{thm:chart}(a) over such fields (Theorems~\ref{thm:residue} and~\ref{thm:DS}, Lemma~\ref{lem:JH}); Vandermonde, Mahler and Krylov matrices (Theorems~\ref{thm:mahler} and~\ref{thm:krylov}); and half-dimensional planes at an infinite place (Theorem~\ref{thm:clifford}).  It adds the corresponding parts of the abstract and of \S\S\ref{subsec:results} and~\ref{subsec:credit}, including the paragraph on later and earlier work.  It also corrects the credit to OpenAI in \S\ref{subsec:credit}: a temperature
attached to each place, $W(S)+\lambda/2$ at the infinite places and $W(S)$ at
the finite places, occurs in the direct-sum rule for tensors
of~\cite[Thm.~A.1(2)]{OpenAIAC}, a manuscript that Version~2 did not cite;
for a direct sum at one point and after division by~$\lambda$ these are the
same temperatures $\tfrac12$ and $0$ as in Theorem~\ref{thm:chart}.  The statements of Version~2 and their numbers are unchanged; the added statements are numbered from~\ref{rem:Lorentz-n} on.

Version~4 adds Sections~\ref{sec:second}--\ref{sec:packing}: the second minimum of $\hat h_4$ (Theorem~\ref{thm:second}); the chart law as a visibility law, with Propositions~\ref{prop:visA} and~\ref{prop:visB}, which rewrite the identity in the proof of Theorem~\ref{thm:floor}, Proposition~\ref{prop:visB}(3), which extends the equality criterion of Theorem~\ref{thm:floor} to every $m$ in the base polytope, with the active charts in place of all charts, and Theorem~\ref{thm:visC} for subspaces of arbitrary rank; and the packing of four-line defects, with the bound for the excess over the entropy bound (Theorem~\ref{thm:packing}).  It adds the corresponding parts of the abstract and of~\S\S\ref{subsec:results} and~\ref{subsec:credit}, replaces the clause of~\S\ref{subsec:credit} that the chart law is not identified with a roof function by a reference to Remark~\ref{rem:roof}, and adds an ancillary script that encloses the constants of Theorem~\ref{thm:second} by interval arithmetic.  The statements of Version~3 and their numbers are unchanged; the added statements are numbered from~\ref{thm:second} on, and the added equations from~\eqref{eq:sextic} on.

Version~5 adds Sections~\ref{sec:adelicBL}--\ref{sec:rankfloor}: the adelic Brascamp--Lieb constant (Theorem~\ref{thm:adelicBL}, stated in~\S\ref{subsec:results} as Theorem~A), with the decomposition of the capacity into local infima in every rank (Lemma~\ref{lem:localglobal}) and the attainment of the local infimum at a finite place by a lattice norm (Lemma~\ref{lem:finiteBL}); the chart law at every rank, for rational weights (Theorem~\ref{thm:rankchart}) and for real weights (Theorem~\ref{thm:rankreal}); and lower bounds for the capacity in higher rank, from direct-sum charts of different ranks (Theorem~\ref{thm:descrank}) and from intersections and sums (Theorem~\ref{thm:intsum}), with the examples of Example~\ref{ex:rankfloor}.  It adds the corresponding parts of the abstract and of~\S\S\ref{subsec:results} and~\ref{subsec:credit}, two sentences to the remark after Theorem~\ref{thm:chart} and one to Remark~\ref{rem:adelic}, and, in two sentences of the abstract and in their bullets in~\S\ref{subsec:results}, the hypotheses of Theorems~\ref{thm:chart} and~\ref{thm:onelaw} (weights in the base polytope; $k\ge3$ distinct points with equal weights), and, in the abstract's account of Theorem~\ref{thm:chart}(b), the term $\frac12\sum_im_i\log m_i$, which the abstracts of Versions~1--4 omitted.  The statements of Version~4 and their numbers are unchanged; the added statements are numbered from~\ref{thm:adelicBL} on, and the added equations from~\eqref{eq:auxtransf} on.

Version~6 adds Sections~\ref{sec:transition}--\ref{sec:ldp}: the second minimum of $G_s$ at every exponent $0<s\le\infty$ (Theorem~\ref{thm:transition}), with an ancillary script for its finite inequalities; the floor, the six-chart test and the gap over fields with a product formula, and additive relations among marked monomials (Theorems~\ref{thm:pff} and~\ref{thm:additive}, with Remarks~\ref{rem:pffA}--\ref{rem:literaltorsion}); a simultaneous degree bound below an auxiliary minimum (Theorem~\ref{thm:degree}); the threshold for real configurations (Proposition~\ref{prop:realLorentz}) and the rigidity of successive-distance weights (Theorem~\ref{thm:rigidity}); and large deviation principles for Galois orbits (Theorems~\ref{thm:ldpline}--\ref{thm:shapeldp} and Proposition~\ref{prop:strongcooling}), with an ancillary script for the constants of Theorem~\ref{thm:quartet}(4).  It adds the corresponding parts of~\S\S\ref{subsec:results} and~\ref{subsec:credit}, and one sentence after Proposition~\ref{prop:temp}.  The abstract is shortened: its first paragraph states Theorem~A and the main results of Version~6, and its second lists the results of the earlier versions, whose statements are in~\S\ref{subsec:results}.  The title is changed from \emph{The uniform chart law is optimal at every place}.  The statements of Version~5 and their numbers are unchanged; the added statements are numbered from~\ref{thm:transition} on, and the added equations from~\eqref{eq:ABs} on.

\section{The chart law}
\label{sec:chart}

\subsection{Positions, charts, capacity}
\label{subsec:positions}
Let $V=K^n$ with standard basis $e_1,\dots,e_n$, and let $z_1,\dots,z_M\in V$
span $V$; put $\ell_i=Kz_i$.  Let $m_1,\dots,m_M>0$ with $\sum m_i=n$.  A
\emph{chart} is a set $B\subseteq\{1,\dots,M\}$ with $|B|=n$ and
$d_B=\det(z_i)_{i\in B}\neq0$, and $\ch$ denotes the set of charts.  A
\emph{chart law} is a probability law $c=(c_B)_{B\in\ch}$ whose marginals
$\sum_{B\ni i}c_B$ equal $m_i$; $\cl(m)$ is the set of chart laws.  It is
non-empty exactly when $m$ lies in the base polytope of the matroid of the
$z_i$, and we assume this throughout.

A \emph{position} $g=(\|\cdot\|_v)_v$ consists of a norm on $V_v=V\otimes K_v$
at each place: a Euclidean ($K_v=\mathbb R$) or Hermitian ($K_v=\mathbb C$) norm
at each infinite place, an ultrametric norm at each finite place, and the
maximum norm in the basis $(e_i)$ at all but finitely many places.  Over a
local field every ultrametric norm on a finite-dimensional space has an
orthogonal basis $f_1,\dots,f_n$, that is,
$\|\sum a_jf_j\|=\max_j|a_j|\|f_j\|$ (Goldman--Iwahori~\cite[Prop.~1.1, p.~139]{GoldmanIwahori}, whose
standing hypothesis, a field complete for a discrete valuation with finite
residue field, holds for $K_v$; their absolute value is $|\cdot|_v^{\,s}$ for
a constant $s>0$, and a basis orthogonal in their sense for the norm
$\|\cdot\|^{s}$ is orthogonal for $\|\cdot\|$).  For such a norm the determinant norm
on $\wedge^n V_v$ is given by $\|e_1\wedge\dots\wedge e_n\|_v=\prod_j\|f_j\|_v/|\det(f_1,\dots,f_n)|_v$,
which does not depend on the orthogonal basis.  Indeed, if $f'_k=\sum_ja_{jk}f_j$ is another orthogonal basis, then
$\prod_k\|f'_k\|=\prod_k\max_j|a_{jk}|\|f_j\|\ge\max_\pi\prod_k|a_{\pi(k)k}|\|f_{\pi(k)}\|\ge|\det a|\prod_j\|f_j\|$, where $\pi$ runs over the permutations, by the ultrametric inequality applied to the expansion of $\det a$ over permutations, and the same argument for $a^{-1}$ gives the
reverse inequality, so $\prod\|f_j\|/|\det f|$ is unchanged.
At an infinite place with Gram matrix $A$ of $(e_i)$ it is $(\det A)^{1/2}$.
Put
\[
\Phi_v(g_v)\;=\;\sum_i m_i\log\|z_i\|_v-\log\|e_1\wedge\dots\wedge e_n\|_v,\qquad
J_g\;=\;\sum_v n_v\Phi_v(g_v).
\]
Writing $\Delta_g(W)=\sum_v n_v\log\|w_1\wedge\dots\wedge w_r\|_v$ for a subspace
$W$ with basis $w_1,\dots,w_r$ (independent of the basis by the product
formula; it is minus the normalized Arakelov degree), one has
$J_g=\sum_i m_i\Delta_g(\ell_i)-\Delta_g(V)$.  Changing $g$ by a scalar at one
place does not change $J_g$ since $\sum m_i=n$.  The \emph{capacity} is
\[
\capa(\ell;m)\;=\;\inf_g J_g .
\]
Let $x_v=(\log|d_B|_v)_{B\in\ch}$ and, for a chart law $c$,
$\ip{c}{x_v}=\sum_Bc_B\log|d_B|_v$.

\subsection{The chart-law formula}

\begin{theorem}[Chart law]\label{thm:chart}
Let $m$ lie in the base polytope.
\begin{enumerate}[label=(\alph*)]
\item If $v$ is finite, then
$\displaystyle\inf_{g_v}\Phi_v(g_v)=\max_{c\in\cl(m)}\ip{c}{x_v}$.
\item If $v$ is infinite, then
$\displaystyle\inf_{g_v}\Phi_v(g_v)=\max_{c\in\cl(m)}\Bigl[\ip{c}{x_v}+\tfrac12H(c)\Bigr]+\tfrac12\sum_im_i\log m_i$.
\item $\capa(\ell;m)=\sum_vn_v\inf_{g_v}\Phi_v(g_v)$.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{lem:detsub}
Let $v$ be finite, $w_1,\dots,w_M>0$, and give $K_v^M$ the norm $N(\lambda)=\max_i|\lambda_i|w_i$.  Let $\epsilon_1,\dots,\epsilon_n$ be a basis of a subspace $R$, and $g_j=\sum_ka_{jk}\epsilon_k$ an orthogonal basis of $R$ for $N$ (it exists by~\cite{GoldmanIwahori}).  Then
$\prod_jN(g_j)/|\det a|=\max_B|\mu_B(\epsilon)|\,w_B$, where $\mu_B(\epsilon)$ is the $n\times n$ minor of the matrix of the $\epsilon_j$ on the columns $B$ and $w_B=\prod_{i\in B}w_i$.  The left side is the determinant norm of $\epsilon_1\wedge\dots\wedge\epsilon_n$ for the restricted norm.
\end{lemma}
\begin{proof}
The orthogonal basis exists by~\cite[Prop.~1.1, p.~139]{GoldmanIwahori} applied to the restriction of $N$ to $R$, as in \S\ref{subsec:positions}.  The minors of $(g_j)$ are $\det a\cdot\mu_B(\epsilon)$, so it suffices to show $\prod_jN(g_j)=\max_B|\mu_B(g)|w_B$.  ($\ge$) $|\mu_B(g)|\le\max_\pi\prod_j|g_{j,\pi(j)}|\le\prod_jN(g_j)/w_B$, since $|g_{ji}|w_i\le N(g_j)$.  ($\le$) Induction on $n$.  For $n=1$ take $i$ maximizing $|g_{1i}|w_i$.  For $n>1$ choose $i_1$ with $|g_{1i_1}|w_{i_1}=N(g_1)$, and put $c_j=g_{ji_1}/g_{1i_1}$ and $g'_j=g_j-c_jg_1$ ($j\ge2$), so $g'_{j,i_1}=0$.  Since $|c_j|N(g_1)=|g_{ji_1}|w_{i_1}\le N(g_j)$ and $(g_j)$ is orthogonal, $N(g'_j)=\max(N(g_j),|c_j|N(g_1))=N(g_j)$.  Moreover $(g_1,g'_2,\dots,g'_n)$ is orthogonal: for coefficients $(a_j)$,
$N(a_1g_1+\sum a_jg'_j)=\max(|a_1-\sum a_jc_j|N(g_1),\max|a_j|N(g_j))$ by orthogonality of $(g_j)$, and since $|a_jc_j|N(g_1)\le|a_j|N(g_j)$ this equals $\max(|a_1|N(g_1),\max|a_j|N(g_j))$ (the inequality $\le$ is clear, and $\ge$ follows by the same computation applied to $g_j=g'_j+c_jg_1$).  The vectors $g'_2,\dots,g'_n$ have vanishing $i_1$-coordinate, so they are orthogonal independent vectors for the restriction of $N$ to the other coordinates.  By induction there is $B'\not\ni i_1$ with $|\mu_{B'}(g')|w_{B'}=\prod_{j\ge2}N(g_j)$.  Row operations do not change minors, and the column $i_1$ of $(g_1,g'_2,\dots)$ is $(g_{1i_1},0,\dots,0)^t$, so for $B=B'\cup\{i_1\}$, $|\mu_B(g)|w_B=|g_{1i_1}|w_{i_1}\cdot|\mu_{B'}(g')|w_{B'}=\prod_jN(g_j)$.
\end{proof}

\begin{proof}[Proof of (a)]
\emph{Lower bound.}  For a chart $B$ the wedge $\bigwedge_{i\in B}z_i$ equals
$d_Be_1\wedge\dots\wedge e_n$, and the ultrametric Hadamard inequality
$\|\bigwedge_{i\in B}z_i\|\le\prod_{i\in B}\|z_i\|$ holds for the determinant
norm: if $z_i=\sum_ja_{ji}f_j$ in an orthogonal basis $(f_j)$, then
$\|\bigwedge_{i\in B}z_i\|=|\det a|\prod_j\|f_j\|\le\prod_{i\in B}\max_j|a_{ji}|\|f_j\|=\prod_{i\in B}\|z_i\|$
by the computation in \S\ref{subsec:positions}.  Taking logarithms gives
$\log|d_B|_v+\log\|e_1\wedge\dots\wedge e_n\|_v\le\sum_{i\in B}\log\|z_i\|_v$.
Averaging over $B$ with weights $c\in\cl(m)$, whose marginals are $m_i$, gives
$\Phi_v\ge\ip{c}{x_v}$.

\emph{Upper bound.}  For $a\in\mathbb R^M$ let $N_a(\lambda)=\max_i|\lambda_i|e^{-a_i}$
on $K_v^M$ and let $\|\cdot\|_a$ be the quotient norm on $V_v$ by the kernel of
$\lambda\mapsto\sum\lambda_iz_i$.  Then $\|z_i\|_a\le e^{-a_i}$.  Since the
$z_i$ span $V_v$, the map $\varphi\mapsto(\varphi(z_i))_i$ embeds $V_v^*$ in
$K_v^M$, and the dual norm
$\|\varphi\|_*=\sup_{x\ne0}|\varphi(x)|/\|x\|_a$ on $V_v^*$ is the restriction
of $\varphi\mapsto\max_i|\varphi(z_i)|e^{a_i}$ to the image.  Indeed, as
$\|x\|_a=\inf\{N_a(\lambda):\sum_i\lambda_iz_i=x\}$, we have
$\|\varphi\|_*=\sup_{\lambda\ne0}|\varphi(\sum_i\lambda_iz_i)|/N_a(\lambda)$.
By the ultrametric inequality
$|\sum_i\lambda_i\varphi(z_i)|\le\max_i|\lambda_i|e^{-a_i}\cdot\max_i|\varphi(z_i)|e^{a_i}$,
and the unit vector $\lambda$ at an index attaining the second maximum gives
equality.  A subspace of an ultrametric maximum-norm space has an orthogonal basis (\S\ref{subsec:positions}), and by Lemma~\ref{lem:detsub} above its determinant norm is the largest weighted Pl\"ucker coordinate.  That is, the determinant norm of $e_1^*\wedge\dots\wedge e_n^*$
for this restriction is the largest weighted Pl\"ucker coordinate
$\max_B|d_B|e^{a_B}$, $a_B=\sum_{i\in B}a_i$.  The determinant norms of a
norm and of its dual multiply to one: if $f$ is an orthogonal basis for $\|\cdot\|$ with dual basis $f^*$, then
$|\varphi(\sum a_jf_j)|\le\max_j|a_j|\|f_j\|\cdot\max_j|b_j|/\|f_j\|$ for $\varphi=\sum b_jf_j^*$, with equality for a suitable $f_j$, so $f^*$ is
orthogonal for the dual norm with $\|f_j^*\|=\|f_j\|^{-1}$ (see also~\cite[Prop.~1.2(3), p.~141]{GoldmanIwahori}); hence $\|e_1\wedge\dots\wedge e_n\|\cdot\|e_1^*\wedge\dots\wedge e_n^*\|_{\mathrm{dual}}=\prod\|f_j\|/|\det f|\cdot\prod\|f_j\|^{-1}\cdot|\det f|=1$.  Therefore
\[
\Phi_v(\|\cdot\|_a)\;\le\;\max_B\bigl(\log|d_B|_v+a_B\bigr)-\ip{m}{a}.
\]
The infimum over $a$ of the right-hand side is the linear programme
$\min\{t-\ip ma:\ t\ge x_{v,B}+a_B\ \forall B\}$, whose dual is
$\max\{\sum_Bc_Bx_{v,B}:c\ge0,\ \sum c_B=1,\ \sum_{B\ni i}c_B=m_i\}$.  Both
programmes are feasible, so strong duality holds and the infimum equals
$\max_{c\in\cl(m)}\ip c{x_v}$.
\end{proof}

\begin{proof}[Proof of (b)]
Write $\|z\|^2=z^*Az$ with $A$ positive definite Hermitian (real symmetric at a
real place), so $2\Phi_v=\sum_im_i\log(z_i^*Az_i)-\log\det A$.  Three exact
steps.
\begin{enumerate}[label=(\arabic*)]
\item For $q,\mu>0$, $m\log q=\min_{\mu>0}(\mu q-m\log\mu)-m+m\log m$.  Summing
  and using $\sum m_i=n$,
  \[
  2\Phi_v=\min_{\mu>0}\Bigl[\operatorname{tr}(AS_\mu)-\sum m_i\log\mu_i\Bigr]-n+\sum m_i\log m_i-\log\det A,
  \quad S_\mu=\sum\mu_iz_iz_i^*.
  \]
\item Since the $z_i$ span $V$, $S_\mu$ is positive definite, and
  $\inf_A[\operatorname{tr}(AS)-\log\det A]=n+\log\det S$, attained at $A=S^{-1}$.
\item By the Cauchy--Binet formula, $\det S_\mu=\sum_{B}\mu^B|d_B|_v^2$, where
  $\mu^B=\prod_{i\in B}\mu_i$.
\end{enumerate}
Interchanging the two infima and putting $\mu=e^a$,
\[
2\inf\Phi_v=\inf_{a\in\mathbb R^M}\Bigl[\log\sum_B|d_B|_v^2e^{a_B}-\ip ma\Bigr]+\sum_im_i\log m_i .
\]
By the Gibbs variational formula $\log\sum_Be^{y_B}=\max_c[\ip cy+H(c)]$ over
probability laws $c$ on $\ch$, with $y_B=2\log|d_B|_v+a_B$, the bracket is
$\max_c[2\ip c{x_v}+H(c)+\ip{\mathrm{marg}(c)-m}{a}]$.  The function is linear in
$a$ and concave and continuous in $c$ on a compact simplex, so by Sion's minimax
theorem~\cite[3.3.~Corollary, p.~174]{Sion} the infimum over $a$ and the maximum over $c$ may be exchanged.  The
infimum over $a$ of $\ip{\mathrm{marg}(c)-m}a$ is $0$ if $\mathrm{marg}(c)=m$
and $-\infty$ otherwise.  Hence
$2\inf\Phi_v=\max_{c\in\cl(m)}[2\ip c{x_v}+H(c)]+\sum m_i\log m_i$.
\end{proof}

\begin{proof}[Proof of (c)]
Since $J_g=\sum_vn_v\Phi_v(g_v)$, the inequality $\ge$ is clear.  Let $v$ be a
finite place at which all $z_i$ lie in $\mathcal O_v^n$ and every non-zero $d_B$
is a unit.  Then $x_v=0$, so $\Phi_v\ge0$ for every norm by~(a), and the
standard maximum norm has $\Phi_v\le0$.  Hence $\inf\Phi_v=0$ at all but finitely
many places and it is attained there by the standard norm.  Local norms can be
chosen independently at the remaining places, and their product is a position.
This gives $\le$.
\end{proof}

\begin{remark}
In the language of soft-maxima, put $S_T(x)=\max_{c\in\cl(m)}[\ip cx+T\,H(c)]$.
Theorem~\ref{thm:chart} says that the local price is $S_0(x_v)$ at a finite
place and $S_{1/2}(x_v)+\tfrac12\sum m_i\log m_i$ at an infinite place.  The
factor $\tfrac12$ is the square in $|d_B|^2$ in the Cauchy--Binet formula.  For
the case of Brascamp--Lieb data of rank one and for a maximum-entropy
formulation, see~\cite{Barthe,StraszakVishnoi}.  Equivalently, $2\inf\Phi_v=\log\operatorname{Cap}_m(P_v)+\sum_im_i\log m_i$ at an infinite place, where $P_v(t)=\sum_B|d_B|_v^2t^{\mathbf 1_B}$ and $\operatorname{Cap}_m(P)=\inf_{t>0}P(t)/t^m$ is the capacity of $P$ at the marginal $m$; this is the penultimate display of the proof of~(b), and $S_{1/2}(x_v)=\frac12\log\operatorname{Cap}_m(P_v)$ is the maximum-entropy duality of Straszak and Vishnoi~\cite[\S8.3, (19)]{StraszakVishnoi}, whose right side for real data is $\operatorname{Cap}_m(P_v)\prod_im_i^{m_i}=e^{2\inf\Phi_v}$; their constant $\mathrm{BL}(B,p)$~\cite[\S2.3, (3)]{StraszakVishnoi} is the inverse square of the usual Brascamp--Lieb constant, $C_v^{-2}$ in the notation of Section~\ref{sec:adelicBL}.  The correction $\frac12\sum_im_i\log m_i\le0$ vanishes only at the vertices of the base polytope.  We do not claim that
the infimum over positions is attained at the lattice positions of a fixed
$K$-form in general; \S\ref{subsec:relchart} and Theorem~\ref{thm:four}(4) identify
the infimum with the value at a lattice position in their cases.
\end{remark}

\section{The entropy floor}
\label{sec:floor}

Define the \emph{entropy defect}
\[
\beta(m)=\max_{c\in\cl(m)}H(c)+\sum_im_i\log m_i ,
\]
which depends only on the matroid and on $m$.  Let $c^*$ be the unique maximizer
of $H$ on $\cl(m)$ (strict concavity).  A \emph{torus-invariant monomial} of the
configuration is $\prod_Bd_B^{k_B}$ with $k\in\mathbb Z^{\ch}$ and
$\sum_Bk_B\mathbf 1_B=0\in\mathbb Z^M$ (then $\sum_Bk_B=0$ automatically since
each chart has $n$ elements); these are the cross-ratios of the configuration.

\begin{theorem}[Entropy floor]\label{thm:floor}
For every number field $K$, every configuration with $m$ in the base polytope,
and every position $g$,
\[
J_g\;\ge\;\capa(\ell;m)\;\ge\;\tfrac12\,\beta(m).
\]
If $m$ lies in the relative interior of the base polytope, then
$\capa(\ell;m)=\tfrac12\beta(m)$ if and only if every torus-invariant monomial
$\prod_Bd_B^{k_B}$ is a root of unity.  For arbitrary $m$ in the base polytope,
the condition that all torus-invariant monomials are roots of unity implies
equality.
\end{theorem}

\begin{proof}
Fix $c\in\cl(m)$.  By Theorem~\ref{thm:chart}, $\inf\Phi_v\ge\ip c{x_v}$ at
finite places, and $\inf\Phi_v\ge\ip c{x_v}+\tfrac12H(c)+\tfrac12\sum m_i\log m_i$
at infinite places.  Multiply by $n_v$ and sum: the terms $\sum_vn_v\ip c{x_v}$
equal $\sum_Bc_B\sum_vn_v\log|d_B|_v=0$ by the product formula, and
$\sum_{v\mid\infty}n_v=1$.  Hence $\capa\ge\tfrac12[H(c)+\sum m_i\log m_i]$, and
we maximize over $c$.

For the equality criterion put $T_v=0$ at finite and $T_v=\tfrac12$ at infinite
places and $F_v(c)=\ip c{x_v}+T_vH(c)$ on $\cl(m)$.  By Theorem~\ref{thm:chart}
and the product formula,
\[
\capa-\tfrac12\beta=\sum_vn_v\bigl[\max_{\cl(m)}F_v-F_v(c^*)\bigr],
\]
a sum of non-negative terms.  So equality holds iff $c^*$ maximizes $F_v$ at every
place $v$.

\emph{If.}  Let $\mathcal K\subseteq\mathbb R^{\ch}$ be the real span of the
vectors $k$ above.  If all torus-invariant monomials are roots of unity, then
$\ip k{x_v}=0$ for all $k$ in $\mathcal K$ and all $v$, so $x_v$ lies in
$\mathcal K^\perp$, the image of the transpose of $k\mapsto\sum k_B\mathbf 1_B$.
That is, $x_{v,B}=\sum_{i\in B}a_i$ for some $a\in\mathbb R^M$, and
$\ip c{x_v}=\ip ma$ is constant on $\cl(m)$.  Then every $c$ is optimal when
$T_v=0$, and $c^*$ is optimal when $T_v=\tfrac12$.

\emph{Only if.}  Let $m$ be in the relative interior.  Then $m$ is a strictly
positive convex combination of all the vectors $\mathbf 1_B$, so $\cl(m)$
contains a law $c^\circ$ with $c^\circ_B>0$ for all $B$.  The maximizer $c^*$ has
full support: along $c^*+t(c^\circ-c^*)$ the derivative of $H$ at $t=0^+$ would
be $+\infty$ if some $c^*_B=0$.  So $c^*$ is in the relative interior of $\cl(m)$,
whose affine hull is $c^*+\mathcal K$.  Since $c^*$ maximizes $F_v$,
$\ip k{x_v}+T_v\ip k{\nabla H(c^*)}=0$ for all $k\in\mathcal K$, and since $c^*$
maximizes $H$, $\ip k{\nabla H(c^*)}=0$.  Hence $\ip k{x_v}=0$ for all $k$ and all
$v$, that is, $|\prod d_B^{k_B}|_v=1$ for all $v$ and all integral $k$ in the
lattice.  An element $x\in K^\times$ with $|x|_v=1$ at every place is a root
of unity.  Indeed, $x$ is an algebraic integer, since $|x|_v\le1$ at every
finite place, and each of its conjugates has modulus one, since every
embedding of $\mathbb Q(x)$ in $\mathbb C$ extends to $K$.  So either
$x=\pm1$, or no conjugate of $x$ is real and Kronecker's
theorem~\cite[Satz~I, p.~173]{Kronecker} applies to the minimal polynomial
of $x$.
\end{proof}

\begin{remark}
The relative-interior hypothesis cannot be dropped in the ``only if''
direction.  For four points of $\mathbb P^1$ with weights $(1,\frac13,\frac13,\frac13)$,
which lie on the boundary of the base polytope, $\cl(m)$ is a single law: the marginal $m_1=1$ forces every chart to contain
the index $1$, and then $c_{1j}=m_j=\frac13$.  So $c=c^*$ is the only law, equality $\capa=\tfrac12\beta=0$ holds for every cross-ratio, in particular for cross-ratios that are not roots of unity.
For $m$ in the relative interior, the criterion is equivalent to the following: after
rescaling the $z_i$ over a finite extension of $K$ every non-zero chart volume is
a root of unity: the map $k\mapsto\prod d_B^{k_B}$ factors through the lattice
spanned by the $\mathbf 1_B$ modulo the roots of unity, and
$\overline{\mathbb Q}^\times/\mu_\infty$ is divisible, so it extends to
$\mathbb Z^M$, whose values on the basis vectors are the rescalings.
\end{remark}

\begin{example}\label{ex:diamond}
\emph{A basis} ($n$ lines in dimension $n$) has $\beta=0$.

\emph{The diamond} is $M=3$ lines in a plane, $m_i=\frac23$.  There are three
charts, $c^*$ is uniform, and $\beta=\log3+2\log\frac23=\log\frac43=4h$ with
$h=\tfrac14\log\tfrac43$.  So $\capa=\tfrac12\log\frac43=2h$ for every $K$ and every three distinct lines of $K^2$, because the three indicator vectors are linearly
independent and the criterion is vacuous.

\emph{Four lines in a plane}, $m_i=\tfrac12$: $\beta=\log\frac32$.

\emph{Root lattices.}  The lines spanned by the $n(n+1)/2$ roots of $A_n$ have
the graphic matroid of $K_{n+1}$ as underlying matroid.  The charts are the
$(n+1)^{n-1}$ spanning trees (Cayley), and $m_i=\frac2{n+1}$ is attained by the
uniform law.  Thus $\beta=n\log2-\log(n+1)$.  The lattice $A_n$ scaled to covolume
one has $\sum m_i\Delta(\ell_i)=\frac n2\log2-\frac12\log(n+1)=\tfrac12\beta$, so the
floor is attained.

\emph{A strict inequality.}  For the seven non-zero vectors of
$\{0,1\}^3$ in $\mathbb Q^3$ (the non-Fano matroid) with $m_i=\frac37$ there
are $29$ charts.  Writing each vector as the string of its coordinates, the
only chart with $|d_B|\ne1$ is $B^\sharp=\{011,101,110\}$, with $|d_{B^\sharp}|=2$.  By Theorem~\ref{thm:chart}(c) the
capacity is the sum of the local infima.  At an odd prime $x_v=0$ and the
infimum is $0$.  At $p=2$ it is the value of the linear programme of
Theorem~\ref{thm:chart}(a), which is $0$, since the uniform law $c^{(1)}$ on the
$28$ charts other than $B^\sharp$ has every marginal $\frac{12}{28}=\frac37$.  At the real place it is
$\tfrac12\inf_a\bigl[\log\sum_B|d_B|^2e^{a_B}-\ip ma\bigr]+\tfrac12\sum_im_i\log m_i$,
by the proof of Theorem~\ref{thm:chart}(b), and the same expression with every
$|d_B|$ replaced by $1$ is $\tfrac12\beta$.  Solving these programmes
numerically gives $\capa\approx0.44656>\tfrac12\beta\approx0.41118$; a script
that does this is included as an ancillary file.  The equality criterion of
Theorem~\ref{thm:floor} fails here: the chart volumes satisfy
$d(001,010,100)\,d(011,101,110)/\bigl(d(001,010,101)\,d(011,100,110)\bigr)=(-1)\cdot2/\bigl((-1)\cdot1\bigr)=2$,
and this is a torus-invariant monomial that is not a root of unity.  Moreover
$m$ lies in the relative interior of the base polytope: the law $c^{(2)}$ with
mass $\frac37$ on $B^\sharp$ and mass $\frac17$ on each of the four charts formed
by three of $001,010,100,111$ has every marginal $\frac37$, so
$\frac12(c^{(1)}+c^{(2)})$ is a chart law with full support.  Hence
Theorem~\ref{thm:floor} shows that $\capa>\tfrac12\beta$; only the two decimals
are numerical.
\end{example}

\section{Three subspaces: the diamond inequality}
\label{sec:diamond}

\subsection{Statement}
A \emph{Euclidean lattice} is a pair $(\Lambda,g)$ with $\Lambda$ a free
$\mathbb Z$-module of finite rank and $g$ a positive definite inner product on
$\Lambda_{\mathbb R}$.  A sublattice $U\subseteq\Lambda$ is \emph{saturated} if
$U=U_{\mathbb Q}\cap\Lambda$.  The map $U\mapsto U_{\mathbb Q}$ is an order
isomorphism from saturated sublattices onto $\mathbb Q$-subspaces of
$\Lambda_{\mathbb Q}$; intersections of saturated sublattices are saturated and
the join is the \emph{saturated sum} $A+B=(A_{\mathbb Q}+B_{\mathbb Q})\cap\Lambda$.
Every sum of sublattices below is the saturated sum unless the word ``plain'' is
used.  The \emph{price} of a sublattice $U$ is $\Delta(U)=\log\operatorname{covol}(U)
=\tfrac12\log\det(g(b_i,b_j))$ for a $\mathbb Z$-basis $(b_i)$ of $U$, and
$\Delta(0)=0$.  Put
\[
h=\tfrac14\log\tfrac43 .
\]
This is the price of a minimal line of the hexagonal lattice of covolume one.

The \emph{hexagonal letter} is $E=\mathbb Za\oplus\mathbb Zb$ with Gram matrix
$\mathsf{G}=\bigl(\begin{smallmatrix}1&-1/2\\-1/2&1\end{smallmatrix}\bigr)$; its minimal vectors are
$\pm a,\pm b,\pm(a+b)$ and its three minimal lines are
$\ell_1=\mathbb Za$, $\ell_2=\mathbb Zb$, $\ell_3=\mathbb Z(a+b)$.  For a
Euclidean lattice $(L,g_L)$ the lattice $L\otimes E$ carries the metric
$g_L\otimes \mathsf{G}$ and the three sublattices $L\otimes\ell_k$.  A scalar multiple of
$\mathsf{G}$ would be absorbed into $L$.

\begin{theorem}[The diamond inequality]\label{thm:diamond}
Let $(\Lambda,g)$ be a Euclidean lattice and $X,Y,Z$ saturated sublattices.  Put
\begin{gather*}
u=(X\cap Y)+(X\cap Z)+(Y\cap Z),\qquad w=(X+Y)\cap(X+Z)\cap(Y+Z),\\
x_1=X\cap(Y+Z)+(Y\cap Z),\quad x_2=Y\cap(X+Z)+(X\cap Z),\quad x_3=Z\cap(X+Y)+(X\cap Y).
\end{gather*}
\begin{enumerate}[label=(\alph*)]
\item $u\subseteq x_k\subseteq w$ for $k=1,2,3$; for $j\neq k$,
  $(x_j)_{\mathbb Q}\cap(x_k)_{\mathbb Q}=u_{\mathbb Q}$ and
  $(x_j)_{\mathbb Q}+(x_k)_{\mathbb Q}=w_{\mathbb Q}$.  Hence
  $\operatorname{rk}w-\operatorname{rk}u=2T$ and $\operatorname{rk}x_k-\operatorname{rk}u=T$
  for an integer $T\ge0$.
\item Let $M=w/u$ carry the quotient metric (the metric of the orthogonal
  projection of $w$ to $u_{\mathbb R}^\perp\cap w_{\mathbb R}$), $X_k'=x_k/u\subseteq M$,
  and $i_{jk}=[M:X'_j\oplus X'_k]=[w:x_j+x_k]$ (plain sum), a positive integer.  Let
  $\Phi=-\tfrac12\sum_{j<k}\log s(X'_j,X'_k)$, where $s$ is the product of the sines
  of the principal angles (see \S\ref{subsec:pair}).  Then, with
  \[
  D\;=\;\Delta(x_1)+\Delta(x_2)+\Delta(x_3)-\tfrac32\bigl[\Delta(u)+\Delta(w)\bigr],
  \]
  \[
  D\;=\;\tfrac12\log(i_{12}i_{13}i_{23})+\Phi,\qquad \Phi\ge3hT,
  \qquad\text{so}\qquad D\ge3hT .
  \]
\item $D=3hT$ if and only if there is an isometric isomorphism
  $(M;X'_1,X'_2,X'_3)\cong(L\otimes E;L\otimes\ell_1,L\otimes\ell_2,L\otimes\ell_3)$
  (carrying the set of the $X'_k$ onto the set of the $L\otimes\ell_k$) for some
  Euclidean lattice $L$ of rank $T$.  Then $L\cong X'_k$ isometrically for each $k$.
  Separately, the first term vanishes iff $M=X'_j\oplus X'_k$ for all three pairs, and
  $\Phi=3hT$ iff the real configuration is the family $q\otimes \mathsf{G}$ of
  Proposition~\ref{prop:angle}.
\end{enumerate}
\end{theorem}

\begin{corollary}[Three lines in a plane]\label{cor:three}
Let $\Lambda$ be a Euclidean lattice of rank two and $\ell_1,\ell_2,\ell_3$ three
distinct saturated sublattices of rank one.  Then
\[
\sum_{k}\Delta(\ell_k)-\tfrac32\Delta(\Lambda)=\tfrac12\log(i_{12}i_{13}i_{23})-\tfrac12\log(s_{12}s_{13}s_{23})\;\ge\;3h,
\]
where $i_{jk}=[\Lambda:\ell_j\oplus\ell_k]$ and $s_{jk}$ is the sine of the angle between
$\ell_j$ and $\ell_k$.  Equality holds iff the index term vanishes and the angle term equals $3h$,
that is iff $\Lambda$ is a scalar multiple of the hexagonal lattice with the three minimal lines.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:diamond} with $X,Y,Z=\ell_1,\ell_2,\ell_3$.  Distinct lines meet in $0$ and any two of them span $\Lambda_{\mathbb Q}$,
so $u=0$, $w=\Lambda$, $x_k=\ell_k$, $T=1$ and $M=\Lambda$, and $D$ is the left side.  A Euclidean lattice $L$ of rank one is $\mathbb Z$ with
the metric $q\,p^2$ for some $q>0$, and $(L\otimes E;L\otimes\ell_k)$ is $(E;\ell_k)$ with the metric of $E$ multiplied by $q$.
\end{proof}

\noindent Since $-\tfrac12\log\bigl((\sqrt3/2)^3\bigr)=3h$, the corollary is the statement
that for three lines at pairwise angles $\theta_{jk}$ the product of the three sines is at most
$(\sqrt3/2)^3$, with the index term added.

\subsection{Proof of (a): a modular-lattice identity}
By the order isomorphism it suffices to argue in the lattice of $\mathbb Q$-subspaces;
write $\wedge=\cap$, $\vee=+$ and $x,y,z$ for $X_{\mathbb Q},Y_{\mathbb Q},Z_{\mathbb Q}$.  The modular law
says $A\subseteq C\Rightarrow A+(B\cap C)=(A+B)\cap C$ (if $c=a+b\in C$ with $a\in A,b\in B$
then $b=c-a\in C$).

(i) $u\le x_1\le w$: $x\wedge y$ and $x\wedge z$ lie below $x\wedge(y\vee z)$, so $x_1\ge u$;
and $x\wedge(y\vee z)$ and $y\wedge z$ lie below $x\vee y$, $x\vee z$ and $y\vee z$.

(ii) $x_1\vee x_2=w$.  Put $p=x\wedge(y\vee z)$, $q=y\wedge(x\vee z)$; since $y\wedge z\le q$ and
$x\wedge z\le p$, $x_1\vee x_2=p\vee q$.  As $p\le x\vee z$, the modular law gives
$p\vee q=(p\vee y)\wedge(x\vee z)$, and as $y\le y\vee z$ it gives $p\vee y=(x\vee y)\wedge(y\vee z)$.
So $p\vee q=w$.

(iii) $x_1\wedge x_2=u$.  By the modular law $x_1=(x\vee(y\wedge z))\wedge(y\vee z)$ and
$x_2=(y\vee(x\wedge z))\wedge(x\vee z)$.  Put $p'=x\vee(y\wedge z)$, $q'=y\vee(x\wedge z)$; then
$x_1\wedge x_2=p'\wedge q'$.  The modular law gives $(x\wedge z)\vee(y\wedge p')=((x\wedge z)\vee y)\wedge p'=p'\wedge q'$
and $(y\wedge z)\vee(x\wedge y)=((y\wedge z)\vee x)\wedge y=p'\wedge y$.  Hence
$p'\wedge q'=(x\wedge z)\vee(y\wedge z)\vee(x\wedge y)=u$.

(iv) The elements $u,w$ are symmetric in $x,y,z$; the transposition $x\leftrightarrow z$ fixes $x_2$ and
exchanges $x_1,x_3$, and $y\leftrightarrow z$ fixes $x_1$ and exchanges $x_2,x_3$.  So (ii) and (iii)
hold for every pair.

(v) For $j\ne k$, $\dim x_j+\dim x_k=\dim w+\dim u$, so all $\dim x_k$ coincide and equal
$\tfrac12(\dim w+\dim u)$.  \qed

\subsection{Reduction to \texorpdfstring{$M=w/u$}{M = w/u}, and the pair identity}
\label{subsec:pair}
\begin{lemma}[Additivity]\label{lem:additive}
For saturated $U\subseteq V$ in $\Lambda$ and $\pi_U$ the orthogonal projection to $U_{\mathbb R}^\perp$,
$\pi_U(V)$ is a lattice and $\Delta(V)=\Delta(U)+\Delta(\pi_U(V))$.
\end{lemma}
\begin{proof}
$V/U$ is torsion-free, so a basis $u_1,\dots,u_s$ of $U$ extends to a basis
$u_1,\dots,u_s,v_1,\dots,v_t$ of $V$, and $\ker\pi_U|_V=V\cap U_{\mathbb R}=U$.  Replacing $v_j$ by
$\pi_U(v_j)$ is a unipotent change of the Gram matrix, after which it is block diagonal.
\end{proof}

Let $M=\pi_u(w)$, $X'_k=\pi_u(x_k)$.  By Lemma~\ref{lem:additive}, $\Delta(x_k)=\Delta(u)+\Delta(X'_k)$ and
$\Delta(w)=\Delta(u)+\Delta(M)$, so
\begin{equation}\label{eq:reduce}
D=\sum_k\Delta(X'_k)-\tfrac32\Delta(M).
\end{equation}
The $X'_k$ are saturated in $M$ (if $nm\in X'_k$ with $m=\pi(\tilde m)$ then $n\tilde m\in x_k+u=x_k$,
so $\tilde m\in x_k$), have rank $T$, are pairwise complementary over $\mathbb R$ (projection commutes
with sums and intersections of subspaces containing $u_{\mathbb R}$, so (a) applies), and
$[M:X'_j\oplus X'_k]=[w:x_j+x_k]$ because $x_j+x_k\supseteq u$.

For complementary real subspaces $A,B$ of a Euclidean space with bases $(a_i),(b_j)$ put
$s(A,B)=\|a_1\wedge\dots\wedge a_p\wedge b_1\wedge\dots\wedge b_q\|/(\|a_1\wedge\dots\wedge a_p\|\,\|b_1\wedge\dots\wedge b_q\|)$,
the product of the sines of the principal angles; it does not depend on the bases.

\begin{lemma}[Pair identity]\label{lem:pair}
$\operatorname{covol}(X'_j)\operatorname{covol}(X'_k)\,s(X'_j,X'_k)=i_{jk}\operatorname{covol}(M)$.
\end{lemma}
\begin{proof}
Bases of $X'_j$ and $X'_k$ together form a basis of $X'_j\oplus X'_k$, which has index $i_{jk}$ in $M$.
\end{proof}
Taking logarithms and summing over the three pairs, each $X'_k$ occurring twice,
$2\sum\Delta(X'_k)-3\Delta(M)=\sum\log i_{jk}-\sum\log s_{jk}$.  With \eqref{eq:reduce}:
\begin{equation}\label{eq:decomp}
D=\tfrac12\log(i_{12}i_{13}i_{23})+\Phi,\qquad\Phi=-\tfrac12\sum_{j<k}\log s(X'_j,X'_k).
\end{equation}
This is an identity, and the first term is $\ge0$ with equality iff all $i_{jk}=1$.

\subsection{The archimedean bound}
In this subsection $\mathbb K\in\{\mathbb R,\mathbb C\}$, ${}^*$ is the conjugate transpose and $P_m(\mathbb K)$ is the set of
positive definite Hermitian $m\times m$ matrices.  For $q\in P_T$ write $q\otimes \mathsf{G}$ for the block matrix
$\bigl(\begin{smallmatrix}q&-q/2\\-q/2&q\end{smallmatrix}\bigr)$.

\begin{proposition}[Angle defect]\label{prop:angle}
Let $V$ be a $\mathbb K$-space of dimension $2T\ge2$ with an inner product $g$, and $X_1,X_2,X_3\subset V$
pairwise complementary subspaces of dimension $T$.  Let $\varphi:X_1\to X_2$ be the unique linear isomorphism
with $X_3=\{x+\varphi x\}$.  Then:
\begin{enumerate}[label=(\roman*)]
\item $\Phi=-\frac12\sum_{j<k}\log s(X_j,X_k)\ge3hT$.
\item $\Phi=3hT$ iff $g(\varphi x,\varphi x')=g(x,x')$ and $g(x,\varphi x')=-\tfrac12g(x,x')$ for all $x,x'\in X_1$;
equivalently the isomorphism $\Psi:X_1\otimes\mathbb K^2\to V$, $x\otimes e_1+x'\otimes e_2\mapsto x+\varphi x'$,
satisfies $\Psi^*g=g|_{X_1}\otimes \mathsf{G}$.
\item In a basis $\beta$ of $X_1$ (coordinates below), the minimizing Gram matrices are exactly the
$q\otimes \mathsf{G}$, $q\in P_T(\mathbb K)$; they form one orbit of the stabilizer $\{k\otimes1:k\in GL_T(\mathbb K)\}$
of the triple.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Coordinates.}  The map $\psi_0:\mathbb K^T\oplus\mathbb K^T\to V$, $(\xi,\eta)\mapsto\beta\xi+\varphi\beta\eta$,
carries $\mathbb K^T\oplus0$, $0\oplus\mathbb K^T$ and the diagonal onto $X_1,X_2,X_3$.  Let $A=\psi_0^*g$
and $C_1=\binom I0$, $C_2=\binom0I$, $C_3=\binom II$.  The $2T\times2T$ matrices $[C_jC_k]$ have determinant
$\pm1$, so $s(X_j,X_k)^2=\det A/(\det C_j^*AC_j\cdot\det C_k^*AC_k)$ and
\[
\Phi=F(A):=\tfrac12\sum_{k=1}^3\log\det(C_k^*AC_k)-\tfrac34\log\det A .
\]

\emph{Lemma A (second variation).}  For $D$ of full column rank, $S$ Hermitian and $\varphi_D(t)=\log\det(D^*e^{tS}D)$,
with $P$ the orthogonal projector onto $\operatorname{col}D$, $\varphi_D''(0)=\|(1-P)SP\|_F^2$.  Since
$\varphi_D(\tau+t)=\varphi_{e^{\tau S/2}D}(t)$, $\varphi_D$ is convex, and $\varphi_D''(0)=0$ iff $S\operatorname{col}D\subseteq\operatorname{col}D$.
Indeed, with $G(t)=D^*e^{tS}D$, $\varphi''=\operatorname{tr}(G^{-1}G'')-\operatorname{tr}((G^{-1}G')^2)$ and at $t=0$
this is $\operatorname{tr}(PS^2)-\operatorname{tr}(PSPS)=\operatorname{tr}(PS(1-P)SP)$.

\emph{Lemma B.}  For $A_0\in P_{2T}$, $S$ Hermitian, $\gamma(t)=A_0^{1/2}e^{tS}A_0^{1/2}$, the function
$f(t)=F(\gamma(t))=\frac12\sum_k\varphi_{D_k}(t)-\frac34(\log\det A_0+t\operatorname{tr}S)$, $D_k=A_0^{1/2}C_k$,
is convex.  Every $A_1\in P_{2T}$ equals $\gamma(1)$ for $S=\log(A_0^{-1/2}A_1A_0^{-1/2})$.  The differential of $F$ at $A$
vanishes iff $\Pi_1+\Pi_2+\Pi_3=\tfrac32\cdot1$, where $\Pi_k=C_k(C_k^*AC_k)^{-1}C_k^*A$ is the $A$-orthogonal projector
onto $\operatorname{col}C_k$.  (Indeed $dF_A[\Delta]=\operatorname{tr}(B_A\Delta)$ with $B_A=\frac12\sum C_k(C_k^*AC_k)^{-1}C_k^*-\frac34A^{-1}$
Hermitian, and $B_A=0$ iff $B_AA=0$.)  Hence a critical point is a global minimum of $F$.

\emph{The hexagonal point.}  For $A_q=q\otimes \mathsf{G}$, the $A_q$-orthogonal complement of $\mathbb K^T\otimes v_k$,
$v_1=e_1,v_2=e_2,v_3=e_1+e_2$, is $\mathbb K^T\otimes v_k^{\perp_\mathsf{G}}$, so $\Pi_k=1\otimes\pi_k$ with $\pi_k$ the
$\mathsf{G}$-orthogonal projector onto $\mathbb Kv_k$.  Since $v_k^t\mathsf Gv_k=1$, $\sum\pi_k=\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)\mathsf{G}=\tfrac32\cdot1$:
$A_q$ is critical.  Also $C_k^*A_qC_k=q$ and $\det A_q=\det(q)^2(3/4)^T$, so
$F(A_q)=\tfrac32\log\det q-\tfrac34(2\log\det q+T\log\tfrac34)=3hT$.  This proves (i).

\emph{Minimizers.}  Let $F(A_1)=3hT$, $A_0=I\otimes \mathsf{G}$ and $S$ with $\gamma(1)=A_1$.  The convex function
$f$ has $f(0)=f(1)=\min F$, hence $f\equiv3hT$ on $[0,1]$, so $\sum_k\varphi_{D_k}$ is affine there.  Each $\varphi_{D_k}$
is convex, so each is affine on $[0,1]$ (it equals an affine function minus a sum of convex functions, hence is also concave),
and $\varphi''_{D_k}(0)=0$ by continuity.  By Lemma~A, $S$ maps $W_k=A_0^{1/2}\operatorname{col}C_k$ into itself, so
$\hat S=A_0^{-1/2}SA_0^{1/2}$ preserves each $\operatorname{col}C_k$.  An endomorphism of $\mathbb K^T\oplus\mathbb K^T$
preserving both summands is $\operatorname{diag}(s_1,s_2)$, and preserving the diagonal forces $s_1=s_2$: $\hat S=s\otimes1$,
and the same computation identifies the stabilizer of the triple as $\{k\otimes1\}$.  Finally $A_0\hat S=A_0^{1/2}SA_0^{1/2}$ is
Hermitian, so $\hat S^*A_0=A_0\hat S$, and
\[
A_1=A_0^{1/2}e^SA_0^{1/2}=A_0e^{\hat S}=e^{\hat S^*/2}A_0e^{\hat S/2}=(k\otimes1)^*(I\otimes \mathsf{G})(k\otimes1)=(k^*k)\otimes \mathsf{G},\quad k=e^{s/2}.
\]
Conversely each $q\otimes \mathsf{G}$ has value $3hT$.  Every $q$ is $k^*k$, which gives (iii).  The Gram matrix $A=\psi_0^*g$ is
of the form $q\otimes \mathsf{G}$ iff $g(\beta\xi,\beta\xi')=g(\varphi\beta\xi,\varphi\beta\xi')=\xi^*q\xi'$ and $g(\beta\xi,\varphi\beta\xi')=-\frac12\xi^*q\xi'$,
which is (ii).
\end{proof}

\subsection{Proof of (b) and (c)}
By \eqref{eq:decomp} and Proposition~\ref{prop:angle}(i) applied to $M_{\mathbb R}$ with the $X'_{k,\mathbb R}$, $D\ge3hT$.  If $T=0$ then $M=0$
and $D=0$.  By \eqref{eq:decomp}, $D=3hT$ iff $i_{12}=i_{13}=i_{23}=1$ and $\Phi=3hT$.

($\Rightarrow$) With all indices one, $M=X'_1\oplus X'_2=X'_1\oplus X'_3=X'_2\oplus X'_3$.  Let $p:M\to X'_1$ be the projection
along $X'_2$ and $r:M\to X'_2$ the projection along $X'_1$.  The restriction of $p$ to $X'_3$ is injective (its kernel is
$X'_3\cap X'_2=0$) and surjective (for $x\in X'_1$ write $x=y+z$ with $y\in X'_2$, $z\in X'_3$; then $p(z)=x$); likewise
$r|_{X'_3}$ is bijective.  So $\varphi=r\circ(p|_{X'_3})^{-1}:X'_1\to X'_2$ is a $\mathbb Z$-isomorphism with
$X'_3=\{x+\varphi x\}$, and $\Psi:X'_1\otimes\mathbb Z^2\to M$, $x\otimes a+x'\otimes b\mapsto x+\varphi x'$, is an
isomorphism carrying $X'_1\otimes\ell_k$ onto $X'_k$.  The real $\varphi$ is $\varphi\otimes\mathbb R$ (by uniqueness), so
Proposition~\ref{prop:angle}(ii) gives $\Psi^*g=g|_{X'_1}\otimes \mathsf{G}$.  So $L=X'_1$ works; moreover $\varphi$ and
$x\mapsto x+\varphi x$ are isometries, so $L\cong X'_k$ for each $k$.

($\Leftarrow$) The pairs $\{a,b\}$, $\{a,a+b\}$, $\{b,a+b\}$ are bases of $E$, so all indices are one, and the configuration
$(L_{\mathbb R}\otimes\mathbb R^2,g_L\otimes \mathsf{G})$ is the case $q=g_L$ of Proposition~\ref{prop:angle}(ii).  \qed

\begin{remark}
For $T=1$ the inequality $\Phi\ge3h$ is the elementary fact that, for three lines in a Euclidean plane, the three angles between them add up to
$\pi$ (suitably oriented), so the product of their sines is at most $(\sqrt3/2)^3$.  For $T\ge2$ it is an inequality of Brascamp--Lieb type for
three projections of half rank with Gaussian extremizers~\cite{Beckner,BrascampLieb,Lieb}.  What is added here is the exact index term, the
equality class $L\otimes E$, and the extension to rings of integers below.
\end{remark}

\subsection{Rings of integers}
Let $d=[K:\mathbb Q]$.  A \emph{Hermitian $\OK$-lattice} $\bar\Lambda$ is a finitely generated projective $\OK$-module $\Lambda$ with a
Hermitian inner product $h_\sigma$ on $\Lambda\otimes_\sigma\mathbb C$ for each embedding $\sigma$, with $h_{\bar\sigma}=\overline{h_\sigma}$ and $h_\sigma$ the complexification of a real inner product on $\Lambda\otimes_\sigma\mathbb R$ when $\sigma$ is real.
For a finite place $v$ put $\|x\|_v=\min\{|a|_v:x\in a\Lambda_v\}$ with $\Lambda_v=\Lambda\otimes\mathcal O_v$, with the lattice
norm on $\wedge^r$; for an infinite place $v$ induced by $\sigma$ use $h_\sigma^{1/2}$ and Gram determinants on $\wedge^r$ (so
$|\cdot|_v$ at complex places is not squared).  For a $K$-subspace $W$ of $\Lambda\otimes K$ of dimension $r$ put
$\Delta(W)=\sum_vn_v\log\|\omega\|_v$ for $0\ne\omega\in\wedge^rW$; for $K=\mathbb Q$ and $\omega$ a wedge of a basis of the summand
$W\cap\Lambda$ this is $\tfrac12\log\det\mathrm{Gram}$.  Saturated submodules are those of the form $S\cap\Lambda$ for a
$K$-subspace $S$; they are direct summands.

\begin{theorem}[Rings of integers]\label{thm:diamondK}
Let $\bar\Lambda$ be a Hermitian $\OK$-lattice, $X,Y,Z$ saturated $\OK$-submodules, and $u,w,x_k,T$ defined as in
Theorem~\ref{thm:diamond} (part~(a) holds over $K$).  Put $M_\Lambda=(w\cap\Lambda)/(u\cap\Lambda)$,
$X_k=(x_k\cap\Lambda)/(u\cap\Lambda)$ and $D=\sum_k\Delta(x_k)-\tfrac32[\Delta(u)+\Delta(w)]$.  Then
\[
D=\frac1{2d}\sum_{j<k}\log\#\bigl(M_\Lambda/(X_j\oplus X_k)\bigr)+\sum_{v\mid\infty}n_v\Phi_v,\qquad\Phi_v\ge3hT,
\]
where $\Phi_v$ is the angle defect of $M\otimes_\sigma K_v$ with the quotient metric.  In particular $D\ge3hT$.  Equality holds iff
$(\bar M_\Lambda;X_1,X_2,X_3)\cong(\bar L\otimes_{\OK}\bar E_{\OK};\,L\otimes a,L\otimes b,L\otimes(a+b))$ for a Hermitian
$\OK$-lattice $\bar L$ of rank $T$, which need not be free, where $E_{\OK}=\OK a\oplus\OK b$ carries the Gram matrix $\mathsf{G}$ at every infinite place.
\end{theorem}

\begin{proof}
We write $V=\Lambda\otimes K$, and for a $K$-subspace $S$ of $V$ we write $S_\Lambda=S\cap\Lambda$.

\emph{Step 0: saturated submodules.}  For a $K$-subspace $S$, $\Lambda/S_\Lambda$ is finitely generated and torsion-free over the Dedekind ring $\OK$, hence projective, so $S_\Lambda$ is a direct summand of $\Lambda$.  The proof of part~(a) of Theorem~\ref{thm:diamond} used only the modular law in the lattice of subspaces, so it holds for $K$-subspaces: with $x,y,z$ the $K$-subspaces spanned by $X,Y,Z$, the subspaces $u,w,x_k$ satisfy $u\subseteq x_k\subseteq w$, $x_j\cap x_k=u$, $x_j+x_k=w$, and $\dim_K x_k/u=T$, $\dim_Kw/u=2T$.  We use $u,w,x_k$ for these $K$-subspaces and $u_\Lambda,w_\Lambda,(x_k)_\Lambda$ for the saturated submodules (these are the submodules called $u,w,x_k$ in the statement).

\emph{Step 1: additivity.}  Let $U\subseteq W$ be $K$-subspaces.  Give $Q=W_\Lambda/U_\Lambda$ the structure of a Hermitian $\OK$-lattice: it is projective, and at each $\sigma$ it carries the quotient metric, that is, the metric of $U_\sigma^\perp\cap W_\sigma$ (real when $\sigma$ is real).  Let $\Delta_Q$ denote the price computed in $Q$ with these local norms.  We claim $\Delta(W)=\Delta(U)+\Delta_Q(W/U)$.

Let $v$ be finite.  Since $U_{\Lambda,v}\subseteq W_{\Lambda,v}$ are direct summands of the free $\mathcal O_v$-module $\Lambda_v$ over the discrete valuation ring $\mathcal O_v$, there is an $\mathcal O_v$-basis $e_1,\dots,e_n$ of $\Lambda_v$ such that $e_1,\dots,e_s$ is a basis of $U_{\Lambda,v}$ and $e_1,\dots,e_r$ a basis of $W_{\Lambda,v}$.  Take a $K$-basis $w_1,\dots,w_r$ of $W$ whose first $s$ vectors form a basis of $U$, and put $\omega_U=w_1\wedge\dots\wedge w_s=c\,e_1\wedge\dots\wedge e_s$ and $\bar w_{s+1}\wedge\dots\wedge\bar w_r=c'\,\bar e_{s+1}\wedge\dots\wedge\bar e_r$ in $\wedge^{r-s}Q_v$.  Adding vectors of $U$ to $w_{s+1},\dots,w_r$ does not change $w_1\wedge\dots\wedge w_r$, so $\omega_W=cc'\,e_1\wedge\dots\wedge e_r$.  The lattice norm gives $\|e_1\wedge\dots\wedge e_s\|_v=\|\bar e_{s+1}\wedge\dots\wedge\bar e_r\|_v=\|e_1\wedge\dots\wedge e_r\|_v=1$, hence $\|\omega_W\|_v=\|\omega_U\|_v\|\bar\omega\|_v$.  At an infinite place, writing $w_{j}=w'_j+(\text{component in }U_\sigma)$ for $j>s$ with $w'_j\perp U_\sigma$, a unipotent change of the Gram matrix gives $\|\omega_W\|_v=\|\omega_U\|_v\|w'_{s+1}\wedge\dots\wedge w'_r\|_v$ and the second factor is the norm of $\bar\omega$ in the quotient metric.  Multiplying by $n_v$ and summing over $v$ gives the claim.

\emph{Step 2: reduction to the quotient $M$.}  Put $M=w/u$, $M_\Lambda=w_\Lambda/u_\Lambda$, $X'_k=x_k/u\subseteq M$ and $X_k=(x_k)_\Lambda/u_\Lambda$.  We claim $X_k=X'_k\cap M_\Lambda$.  The inclusion $\subseteq$ is clear.  If $m\in M_\Lambda\cap X'_k$ is the image of $\tilde m\in w_\Lambda$, then $\tilde m\in x_k+u=x_k$ (as $K$-subspaces), so $\tilde m\in(x_k)_\Lambda$.  Hence $X_k$ is saturated in $M_\Lambda$, and therefore (Step~0 for the lattice $M_\Lambda$) a direct summand of $M_\Lambda$, projective of rank $T$.  Moreover the local norms of $X_k$ obtained from $M_\Lambda$ agree with the quotient norms of $(x_k)_\Lambda/u_\Lambda$: at a finite place because the lattice norm on $\wedge^T$ of a direct summand is the restriction of the lattice norm of the ambient module (a basis of the summand extends to a basis of the module); at an infinite place because the orthogonal projection of $x_{k,\sigma}$ onto $u_\sigma^\perp$ is the image of $x_{k,\sigma}$ in $M_\sigma=u_\sigma^\perp\cap w_\sigma$.  Applying Step~1 to $u\subseteq x_k$ and to $u\subseteq w$,
$\Delta(x_k)=\Delta(u)+\Delta_M(X'_k)$ and $\Delta(w)=\Delta(u)+\Delta(M)$, and therefore
\begin{equation}\label{eq:reduceK}
D=\sum_k\Delta_M(X'_k)-\tfrac32\Delta(M).
\end{equation}
The three subspaces $X'_k\otimes_\sigma\mathbb C$ of $M\otimes_\sigma\mathbb C$ are $T$-dimensional and pairwise complementary, because $X'_j\cap X'_k=0$ and $X'_j+X'_k=M$ over $K$ and this persists under extension of scalars.

\emph{Step 3: the pair identity.}  Let $A\oplus B=M$ be complementary $K$-subspaces and put $A_\Lambda=A\cap M_\Lambda$, $B_\Lambda=B\cap M_\Lambda$.  For non-zero top wedges $\alpha\in\wedge A$, $\beta\in\wedge B$ and each place $v$ put $s_v(A,B)=\|\alpha\wedge\beta\|_v/(\|\alpha\|_v\|\beta\|_v)$; this does not depend on the choice of $\alpha,\beta$.  Taking $\alpha\wedge\beta$ as the wedge in the definition of $\Delta(M)$ and using the product formula for the factors,
\begin{equation}\label{eq:pairK}
\Delta(A)+\Delta(B)-\Delta(M)=-\sum_vn_v\log s_v(A,B).
\end{equation}
At an infinite place $s_v$ is the product of the sines of the principal angles, as in \S\ref{subsec:pair}.  Let $v$ be finite.  Since $A_\Lambda,B_\Lambda$ are direct summands of $M_\Lambda$, an $\mathcal O_v$-basis of $A_{\Lambda,v}$ extends to one of $M_{\Lambda,v}$, so the wedges $\alpha,\beta$ of $\mathcal O_v$-bases of $A_{\Lambda,v},B_{\Lambda,v}$ have $\|\alpha\|_v=\|\beta\|_v=1$, and $\alpha\wedge\beta=\delta_v\cdot\epsilon$ with $\epsilon$ the wedge of an $\mathcal O_v$-basis of $M_{\Lambda,v}$ and $\delta_v$ the determinant of the concatenated basis of $(A_\Lambda\oplus B_\Lambda)_v$ in that basis.  Thus $\delta_v\in\mathcal O_v$, $\delta_v\ne0$ (as $A\oplus B=M$), and $s_v(A,B)=|\delta_v|_v\le1$.  By the elementary divisor theorem over $\mathcal O_v$, $\#\bigl(M_{\Lambda,v}/(A_\Lambda\oplus B_\Lambda)_v\bigr)=\#(\mathcal O_v/\delta_v)=q_v^{\operatorname{ord}_v\delta_v}$.  Let $e,f$ be the ramification index and residue degree of $v$ over $p$, so $|\varpi_v|_v=p^{-1/e}$, $q_v=p^f$ and $[K_v:\mathbb Q_p]=ef$; then
\[
-n_v\log s_v=-\tfrac{ef}d\log|\delta_v|_v=\tfrac{ef}d\cdot\tfrac{\operatorname{ord}_v\delta_v}e\log p=\tfrac1d\operatorname{ord}_v(\delta_v)\log q_v=\tfrac1d\log\#\bigl(M_{\Lambda,v}/(A_\Lambda\oplus B_\Lambda)_v\bigr).
\]
The module $Q=M_\Lambda/(A_\Lambda\oplus B_\Lambda)$ is finitely generated and killed by a non-zero element (since $A\oplus B=M$), hence finite, and a finite $\OK$-module is the direct sum of its localizations, so $\#Q=\prod_v\#(Q\otimes\mathcal O_v)$; since localization is exact, $Q\otimes\mathcal O_v=M_{\Lambda,v}/(A_\Lambda\oplus B_\Lambda)_v$.  Hence
\begin{equation}\label{eq:finiteK}
-\sum_{v\nmid\infty}n_v\log s_v(A,B)=\tfrac1d\log\#\bigl(M_\Lambda/(A_\Lambda\oplus B_\Lambda)\bigr)\ \ge\ 0.
\end{equation}

\emph{Step 4: the bound.}  If $T=0$ then $M=0$ and every term below is zero; let $T\ge1$.  Apply \eqref{eq:pairK} to the three pairs $\{X'_j,X'_k\}$, add, and halve.  Since each $X'_k$ occurs in two pairs, \eqref{eq:reduceK} gives
\[
D=\sum_vn_v\Phi_v,\qquad\Phi_v=-\tfrac12\sum_{j<k}\log s_v(X'_j,X'_k).
\]
By \eqref{eq:finiteK} with $A_\Lambda=X_j$, $B_\Lambda=X_k$ (Step~2), the finite places contribute $\frac1{2d}\sum_{j<k}\log\#(M_\Lambda/(X_j\oplus X_k))\ge0$.  At an infinite place $v$ induced by $\sigma$, $\Phi_v$ is the angle defect of $M\otimes_\sigma K_v$ with the quotient metric and the three pairwise complementary subspaces $X'_k\otimes_\sigma K_v$ of dimension $T$, where $K_v=\mathbb R$ or $\mathbb C$ and the metric is real or Hermitian accordingly; so Proposition~\ref{prop:angle}(i) over $\mathbb K=K_v$ gives $\Phi_v\ge3hT$.  Since $\sum_{v\mid\infty}n_v=1$, $D\ge3hT$.  This is the displayed formula and the bound.

\emph{Step 5: equality, necessity.}  Suppose $D=3hT$.  Since $n_v>0$ and each term is at least its bound, every finite term vanishes, that is, $\#(M_\Lambda/(X_j\oplus X_k))=1$ and $M_\Lambda=X_j\oplus X_k$ for the three pairs, and $\Phi_v=3hT$ at every infinite $v$.  Let $p:M_\Lambda\to X_1$ be the projection along $X_2$ and $r:M_\Lambda\to X_2$ the projection along $X_1$; these are $\OK$-linear.  The restriction $p|_{X_3}$ is injective (its kernel is $X_3\cap X_2=0$) and surjective (for $x\in X_1$ write $x=y+z$ with $y\in X_2$, $z\in X_3$, using $M_\Lambda=X_2\oplus X_3$; then $p(z)=x$); likewise $r|_{X_3}$ is bijective.  So $\varphi=r\circ(p|_{X_3})^{-1}:X_1\to X_2$ is an $\OK$-linear isomorphism and $X_3=\{x+\varphi x\}$.  Let $E_{\OK}=\OK a\oplus\OK b$ and define $\Psi:X_1\otimes_{\OK}E_{\OK}\to M_\Lambda$, $x\otimes a+x'\otimes b\mapsto x+\varphi x'$.  As $X_1\otimes E_{\OK}=(X_1\otimes a)\oplus(X_1\otimes b)$, $M_\Lambda=X_1\oplus X_2$ and $\varphi$ is onto $X_2$, $\Psi$ is an isomorphism, and it carries $X_1\otimes a$, $X_1\otimes b$, $X_1\otimes(a+b)$ onto $X_1,X_2,X_3$.  For each $\sigma$, the subspace $X'_3\otimes_\sigma K_v$ is the graph of $\varphi\otimes_\sigma1$, which is therefore the map of Proposition~\ref{prop:angle}; since $\Phi_v=3hT$, part~(ii) gives $\Psi_\sigma^*h_\sigma=h_\sigma|_{X_1}\otimes\mathsf G$.  At a complex place $v$ this applies to one of the two embeddings inducing $v$; for the conjugate embedding $\bar\sigma$ the identity follows by complex conjugation, since $h_{\bar\sigma}=\overline{h_\sigma}$ and $\mathsf G$ is real.  Thus, with $\bar L=\bar X_1$ (projective, being a direct summand of the projective module $M_\Lambda$, with the metrics restricted from $M$), $\Psi$ is an isometric isomorphism $\bar L\otimes_{\OK}\bar E_{\OK}\to\bar M_\Lambda$ carrying $L\otimes a,L\otimes b,L\otimes(a+b)$ onto $X_1,X_2,X_3$.  Moreover $\varphi$ and $x\mapsto x+\varphi x$ are isometries at every $\sigma$, since $g(\varphi x,\varphi x')=g(x,x')$ and $g(x+\varphi x,x'+\varphi x')=(1-\frac12-\frac12+1)g(x,x')$; so $\bar L\cong\bar X_2\cong\bar X_3$.

\emph{Step 6: equality, sufficiency.}  Suppose an isometric $\OK$-isomorphism $\Theta:\bar L\otimes_{\OK}\bar E_{\OK}\to\bar M_\Lambda$ carries the three submodules $L\otimes a,L\otimes b,L\otimes(a+b)$ onto $X_1,X_2,X_3$ in some order (the quantities $D$, the indices and $\Phi_v$ are symmetric in the three submodules).  Each of $\{a,b\}$, $\{a,a+b\}$, $\{b,a+b\}$ is an $\OK$-basis of $E_{\OK}$, so $L\otimes E_{\OK}=(L\otimes y)\oplus(L\otimes y')$ for each of these pairs $\{y,y'\}$; hence $M_\Lambda=X_j\oplus X_k$ and all finite terms vanish by \eqref{eq:finiteK}.  At each $\sigma$ the metric is $h_{L,\sigma}\otimes\mathsf G$ and the three subspaces are $L_\sigma\otimes K_vv_k$ with $v_1,v_2,v_3=a,b,a+b$, which is the case $q=h_{L,\sigma}$ of Proposition~\ref{prop:angle}(ii); hence $\Phi_v=3hT$ at every infinite place.  By Step~4, $D=3hT$.  For $T=0$ everything is zero.
\end{proof}

\begin{remark}\label{rem:nonfree}
The module $L$ can be non-free.  Take $K=\mathbb Q(\sqrt{-5})$ and $\mathfrak p=(2,1+\sqrt{-5})$, an ideal of norm $2$; it is not principal,
since $x^2+5y^2=2$ has no integer solution.  Let $\bar L$ be $\mathfrak p$ with the metric $q|z|^2$ at the complex place, for some real $q>0$.
Let $\Lambda=U\oplus(\mathfrak pa\oplus\mathfrak pb)$, an orthogonal sum with $U$ any Hermitian $\OK$-lattice, where
$\mathfrak pa\oplus\mathfrak pb\subset Ka\oplus Kb$ carries the metric $q\,\mathsf G$ in the basis $a,b$; thus $\mathfrak pa\oplus\mathfrak pb$ is
$\bar L\otimes_{\OK}\bar E_{\OK}$.  Take $X=\mathfrak pa$, $Y=\mathfrak pb$ and $Z=\mathfrak p(a+b)$.  They are saturated, since
$Ky\cap\Lambda=\mathfrak py$ for $y=a,b,a+b$.  Then $u=0$, $w=Ka\oplus Kb$, $M_\Lambda=\mathfrak pa\oplus\mathfrak pb$ with the restricted
metric, $T=1$, and $X_1,X_2,X_3=X,Y,Z$ are $L\otimes a,L\otimes b,L\otimes(a+b)$.  So Theorem~\ref{thm:diamondK} gives $D=3h$, with this
$\bar L$.  Since $L\otimes a\cong L$, every $\bar L$ in the equality statement for this triple is isomorphic to $\mathfrak p$ as a module, so
it is not free.  The module $\mathfrak pa\oplus\mathfrak pb$ itself is free, since its Steinitz class is $\mathfrak p^2=(2)$; its summands
are not.
\end{remark}

\subsection{Relation to the chart law}
\label{subsec:relchart}
For $T=1$, $u=0$, $w=V=K^2$ and three distinct lines, $D=\tfrac32[\sum_i\tfrac23\Delta(\ell_i)-\Delta(V)]$ is $\tfrac32J_g$ for the weights
$m_i=\tfrac23$, so Theorem~\ref{thm:diamondK} with $L=\OK$ and Theorem~\ref{thm:floor} (Example~\ref{ex:diamond}) give that any three distinct lines of $K^2$ have capacity $2h$ in the
sense of \S\ref{sec:chart}, and that the infimum is attained at a lattice position, namely the hexagonal position $\OK a\oplus\OK b$ transported by a linear map.  The diamond is the smallest configuration with no common basis; it has no moduli.

\section{Four lines in a plane: the perimeter height}
\label{sec:four}

For four distinct lines $\ell_i=Kz_i$ ($i=1,\dots,4$) in $V=K^2$ and a position $g$, put
\[
J^{(4)}_g=\sum_{i=1}^4\Delta_g(\ell_i)-2\Delta_g(V)=2J_g(\ell;\tfrac12,\tfrac12,\tfrac12,\tfrac12),\qquad
\capa_4=\inf_gJ^{(4)}_g .
\]
After a linear change of coordinates the $z_i$ are $(1,0),(0,1),(1,1),(1,\lambda)$ with $\lambda\in K\smallsetminus\{0,1\}$ the
cross-ratio.  Define
\[
\hat h_4(\lambda)=\sum_{v\nmid\infty}n_v\log\max(1,|\lambda|_v,|1-\lambda|_v)+\sum_{v\mid\infty}n_v\log\frac{1+|\lambda|_v+|1-\lambda|_v}2 .
\]
At a real place the summand is $\log\max(1,|\lambda|,|1-\lambda|)$; at a complex place it is the logarithm of the
half-perimeter of the triangle with vertices $0,1,\lambda$.  If $a_0\prod_j(x-\lambda_j)$ is the primitive integer minimal
polynomial of $\lambda$ over $\mathbb Q$, of degree $d$, then
$\hat h_4(\lambda)=\tfrac1d[\log|a_0|+\sum_j\log\tfrac{1+|\lambda_j|+|1-\lambda_j|}2]$.

\begin{theorem}[Four lines]\label{thm:four}
For four distinct lines in a plane over $K$ with cross-ratio $\lambda$:
\begin{enumerate}[label=(\arabic*)]
\item $\capa_4=\hat h_4(\lambda)$.
\item $\hat h_4$ is invariant under $\lambda\mapsto1-\lambda$ and $\lambda\mapsto1/\lambda$.  For totally real $\lambda$ it is the Weil height of
  $[1:\lambda:1-\lambda]$.
\item $\hat h_4(\lambda)\ge\log\frac32$ for every algebraic $\lambda\neq0,1$, with equality iff $\lambda=e^{\pm i\pi/3}$.
\item Let $a,b,c$ be coprime positive integers with $a+b=c$, and $\ell_i$ the lines spanned by $(1,0),(0,1),(1,1),(a,-b)$.  Then
  $\capa_4=\log c$.  Equivalently, for every $\mathbb Z$-lattice $\Lambda\subset\mathbb Q^2$ with a Euclidean metric of covolume one,
  $\sum_i\Delta_\Lambda(\ell_i)\ge\log c$, with equality for $\Lambda=\mathbb Z^2$ and the quadratic form
  $\sqrt{b/a}\,p^2+\sqrt{a/b}\,q^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Apply Theorem~\ref{thm:chart} with $n=2$, $M=4$, $m_i=\frac12$.  The marginal equations give $c_{12}=c_{34}$, $c_{13}=c_{24}$,
$c_{14}=c_{23}$, so a chart law is a law $\alpha=(\alpha_1,\alpha_2,\alpha_3)$ on the three perfect matchings $12|34$, $13|24$,
$14|23$, with entropy $H(\alpha)+\log2$ and energy $\tfrac12\sum_k\alpha_k\log|P_k|_v$, where
$P=(d_{12}d_{34},d_{13}d_{24},d_{14}d_{23})=(\lambda-1,-1,-\lambda)$.  At a finite place the maximum is $\tfrac12\log\max_k|P_k|_v$.  At an
infinite place the Gibbs formula gives $\tfrac12\log\sum_k|P_k|_v+\tfrac12\log2$, and the mass term is $\tfrac12\sum m_i\log m_i=-\log2$.
Doubling gives the local terms of $\hat h_4$, and part (c) of Theorem~\ref{thm:chart} gives the sum.

For the minimal polynomial form put $\psi(z)=\log\frac{1+|z|+|1-z|}2$ for $z\in\mathbb C$, so that $\psi(\bar z)=\psi(z)$.  A real place of $K$
carries one embedding $K\to\mathbb C$ and has $n_v=1/[K:\mathbb Q]$, a complex place carries two conjugate embeddings and has
$n_v=2/[K:\mathbb Q]$, and each $\lambda_j$ is the image of $\lambda$ under exactly $[K:\mathbb Q(\lambda)]$ embeddings.  Hence the
archimedean part of $\hat h_4(\lambda)$ is $\frac1{[K:\mathbb Q]}\sum_\sigma\psi(\sigma\lambda)=\frac1d\sum_j\psi(\lambda_j)$.  At a finite place
$\max(1,|\lambda|_v,|1-\lambda|_v)=\max(1,|\lambda|_v)$.  For $x$ in a number field $F$ put
$S_F(x)=\sum_{w\nmid\infty}n_w\log\max(1,|x|_w)$, the sum over the finite places of $F$.  It does not depend on $F$: if $F\subseteq F'$ and $w'$ is a
place of $F'$ above the place $w$ of $F$, then $|x|_{w'}=|x|_w$, and $\sum_{w'\mid w}n_{w'}=n_w$.  Let $F$ be a finite Galois extension of
$\mathbb Q$ containing $K$.  Its Galois group permutes the finite places above each prime and preserves the $n_w$, so $S_F(\lambda_j)=S_F(\lambda)$
for every $j$.  At a finite place $w$ of $F$, Gauss's lemma for the norm $\max_i|c_i|_w$ of a polynomial $\sum_ic_ix^i$ over $F_w$, which is
multiplicative, gives $|a_0|_w\prod_j\max(1,|\lambda_j|_w)=1$, because the minimal polynomial has coprime integer coefficients.  Taking
$\sum_{w\nmid\infty}n_w\log$ of both sides and using $\sum_{w\nmid\infty}n_w\log|a_0|_w=-\log|a_0|$, which is the product formula, gives
$dS_F(\lambda)=\log|a_0|$.  Adding the archimedean and the finite parts gives the formula.

(2) Under $\lambda\mapsto1/\lambda$ each local term shifts by $-\log|\lambda|_v$ and these sum to zero; $\lambda\mapsto1-\lambda$ permutes the
three terms.  For real $\lambda$, $\tfrac12(1+|\lambda|+|1-\lambda|)=\max(1,|\lambda|,|1-\lambda|)$ by the three cases $\lambda<0$, $0<\lambda<1$, $\lambda>1$.

(3) By the arithmetic--geometric mean inequality, $\tfrac12(1+|\lambda|_v+|1-\lambda|_v)\ge\tfrac32|\lambda(1-\lambda)|_v^{1/3}$ at infinite places, and
$\max(1,|\lambda|_v,|1-\lambda|_v)\ge|\lambda(1-\lambda)|_v^{1/3}$ at finite places.  Summing with weights $n_v$ and using the product formula for
$\lambda(1-\lambda)$ gives $\hat h_4(\lambda)\ge\log\frac32$.  Equality forces $|\lambda|_v=|1-\lambda|_v=1$ at all places, so $\lambda$ is a root
of unity with $|1-\lambda|=1$ (Kronecker~\cite[Satz~I, p.~173]{Kronecker}, as in the proof of Theorem~\ref{thm:floor}), that is $\lambda=e^{\pm i\pi/3}$.

(4) With $z=(1,0),(0,1),(1,1),(a,-b)$ one has $P=(-c,-a,b)$, and since $\gcd(a,b)=1$, $\max_k|P_k|_p=1$ for every prime $p$, so the finite
terms vanish; the infinite term is $\log\frac{a+b+c}2=\log c$.  Since lattices are among the positions, $\sum_i\Delta_\Lambda(\ell_i)\ge\capa_4=\log c$.
For $\Lambda=\mathbb Z^2$ the primitive vectors $(1,0),(0,1),(1,1),(a,-b)$ generate $\ell_i\cap\Lambda$ and for the form $Q=sp^2+tq^2$ with
$s=\sqrt{b/a}$, $t=\sqrt{a/b}$ (so $st=1$ and $\operatorname{covol}=1$), $\sum_i\Delta(\ell_i)=\tfrac12\sum_i\log Q(z_i)=\tfrac12\log\bigl[(s+t)(sa^2+tb^2)\bigr]=\tfrac12\log(a+b)^2=\log c$.

Conversely, the lattice statement implies $\capa_4=\log c$, so the two forms are equivalent.  Its equality case gives $\capa_4\le\log c$.
For $\Lambda=\mathbb Z^2$ the $z_i$ are primitive, so the finite local terms $\Phi_p$ (for $m_i=\tfrac12$) of this lattice position vanish,
and the lattice inequality for $\mathbb Z^2$ with every Euclidean metric, rescaled to covolume one (which does not change $J^{(4)}_g$), says
that $2\Phi_\infty(g_\infty)\ge\log c$ for every Euclidean norm $g_\infty$ on $\mathbb R^2$.  At a prime $p$, Theorem~\ref{thm:chart}(a) and the
computation in~(1) give $\Phi_p(g_p)\ge\tfrac12\log\max_k|P_k|_p=0$ for every ultrametric norm $g_p$.  Hence
$J^{(4)}_g=2\sum_vn_v\Phi_v(g_v)\ge\log c$ for every position $g$, that is, $\capa_4\ge\log c$.
\end{proof}

\begin{remark}
The $S_3$-invariance of $\hat h_4$ and its minimum at the sixth roots of unity (where the elliptic curve with $j=0$ is the hexagonal curve) place
it near the heights studied by Zhang and Zagier on $\mathbb P^1\smallsetminus\{0,1,\infty\}$~\cite{Zagier}; for the cross-ratio $\lambda=-b/a$ of an abc triple $a+b=c$
it equals the ordinary height $\log c$ of $(a:-b:c)$, by Theorem~\ref{thm:four}(2), and the content of Theorem~\ref{thm:four} is the identification of that height with the capacity of four
lines and the sharp floor $\log\frac32$ for the half-$\ell^1$ archimedean term.  Equality in the lower bound for $\capa$ of Theorem~\ref{thm:floor} holds for
four lines iff $\lambda-1$ and $\lambda$ are roots of unity, which is the case $\lambda=e^{\pm i\pi/3}$ of~(3).
\end{remark}

\section{A Gram--Schmidt formula in tensor powers of the hexagonal lattice}
\label{sec:GS}

Let $E=\mathbb Ze_0\oplus\mathbb Ze_1$ with Gram matrix $3^{-1/2}\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$,
so $E$ is hexagonal of covolume one, and let $\mathcal E_n=E^{\otimes n}$ with the product metric.  Put $f_-=e_0-e_1$ and
$f_+=e_0+e_1$, which are orthogonal.  For $u\in\{0,1\}^n$ let $|u|=\sum u_j$ and
$f_u=\bigotimes_jf_{(u_j)}$ with $f_{(1)}=f_+$ and $f_{(0)}=f_-$.  For a non-empty $S\subseteq\{0,1\}^n$ let $W_S$ be the
\emph{saturated span} $\operatorname{span}_{\mathbb Q}\{f_u:u\in S\}\cap \mathcal E_n$.  Let $Z$ be the matrix indexed by $\{0,1\}^n$ with
$Z[u,v]=(-1)^{|u|-|v|}$ if $v\le u$ coordinatewise and $0$ otherwise, and
\[
\nu(S)=\min\Bigl\{v_2(\det Z_{S,T})+\sum_{v\in T}|v|\ :\ T\subseteq\{0,1\}^n,\ |T|=|S|,\ \det Z_{S,T}\ne0\Bigr\},
\]
where $Z_{S,T}$ is the submatrix with rows in $S$ and columns in $T$.  A set $S$ is a \emph{down-set} if $u\in S$ and $v\le u$ imply $v\in S$.

\begin{theorem}[Gram--Schmidt chart formula]\label{thm:GS}
For every $n\ge1$ and every non-empty $S\subseteq\{0,1\}^n$,
\[
\Delta(W_S)=h\sum_{u\in S}(n-2|u|)+\tau(S),\qquad\tau(S)=\Bigl(\sum_{u\in S}|u|-\nu(S)\Bigr)\log2\ \ge0,
\]
and $\tau(S)=0$ if and only if $S$ is a down-set.  For a down-set the first term is $h|\partial S|$, where $\partial S$ is the set of edges of the
cube with exactly one endpoint in $S$.
\end{theorem}

\begin{proof}
The vectors $f_-,e_0$ form a $\mathbb Z$-basis of $E$ and $f_+=2e_0-f_-$.  Let $b_v$ be the product basis vector with $f_-$ where $v_j=0$ and $e_0$
where $v_j=1$.  Expanding, $f_u=\sum_{v\le u}(-1)^{|u|-|v|}2^{|v|}b_v$.  The $f_u$ are pairwise orthogonal and, as $|f_-|^2=2\cdot3^{-1/2}$ and
$|f_+|^2=6\cdot3^{-1/2}$, $\det\mathrm{Gram}(f_u:u\in S)=\prod_{u\in S}\bigl(2^n3^{|u|}\bigr)3^{-n|S|/2}$.  The index $g$ of
$\bigoplus_{u\in S}\mathbb Zf_u$ in $W_S$ is the gcd of the maximal minors of the coordinate matrix $F=(Z[u,v]2^{|v|})_{u\in S,v}$.  Indeed,
write $F=U\,[D\;0]\,V$ in Smith normal form, with $U\in GL_{|S|}(\mathbb Z)$, $V\in GL_{2^n}(\mathbb Z)$ and $D=\operatorname{diag}(d_1,\dots,d_{|S|})$,
where $d_i\ne0$ because the $f_u$ are linearly independent.  The row lattice of $F$ is that of $[D\;0]\,V$.  Its saturation is the row lattice of
$[I\;0]\,V$: if $y\in\mathbb Z^{2^n}$ equals $x[I\;0]\,V$ with $x$ rational, then $(x,0)=yV^{-1}$ is integral.  So the index is $\prod_i|d_i|$.  By the
Cauchy--Binet formula the gcd of the maximal minors does not change under multiplication by unimodular matrices on either side, and for $[D\;0]$ it
is $\prod_i|d_i|$.  The minor on the columns
$T$ is $\det(Z_{S,T})2^{\sum_{v\in T}|v|}$.  The minor on $T=S$ is $\pm2^{\sum_{u\in S}|u|}$, since $Z_{S,S}$ is unitriangular for a linear extension of the order, so
$g$ is a power of $2$ and $v_2(g)=\nu(S)\le\sum_{u\in S}|u|$.  Then
\[
\Delta(W_S)=\tfrac12\Bigl[\sum_{u\in S}\bigl(n\log2+|u|\log3\bigr)-\tfrac{n|S|}2\log3\Bigr]-\nu(S)\log2,
\]
and $\tfrac12[n\log2+(|u|-\tfrac n2)\log3]=(n-2|u|)h+|u|\log2$ because $h=\tfrac12\log2-\tfrac14\log3$.  This is the formula.

If $S$ is a down-set, every column outside $S$ vanishes on the rows in $S$, so $T=S$ is the only admissible choice and $\tau(S)=0$.  Each $u$ has $|u|$
down-neighbours and $n-|u|$ up-neighbours in the cube; for a down-set all down-neighbours of $u\in S$ lie in $S$, so $\sum_{u\in S}(n-2|u|)$ counts each
boundary edge once.  If $S$ is not a down-set, pick $v\notin S$ with $v\le u'$ for some $u'\in S$ and let $u$ be minimal in $S$ among the elements above $v$.
Replace the column $u$ of $Z_{S,S}$ by the column $v$.  By Cramer's rule the new determinant is $\pm\sum_{u''\in S}(Z_{S,S}^{-1})_{u,u''}Z[u'',v]$, and
$Z_{S,S}^{-1}$ lies in the incidence algebra of $S$, so only $u''$ with $v\le u''\le u$ contribute; by minimality $u''=u$ and the determinant is $\pm1$.  The
weight $\sum_{v\in T}|v|$ drops by $|u|-|v|>0$, so $\nu(S)<\sum_{u\in S}|u|$ and $\tau(S)>0$.
\end{proof}

\begin{remark}
For a down-set $S$ the value $h|\partial S|$ is the quantity minimized by initial segments of the binary order in Harper's edge-isoperimetric theorem~\cite{Harper,Lindsey}; for the hexagonal lattice see~\cite{BakerHL}.
For $S=\{u:n-|u|\text{ even}\}$ ($n\ge2$) the first term of Theorem~\ref{thm:GS} vanishes, since $\sum_{j\equiv n\,(2)}\binom nj(n-2j)=0$ for $n\ge2$, so the whole
price of $W_S$ is $\tau(S)$.  In general the Gram--Schmidt frame $(f_u)$ is orthogonal at the infinite place, and the index of
$\bigoplus_{u\in S}\mathbb Zf_u$ in $W_S$ is a power of $2$, so the defect of the frame is carried entirely by the prime $2$ and equals the price of a
minimum-weight basis of the columns of $Z_{S,\cdot}$.  For $n=1$ the three non-empty subsets $\{0\}$, $\{1\}$, $\{0,1\}$ give the prices $h$, $\log2-h$ and $0$ of the lines $\mathbb Zf_-$, $\mathbb Zf_+$ and of $E$.
\end{remark}

\section{Theta functions: subobjects and quotients}
\label{sec:theta}

\subsection{Setting}
Let $(\Lambda,q)$ be a Euclidean lattice of rank $n$ in $\Lambda_{\mathbb R}$ with the norm $\|x\|^2=q(x)$, and let $\ell_1,\dots,\ell_M$ be
lines of $\Lambda_{\mathbb Q}$ spanning it, with weights $m_i>0$, $\sum m_i=n$, and $\cl(m)\ne\emptyset$ (the weights lie in the base polytope of
the matroid of the lines).  Let $z_i$ be a generator of the rank-one lattice $\ell_i\cap\Lambda$.  Put
\[
J=\sum_im_i\log\|z_i\|-\log\operatorname{covol}(\Lambda),
\]
the joint price at the lattice position; it equals $J_g$ for $g$ the position given by $\Lambda$ at all finite places and $q$ at the real place,
with $K=\mathbb Q$.  For a lattice $L$ of any rank in a Euclidean space put $\theta_L(t)=\sum_{x\in L}e^{-\pi tq(x)}$ for $t>0$ ($\theta_0=1$).  The
\emph{theta price at resolution $t$} is
\[
J_t=\log\theta_\Lambda(t)-\sum_im_i\log\theta_{\ell_i\cap\Lambda}(t).
\]
Let $\Lambda^*$ be the dual lattice, $\pi_i$ the orthogonal projection onto the real line of $\ell_i$, and for $s>0$
\[
D_s=\sum_im_i\log\theta_{\pi_i(\Lambda^*)}(s)-\log\theta_{\Lambda^*}(s).
\]
The Poisson summation formula for a lattice $L$ of rank $r$ is $\theta_L(t)=t^{-r/2}\operatorname{covol}(L)^{-1}\theta_{L^*}(1/t)$.

\begin{theorem}[Limits]\label{thm:limits}
$J_t\to J$ as $t\to0^+$ and $J_t\to0$ as $t\to\infty$.
\end{theorem}
\begin{proof}
By Poisson summation, $\theta_L(t)=t^{-r/2}\operatorname{covol}(L)^{-1}(1+o(1))$ as $t\to0$ for a lattice of rank $r$.  The lattice $\Lambda$ has rank $n$,
each $\ell_i\cap\Lambda$ has rank $1$ and covolume $\|z_i\|$, and $\sum_im_i=n$, so the powers of $t$ cancel and $J_t\to J$.  As $t\to\infty$ every theta
function tends to $1$.
\end{proof}

\begin{theorem}[Poisson exchange]\label{thm:poisson}
$\pi_i(\Lambda^*)=(\ell_i\cap\Lambda)^*$ for every $i$, and for every $t>0$
\[
J_t=J-D_{1/t}.
\]
\end{theorem}
\begin{proof}
The dual of $\mathbb Zz_i$ in the line is $\mathbb Zz_i/\|z_i\|^2$.  Since $z_i$ is primitive, it extends to a basis of $\Lambda$, and the corresponding dual basis
element shows that $y\mapsto\langle y,z_i\rangle$ maps $\Lambda^*$ onto $\mathbb Z$.  Since $\pi_i(y)=\langle y,z_i\rangle z_i/\|z_i\|^2$, $\pi_i(\Lambda^*)=\mathbb Zz_i/\|z_i\|^2=(\ell_i\cap\Lambda)^*$.
Applying Poisson summation to $\Lambda$ and to each $\ell_i\cap\Lambda$ and subtracting,
$J_t=[-\log\operatorname{covol}\Lambda+\sum m_i\log\|z_i\|]+\log\theta_{\Lambda^*}(1/t)-\sum m_i\log\theta_{\pi_i(\Lambda^*)}(1/t)=J-D_{1/t}$, the powers of $t$ cancelling because $\sum m_i=n$.
\end{proof}

The left side of the identity in Theorem~\ref{thm:poisson} is a statement about subobjects of $\Lambda$, and the right side is a statement about
quotients (projections) of $\Lambda^*$.

\begin{theorem}[Subobject and quotient inequalities]\label{thm:subquot}
For every Euclidean lattice $\Lambda$, every configuration of lines with $\cl(m)\neq\emptyset$, and every $t>0$, $s>0$,
\[
J_t\ge0,\qquad D_s\ge0,\qquad\text{hence}\qquad0\le J_t\le J .
\]
\end{theorem}
\begin{proof}
\emph{$J_t\ge0$.}  Fix a chart $B$ and put $\Lambda_B=\bigoplus_{i\in B}\mathbb Zz_i\subseteq\Lambda$, a sublattice of full rank, so
$\theta_\Lambda\ge\theta_{\Lambda_B}$ since all terms are positive.  Write $q(\sum a_iz_i)=\sum a_i^2q(z_i)+X(a)$ with $X(a)=\sum_{i\ne j}a_ia_j\langle z_i,z_j\rangle$.  The
weights $\prod_ie^{-\pi ta_i^2q(z_i)}$ define a product probability measure on $\mathbb Z^B$ (after normalization) that is invariant under each $a_i\mapsto-a_i$, so $\mathbb E[a_ia_j]=0$ for $i\ne j$ and $\mathbb E[X]=0$.
By Jensen's inequality for the convex function $x\mapsto e^{-\pi tx}$,
$\theta_{\Lambda_B}(t)=\prod_{i\in B}\theta_{\mathbb Zz_i}(t)\cdot\mathbb E[e^{-\pi tX}]\ge\prod_{i\in B}\theta_{\mathbb Zz_i}(t)$.  Take logarithms and average over $B$ with a chart law
$c\in\cl(m)$; the marginals turn the right side into $\sum_im_i\log\theta_{\mathbb Zz_i}(t)$.  So $\log\theta_\Lambda(t)\ge\sum m_i\log\theta_{\ell_i\cap\Lambda}(t)$.

\emph{$D_s\ge0$.}  Fix $B$.  Since $\Lambda_B\subseteq\Lambda$ have the same rank, $\Lambda^*\subseteq\Lambda_B^*$, and $\Lambda_B^*$ has the dual basis $(z_i^*)_{i\in B}$; hence
$\theta_{\Lambda^*}(s)\le\theta_{\Lambda_B^*}(s)$.  For a lattice $L$ with ordered basis $b_1,\dots,b_n$, let $b_j^\sharp$ be the component of $b_j$ orthogonal to $\operatorname{span}(b_k:k>j)$ and $\gamma_j=\|b_j^\sharp\|$.
The $b_k^\sharp$-coordinate of $x=\sum a_jb_j$ is $\gamma_k(a_k+\sum_{j<k}\mu_{jk}a_j)$ for real $\mu_{jk}$.  Summing first over $a_n$, then over $a_{n-1}$, and so on, and using that a shifted Gaussian sum over
$\mathbb Z$ is at most the centred one (its Fourier coefficients are positive), $\theta_L(s)\le\prod_j\theta_{\mathbb Z}(s\gamma_j^2)$, where $\theta_{\mathbb Z}(s)=\sum_ae^{-\pi sa^2}$.  Now $\gamma_j$ is the distance from $b_j$ to
a subspace contained in the span of all other basis vectors, so $\gamma_j\ge d_j$, the distance from $b_j$ to the span of the others, and $\theta_{\mathbb Z}$ is decreasing, so $\theta_L(s)\le\prod_j\theta_{\mathbb Z}(sd_j^2)$.
For $L=\Lambda_B^*$ with basis $z_i^*$, the span of $\{z_k^*:k\ne i\}$ is $z_i^\perp$ (they lie in it and have the right dimension), so $d_i=|\langle z_i^*,z_i\rangle|/\|z_i\|=1/\|z_i\|$ and
$\theta_{\mathbb Z}(sd_i^2)=\theta_{\mathbb Zz_i/\|z_i\|^2}(s)=\theta_{\pi_i(\Lambda^*)}(s)$ by Theorem~\ref{thm:poisson}.  So $\log\theta_{\Lambda^*}(s)\le\sum_{i\in B}\log\theta_{\pi_i(\Lambda^*)}(s)$ for each chart; averaging
over $B$ with a law $c\in\cl(m)$ gives $D_s\ge0$.  Finally $J_t=J-D_{1/t}\le J$ by Theorem~\ref{thm:poisson}.
\end{proof}

\begin{remark}
As $t\to0$ the inequality $J_t\ge0$ reads $J\ge0$, which is Hadamard's inequality averaged over charts; the inequality $D_s\ge0$ for large $s$ expresses the
injectivity of $\Lambda^*\to\prod_{i\in B}\pi_i(\Lambda^*)$.  Poisson summation exchanges the lower bound for subobjects and the upper bound
for quotients.  Inequalities of this theta-function type for lattice cosets are also in~\cite{RegevSD}; see~\cite{BostTheta} for theta invariants of Euclidean lattices.
Theorem~\ref{thm:subquot} does not use tightness of the position: every Euclidean lattice is allowed.
\end{remark}

\section{One chart law at every place, and the temperatures}
\label{sec:onelaw}

\subsection{Points of the projective line}
Throughout this section the configuration consists of $k\ge3$ distinct points of $\mathbb P^1(K)$, that is $V=K^2$, $z_1,\dots,z_k$ pairwise independent vectors,
weights $m_i=\tfrac2k$ (so $\sum m_i=2=n$), charts the $\binom k2$ pairs $\{i,j\}$ with $d_{ij}=\det(z_i,z_j)$, and $c^*$ the uniform law on pairs, which has marginals
$(k-1)/\binom k2=\tfrac2k$ and is the entropy maximizer in $\cl(m)$ by symmetry and strict concavity.  Then $\beta=\log\binom k2+2\log\tfrac2k=\log\frac{2(k-1)}k$.

For $x\in\mathbb R^{\ch}$ put $S_{1/2}(x)=\max_{c\in\cl(m)}[\ip cx+\tfrac12H(c)]$.  For a configuration $P=(z_1,\dots,z_k)$ of pairwise independent vectors of $\mathbb C^2$ (that is, of $k$ distinct points of $\mathbb P^1(\mathbb C)$) let
$x(P)=(\log|d_{ij}|)_{i<j}$.  For $c\in\cl(m)$ the quantity $S_{1/2}(x(P))-\ip c{x(P)}$ is unchanged by rescaling the $z_i$ and by $GL_2(\mathbb C)$, since these change
$x(P)$ by a term whose pairing is the same for all laws in $\cl(m)$.  Define
\[
W(c)=\inf_P\bigl[S_{1/2}(x(P))-\ip c{x(P)}\bigr],\qquad
E_\infty(k)=\inf_P\bigl[S_{1/2}(x(P))-\ip{c^*}{x(P)}\bigr]-\tfrac12H(c^*)\ \ge0 ,
\]
the infima over such configurations $P$.  Non-negativity holds since $c^*$ is admissible in the maximum defining $S_{1/2}$.  For $k=3$, $\cl(m)=\{c^*\}$ (each of the three pairs has weight $\frac13$), so $E_\infty(3)=0$.

\begin{theorem}[One law at every place]\label{thm:onelaw}
Let $K$ be any number field and $k\ge3$.  For $k$ distinct points of $\mathbb P^1(K)$:
\begin{enumerate}[label=(\roman*)]
\item for every $c\in\cl(m)$, \begin{equation}\label{eq:onelawbound}\capa(\ell;m)\ \ge\ \tfrac12\sum_im_i\log m_i+W(c);\end{equation}
\item $W(c)\ge\tfrac12H(c)$;
\item $\sup_{c\in\cl(m)}W(c)=W(c^*)=\tfrac12H(c^*)+E_\infty(k)$.
\end{enumerate}
In particular $\capa(\ell;m)\ge\tfrac12\log\frac{2(k-1)}k+E_\infty(k)$, and among the bounds (i) this is the best.
\end{theorem}

\begin{proof}
(i) At a finite place Theorem~\ref{thm:chart}(a) gives $\inf\Phi_v\ge\ip c{x_v}$.  At an infinite place Theorem~\ref{thm:chart}(b) gives
$\inf\Phi_v=S_{1/2}(x_v)+\tfrac12\sum m_i\log m_i$, and $x_v=x(P_v)$ for the configuration $P_v$ of $z_i\in K_v^2\subseteq\mathbb C^2$ (a real
configuration is a complex one with the same $|d_B|$).  By Theorem~\ref{thm:chart}(c), the product formula $\sum_vn_v\ip c{x_v}=\sum_Bc_B\sum_vn_v\log|d_B|_v=0$ and
$\sum_{v\mid\infty}n_v=1$,
\[
\capa\ \ge\ \tfrac12\sum m_i\log m_i+\sum_{v\mid\infty}n_v\bigl[S_{1/2}(x_v)-\ip c{x_v}\bigr]\ \ge\ \tfrac12\sum m_i\log m_i+W(c).
\]
(ii) $S_{1/2}(x)\ge\ip cx+\tfrac12H(c)$ by definition of the maximum.

(iii) $W$ is an infimum of affine functions of $c$, hence concave.  The symmetric group $\mathfrak S_k$ acts on pairs, preserves $\cl(m)$ and $S_{1/2}$, and permutes
the set of configurations, so $W(\sigma c)=W(c)$.  For the average $\bar c$ of the orbit of $c$, concavity gives $W(\bar c)\ge\frac1{k!}\sum_\sigma W(\sigma c)=W(c)$, and $\bar c$ is the uniform law on
pairs, that is $c^*$, since $\mathfrak S_k$ acts transitively on pairs.  So $\sup W=W(c^*)$, and $W(c^*)=\inf_P[S_{1/2}-\ip{c^*}x]=\tfrac12H(c^*)+E_\infty(k)$ by definition.
Finally $\tfrac12\sum m_i\log m_i+\tfrac12H(c^*)=\tfrac12\beta=\tfrac12\log\frac{2(k-1)}k$.
\end{proof}

The case $c=c^*$ of~(i) and~(ii) is the bound $\capa\ge\tfrac12\beta$ of Theorem~\ref{thm:floor} (plus the term $E_\infty(k)\ge0$).  The quantity $E_\infty(k)$ depends on $k$ only.

\begin{remark}[Relation to adelic capacity theory]\label{rem:adelic}
Inequality~(i) with $c=c^*$ is an immediate consequence of Theorem~\ref{thm:chart}
and the product formula.  It is an instance of the principle behind the
Fekete--Szeg\H{o} theorem with splitting conditions of
Cantor~\cite[Thm.~5.1.1]{Cantor} and Rumely~\cite[Thm.~2.1]{RumelyFS2}
(Rumely~\cite[p.~347]{RumelyFS2} records and repairs gaps in Cantor's proof;
see also~\cite{Rumely} for curves): a sum of local minimal energies, one for each
place, bounds a global energy from below, because the product formula makes the
sum of the local contributions of the pair volumes vanish.  For a fixed number
of points this principle appears in Baker--Rumely~\cite[Lemma~4.1(D) and (3.22)]{BakerRumely}:
summed over all places, the local discrete energies of the $N$ conjugates of a
point give twice its canonical height, and each local discrete energy is at
least the minimal discrete energy for $N$ points.  The comparison with
transfinite diameters and capacities is then made in the
limit $N\to\infty$.  A place-summed discrete energy of the conjugates of
a point, with the trivial lower bound $0$ at the finite places, gives the
Arakelov height in Fili, Petsche and Pritsker~\cite[(4)--(6) and p.~3]{FPP},
whose floor $\tfrac12\log2$ on $\mathbb P^1(\Qbar)\smallsetminus\{0,\infty\}$ is attained exactly at the roots of
unity~\cite[Thm.~1]{FPP}.  What is added here, for each fixed $k$, is the
entropy $\tfrac12\beta$, which arises at infinite places from Cauchy--Binet
(Theorem~\ref{thm:chart}(b)), and the optimality statement~(iii) among bounds
of the form~(i); we do not know of these in that literature.  The Brascamp--Lieb constants of the configuration at all places, and their product over the adeles, are computed in Theorem~\ref{thm:adelicBL}.
\end{remark}

\subsection{The temperature as a threshold}
Let $v$ be a place of $K$, $T>0$, and $z_1,\dots,z_k\in K_v^2$ pairwise independent.  The \emph{chart polynomial at temperature $T$} of the configuration is
\[
Q_T(\mu)=\sum_{B}\mu^B|d_B|_v^{1/T}=\sum_{i<j}\mu_i\mu_j|d_{ij}|_v^{1/T},
\]
a quadratic form whose symmetric matrix $\mathsf N^{(T)}$ has zero diagonal and entries $|d_{ij}|_v^{1/T}$.  Since $\mathsf N^{(T)}$ is non-zero with trace zero it has at least one positive eigenvalue; we say that
$Q_T$ is \emph{Lorentzian} for the configuration if it has exactly one~\cite{BrandenHuh}.  By Theorem~\ref{thm:chart} the local price is a soft maximum over charts with $T=0$ at finite places and $T=\tfrac12$ at infinite places; at
$T=\tfrac12$, $Q_T$ is the Cauchy--Binet polynomial $\det S_\mu$ of the proof of Theorem~\ref{thm:chart}(b).

\begin{proposition}[Threshold temperatures]\label{prop:temp}
\begin{enumerate}[label=(\alph*)]
\item Let $v$ be finite.  For every $T>0$ and every configuration of $k\ge3$ pairwise independent vectors of $K_v^2$, $Q_T$ is Lorentzian.
\item Let $v$ be infinite.  If $T\ge\tfrac12$, $Q_T$ is Lorentzian for every such configuration.  If $0<T<\tfrac12$ and $k\ge4$ there is a configuration in $\mathbb R^2\subseteq K_v^2$ for which $Q_T$ has two positive eigenvalues.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $|d_{ij}|_v=\|z_i\|\|z_j\|\delta_{ij}$ with $\delta_{ij}=|d_{ij}|_v/(\|z_i\|\|z_j\|)$ the chordal distance, for the Hermitian norm at an infinite place and the maximum norm at a finite place.  By Sylvester's
law of inertia, $\mathsf N^{(T)}$ has the same inertia as $(\delta_{ij}^\alpha)$, $\alpha=1/T$.

\emph{Reduction.}  If $\sum_{i,j}x_ix_j\delta_{ij}^\alpha\le0$ whenever $\sum x_i=0$, then the form is negative semidefinite on a hyperplane, so by the min-max principle $\mathsf N$ has at most one positive eigenvalue, hence exactly one.

(a) By the Pl\"ucker identity $d(x,y)z=d(z,y)x+d(x,z)y$ and the ultrametric inequality, $|d(x,y)|\|z\|\le\max(|d(z,y)|\|x\|,|d(x,z)|\|y\|)$, so $\delta_{xy}\le\max(\delta_{xz},\delta_{zy})$: $\delta$ is an ultrametric, and so is $\rho=\delta^\alpha$ for
every $\alpha>0$.  Put $\chi_r(i,j)=\mathbf 1[\rho_{ij}\le r]$; for an ultrametric this is the indicator of an equivalence relation, so $\sum x_ix_j\chi_r(i,j)=\sum_{\text{classes}}(\sum_{i\in\text{class}}x_i)^2\ge0$.  With $R\ge\max\rho$,
$\rho_{ij}=\int_0^R(1-\chi_r(i,j))\,dr$, so for $\sum x_i=0$, $\sum x_ix_j\rho_{ij}=-\int_0^R\sum x_ix_j\chi_r\,dr\le0$.

(b) \emph{Sufficiency.}  Let $z_i$ be unit vectors of $\mathbb C^2$ and $n_i\in S^2\subset\mathbb R^3$ the corresponding Bloch vectors, so that $|\langle z_i,z_j\rangle|^2=\tfrac12(1+n_i\cdot n_j)$ and
$\delta_{ij}^2=1-|\langle z_i,z_j\rangle|^2=\tfrac14|n_i-n_j|^2$.  Thus $\delta_{ij}=\tfrac12|n_i-n_j|$ is half the Euclidean distance of points of $\mathbb R^3$.  For $\alpha=2$ and $\sum x_i=0$, $\sum x_ix_j|n_i-n_j|^2=-2|\sum x_in_i|^2\le0$.
For $\alpha=2s$ with $0<s<1$ use $t^s=\frac s{\Gamma(1-s)}\int_0^\infty(1-e^{-\lambda t})\lambda^{-1-s}d\lambda$ with $t=|n_i-n_j|^2$: since Gaussian kernels are positive semidefinite,
$\sum x_ix_j(1-e^{-\lambda|n_i-n_j|^2})=-\sum x_ix_je^{-\lambda|n_i-n_j|^2}\le0$ for $\sum x_i=0$, and integrating gives $\sum x_ix_j\delta_{ij}^\alpha\le0$.  This holds for all $0<\alpha\le2$, that is $T\ge\tfrac12$, and the reduction applies.
(These are the facts that $\|x-y\|^\alpha$ is of negative type for $0<\alpha\le2$, due to Schoenberg~\cite{Schoenberg}.)

\emph{Necessity.}  Let $z_1=(1,0)$, $z_2=(1,1)$, $z_3=(0,1)$, $z_4=(-1,1)$, so $\delta_{13}=\delta_{24}=1$ and $\delta_{12}=\delta_{23}=\delta_{34}=\delta_{41}=2^{-1/2}$.  For a symmetric $4\times4$ matrix $\mathsf N$ with
zero diagonal, put $X=\mathsf N_{12}\mathsf N_{34}$, $Y=\mathsf N_{13}\mathsf N_{24}$, $Z=\mathsf N_{14}\mathsf N_{23}$; then $\det\mathsf N=X^2+Y^2+Z^2-2XY-2YZ-2ZX$.  For $\mathsf N=(\delta_{ij}^\alpha)$ we get $X=Z=2^{-\alpha}$ and $Y=1$, so
$\det\mathsf N=1-4\cdot2^{-\alpha}$, which is positive iff $\alpha>2$.  Since $\operatorname{tr}\mathsf N=0$ and $\det\mathsf N>0$, the number of negative eigenvalues is even; it is at least one and at most three, hence $2$, so $\mathsf N$ has two positive
eigenvalues.  For $k>4$ add arbitrary further points: by Cauchy interlacing a matrix with a $4\times4$ principal submatrix with two positive eigenvalues has at least two positive eigenvalues.  Now $\alpha>2$ iff $T<\tfrac12$.

\emph{Three points.}  The hypothesis $k\ge4$ cannot be dropped.  For $k=3$, at every place and for every $T>0$,
\[
\mathsf N^{(T)}=\begin{pmatrix}0&a&b\\a&0&c\\b&c&0\end{pmatrix}\qquad\text{with }a,b,c>0.
\]
Its trace is $0$ and its determinant is $2abc>0$, so the
number of its negative eigenvalues is even, and it is not $0$ because the trace vanishes.  Hence $\mathsf N^{(T)}$ has two negative eigenvalues and
exactly one positive eigenvalue.
\end{proof}

For real configurations the second assertion of~(b) holds for every configuration of $k\ge4$ points, by Proposition~\ref{prop:realLorentz}.

\begin{remark}
The supremal exponent $\alpha$ for which $\delta^\alpha$ is of negative type is the generalized roundness of the metric space $(X,\delta)$ in the sense of Enflo~\cite{Enflo}, by the theorem of Lennard, Tonge and Weston~\cite[Thm.~2.4]{LTW}.
Proposition~\ref{prop:temp} says that the chordal metric of the projective line at an infinite place has roundness exactly $2$ (four points on a circle already show this, since a configuration for which $(\delta_{ij}^\alpha)$ has two positive eigenvalues is not of negative type for the exponent $\alpha$, by the min-max argument of the Reduction), and that at a finite place
it is infinite, in agreement with the fact that ultrametric spaces have infinite generalized roundness~\cite[Thm.~5.1]{Faver}.  The temperatures $\tfrac12$ and $0$ of Theorem~\ref{thm:chart} are thus the
reciprocals of the roundness of the chordal metric at the two kinds of place.  We do not claim that the temperatures of Theorem~\ref{thm:chart} are determined by this threshold: Proposition~\ref{prop:temp} records that they are the coldest temperatures at which the chart polynomial is Lorentzian for every configuration at an infinite place, and (as a limit) every positive temperature at a finite place.  Exponents of this type, and kernels $e^{-td}$ of negative type, also occur in the theory of the magnitude of a metric space~\cite{Leinster,Meckes}.
\end{remark}

\begin{remark}[Higher rank at a finite place]\label{rem:Lorentz-n}
Let $v$ be a finite place, $n\ge2$, and $z_1,\dots,z_M$ vectors spanning $K_v^n$, and put $Q_T(\mu)=\sum_B\mu^B|d_B|_v^{1/T}$, the sum over the charts, for $T>0$.  For $n=2$ this is the polynomial of Proposition~\ref{prop:temp}.

(i) For every $T>0$ the polynomial $Q_T$ is Lorentzian in the sense of Br\"and\'en and Huh (see~\cite[Thm.~2.25]{BrandenHuh}).  This is a known consequence of~\cite[Thm.~3.14]{BrandenHuh}, which says that for a function $\nu$ on $\mathbb Z_{\ge0}^M$ with values in $\mathbb R\cup\{+\infty\}$ the polynomials $f^\nu_q=\sum_\alpha q^{\nu(\alpha)}\mu^\alpha/\alpha!$ are Lorentzian for all $0<q\le1$ if and only if $\nu$ is M-convex; for $\{0,1\}$-vectors M-convex functions are the valuated matroids of Dress and Wenzel~\cite{DressWenzel}.  Put $\nu(B)=-\log|d_B|_v$ for charts and $\nu(B)=+\infty$ otherwise.  If $B,B'$ are charts and $i\in B\smallsetminus B'$, expanding $z_i$ in the basis $(z_j)_{j\in B'}$ by Cramer's rule and substituting into $d_B$ gives the exchange relation
\[
d_Bd_{B'}=\sum_{j\in B'\smallsetminus B}\pm\,d_{B-i+j}\,d_{B'-j+i},
\]
so by the ultrametric inequality $\nu(B)+\nu(B')\ge\min_{j\in B'\smallsetminus B}\bigl[\nu(B-i+j)+\nu(B'-j+i)\bigr]$, and the minimum is finite.  That is, $\nu$ is M-convex on $\{0,1\}$-vectors, and $Q_T=\sum_Bq^{\nu(B)}\mu^B$ with $q=e^{-1/T}\in(0,1)$ is the polynomial $f^\nu_q$ of~\cite[Thm.~3.14]{BrandenHuh}.  Thresholds in the parameter $q$ for Lorentzian polynomials attached to matroids over the triangular hyperfields are studied by Baker, Huh, Kummer and Lorscheid~\cite[Def.~1.3, Thm.~1.2 and Prop.~1.4]{BHKL}.

(ii) At a finite place the Lorentzian property does not extend to real stability (no zero in $\mathcal H^M$, $\mathcal H$ the open upper half-plane) once $n\ge3$.  Let $n\ge3$ and $T>0$.  Take the seven non-zero vectors of $\{0,1\}^3$ of Example~\ref{ex:diamond}, numbered $z_0,\dots,z_6$ in the order $001,010,011,100,101,110,111$, followed by $e_4,\dots,e_n$, so that $M=n+4$.  The charts are the sets $B\cup\{7,\dots,n+3\}$ with $B$ a chart of the first seven vectors, and $d$ is unchanged, so $Q_T=\mu_7\cdots\mu_{n+3}\,Q$ with $Q$ the chart polynomial of $z_0,\dots,z_6$.  The dependent triples are $\{0,1,2\},\{0,3,4\},\{0,5,6\},\{1,3,5\},\{1,4,6\},\{2,3,6\}$, by a direct check (Example~\ref{ex:diamond} records that there are $29$ charts); the chart $\{2,4,5\}$ has $d=\pm2$, so $|d|_v=|2|_v$, and the other $28$ charts have $d=\pm1$.  So
\[
Q=\sum_{B\ne\{2,4,5\}}\mu^B+w\,\mu_2\mu_4\mu_5,\qquad w=|2|_v^{1/T}\in(0,1].
\]
Put $\mu_0=\mu_1=\mu_3=1$, $\mu_5=-1$, $\mu_6=2$.  The five triples $\{2,4,k\}$, $k\in\{0,1,3,5,6\}$, are charts, so the coefficient of $\mu_2\mu_4$ is $1+1+1-w+2=5-w$.  The charts containing $2$ and not $4$ are $\{2,a,b\}$ for the eight pairs $\{a,b\}\subset\{0,1,3,5,6\}$ other than $\{0,1\}$ and $\{3,6\}$, and the coefficient of $\mu_2$ is $1-1+2+1-1+2-1-2=1$.  Exchanging the first two coordinates of $\mathbb R^3$ permutes the seven vectors by $1\leftrightarrow3$, $2\leftrightarrow4$ and fixes $0,5,6$, so the coefficient of $\mu_4$ is also $1$.  The charts inside $\{0,1,3,5,6\}$ are the eight triples other than $\{1,3,5\}$ and $\{0,5,6\}$, and the constant term is $1-1+2-1+2+2-2-2=1$.  Hence $Q$ becomes $(5-w)\mu_2\mu_4+\mu_2+\mu_4+1$.  At $\mu_2=i$ it vanishes for
\[
\mu_4=-\frac{1+i}{1+(5-w)i}=\frac{(w-6)+(4-w)i}{1+(5-w)^2},
\]
whose imaginary part is positive because $w<4$.  Now replace each of the five fixed real coordinates $x_k$ by $x_k+i\varepsilon$, keep $\mu_2=i$, and solve the equation $Q=0$, which is affine in $\mu_4$, for $\mu_4$.  The coefficient of $\mu_4$ is $1+(5-w)i\neq0$ at $\varepsilon=0$, so the solution depends continuously on $\varepsilon$ and lies in $\mathcal H$ for small $\varepsilon>0$.  This is a zero of $Q$ in $\mathcal H^7$; with $\mu_7=\dots=\mu_{n+3}=i$ it is a zero of $Q_T$ in $\mathcal H^{n+4}$.  So $Q_T$ is Lorentzian by~(i) but not real stable.
\end{remark}

\subsection{The constant \texorpdfstring{$E_\infty(k)$}{E-infinity(k)} and the logarithmic energy on the sphere}
\label{subsec:Einf}

For $k\ge2$ points $n_1,\dots,n_k$ of the unit sphere $S^2\subset\mathbb R^3$ put
\[
\mathcal G_k(n_1,\dots,n_k)=\frac1{k(k-1)}\sum_{i\ne j}\log\frac1{|n_i-n_j|}+\frac12\log\frac{2k}{k-1},
\]
the sum over ordered pairs, with $\mathcal G_k=+\infty$ if two points coincide, and let
\[
\mathcal E_{\log}(S^2,k)=\inf\Bigl\{\sum_{i\ne j}\log\frac1{|n_i-n_j|}\ :\ n_1,\dots,n_k\in S^2\text{ pairwise distinct}\Bigr\}
\]
be the minimal logarithmic energy of $k$ points of $S^2$, counted over ordered pairs.  For $u=(u_1,u_2)\in\mathbb C^2$ with $\|u\|=1$ put $n(u)=\bigl(2\operatorname{Re}(\bar u_1u_2),\,2\operatorname{Im}(\bar u_1u_2),\,|u_1|^2-|u_2|^2\bigr)\in\mathbb R^3$.

\begin{theorem}[The constant $E_\infty(k)$]\label{thm:Einf}
Let $k\ge3$.
\begin{enumerate}[label=(\alph*)]
\item $E_\infty(k)=\dfrac{\mathcal E_{\log}(S^2,k)}{k(k-1)}+\dfrac12\log\dfrac{2k}{k-1}=\min_{(S^2)^k}\mathcal G_k$, and the infimum defining $\mathcal E_{\log}(S^2,k)$ is attained.
\item $\mathcal G_k(n_1,\dots,n_k)\ge0$ for all $n_1,\dots,n_k\in S^2$, with equality if and only if $\sum_in_i=0$ and $|n_i-n_j|=\sqrt{2k/(k-1)}$ for all $i\ne j$.
\item $E_\infty(3)=E_\infty(4)=0$; the minimum of $\mathcal G_3$ is attained exactly at the equilateral triangles inscribed in great circles, and that of $\mathcal G_4$ exactly at the regular tetrahedra inscribed in $S^2$.  For every $k\ge5$, $E_\infty(k)>0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The map $n$.}  For unit vectors $u,u'$ of $\mathbb C^2$: $|n(u)|^2=4|\bar u_1u_2|^2+(|u_1|^2-|u_2|^2)^2=(|u_1|^2+|u_2|^2)^2=1$, and $n(e^{i\theta}u)=n(u)$.  Expanding both sides with $|u_1|^2+|u_2|^2=|u'_1|^2+|u'_2|^2=1$ gives $n(u)\cdot n(u')=2|u^*u'|^2-1$, and Lagrange's identity $|u^*u'|^2+|\det(u,u')|^2=\|u\|^2\|u'\|^2=1$ then gives
\[
|n(u)-n(u')|^2=2-2\,n(u)\cdot n(u')=4|\det(u,u')|^2 .
\]
Hence $n(u)=n(u')$ only if $u,u'$ span the same line.  Every point $(a,b,c)$ of $S^2$ is a value of $n$: take $u=(0,1)$ if $c=-1$, and $u=\bigl(\sqrt{(1+c)/2},\,(a+ib)/\sqrt{2(1+c)}\bigr)$ otherwise.  So $n$ induces a bijection from $\mathbb P^1(\mathbb C)$ onto $S^2$.

(a) Let $P=(z_1,\dots,z_k)$ be pairwise independent vectors of $\mathbb C^2$ and $m_i=\frac2k$.  The proof of Theorem~\ref{thm:chart}(b) uses only that the $z_i$ span $\mathbb C^2$, so it gives
\[
S_{1/2}(x(P))+\log\tfrac2k=\inf_{A}\Bigl[\frac1k\sum_i\log(z_i^*Az_i)-\frac12\log\det A\Bigr],
\]
the infimum over positive definite Hermitian $A$.  The bracket does not change when $A$ is multiplied by a positive scalar, since $\sum_im_i=2$, so we may take $\det A=1$, that is, $A=g^*g$ with $g=A^{1/2}\in\SL_2(\mathbb C)$; the bracket is then $\frac2k\sum_i\log\|gz_i\|$.  Put $u_i=gz_i/\|gz_i\|$.  Since $\det g=1$ and each $i$ lies in $k-1$ pairs,
\[
\ip{c^*}{x(P)}=\frac2{k(k-1)}\sum_{i<j}\log|\det(gz_i,gz_j)|=\frac2{k(k-1)}\sum_{i<j}\log|\det(u_i,u_j)|+\frac2k\sum_i\log\|gz_i\| .
\]
The terms $\frac2k\sum_i\log\|gz_i\|$ cancel, and with $H(c^*)=\log\frac{k(k-1)}2$ and $|\det(u_i,u_j)|=\frac12|n(u_i)-n(u_j)|$ we obtain
\[
S_{1/2}(x(P))-\ip{c^*}{x(P)}-\tfrac12H(c^*)=\inf_{g\in\SL_2(\mathbb C)}\frac1{k(k-1)}\sum_{i\ne j}\log\frac1{|n(u_i)-n(u_j)|}+c_k,
\]
where $c_k=\log2-\log\frac2k-\frac12\log\frac{k(k-1)}2=\frac12\log\frac{2k}{k-1}$.  As $P$ runs over all configurations and $g$ over $\SL_2(\mathbb C)$, the lines $\mathbb Cu_i$ run over all $k$-tuples of distinct points of $\mathbb P^1(\mathbb C)$ (already for $g=1$), so the points $n(u_i)$ run over all $k$-tuples of distinct points of $S^2$.  This is the first equality.  The function $\sum_{i\ne j}\log(1/|n_i-n_j|)$ on $(S^2)^k$, with value $+\infty$ when two points coincide, is lower semicontinuous, and each term is at least $-\log2$ because $|n_i-n_j|\le2$.  It therefore attains its infimum on the compact space $(S^2)^k$, at a tuple of distinct points since distinct tuples give finite values.  This proves the second equality and the attainment.

(b) If two points coincide, $\mathcal G_k=+\infty$.  Otherwise put $t_{ij}=|n_i-n_j|^2>0$ for $i<j$.  Since $|n_i|=1$,
\[
\sum_{i<j}t_{ij}=\frac12\sum_{i,j}\bigl(|n_i|^2+|n_j|^2-2n_i\cdot n_j\bigr)=k^2-\Bigl|\sum_in_i\Bigr|^2\le k^2,
\]
with equality iff $\sum_in_i=0$.  By the inequality of arithmetic and geometric means for the $N=\binom k2$ numbers $t_{ij}$,
$\prod_{i<j}t_{ij}\le\bigl(\frac1N\sum t_{ij}\bigr)^N\le\bigl(\frac{2k}{k-1}\bigr)^N$, with equality iff all $t_{ij}$ are equal and $\sum n_i=0$.  Taking $-\frac1{2N}\log$ gives $\mathcal G_k\ge0$, with the stated equality case.

(c) For $k=3$ three points of $S^2$ with $\sum n_i=0$ and pairwise distances $\sqrt3$ are the vertices of an equilateral triangle inscribed in a great circle, and such triangles exist; for $k=4$ four points with pairwise distances $\sqrt{8/3}$ are the vertices of a regular tetrahedron, whose vertices sum to $0$ when it is inscribed in $S^2$.  By~(a) and~(b), $E_\infty(3)=E_\infty(4)=0$, attained exactly there.  Let $k\ge5$ and, by~(a), let $n_1,\dots,n_k$ attain $E_\infty(k)=\mathcal G_k(n)$.  If $\mathcal G_k(n)=0$, then by~(b) all pairwise distances equal $d=\sqrt{2k/(k-1)}$, and the vectors $v_i=n_i-n_k$ ($1\le i\le k-1$) satisfy $|v_i|^2=d^2$ and $v_i\cdot v_j=\frac12\bigl(|v_i|^2+|v_j|^2-|v_i-v_j|^2\bigr)=\frac{d^2}2$ for $i\ne j$.  Their Gram matrix $\frac{d^2}2(I+J)$, with $J$ the all-ones matrix, is positive definite of rank $k-1\ge4$, which is impossible for $k-1$ vectors of $\mathbb R^3$.  So $E_\infty(k)>0$.
\end{proof}

By Theorem~\ref{thm:Einf}(c), the bound $\tfrac12\log\frac{2(k-1)}k+E_\infty(k)$ of Theorem~\ref{thm:onelaw} is larger than the bound $\tfrac12\beta$ of Theorem~\ref{thm:floor} exactly when $k\ge5$.

\begin{remark}[Relation to the logarithmic energy problem]\label{rem:Einf}
By Theorem~\ref{thm:Einf}(a), $E_\infty(k)$ is an affine function of the minimal logarithmic energy $\mathcal E_{\log}(S^2,k)$; half of $\mathcal E_{\log}(S^2,k)$ is the minimal energy, over unordered pairs, that occurs in Smale's seventh problem~\cite[Problem~7]{Smale}.  The minimizers of the logarithmic energy on $S^2$, and hence the configurations attaining $E_\infty(k)$, are known for small $k$: the triangular bipyramid for $k=5$ (Dragnev, Legg and Townsend~\cite[Thm.~1]{DLT}), the octahedron for $k=6$ (Kolushov and Yudin~\cite{KolushovYudin}) and the icosahedron for $k=12$ (Andreev~\cite{Andreev96}); Cohn and Kumar~\cite[Thm.~1.2 and Table~1]{CohnKumar} prove that the regular tetrahedron, octahedron and icosahedron are universally optimal, which covers the logarithmic energy~\cite[pp.~100--101]{CohnKumar}.  By Theorem~\ref{thm:Einf}(a) and the theorems of Kolushov and Yudin and of Andreev, $E_\infty(6)=\frac1{10}\log\frac{3888}{3125}$ and $E_\infty(12)=\frac12\log\frac6{11}+\frac5{22}\log5$.  Bétermin and Sandier~\cite[Thm.~1.5]{BetSan} prove $\mathcal E_{\log}(S^2,k)=(\frac12-\log2)k^2-\frac12k\log k+Ck+o(k)$ in the ordered-pair normalization used here (in the normalization by unordered pairs, where every term is halved, an expansion beginning with these three terms was conjectured by Rakhmanov, Saff and Zhou~\cite[Conj.~4.1]{RSZ}); so Theorem~\ref{thm:Einf}(a) gives $E_\infty(k)\to\frac12(1-\log2)$ as $k\to\infty$.  For the constant $C$ see Brauchart, Hardin and Saff~\cite{BHS}, \cite[Thm.~1.5]{BetSan} and Steinerberger~\cite{Steinerberger}.  In terms of the chordal distance $\delta(z,z')=|\det(u,u')|$ of $\mathbb P^1(\mathbb C)$, with $u,u'$ unit representatives, the identity reads
\[
E_\infty(k)+\tfrac12\beta=\min\frac1{k(k-1)}\sum_{i\ne j}\log\frac1{\delta(z_i,z_j)},
\]
the minimum over $k$ distinct points of $\mathbb P^1(\mathbb C)$, since $\delta=\frac12|n-n'|$.  The right side is the minimal archimedean discrete energy of $k$ points in the normalization of Fili, Petsche and Pritsker~\cite[\S1 and (6)]{FPP}, whose $\delta$ is one half of the chordal distance on the unit sphere; they use this energy for the conjugates of an algebraic number, not for fixed $k$, and their minimal continuous energy on $\mathbb P^1(\mathbb C)$ is $\frac12$~\cite[Thm.~2]{FPP}, which is the limit of $E_\infty(k)+\frac12\beta$.  So the bound of Theorem~\ref{thm:onelaw} is $\capa(\ell;m)\ge\min_{z}\frac1{k(k-1)}\sum_{i\ne j}\log\frac1{\delta(z_i,z_j)}$.
\end{remark}

\section{Stability of the three-subspace inequality}
\label{sec:stab}

\subsection{The angle defect near the hexagonal locus}
Let $\mathbb K\in\{\mathbb R,\mathbb C\}$ and $T\ge1$, and let $P_m(\mathbb K)$ and $\mathsf G$ be as in \S\ref{sec:diamond}.  In this section we identify $\mathbb K^T\oplus\mathbb K^T$ with $\mathbb K^T\otimes\mathbb K^2$ by $(\xi,\eta)\mapsto\xi\otimes e_1+\eta\otimes e_2$.  Then the block matrix $q\otimes\mathsf G$ of \S\ref{sec:diamond} is the Kronecker product $q\otimes\mathsf G$, and the matrices $C_1,C_2,C_3$ of the proof of Proposition~\ref{prop:angle} are $\xi\mapsto\xi\otimes v_k$ with $v_1=e_1$, $v_2=e_2$, $v_3=e_1+e_2$.  For $A\in P_{2T}(\mathbb K)$ put, as in that proof,
\[
\Phi(A)=\tfrac12\sum_{k=1}^3\log\det(C_k^*AC_k)-\tfrac34\log\det A ,
\]
the angle defect of the triple whose Gram matrix in the coordinates $\psi_0$ of that proof is $A$; by Proposition~\ref{prop:angle}, $\Phi(A)\ge3hT$.  On $P_m(\mathbb K)$ we use
\[
d_R(A_0,A_1)=\bigl\|\log(A_0^{-1/2}A_1A_0^{-1/2})\bigr\|_F ,
\]
the distance of the Riemannian metric $\ip{\Delta_1}{\Delta_2}_A=\tr(A^{-1}\Delta_1A^{-1}\Delta_2)$; with it $P_m(\mathbb K)$ is a complete CAT(0) space, the geodesic from $A_0$ to $A_1$ is $t\mapsto A_0^{1/2}(A_0^{-1/2}A_1A_0^{-1/2})^tA_0^{1/2}$, and $d_R$ is invariant under $A\mapsto X^*AX$ for $X\in\GL_m(\mathbb K)$ (Bhatia~\cite[Ch.~6, and Thm.~6.1.6 for the geodesic]{BhatiaPD}).  Let $\mathcal H_T=\{q\otimes\mathsf G:q\in P_T(\mathbb K)\}$ be the hexagonal locus, which by Proposition~\ref{prop:angle}(iii) is the set of minimizers of $\Phi$, and $R(A)=\inf_{A_0\in\mathcal H_T}d_R(A_0,A)$.  Changing the basis $\beta$ of the proof of Proposition~\ref{prop:angle} to $\beta k$ replaces $A$ by $(k\otimes1)^*A(k\otimes1)$, which preserves $\mathcal H_T$ and $d_R$, so $R(A)$ depends only on the triple.  We write $\tr_2$ for the partial trace $\Herm(\mathbb K^T\otimes\mathbb K^2)\to\Herm_T(\mathbb K)$, $\tr_2(X\otimes Y)=\tr(Y)X$, and $\sigma_z=\bigl(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\bigr)$, $\sigma_x=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, $\sigma_y=\bigl(\begin{smallmatrix}0&-i\\i&0\end{smallmatrix}\bigr)$.

\begin{theorem}[Stability of the angle defect]\label{thm:stab-angle}
Let $T\ge1$, $\mathbb K\in\{\mathbb R,\mathbb C\}$, let $V,g,X_1,X_2,X_3,\beta,\varphi$ and $\psi_0$ be as in Proposition~\ref{prop:angle} and its proof, and let $A=\psi_0^*g\in P_{2T}(\mathbb K)$; every $A\in P_{2T}(\mathbb K)$ arises in this way.  Put $R=R(A)$ and $\delta=\Phi(A)-3hT\ge0$.
\begin{enumerate}[label=(\arabic*)]
\item There is a unique $A_0=q_0\otimes\mathsf G\in\mathcal H_T$ with $d_R(A_0,A)=R$.  Writing $S=\log(A_0^{-1/2}AA_0^{-1/2})$, so that $A=A_0^{1/2}e^SA_0^{1/2}$ and $\|S\|_F=R$, one has $\tr_2S=0$; that is, in the expansion
\[
S=H_0\otimes I_2+H_z\otimes\sigma_z+H_x\otimes\sigma_x+H_y\otimes\sigma_y ,
\]
with $H_\alpha$ Hermitian (for $\mathbb K=\mathbb R$: $H_z,H_x$ real symmetric and $H_y=iK_y$ with $K_y$ real skew-symmetric), $H_0=0$.  Conversely, if $A_0\in\mathcal H_T$ and $S$ is Hermitian (real symmetric for $\mathbb K=\mathbb R$) with $\tr_2S=0$, then $A_0$ is the point of $\mathcal H_T$ nearest to $A_0^{1/2}e^SA_0^{1/2}$, at distance $\|S\|_F$.
\item Along $\gamma(t)=A_0^{1/2}e^{tS}A_0^{1/2}$ the function $f(t)=\Phi(\gamma(t))$ satisfies $f'(0)=0$ and
\[
f''(0)=\tfrac34\bigl(\|H_z\|_F^2+\|H_x\|_F^2\bigr)+\tfrac32\|H_y\|_F^2=\tfrac38\|S\|_F^2+\tfrac34\|H_y\|_F^2\ \ge\ \tfrac38R^2,
\]
with equality if and only if $H_y=0$.
\item One has
\[
\delta\ \ge\ \tfrac3{32}\bigl(2R-1+e^{-2R}\bigr)\ \ge\ \tfrac3{16}\,\frac{R^2}{1+R},
\]
and consequently $R\le\frac83\delta+\sqrt{(\frac83\delta)^2+\frac{16}3\delta}\le\frac4{\sqrt3}\sqrt\delta+\frac{16}3\delta$.  The constant $\frac3{16}$ in $\delta\ge\frac3{16}R^2(1+O(R))$, and the constant $\frac4{\sqrt3}$ in $R\le\frac4{\sqrt3}\sqrt\delta\,(1+O(\sqrt\delta))$, cannot be improved, for every $T\ge1$ and both fields: they are attained in the limit along $S=s(I_T\otimes\sigma_z)$, $s\to0$.
\item Let $g_{\mathrm{hex}}$ be the metric with Gram matrix $A_0$ in the coordinates $\psi_0$, and let $\tau\in\GL(V)$ be the map $\psi_0A_0^{-1/2}e^{-S/2}A_0^{1/2}\psi_0^{-1}$.  Then $e^{-R}g_{\mathrm{hex}}\le g\le e^Rg_{\mathrm{hex}}$, and $e^{-R}q_0\le g|_{X_1}\le e^Rq_0$ in the basis $\beta$.  The subspaces $\tilde X_k=\tau(X_k)$ form, in $(V,g)$, a triple isometric to $(\mathbb K^T\otimes\mathbb K^2,q_0\otimes\mathsf G;\mathbb K^T\otimes\mathbb Kv_k)$, and the principal angles $\Theta_g(X_k,\tilde X_k)$ in $(V,g)$ satisfy
\[
\max_k\sin\theta_{\max}(X_k,\tilde X_k)\le\tanh\tfrac R2,\qquad
\max_k\bigl\|\sin\Theta_g(X_k,\tilde X_k)\bigr\|_2\le\min\bigl\{\sqrt T\tanh\tfrac R2,\ e^{R/2}(e^{R/2}-1)\bigr\}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The set $\mathcal H_T$ is closed: if $q_n\otimes\mathsf G\to A'$ in $P_{2T}$, then $q_n=C_1^*(q_n\otimes\mathsf G)C_1\to C_1^*A'C_1$, which is positive definite, so $A'=(C_1^*A'C_1)\otimes\mathsf G$.  It is geodesically convex: for $A_j=q_j\otimes\mathsf G$ one has $A_0^{1/2}=q_0^{1/2}\otimes\mathsf G^{1/2}$ and $A_0^{-1/2}A_1A_0^{-1/2}=(q_0^{-1/2}q_1q_0^{-1/2})\otimes I_2$, so the geodesic from $A_0$ to $A_1$ is $\bigl(q_0^{1/2}(q_0^{-1/2}q_1q_0^{-1/2})^tq_0^{1/2}\bigr)\otimes\mathsf G\in\mathcal H_T$.  A closed convex subset of a complete CAT(0) space has a unique nearest point to every point (Bridson and Haefliger~\cite[Prop.~II.2.4]{BridsonHaefliger}), which gives $A_0$.

For $h\in\Herm_T(\mathbb K)$ put $H=h\otimes I_2$ and $A_0(s)=A_0^{1/2}e^{sH}A_0^{1/2}=(q_0^{1/2}e^{sh}q_0^{1/2})\otimes\mathsf G\in\mathcal H_T$; by the formula above, $s\mapsto A_0(s)$ is the geodesic from $A_0$ through any prescribed point of $\mathcal H_T$, for a suitable $h$.  By congruence invariance, $d_R(A_0(s),A)^2=\|\log X(s)\|_F^2$ with $X(s)=e^{-sH/2}e^Se^{-sH/2}$.  In an eigenbasis of $e^S$, with eigenvalues $x_a$, the derivative of $\log$ at $e^S$ in a Hermitian direction $Y$ has diagonal entries $Y_{aa}/x_a$ (Daleckii--Krein; see~\cite[Thm.~V.3.3]{BhatiaMA}), so $\tr(S\,D\!\log_{e^S}[Y])=\tr(Se^{-S}Y)$.  With $X'(0)=-\frac12(He^S+e^SH)$ this gives
\[
\begin{aligned}\frac d{ds}\Big|_{s=0}d_R(A_0(s),A)^2&=2\tr\bigl(Se^{-S}X'(0)\bigr)=-\tr(Se^{-S}He^S)-\tr(SH)\\&=-2\tr(SH)=-2\tr\bigl(\tr_2(S)\,h\bigr),\end{aligned}
\]
because $S$ commutes with $e^{\pm S}$.  At the minimizer this vanishes for every $h$, and $\tr_2S\in\Herm_T(\mathbb K)$, so $\tr_2S=0$.  Since $\tr\sigma_\alpha=0$ and $\tr I_2=2$, $\tr_2S=2H_0$, so $H_0=0$.  For $\mathbb K=\mathbb R$, $S$ is real symmetric, which forces $H_z,H_x$ real symmetric and $H_y$ purely imaginary and Hermitian.  Conversely, let $\tr_2S=0$.  The function $s\mapsto d_R(A_0(s),A)^2$ is convex along the geodesic $s\mapsto A_0(s)$, since the distance to a point, hence its square, is convex along geodesics in a CAT(0) space~\cite[Prop.~II.2.2]{BridsonHaefliger}, and by the computation above its derivative at $s=0$ is $-2\tr(\tr_2(S)h)=0$.  So $d_R(A_0(1),A)\ge d_R(A_0,A)=\|S\|_F$ for every $h$, and every point of $\mathcal H_T$ is of the form $A_0(1)$.

(2) By Lemma~B of the proof of Proposition~\ref{prop:angle}, $f(t)=\frac12\sum_k\varphi_{D_k}(t)-\frac34(\log\det A_0+t\tr S)$ with $D_k=A_0^{1/2}C_k$, and $f'(0)=0$ because every point of $\mathcal H_T$ is a critical point of $\Phi$ (``The hexagonal point'' in that proof).  By Lemma~A there, $f''(0)=\frac12\sum_k\|(1-P_k)SP_k\|_F^2$ with $P_k$ the orthogonal projector onto $\operatorname{col}D_k$.  Since $A_0^{1/2}=q_0^{1/2}\otimes\mathsf G^{1/2}$ and $q_0^{1/2}$ is invertible, $\operatorname{col}D_k=\mathbb K^T\otimes\mathbb Ru_k$ with $u_k=\mathsf G^{1/2}v_k$, so $P_k=I_T\otimes\pi_k$ with $\pi_k=u_ku_k^t$.  One has $u_k^tu_k=v_k^t\mathsf Gv_k=1$, $u_1^tu_2=-\frac12$ and $u_1^tu_3=u_2^tu_3=\frac12$, so $u_1,u_2,-u_3$ are unit vectors of $\mathbb R^2$ at mutual angles $2\pi/3$, and $\sum_k\pi_k=\frac32I_2$.  For Hermitian $H_\alpha$,
\[
\Bigl\|\sum_\alpha H_\alpha\otimes(1-\pi_k)\sigma_\alpha\pi_k\Bigr\|_F^2=\sum_{\alpha,\beta}\tr(H_\alpha H_\beta)\,\tr\bigl((1-\pi_k)\sigma_\beta\pi_k\sigma_\alpha\bigr),
\]
and, since $\pi_k\sigma\pi_k=(u_k^t\sigma u_k)\pi_k$,
\[
\begin{aligned}\mathsf M_{\alpha\beta}:=\sum_k\tr\bigl((1-\pi_k)\sigma_\beta\pi_k\sigma_\alpha\bigr)&=\tr\Bigl(\sum_k\pi_k\,\sigma_\alpha\sigma_\beta\Bigr)-\sum_k(u_k^t\sigma_\alpha u_k)(u_k^t\sigma_\beta u_k)\\&=3\delta_{\alpha\beta}-\sum_k(u_k^t\sigma_\alpha u_k)(u_k^t\sigma_\beta u_k).\end{aligned}
\]
Choose a rotation of $\mathbb R^2$ taking $u_1,u_2,-u_3$ to $(\cos\theta_k,\sin\theta_k)$ with $\theta_k=2\pi(k-1)/3$; conjugation by $I_T\otimes(\text{rotation})$ rotates the pair $(H_z,H_x)$, fixes $H_y$, and preserves $\|H_z\|_F^2+\|H_x\|_F^2$, $\|H_y\|_F^2$ and $\|S\|_F$, so we may compute in the rotated frame.  There $u_k^t\sigma_zu_k=\cos2\theta_k$, $u_k^t\sigma_xu_k=\sin2\theta_k$, $u_k^t\sigma_yu_k=0$, and $\sum_k\cos^22\theta_k=\sum_k\sin^22\theta_k=\frac32$, $\sum_k\cos2\theta_k\sin2\theta_k=0$.  So $\mathsf M=\operatorname{diag}(\frac32,\frac32,3)$ on $(z,x,y)$, and $f''(0)=\frac12\sum_{\alpha,\beta}\tr(H_\alpha H_\beta)\mathsf M_{\alpha\beta}$ is the displayed value.  Since $\tr(\sigma_\alpha\sigma_\beta)=2\delta_{\alpha\beta}$ and $H_0=0$, $\|S\|_F^2=2(\|H_z\|_F^2+\|H_x\|_F^2+\|H_y\|_F^2)$, which gives the second form.

(3) If $R=0$ both sides vanish; let $R>0$ and $\kappa=\|S\|_{\mathrm{op}}\in(0,R]$.  Fix $k$, let $\tilde D$ have orthonormal columns spanning $W(0)=\operatorname{col}D_k$, and put $W(t)=e^{tS/2}W(0)$, $G(t)=\tilde D^*e^{tS}\tilde D$ and $P(t)$ the orthogonal projector onto $W(t)$.  Changing the basis of $W(0)$ adds a constant to $\varphi_{D_k}$, so $\varphi_{D_k}''=\varphi_{\tilde D}''$, and by Lemma~A applied at time $t$ (through $\varphi_D(\tau+t)=\varphi_{e^{\tau S/2}D}(t)$),
\[
\varphi_{\tilde D}''(t)=\|(1-P(t))SP(t)\|_F^2=\tr\Bigl(G(t)^{-1}\tilde D^*S\,e^{tS/2}(1-P(t))e^{tS/2}\,S\tilde D\Bigr).
\]
For $t\ge0$, $e^{-t\kappa}\le e^{tS}\le e^{t\kappa}$, so $G(t)^{-1}\ge e^{-t\kappa}I_T$; and for every $\xi$,
\[
\ip\xi{e^{tS/2}(1-P(t))e^{tS/2}\xi}=\min_{w\in W(t)}\|e^{tS/2}\xi-w\|^2=\min_{y\in W(0)}\|e^{tS/2}(\xi-y)\|^2\ge e^{-t\kappa}\ip\xi{(1-P(0))\xi}.
\]
For positive semidefinite $X\ge X_0$ and $Y\ge Y_0\ge0$ one has $\tr(XY)-\tr(X_0Y_0)=\tr(X(Y-Y_0))+\tr((X-X_0)Y_0)\ge0$; hence $\varphi_{\tilde D}''(t)\ge e^{-2t\kappa}\varphi_{\tilde D}''(0)$, and summing over $k$, $f''(t)\ge e^{-2t\kappa}f''(0)$.  Therefore
\[
\begin{aligned}\delta=f(1)-f(0)=\int_0^1(1-t)f''(t)\,dt&\ge f''(0)\int_0^1(1-t)e^{-2t\kappa}\,dt\\&\ge\tfrac38R^2\cdot\frac{2R-1+e^{-2R}}{4R^2}=\tfrac3{32}(2R-1+e^{-2R}),\end{aligned}
\]
since $\int_0^1(1-t)e^{-at}dt=(a-1+e^{-a})/a^2$ decreases in $a$ and $\kappa\le R$.  The function $g(R)=(1+R)(2R-1+e^{-2R})-2R^2=R-1+(1+R)e^{-2R}$ has $g(0)=0$ and $g'(R)=1-(1+2R)e^{-2R}\ge0$, so $2R-1+e^{-2R}\ge2R^2/(1+R)$ and $\delta\ge\frac3{16}R^2/(1+R)$.  This says $R^2-\frac{16}3\delta R-\frac{16}3\delta\le0$, which gives the bound for $R$, and $\sqrt{u+v}\le\sqrt u+\sqrt v$ gives the last form.  For $S=sS_1$ with $S_1=I_T\otimes\sigma_z$ we have $\tr_2S=0$ and $H_y=0$, so by~(1) $R=|s|\,\|S_1\|_F$, and by~(2) the analytic function $s\mapsto\Phi(A_0^{1/2}e^{sS_1}A_0^{1/2})$ equals $3hT+\frac3{16}\|S_1\|_F^2s^2+O(s^3)$; so $\delta=\frac3{16}R^2+O(R^3)$, which shows that both constants cannot be improved.

(4) The eigenvalues of $S$ lie in $[-\kappa,\kappa]\subseteq[-R,R]$, so $e^{-R}\le e^S\le e^R$, and congruence by $A_0^{1/2}$ gives $e^{-R}A_0\le A\le e^RA_0$; compressing by $C_1$, and $C_1^*A_0C_1=q_0$, gives the bound on $X_1$.  Put $\hat\tau=A_0^{-1/2}e^{-S/2}A_0^{1/2}$.  Then $\hat\tau^*A\hat\tau=A_0$, so $\tau$ is an isometry from $(V,g_{\mathrm{hex}})$ onto $(V,g)$, and it carries the triple $(X_k)$, which is hexagonal for $g_{\mathrm{hex}}$ by Proposition~\ref{prop:angle}(ii), onto $(\tilde X_k)$.  The map $Y=e^{S/2}A_0^{1/2}$ satisfies $Y^*Y=A$, so it is an isometry from $(\mathbb K^{2T},A)$ onto $\mathbb K^{2T}$ with the standard inner product; it carries $\operatorname{col}C_k$ to $e^{S/2}W_k$ and $\hat\tau\operatorname{col}C_k$ to $W_k$, where $W_k=A_0^{1/2}\operatorname{col}C_k$.  So $\Theta_g(X_k,\tilde X_k)=\Theta(W_k,e^{S/2}W_k)$.  For a unit vector $x\in W_k$ and $B=e^{S/2}$, whose spectrum lies in $[e^{-\kappa/2},e^{\kappa/2}]$, the Kantorovich inequality $\ip x{Bx}\ge\frac{2\sqrt{ab}}{a+b}\|Bx\|$ for spectrum in $[a,b]$~\cite{GreubRheinboldt} gives $\sin^2\angle(x,Bx)\le1-\frac{4}{(e^{\kappa/2}+e^{-\kappa/2})^2}=\tanh^2\frac\kappa2$.  Since the distance from $x$ to $BW_k$ is at most its distance to the line $\mathbb KBx$, $\sin\theta_{\max}\le\tanh\frac\kappa2\le\tanh\frac R2$, and $\|\sin\Theta\|_2\le\sqrt T\sin\theta_{\max}$.  Finally $\tilde D(1)=e^{S/2}\tilde DG(1)^{-1/2}$ has orthonormal columns spanning $e^{S/2}W_k$, and $(1-P(0))\tilde D=0$, so
\[
\begin{aligned}\|\sin\Theta(W_k,e^{S/2}W_k)\|_2&=\|(1-P(0))(e^{S/2}-1)\tilde DG(1)^{-1/2}\|_F\\&\le\|e^{S/2}-1\|_F\,\|G(1)^{-1/2}\|_{\mathrm{op}}\le e^{R/2}(e^{R/2}-1),\end{aligned}
\]
using $G(1)\ge e^{-\kappa}$ and $|e^{\lambda/2}-1|\le|\lambda|\frac{e^{R/2}-1}R$ for $|\lambda|\le R$ (the function $(e^{x/2}-1)/x$ increases, and $\frac{e^{R/2}-1}R\ge\frac12$), together with $\sum_j\lambda_j^2=R^2$ for the eigenvalues $\lambda_j$ of $S$.
\end{proof}

\begin{remark}\label{rem:stab-large}
For large $R$ the growth of $\delta$ is linear, and its slope is larger than the slope $\frac3{16}$ of the bound of Theorem~\ref{thm:stab-angle}(3): below we show $\delta\ge\frac18(\sqrt3R-1+e^{-\sqrt3R})$, so $\delta/R\ge\frac{\sqrt3}8-\frac1{8R}$.  Let $A_0$, $S$ be as in Theorem~\ref{thm:stab-angle}(1) and $\kappa=\|S\|_{\mathrm{op}}$.  Since $\tr S=\tr(\tr_2S)=0$, $\log\det A=\log\det A_0$; and since $e^{-\kappa}A_0\le A\le e^{\kappa}A_0$, each $\log\det(C_k^*AC_k)$ differs from its value at $A_0$ by at most $T\kappa$.  So $\delta\le\frac32T\kappa\le\frac32TR$.  Conversely, let $w=\xi\otimes e_1+\eta\otimes e_2$ be a unit eigenvector of $S$ with eigenvalue $\pm\kappa$, and $Y=\xi\xi^*+\eta\eta^*$.  Since $\tr\bigl(S(Y\otimes I_2)\bigr)=\tr(\tr_2(S)\,Y)=0$ and $w^*(Y\otimes I_2)w=\tr Y^2$,
\[
\kappa=\bigl|\tr\bigl(S(ww^*-\tfrac12Y\otimes I_2)\bigr)\bigr|\le R\,\bigl\|ww^*-\tfrac12Y\otimes I_2\bigr\|_F=R\bigl(1-\tfrac12\tr Y^2\bigr)^{1/2}\le\tfrac{\sqrt3}2R,
\]
because $Y$ is positive semidefinite of rank at most $2$ with $\tr Y=1$, so $\tr Y^2\ge\frac12$.  The constant $\frac{\sqrt3}2$ cannot be improved when $T\ge2$: for $\xi=\epsilon_1/\sqrt2$, $\eta=\epsilon_2/\sqrt2$, with $\epsilon_1,\epsilon_2$ the first two standard basis vectors of $\mathbb K^T$, and $P$ the orthogonal projection of $\mathbb K^T$ onto $\operatorname{span}(\epsilon_1,\epsilon_2)$, the matrix $S=ww^*-\frac14P\otimes I_2$ has $\tr_2S=Y-\frac12P=0$, $\|S\|_F^2=1-\frac12\tr Y^2=\frac34$ and $Sw=\frac34w$, while its other eigenvalues are $-\frac14$, three times, and $0$, which occurs only for $T\ge3$; so $\|S\|_{\mathrm{op}}=\frac34=\frac{\sqrt3}2\|S\|_F$.  With $\kappa\le\frac{\sqrt3}2R$ in place of $\kappa\le R$, the proof of Theorem~\ref{thm:stab-angle}(3) gives $\delta\ge\frac18\bigl(\sqrt3R-1+e^{-\sqrt3R}\bigr)$, whose slope $\frac{\sqrt3}8$ exceeds $\frac3{16}$.  For example, let $T=1$, $A_0=\mathsf G$, and choose the rotation $O$ of the proof of~(2), so that $\mathsf G^{1/2}v_1,\mathsf G^{1/2}v_2,-\mathsf G^{1/2}v_3$ are $O^t(\cos\theta_k,\sin\theta_k)$.  For $S=s\,O^t\sigma_zO$ one has $\tr S=0$, so $R=\sqrt2|s|$ by~(1), and $u^te^Su=\cos^2\theta\,e^s+\sin^2\theta\,e^{-s}$ for the three vectors gives
\[
\delta=\tfrac s2+\log\frac{e^s+3e^{-s}}4 ,
\]
which is $\frac3{2\sqrt2}R+O(1)$ as $s\to+\infty$ and $\frac1{2\sqrt2}R+O(1)$ as $s\to-\infty$.
\end{remark}

\subsection{Rings of integers}
In the setting of Theorem~\ref{thm:diamondK} put $i_{jk}=\#\bigl(M_\Lambda/(X_j\oplus X_k)\bigr)$,
\[
I_{\mathrm{def}}=\frac1{2d}\sum_{j<k}\log i_{jk},\qquad\Phi_{\mathrm{def}}=\sum_{v\mid\infty}n_v(\Phi_v-3hT),
\]
so that $D-3hT=I_{\mathrm{def}}+\Phi_{\mathrm{def}}$ with both terms non-negative, by Theorem~\ref{thm:diamondK}.  At an infinite place $v$, induced by $\sigma$, let $A_v\in P_{2T}(K_v)$ be the Gram matrix of the quotient metric of $M\otimes_\sigma K_v$ in the coordinates $\psi_0$ built from a basis of $X'_1\otimes_\sigma K_v$ and the map $\varphi$ of Proposition~\ref{prop:angle}, let $R_v=R(A_v)$, and let $q_{0,v}$ be the metric on $X'_1\otimes_\sigma K_v$ given by the nearest point $q_{0,v}\otimes\mathsf G$ of Theorem~\ref{thm:stab-angle}(1).  For the conjugate embedding the data are conjugate, so $R_v$ does not depend on the choice of $\sigma$ and, by uniqueness, $q_{0,\bar\sigma}=\overline{q_{0,\sigma}}$; thus $\bar L=(X_1,(q_{0,\sigma})_\sigma)$ is a Hermitian $\OK$-lattice.  Let $\varphi:X'_1\to X'_2$ be the $K$-linear isomorphism with $X'_3=\{x+\varphi x\}$, put $N_{\mathrm{hex}}=X_1\oplus\varphi(X_1)\subset M$, the hexagonal lattice based at $X_1$, with the metrics $\Psi_*(q_{0,\sigma}\otimes\mathsf G)$, where $\Psi:X_1\otimes_{\OK}E_{\OK}\to N_{\mathrm{hex}}$, $x\otimes a+x'\otimes b\mapsto x+\varphi x'$, and put
\[
d_{\mathrm{comm}}(M_\Lambda,N_{\mathrm{hex}})=\#\bigl(M_\Lambda/(M_\Lambda\cap N_{\mathrm{hex}})\bigr)\cdot\#\bigl(N_{\mathrm{hex}}/(M_\Lambda\cap N_{\mathrm{hex}})\bigr).
\]

\begin{theorem}[Stability over rings of integers]\label{thm:stab-diamondK}
In the setting of Theorem~\ref{thm:diamondK}, assume $T\ge1$ (for $T=0$, $M_\Lambda=0$ and every term vanishes).
\begin{enumerate}[label=(\arabic*)]
\item If $D-3hT<\frac{\log2}{2d}$, then $i_{12}=i_{13}=i_{23}=1$, so $M_\Lambda=X_j\oplus X_k$ for all three pairs, $N_{\mathrm{hex}}=M_\Lambda$, and $\Psi$ is an $\OK$-isomorphism $X_1\otimes_{\OK}E_{\OK}\to M_\Lambda$ carrying $X_1\otimes a$, $X_1\otimes b$, $X_1\otimes(a+b)$ onto $X_1,X_2,X_3$; it is an isometry from $\bar L\otimes_{\OK}\bar E_{\OK}$ onto $M_\Lambda$ with the metrics $\Psi_*(q_{0,\sigma}\otimes\mathsf G)$, which differ from the metrics of $\bar M_\Lambda$ by factors in $[e^{-R_v},e^{R_v}]$.  Moreover
\[
\tfrac3{32}\sum_{v\mid\infty}n_v\bigl(2R_v-1+e^{-2R_v}\bigr)\le D-3hT,
\]
and $R_v\le\frac4{\sqrt3}\sqrt{(D-3hT)/n_v}+\frac{16}3(D-3hT)/n_v$ at every infinite place $v$.
\item For arbitrary indices,
\[
d_{\mathrm{comm}}(M_\Lambda,N_{\mathrm{hex}})\le i_{12}\,i_{13}\,i_{23},\quad\text{that is,}\quad\tfrac1d\log d_{\mathrm{comm}}(M_\Lambda,N_{\mathrm{hex}})\le2I_{\mathrm{def}},
\]
and equality occurs; and $\frac3{32}\sum_{v\mid\infty}n_v(2R_v-1+e^{-2R_v})\le D-3hT-I_{\mathrm{def}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Each $i_{jk}$ is the order of a finite group, so if one of them is not $1$ it is at least $2$, and then $D-3hT\ge I_{\mathrm{def}}\ge\frac{\log2}{2d}$, because $\Phi_{\mathrm{def}}\ge0$.  Hence all $i_{jk}=1$ and $M_\Lambda=X_j\oplus X_k$.  Step~5 of the proof of Theorem~\ref{thm:diamondK} uses only these three decompositions to construct the $\OK$-linear isomorphism $X_1\to X_2$ whose graph is $X_3$; it is the restriction of $\varphi$, so $\varphi(X_1)=X_2$ and $N_{\mathrm{hex}}=M_\Lambda$, and the same step shows that $\Psi$ is an isomorphism with the stated images.  In the coordinates $\psi_0$, $\Psi$ is $\psi_0$ itself, so the metric $\Psi_*(q_{0,v}\otimes\mathsf G)$ has Gram matrix $q_{0,v}\otimes\mathsf G$, the nearest hexagonal point to $A_v$, and Theorem~\ref{thm:stab-angle}(4) gives the comparison of metrics.  Now $I_{\mathrm{def}}=0$, so $D-3hT=\sum_{v\mid\infty}n_v(\Phi_v-3hT)$, where $\Phi_v=\Phi(A_v)$ by the proof of Proposition~\ref{prop:angle}; Theorem~\ref{thm:stab-angle}(3) bounds each term below by $\frac3{32}n_v(2R_v-1+e^{-2R_v})$.  Since every term is non-negative, $\Phi_v-3hT\le(D-3hT)/n_v$, and the inverse bound of Theorem~\ref{thm:stab-angle}(3) gives the bound for $R_v$.

(2) Put $A=X_1\oplus X_2$ and $B=X_1\oplus(X_2\cap\varphi(X_1))$, so that $B\subseteq A\cap N_{\mathrm{hex}}\subseteq M_\Lambda\cap N_{\mathrm{hex}}$.  We claim $X_2\cap(X_1\oplus X_3)=X_2\cap\varphi(X_1)$.  If $y\in X_2$ equals $x_1+x'+\varphi x'$ with $x_1\in X_1$ and $x'\in X'_1$, then comparing components in $X'_1\oplus X'_2$ gives $x'=-x_1$ and $y=\varphi(-x_1)\in\varphi(X_1)$.  Conversely, if $y=\varphi(x_1)\in X_2$ with $x_1\in X_1$, then $x_1+\varphi x_1\in X'_3\cap M_\Lambda=X_3$ by Step~2 of the proof of Theorem~\ref{thm:diamondK}, so $y=-x_1+(x_1+\varphi x_1)\in X_1\oplus X_3$.  Hence the inclusion $X_2\to M_\Lambda$ induces an injection $X_2/(X_2\cap\varphi(X_1))\to M_\Lambda/(X_1\oplus X_3)$, and
\[
\#\bigl(M_\Lambda/(M_\Lambda\cap N_{\mathrm{hex}})\bigr)\le\#(M_\Lambda/B)=\#(M_\Lambda/A)\,\#(A/B)=i_{12}\,\#\bigl(X_2/(X_2\cap\varphi(X_1))\bigr)\le i_{12}\,i_{13}.
\]
In the same way $X_1\cap(X_2\oplus X_3)=X_1\cap\varphi^{-1}(X_2)$: if $x\in X_1$ equals $y+x'+\varphi x'$ with $y\in X_2$, then $x'=x$ and $\varphi(x)=-y\in X_2$; conversely, if $\varphi(x)\in X_2$ then $x+\varphi(x)\in X_3$ and $x=-\varphi(x)+(x+\varphi(x))$.  So $X_1/(X_1\cap\varphi^{-1}(X_2))$ injects into $M_\Lambda/(X_2\oplus X_3)$, and, since $\varphi$ maps $X_1$ onto $\varphi(X_1)$ and $X_1\cap\varphi^{-1}(X_2)$ onto $X_2\cap\varphi(X_1)$,
\[
\#\bigl(N_{\mathrm{hex}}/(M_\Lambda\cap N_{\mathrm{hex}})\bigr)\le\#(N_{\mathrm{hex}}/B)=\#\bigl(\varphi(X_1)/(X_2\cap\varphi(X_1))\bigr)=\#\bigl(X_1/(X_1\cap\varphi^{-1}(X_2))\bigr)\le i_{23}.
\]
Multiplying gives the bound.  For equality take $K=\mathbb Q$, $\Lambda=\mathbb Z^2$ with any Euclidean metric, $X=\mathbb Z(1,0)$, $Y=\mathbb Z(0,1)$ and $Z=\mathbb Z(a,b)$ with $\gcd(a,b)=1$ and $ab\ne0$.  Then $u=0$, $T=1$, $i_{12}=1$, $i_{13}=|b|$, $i_{23}=|a|$, $\varphi(1,0)=(0,b/a)$, $M_\Lambda\cap N_{\mathrm{hex}}=\mathbb Z(1,0)\oplus b\mathbb Z(0,1)$, and $d_{\mathrm{comm}}=|b|\cdot|a|=i_{12}i_{13}i_{23}$.  The last inequality is Theorem~\ref{thm:stab-angle}(3) at each infinite place, summed with the weights $n_v$, since $\Phi_{\mathrm{def}}=D-3hT-I_{\mathrm{def}}$.
\end{proof}

\begin{remark}
At a finite place $v$, if the elementary divisors of $N_{\mathrm{hex},v}$ relative to $M_{\Lambda,v}$ are $\varpi_v^{a_1},\dots,\varpi_v^{a_{2T}}$, then in an adapted basis $M_{\Lambda,v}\cap N_{\mathrm{hex},v}$ has the elementary divisors $\varpi_v^{\max(a_i,0)}$, so the local factor of $d_{\mathrm{comm}}$ is $q_v^{\sum_i|a_i|}$, and $\log d_{\mathrm{comm}}=\sum_{v\nmid\infty}\log q_v\sum_i|a_{v,i}|$; at each finite place this is the $\ell^1$ (volume) distance between the two vertices $M_{\Lambda,v},N_{\mathrm{hex},v}$ of the extended Bruhat--Tits building.  Theorem~\ref{thm:stab-diamondK}(2) bounds it, and Theorem~\ref{thm:stab-angle} bounds the Riemannian distances $R_v$ at the infinite places, in terms of $D-3hT$.  Below the threshold of~(1) only the module isomorphism is forced: the metrics are hexagonal only up to the factors $e^{\pm R_v}$, which may be different from $1$.
\end{remark}

\section{Complete discretely valued fields}
\label{sec:DVF}

\subsection{Norms and lattices}
In this section $F$ is a field complete for a discrete valuation, with valuation ring $\mathcal O$, uniformizer $\varpi$ and residue field $\kappa=\mathcal O/\varpi\mathcal O$, which may be finite or infinite, of any characteristic; for instance $F=K_v$ for a finite place $v$ of a number field, $F=\mathbb F_q(\!(t)\!)$, or $F=\mathbb C(\!(t)\!)$.  We fix an absolute value $|\cdot|$ on $F$ defining the valuation and put $\ell=-\log|\varpi|>0$; every constant below that involves $\ell$ refers to this normalization, and all equalities between infima are unchanged when $|\cdot|$ is replaced by a power.  For $F=K_v$ with the absolute value of \S1.4, $\ell=(\log p)/e_v$.  An \emph{ultrametric norm} on $V=F^n$ is a map $\|\cdot\|:V\to[0,\infty)$ with $\|x\|=0$ only for $x=0$, $\|ax\|=|a|\,\|x\|$ and $\|x+y\|\le\max(\|x\|,\|y\|)$; its values need not lie in $|F^\times|$.  A basis $(f_j)$ is orthogonal if $\|\sum a_jf_j\|=\max_j|a_j|\,\|f_j\|$.  An $\mathcal O$-lattice $L\subset V$ is a finitely generated $\mathcal O$-submodule spanning $V$; it is free of rank $n$, its \emph{lattice norm} $\|x\|_L=\inf\{|a|:x\in aL\}$ is $\max_j|c_j|$ for $x=\sum c_je_j$ in any $\mathcal O$-basis $(e_j)$ of $L$, and $\bar L=L/\varpi L$.

\begin{lemma}[Orthogonal bases]\label{lem:orthDV}
\begin{enumerate}[label=(\alph*)]
\item Every ultrametric norm $g$ on $V$ has an orthogonal basis, and every orthogonal basis of a subspace extends to an orthogonal basis of $V$.
\item For every $\mathcal O$-lattice $L$ and every ultrametric norm $g$ there is an $\mathcal O$-basis of $L$ that is orthogonal both for $\|\cdot\|_L$ and for $g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $H\subsetneq V$ be a subspace with a $g$-orthogonal basis $u_1,\dots,u_r$ (for $H=0$ the empty one) and $v_0\in V\smallsetminus H$.  On $H$, $g$ is the norm $\sum a_ku_k\mapsto\max_k|a_k|g(u_k)$, for which $H$ is complete, so $H$ is closed and $d=\inf_{h\in H}g(v_0-h)>0$.  For $s>d$ put $B_s=\{h\in H:g(v_0-h)\le s\}\ne\emptyset$.  By the ultrametric inequality $B_s=h_s+Y_s$ for any $h_s\in B_s$, where $Y_s=\{\sum a_ku_k:|a_k|\le s/g(u_k)\}$.  Since $|F^\times|=e^{-\ell\mathbb Z}$ is discrete, each set $\{a\in F:|a|\le\rho\}$ is constant for $\rho$ in an interval $[\rho_0,\rho_0+\varepsilon)$, so there is $s_1>d$ with $Y_s=Y_d$ for all $s\in(d,s_1)$.  For $d<s'<s<s_1$ the sets $B_{s'}\subseteq B_s$ are cosets of the same group $Y_d$, hence equal; so $B=B_s$ does not depend on $s\in(d,s_1)$, and every $h_*\in B$ has $g(v_0-h_*)=d$.  Put $u_{r+1}=v_0-h_*$.  For $a\ne0$ and $h\in H$, $g(au_{r+1}+h)=|a|\,g(v_0-(h_*-h/a))\ge|a|\,d=|a|\,g(u_{r+1})$; together with the ultrametric inequality this gives $g(au_{r+1}+h)=\max(|a|g(u_{r+1}),g(h))$, so $u_1,\dots,u_{r+1}$ is orthogonal.  Induction on $\dim$ proves~(a).

(b) Let $u_1,\dots,u_n$ be a $g$-orthogonal basis.  The dual norm $g^*(\lambda)=\sup_{x\ne0}|\lambda(x)|/g(x)$ on $V^*$ equals $\max_k|\lambda(u_k)|/g(u_k)$, so its non-zero values lie in the discrete set $\bigcup_kg(u_k)^{-1}|F^\times|$.  It is bounded on the dual lattice $L^*=\{\lambda:\lambda(L)\subseteq\mathcal O\}$, because $g^*(\sum b_je_j^*)\le\max_jg^*(e_j^*)$ for the dual basis of an $\mathcal O$-basis of $L$ and $|b_j|\le1$.  So $M^*=\max_{\lambda\in L^*}g^*(\lambda)$ is attained at some $\lambda_1$.  Choose $k_0$ with $g^*(\lambda_1)=|\lambda_1(u_{k_0})|/g(u_{k_0})$ and put $e_1=\lambda_1(u_{k_0})^{-1}u_{k_0}$.  Then $\lambda_1(e_1)=1$, $g(e_1)=1/M^*$, and $|\lambda(e_1)|\le g^*(\lambda)g(e_1)\le1$ for every $\lambda\in L^*$, so $e_1\in L^{**}=L$.  Every $x\in L$ is $\lambda_1(x)e_1+(x-\lambda_1(x)e_1)$ with $\lambda_1(x)\in\mathcal O$, so $L=\mathcal Oe_1\oplus(L\cap\ker\lambda_1)$, and $\|ae_1+y\|_L=\max(|a|,\|y\|_L)$ for $y\in\ker\lambda_1$.  Also $|a|g(e_1)=|\lambda_1(ae_1+y)|/M^*\le g(ae_1+y)$, and as in~(a) this gives $g(ae_1+y)=\max(|a|g(e_1),g(y))$.  Induction on $n$, applied to $L\cap\ker\lambda_1$ in $\ker\lambda_1$, gives the basis.
\end{proof}

By Lemma~\ref{lem:orthDV}(a) the determinant norm of an ultrametric norm on $F^n$ is defined as in \S\ref{subsec:positions}, $\|e_1\wedge\dots\wedge e_n\|=\prod_j\|f_j\|/|\det f|$ for an orthogonal basis $f$, independently of $f$ by the argument there; and the determinant norm of a subspace is that of the restricted norm.

\begin{remark}[Theorem~\ref{thm:chart}(a) over $F$]\label{rem:localform}
The proofs of Lemma~\ref{lem:detsub} and of Theorem~\ref{thm:chart}(a) use, besides the ultrametric inequality and the duality theorem of linear programming, only the existence of orthogonal bases for ultrametric norms on subspaces of $F^n$ and $F^M$.  By Lemma~\ref{lem:orthDV}(a) they therefore hold verbatim for vectors $z_1,\dots,z_M$ spanning $F^n$, over every complete discretely valued field $F$, with $\Phi$ the local term of \S\ref{subsec:positions} for an ultrametric norm on $F^n$.  Weights $m_i=0$ may be allowed: if $c\in\cl(m)$ then the charts in the support of $c$ avoid the indices with $m_i=0$, so the remaining vectors still span and these indices can be deleted.  Theorem~\ref{thm:DS}(3) below obtains the same statement by a different route.
\end{remark}

\subsection{Subspace configurations and the residue criterion}
Let $W_1,\dots,W_M\subseteq V=F^n$ be subspaces of dimensions $r_i\ge1$, with basis matrices $B_i\in F^{n\times r_i}$ and $\omega_i$ the wedge of the columns of $B_i$, and let $m_i\ge0$ with $\sum_im_ir_i=n$.  For an ultrametric norm $g$ on $V$ put
\[
\Phi(g;W,m)=\sum_im_i\log\|\omega_i\|_g-\log\|e_1\wedge\dots\wedge e_n\|_g ,
\]
with $\|\omega_i\|_g$ the determinant norm of $g|_{W_i}$; for $r_i=1$ this is the local term of \S\ref{subsec:positions}.  It does not change when $g$ is multiplied by a constant, and changing the bases $B_i$ changes it by a constant.  If $f$ is an orthogonal basis of $g$, written as a matrix, with $t_k=\log g(f_k)$, then by Lemma~\ref{lem:detsub}, applied to the norm $\max_k|c_k|e^{t_k}$ in the coordinates $c=f^{-1}x$,
\begin{equation}\label{eq:plucker-norm}
\log\|\omega_i\|_g=\max_{I}\bigl(\log|p_I(f^{-1}B_i)|+t_I\bigr),\qquad \log\|e_1\wedge\dots\wedge e_n\|_g=\sum_kt_k-\log|\det f|,
\end{equation}
the maximum over the $r_i$-subsets $I$ of $\{1,\dots,n\}$ with $p_I\ne0$, where $p_I$ is the maximal minor on the rows $I$ and $t_I=\sum_{k\in I}t_k$.  We say that $(V;W;m)$ satisfies the \emph{dimension condition} (BL) if $\sum_im_i\dim(W_i\cap U)\le\dim U$ for every subspace $U\subseteq V$, and \emph{strict} (BL) if the inequality is strict for $0\ne U\ne V$; at real places this is the finiteness condition of Bennett, Carbery, Christ and Tao~\cite[Thm.~1.15]{BCCT}.  For an $\mathcal O$-lattice $L$ the \emph{reduced subspaces} are $\bar W_i=((W_i\cap L)+\varpi L)/\varpi L\subseteq\bar L$; since $L/(W_i\cap L)$ is torsion-free, $W_i\cap L$ is a direct summand of $L$ and $\dim_\kappa\bar W_i=r_i$.

We use one elementary fact about flags.  Let $W\subseteq\kappa'^{\,n}$ be a subspace of dimension $r$ over a field $\kappa'$, let $\lambda_1\ge\dots\ge\lambda_n$ be real, and let $U_d$ be the span of the last $d$ standard basis vectors.  Then
\begin{equation}\label{eq:greedy}
\max\{\lambda_I:p_I(W)\ne0\}=\lambda_1r-\sum_{d=1}^{n-1}(\lambda_{n-d}-\lambda_{n-d+1})\dim(W\cap U_d),
\end{equation}
where $p_I(W)$ is the minor of a basis matrix of $W$ on the rows $I$.  Indeed, if $p_I(W)\ne0$ the coordinate functionals with indices in $I$ restrict to a basis of $W^*$; those with index at most $n-d$ vanish on $W\cap U_d$, so there are at most $r-\dim(W\cap U_d)$ of them, that is, $|I\cap\{n-d+1,\dots,n\}|\ge\dim(W\cap U_d)$.  Since $\lambda_I=\lambda_1r-\sum_d(\lambda_{n-d}-\lambda_{n-d+1})|I\cap\{n-d+1,\dots,n\}|$, this gives $\le$.  For equality let $I$ be the set of $k$ with $\dim(W\cap U_{n-k+1})>\dim(W\cap U_{n-k})$; choosing for each $k\in I$ a vector of $W\cap U_{n-k+1}$ outside $U_{n-k}$ gives a basis of $W$ whose matrix on the rows $I$ is triangular with non-zero diagonal, so $p_I(W)\ne0$, and $|I\cap\{n-d+1,\dots,n\}|=\dim(W\cap U_d)$ for all $d$.  Applied to $-\lambda$ with the order of the basis reversed, \eqref{eq:greedy} gives $\min\{\lambda_I:p_I(W)\ne0\}=\lambda_nr+\sum_{d=1}^{n-1}(\lambda_d-\lambda_{d+1})\dim(W\cap\Lambda_d)$, with $\Lambda_d$ the span of the first $d$ basis vectors.

\begin{theorem}[Residue criterion]\label{thm:residue}
Let $L\subset V=F^n$ be an $\mathcal O$-lattice and let $m_i>0$ with $\sum_im_ir_i=n$.  Then $\|\cdot\|_L$ minimizes $\Phi(\cdot;W,m)$ over all ultrametric norms on $V$ if and only if $(\bar L;\bar W_1,\dots,\bar W_M;m)$ satisfies (BL) over $\kappa$.
\end{theorem}

\begin{proof}
Let $g$ be an ultrametric norm.  By Lemma~\ref{lem:orthDV}(b) there is an $\mathcal O$-basis $e$ of $L$ orthogonal for $\|\cdot\|_L$ and for $g$; order it so that $\lambda_k=\log g(e_k)$ decreases.  Let $g(t)$ be the norm orthogonal in $e$ with $\log\|e_k\|_{g(t)}=t\lambda_k$, so $g(0)=\|\cdot\|_L$ and $g(1)=g$.  Choose the $B_i$ so that their columns form an $\mathcal O$-basis of $W_i\cap L$.  Then the minors $p_{i,I}=p_I(e^{-1}B_i)$ lie in $\mathcal O$, the reduction of $e^{-1}B_i$ is a basis matrix of $\bar W_i$ in the basis $\bar e$ of $\bar L$, and $|p_{i,I}|=1$ if and only if the corresponding minor $\bar p_{i,I}$ of $\bar W_i$ is non-zero.  By~\eqref{eq:plucker-norm},
\[
\Phi(g(t))=\sum_im_i\max_I\bigl(\log|p_{i,I}|+t\lambda_I\bigr)-t\sum_k\lambda_k+\log|\det e| ,
\]
a convex function of $t$.  For small $t>0$ each maximum is attained among the $I$ with $|p_{i,I}|=1$, which exist since $\dim\bar W_i=r_i$, because the others have $\log|p_{i,I}|\le-\ell$.  Hence, by~\eqref{eq:greedy} applied to $\bar W_i$ and to $\bar L$ itself, and since $\sum_im_ir_i=n$ cancels the terms in $\lambda_1$,
\begin{equation}\label{eq:RS1}
\frac{d^+}{dt}\Big|_{t=0}\Phi(g(t))=\sum_{d=1}^{n-1}(\lambda_{n-d}-\lambda_{n-d+1})\Bigl[\dim U_d-\sum_im_i\dim(\bar W_i\cap U_d)\Bigr],\qquad U_d=\operatorname{span}(\bar e_{n-d+1},\dots,\bar e_n).
\end{equation}
If (BL) holds over $\kappa$, every bracket is non-negative, so the right derivative is non-negative and by convexity $\Phi(g)\ge\Phi(\|\cdot\|_L)$.  Conversely, let $U\subseteq\bar L$ violate (BL).  Then $0<d_0=\dim U<n$, since equality holds for $U=0$ and $U=\bar L$.  Lift a basis of $\bar L$ whose last $d_0$ vectors span $U$ to an $\mathcal O$-basis $e$ of $L$ (by Nakayama's lemma every lift is a basis), and take $\lambda=(1,\dots,1,0,\dots,0)$ with $n-d_0$ entries $1$.  Only $d=d_0$ contributes to~\eqref{eq:RS1}, and the derivative is $d_0-\sum_im_i\dim(\bar W_i\cap U)<0$; so $\Phi(g(t))<\Phi(\|\cdot\|_L)$ for small $t>0$.
\end{proof}

\begin{lemma}[Reduction, finiteness and attainment]\label{lem:JH}
Let $(V;W;m)$ satisfy (BL) over $F$, with $m_i>0$, and write $\inf\Phi$ for the infimum of $\Phi(\cdot;W,m)$ over the ultrametric norms on $V$.
\begin{enumerate}[label=(\arabic*)]
\item Let $0\ne U\subsetneq V$ with $\sum_im_i\dim(W_i\cap U)=\dim U$.  Then $(U;(W_i\cap U)_i;m)$ and $(V/U;((W_i+U)/U)_i;m)$ satisfy (BL), subspaces of dimension $0$ being omitted, and $\inf\Phi_V=\inf\Phi_U+\inf\Phi_{V/U}$.  Consequently $\inf\Phi_V$ is the sum of the infima for the successive quotients of any filtration of $V$ by such subspaces whose quotients satisfy strict (BL).
\item If $F$ is locally compact and $(V;W;m)$ satisfies strict (BL), then $\inf\Phi$ is finite and attained.  By~(1), $\inf\Phi>-\infty$ for every configuration satisfying (BL) over a locally compact $F$.
\item If $F$ has characteristic $0$ and $m$ is rational, then $\inf\Phi>-\infty$.
\item Let $m$ be rational, $m_i=p_i/q_0$ with integers $p_i,q_0\ge1$, and assume $\inf\Phi>-\infty$.  There is an integer $N\ge1$, depending only on $n$, $M$ and the $r_i$, such that $\inf\Phi$ is attained by a norm $g_*$ with an orthogonal basis whose logarithmic lengths lie in $\frac1N\mathbb Z\ell$.  Let $\tilde F=F(\tilde\varpi)$ with $\tilde\varpi^N=\varpi$, a totally ramified extension of degree $N$ with residue field $\kappa$.  The extension $\tilde g$ of $g_*$ to $\tilde F^n$ is the lattice norm of an $\mathcal O_{\tilde F}$-lattice $L$, it minimizes $\Phi$ over all ultrametric norms on $\tilde F^n$, the infima over $\tilde F$ and over $F$ coincide, and $(\bar L;\bar W;m)$ satisfies (BL) over $\kappa$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The condition (BL) for the two pieces: for $U'\subseteq U$, $\sum m_i\dim(W_i\cap U\cap U')=\sum m_i\dim(W_i\cap U')\le\dim U'$; for $U\subseteq U'$, the modular law gives $(W_i+U)\cap U'=(W_i\cap U')+U$, so $\dim\bigl(((W_i+U)/U)\cap(U'/U)\bigr)=\dim(W_i\cap U')-\dim(W_i\cap U)$, and summing with the weights gives at most $\dim U'-\dim U$.  The weights are normalized for both pieces, since $\sum m_i\dim(W_i\cap U)=\dim U$.

($\ge$) Let $g$ be a norm on $V$.  By Lemma~\ref{lem:orthDV}(a) take an orthogonal basis $u_1,\dots,u_a,f_1,\dots,f_b$ of $V$ whose first $a$ vectors span $U$.  The quotient norm on $V/U$ has the orthogonal basis $\bar f_j$ with $\|\bar f_j\|=g(f_j)$, because $g(\sum b_jf_j+u)=\max(\max_j|b_j|g(f_j),g(u))$ for $u\in U$; so the determinant norms satisfy $\|\mathrm{vol}_V\|=\|\mathrm{vol}_U\|\,\|\mathrm{vol}_{V/U}\|$ for compatible volume forms.  Let $p_1,\dots,p_s$ be a basis of $W_i\cap U$ and $w_1,\dots,w_t$ vectors completing it to a basis of $W_i$, whose images form a basis of $(W_i+U)/U$.  In the basis $(u,f)$ the coordinate matrix of $(p,w)$ is block upper triangular, with a block $P$ for $p$ in the rows of $u$ and a block $W^F$ for the $f$-components of $w$; its maximal minors on row sets with exactly $t$ rows among the $f$ are $\pm\det P_{I_U}\det W^F_{I_F}$.  By Lemma~\ref{lem:detsub} the maximum of these, weighted by the lengths, is $\|p_1\wedge\dots\wedge p_s\|\cdot\|\bar w_1\wedge\dots\wedge\bar w_t\|$, and the determinant norm of $W_i$ is the maximum over all row sets.  Hence $\|\omega_{W_i}\|\ge\|\omega_{W_i\cap U}\|\,\|\omega_{(W_i+U)/U}\|$, and $\Phi_V(g)\ge\Phi_U(g|_U)+\Phi_{V/U}(\bar g)$.

($\le$) Let $g_U$, $g_Q$ be norms on $U$ and $Q=V/U$, choose a complement $\tilde Q$ of $U$ identified with $Q$, and for $\tau>0$ let $g_\tau(u+q)=\max(e^{-\tau}g_U(u),g_Q(q))$, which is orthogonal in the union of orthogonal bases of $g_U$ and of $g_Q$.  Then $\|\mathrm{vol}_V\|_{g_\tau}=e^{-\tau\dim U}\|\mathrm{vol}_U\|_{g_U}\|\mathrm{vol}_Q\|_{g_Q}$.  Let $s_i=\dim(W_i\cap U)$ and $t_i=r_i-s_i$, and use the block form of the coordinate matrix of $(p,w)$ above.  A maximal minor using fewer than $s_i$ rows from the basis of $U$ uses more than $t_i$ rows from the block $(0\ W^F)$, which has rank $t_i$, so it vanishes; a minor using $s_i+j$ such rows, $j\ge0$, carries the weight $e^{-\tau(s_i+j)}$; and the minors with $j=0$ give $e^{-\tau s_i}\|\omega_{W_i\cap U}\|_{g_U}\|\omega_{(W_i+U)/U}\|_{g_Q}>0$.  So for large $\tau$, $\|\omega_{W_i}\|_{g_\tau}=e^{-\tau s_i}\|\omega_{W_i\cap U}\|_{g_U}\|\omega_{(W_i+U)/U}\|_{g_Q}$, and since $\sum m_is_i=\dim U$ the powers of $e^{-\tau}$ cancel: $\Phi_V(g_\tau)=\Phi_U(g_U)+\Phi_Q(g_Q)$.  The last statement follows by induction on the length of the filtration.

(2) Let $\varepsilon_0=\min_{0\ne U\ne V}\bigl[\dim U-\sum m_i\dim(W_i\cap U)\bigr]>0$, a minimum over finitely many values.  By Lemma~\ref{lem:orthDV}(b) with $L=\mathcal O^n$, every norm $g$, normalized by multiplying with a constant so that its logarithmic lengths have sum $0$, has an orthogonal basis $e\in\GL_n(\mathcal O)$ with logarithmic lengths $\lambda_1\ge\dots\ge\lambda_n$, $\sum\lambda_k=0$, and then $\Phi(g)=\Phi(e,\lambda)=\sum_im_i\max_I(\log|p_I(e^{-1}B_i)|+\lambda_I)$ by~\eqref{eq:plucker-norm}; this is continuous in $(e,\lambda)$.  Suppose $(e^{(j)},\lambda^{(j)})$ has $R_j=\max_k|\lambda^{(j)}_k|\to\infty$.  Since $\GL_n(\mathcal O)$ is compact, after passing to a subsequence $e^{(j)}\to e^{(\infty)}$ and $\lambda^{(j)}/R_j\to\hat\lambda$, with $\hat\lambda$ decreasing, $\sum\hat\lambda_k=0$ and $\max|\hat\lambda_k|=1$.  Let $U_d$ be the span of the last $d$ vectors of $e^{(\infty)}$ and, for each $i$, $I_i$ an $r_i$-set attaining~\eqref{eq:greedy} for $W_i$ in the basis $e^{(\infty)}$ and the weights $\hat\lambda$.  Then $|p_{I_i}((e^{(j)})^{-1}B_i)|\ge c_i>0$ for large $j$, so
\[
\begin{aligned}\frac{\Phi(g_j)}{R_j}&\ge\frac{\sum_im_i\log c_i}{R_j}+\sum_im_i\frac{\lambda^{(j)}_{I_i}}{R_j}\\&\longrightarrow\sum_{d=1}^{n-1}(\hat\lambda_{n-d}-\hat\lambda_{n-d+1})\Bigl[d-\sum_im_i\dim(W_i\cap U_d)\Bigr]\ge\varepsilon_0(\hat\lambda_1-\hat\lambda_n)>0,\end{aligned}
\]
by~\eqref{eq:greedy} and $\sum_k\hat\lambda_k=0$.  So $\Phi\to+\infty$ as $\max|\lambda_k|\to\infty$; the sublevel set of a value $\Phi(g_0)$ lies in the image of the compact set $\GL_n(\mathcal O)\times\{\lambda:\sum\lambda_k=0,\ \max|\lambda_k|\le R\}$ for some $R$, and the continuous function $\Phi(e,\lambda)$ attains its minimum there.  If (BL) holds but not strictly, a proper non-zero $U$ with equality exists, and~(1) and induction on $\dim V$ reduce the finiteness to the strict case; for $\dim V=1$, $\Phi$ is constant.

(3) Let $\bar F$ be an algebraic closure of $F$.  First, (BL) holds over $\bar F$ for the subspaces $W_i\otimes\bar F$.  The function $\phi(U)=\sum_im_i\dim(W_i\cap U)-\dim U$ on subspaces of $\bar F^n$ is supermodular, since $(W_i\cap U_1)+(W_i\cap U_2)\subseteq W_i\cap(U_1+U_2)$, so the maximizers of $\phi$ are closed under sums and there is a largest one, $U^*$.  The group $\operatorname{Gal}(\bar F/F)$ permutes the maximizers, so it fixes $U^*$; the reduced row echelon basis of $U^*$ is then fixed by the Galois group, so $U^*$ is defined over $F$ ($F$ is perfect), and $\phi(U^*)$ is computed by the same dimensions over $F$.  Hence $\max\phi=\phi(U^*)\le0$.

Write $m_i=a_i/q_0$ with integers $a_i,q_0\ge1$ (possible since $m$ is rational and every $m_i>0$), let $E=\bigotimes_i(\wedge^{r_i}\bar F^n)^{\otimes a_i}$ with the action of $G=\SL_n(\bar F)$, and $\hat x=\bigotimes_i\omega_i^{\otimes a_i}\in E$.  Let $\lambda$ be a one-parameter subgroup of $G$; in a suitable basis $f$ of $\bar F^n$ it acts by $\lambda(t)f_k=t^{\lambda_k}f_k$ with integers $\lambda_1\ge\dots\ge\lambda_n$ of sum $0$.  Writing $\omega_i=\sum_Ip_{i,I}f_I$, the vector $\lambda(t)\hat x$ is a sum of terms $t^{e}\cdot(\text{tensor of basis vectors})$, the tensors being linearly independent, and the smallest exponent occurring is $\sum_ia_i\min\{\lambda_I:p_{i,I}\ne0\}$.  By the minimum form of~\eqref{eq:greedy} and $\sum_k\lambda_k=\lambda_nn+\sum_d(\lambda_d-\lambda_{d+1})d=0$, this exponent is $q_0\sum_{d=1}^{n-1}(\lambda_d-\lambda_{d+1})\bigl[\sum_im_i\dim(W_i\cap\Lambda_d)-d\bigr]\le0$.  So $\lambda(t)\hat x$ does not tend to $0$ as $t\to0$, for every $\lambda$.  By the Hilbert--Mumford criterion in its projective form~\cite[Ch.~2, \S1, Thm.~2.1]{MFK}, applied to the reductive group $G$ acting on $\mathbb P(E)$ with the $G$-linearized ample sheaf $\mathcal O(1)$, the point $[\hat x]$ is semistable.  Indeed, the numerical condition of that theorem at $[\hat x]$, namely $\mu([\hat x],\lambda)\ge0$ for every one-parameter subgroup $\lambda$ of $G$, depends only on the set of weights of $\lambda$ that occur in $\hat x$, and says that these weights are not all of one fixed strict sign~\cite[Ch.~2, \S1]{MFK}.  Since $\lambda^{-1}$ is a one-parameter subgroup together with $\lambda$, the condition holds if and only if, for every $\lambda$, the weights of $\lambda$ occurring in $\hat x$ are not all positive, that is, $\lambda(t)\hat x$ does not tend to $0$ as $t\to0$; and this is what we have shown.  By the definition of semistable points~\cite[Ch.~1]{MFK}, there is a $G$-invariant section of $\mathcal O(D)$ on $\mathbb P(E)$, for some $D\ge1$, that does not vanish at $[\hat x]$; that is, a homogeneous $G$-invariant polynomial $\Psi$ on $E$ of degree $D$ with $\Psi(\hat x)\ne0$.  Then $s(\omega_1,\dots,\omega_M)=\Psi(\bigotimes_i\omega_i^{\otimes a_i})$ is a polynomial in the Pl\"ucker coordinates, of degree $Da_i$ in $\omega_i$, invariant under $\SL_n(\bar F)$, with $s(\omega)\ne0$.  Invariance under $\SL_n$ over a field is invariance under the elementary matrices $1+cE_{ab}$, which is a family of polynomial identities in $c$; since $F$ is infinite these identities hold for all $c\in\bar F$ as soon as they hold for all $c\in F$.  So the invariant polynomials form the solution space of a linear system with coefficients in $F$, which is spanned over $\bar F$ by solutions with coefficients in $F$, and we may assume that $s$ has coefficients in $F$.  For $h\in\GL_n(F)$ write $h=ch_0$ over $\bar F$ with $c^n=\det h$ and $h_0\in\SL_n(\bar F)$; then $s(h\omega)=c^{\sum_iDa_ir_i}s(h_0\omega)=(\det h)^{Dq_0}s(\omega)$.  Applying this to diagonal $h$ and comparing coefficients shows that every monomial $\prod_{i,j}p_{i,I_{ij}}$ occurring in $s$ has $\sum_{i,j}\mathbf 1_{I_{ij}}=Dq_0(1,\dots,1)$.  Now let $g$ have an orthogonal basis $f$ with logarithmic lengths $t_k$, and $\omega'_i$ the wedges of the columns of $f^{-1}B_i$.  By~\eqref{eq:plucker-norm}, $|p_I(\omega'_i)|e^{t_I}\le\|\omega_i\|_g$, so every monomial of $s$ at $\omega'$ is at most $\prod_i\|\omega_i\|_g^{Da_i}e^{-Dq_0\sum_kt_k}$ in absolute value.  With $C_s$ the largest absolute value of a coefficient of $s$,
\[
|s(\omega)|=|\det f|^{Dq_0}|s(\omega')|\le C_s\prod_i\|\omega_i\|_g^{Da_i}\,\|e_1\wedge\dots\wedge e_n\|_g^{-Dq_0},
\]
so that
\[
\Phi(g)\ge\frac1{Dq_0}\log\frac{|s(\omega)|}{C_s}>-\infty .
\]

(4) Every norm $g$ has an orthogonal basis $e$ (Lemma~\ref{lem:orthDV}(a)); multiplying $g$ by a constant we may take $t_n=0$ for its logarithmic lengths.  By~\eqref{eq:plucker-norm} and since every $m_i>0$, for fixed $e$ the infimum of $\Phi$ over $t$ is the value of the linear programme
\[
\min\Bigl\{\sum_im_iu_i-\sum_{k<n}t_k\ :\ u_i-\sum_{k\in I\smallsetminus\{n\}}t_k\ge\log|p_I(e^{-1}B_i)|\ \ \forall i,\ \forall I\text{ with }p_I(e^{-1}B_i)\ne0\Bigr\}+\log|\det e|
\]
in the variables $z=(t_1,\dots,t_{n-1},u_1,\dots,u_M)$, which is feasible and bounded below.  Its constraint matrix consists of rows of a fixed matrix $\mathsf A_{\mathrm{univ}}$ with entries in $\{-1,0,1\}$, indexed by all pairs $(i,I)$ and depending only on $n$, $M$ and the $r_i$, and its right-hand side lies in $\mathbb Z\ell$.  Let $N$ be the least common multiple of the absolute values of the non-zero minors of $\mathsf A_{\mathrm{univ}}$.  The minimum is attained on a minimal face of the feasible polyhedron, which is an affine subspace $\{\mathsf A_0z=b_0\}$ given by a subsystem of the constraints~\cite[\S8.5]{Schrijver}; choosing a non-singular square submatrix of maximal size of $\mathsf A_0$ and solving by Cramer's rule with the other variables $0$ gives an optimal $z^*\in\frac1N\mathbb Z\ell$.  So $\inf_t\Phi(e,t)\in\frac1{q_0N}\mathbb Z\ell$ for every $e$, these values are bounded below by $\inf\Phi$, and a subset of a discrete set that is bounded below has a smallest element.  This gives $g_*$, orthogonal in a basis $e$ with $g_*(e_k)=|\varpi|^{a_k/N}=|\tilde\varpi|^{a_k}$, $a_k\in\mathbb Z$.

Let $f_k=\tilde\varpi^{-a_k}e_k$.  The norm $\tilde g(\sum c_ke_k)=\max_k|c_k|g_*(e_k)$ on $\tilde F^n$ has $\tilde g(f_k)=1$, so it is the lattice norm of $L=\bigoplus_k\mathcal O_{\tilde F}f_k$, and $\Phi(\tilde g)=\Phi(g_*)$ by~\eqref{eq:plucker-norm}, since the minors $p_I(e^{-1}B_i)$ lie in $F$.  Grade $\bar L=\bigoplus_{r\in\mathbb Z/N}\bar L_r$ with $\bar L_r$ spanned by the $\bar f_k$ with $a_k\equiv r$.  Every $w\in(W_i\otimes\tilde F)\cap L$ is uniquely $w=\sum_{j=0}^{N-1}\tilde\varpi^jw^{(j)}$ with $w^{(j)}=\sum_kc_{j,k}e_k\in W_i$, $c_{j,k}\in F$, and its $k$-th coordinate in the basis $f$ is $\sum_jc_{j,k}\tilde\varpi^{j+a_k}$.  The valuations of the non-zero summands are distinct modulo $N$, so $w\in L$ if and only if every $\tilde\varpi^jw^{(j)}\in L$, and the reduction of $\tilde\varpi^jw^{(j)}$ lies in $\bar L_{-j}$, because only coordinates with $j+a_k\equiv0$ can be units.  Hence every $\bar W_i$ is graded: $\bar W_i=\bigoplus_r(\bar W_i\cap\bar L_r)$.

Suppose $U\subseteq\bar L$ has $\phi(U)=\sum_im_i\dim(\bar W_i\cap U)-\dim U>0$.  Order $\mathbb Z/N$ as $0,1,\dots,N-1$, let $\Pi_s:\bar L\to\bar L_s$ be the projections, $\bar L_{\le s}=\bigoplus_{r\le s}\bar L_r$, and $U_s=\Pi_s(U\cap\bar L_{\le s})$, so that $\operatorname{gr}U=\bigoplus_sU_s$ has $\dim\operatorname{gr}U=\dim U$.  For $x\in\bar W_i\cap U\cap\bar L_{\le s}$, $\Pi_s(x)\in\bar W_i\cap U_s$ because $\bar W_i$ is graded; so $\dim(\bar W_i\cap\operatorname{gr}U)\ge\dim(\bar W_i\cap U)$, and $\phi(\operatorname{gr}U)\ge\phi(U)>0$.  Since $\bar W_i\cap\operatorname{gr}U=\bigoplus_s(\bar W_i\cap U_s)$, $\phi(\operatorname{gr}U)=\sum_s\phi(U_s)$, and some $U_r\subseteq\bar L_r$ has $\phi(U_r)>0$; then $U_r\ne0$, and $U_r\ne\bar L$ since $\phi(\bar L)=0$.  Write $a_k=r+Nb_k$ for the $k$ in the class $r$, and $h_k=\varpi^{-b_k}e_k$, so that $f_k=\tilde\varpi^{-r}h_k$ and all these $h_k$ have the same length $|\varpi|^{r/N}$.  Choose $P\in\GL(\mathcal O)$, indexed by the class $r$, whose reduction carries $(\bar f_k)$ to a basis of $\bar L_r$ whose last $d_0=\dim U_r$ vectors span $U_r$, and put $h'=hP$.  Since $P$ is invertible over $\mathcal O$ and the $h_k$ are orthogonal of equal length, the $F$-basis $e'$ formed by the $h'_j$ and the $e_k$ outside the class $r$ is $g_*$-orthogonal.  For $t\ge0$ let $g(t)$ be the norm on $F^n$ orthogonal in $e'$, with the lengths of $g_*$ multiplied by $e^t$ on all vectors of $e'$ except the last $d_0$ vectors $h'_j$.  Over $\tilde F$, $g(t)$ is orthogonal in the $\mathcal O_{\tilde F}$-basis $f'$ of $L$ formed by the $\tilde\varpi^{-r}h'_j$ and the $f_k$ outside the class $r$, with logarithmic lengths $t\lambda$, $\lambda\in\{0,1\}^n$ the indicator of the complement of those $d_0$ vectors, and the reductions of those $d_0$ vectors span $U_r$.  By~\eqref{eq:RS1} the right derivative of $\Phi(g(t))$ at $0$ is $d_0-\sum_im_i\dim(\bar W_i\cap U_r)<0$, so $\Phi(g(t))<\Phi(g_*)$ for small $t>0$, contradicting the minimality of $g_*$ over $F$.  Hence $(\bar L;\bar W;m)$ satisfies (BL), by Theorem~\ref{thm:residue} over $\tilde F$ the norm $\tilde g=\|\cdot\|_L$ minimizes $\Phi$ over $\tilde F$, and $\inf_{\tilde F}\Phi=\Phi(g_*)=\inf_F\Phi$.
\end{proof}

\subsection{Direct-sum chart laws}
Fix integers $k\ge2$, $r\ge1$ and $M\ge k$, and put $d=kr$.  For an $M$-tuple $W=(W_1,\dots,W_M)$ of $r$-dimensional subspaces of a $d$-dimensional space over a field, let $\mathcal B_\DS(W)$ be the set of $k$-subsets $S\subseteq\{1,\dots,M\}$ with $\bigoplus_{i\in S}W_i$ the whole space, and for $m\in\mathbb R_{\ge0}^M$ with $\sum_im_i=k$ put
\[
\mathcal C_\DS(W;m)=\Bigl\{c\in\mathbb R_{\ge0}^{\mathcal B_\DS(W)}:\sum_{S\ni i}c_S=m_i\ \forall i\Bigr\},\qquad
\mathcal P_\DS(W)=\operatorname{conv}\{\mathbf 1_S:S\in\mathcal B_\DS(W)\},
\]
\[
\mathcal P_{\mathrm{BL}}(W)=\Bigl\{m\in\mathbb R_{\ge0}^M:\sum_im_i=k,\ \sum_im_i\dim(W_i\cap U)\le\dim U\text{ for all subspaces }U\Bigr\}.
\]
Every $c\in\mathcal C_\DS(W;m)$ has total mass $1$; $\mathcal C_\DS(W;m)\ne\emptyset$ if and only if $m\in\mathcal P_\DS(W)$; and $\mathcal P_\DS(W)\subseteq\mathcal P_{\mathrm{BL}}(W)$, since $\sum_{i\in S}\dim(W_i\cap U)\le\dim U$ for a direct sum.  Over $F$, with basis matrices $B_i$ and $d_S=\det[B_i]_{i\in S}$, put
\[
\mathrm{DS}(W;m)=\max_{c\in\mathcal C_\DS(W;m)}\sum_Sc_S\log|d_S|\qquad(\mathcal C_\DS(W;m)\ne\emptyset).
\]
Then $\inf\Phi(\cdot;W,m)\ge\mathrm{DS}(W;m)$.  Indeed, for $S\in\mathcal B_\DS(W)$ and a norm $g$ with orthogonal basis $f$ and logarithmic lengths $t$, the Laplace expansion of $\det[f^{-1}B_i]_{i\in S}$ along the column blocks writes it as a signed sum of products $\prod_{i\in S}p_{I_i}(f^{-1}B_i)$ over partitions $(I_i)$ of $\{1,\dots,d\}$, each of absolute value at most $\prod_{i\in S}\|\omega_i\|_ge^{-\sum t}$ by~\eqref{eq:plucker-norm}; so $|d_S|\,\|e_1\wedge\dots\wedge e_d\|_g\le\prod_{i\in S}\|\omega_i\|_g$, and averaging with $c$ gives $\Phi(g)\ge\sum_Sc_S\log|d_S|$.  For $r=1$, $\mathcal B_\DS(W)$ is the set of charts, $\mathcal C_\DS(W;m)=\cl(m)$, and $\mathrm{DS}(W;m)$ is the right side of Theorem~\ref{thm:chart}(a).

\begin{theorem}[Residue and direct-sum polytopes]\label{thm:DS}
Let $F$ be a complete discretely valued field, with $\ell$ as above.
\begin{enumerate}[label=(\arabic*)]
\item The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\inf_g\Phi(g;W,m)=\mathrm{DS}(W;m)$ for every $M$-tuple $W$ of $r$-dimensional subspaces of $F^d$ and every $m\in\mathbb R_{\ge0}^M$ with $\sum_im_i=k$ and $\mathcal C_\DS(W;m)\ne\emptyset$.
\item $\mathcal P_{\mathrm{BL}}(\bar W)=\mathcal P_\DS(\bar W)$ for every $M$-tuple $\bar W$ of $r$-dimensional subspaces of $\kappa^d$.
\end{enumerate}
\item Let $\bar W$ be an $M$-tuple of $r$-dimensional subspaces of $\kappa^d$ and $m\in\mathcal P_{\mathrm{BL}}(\bar W)\smallsetminus\mathcal P_\DS(\bar W)$.  There are $\delta=\delta(\bar W,m)>0$ and a lift $W$ over $F$ with $\mathcal B_\DS(W)$ equal to the set of all $k$-subsets, such that $\inf_g\Phi(g;W,m)-\mathrm{DS}(W;m)\ge\delta\ell$.  Suppose moreover that $\bar W$ has a lift $\tilde W$, given by matrices $\tilde B_i$ over $\mathcal O$ reducing to bases of the $\bar W_i$, with $\mathcal C_\DS(\tilde W;m)=\emptyset$; this holds when $\operatorname{char}F=\operatorname{char}\kappa$, and whenever $\bar W$ is the reduction of an integral configuration with $\mathcal C_\DS=\emptyset$.  Then there is $\delta'\in(0,\delta]$ such that for every integer $a\ge1$ there is a configuration $W^{(a)}$ with $\mathcal B_\DS(W^{(a)})$ the set of all $k$-subsets and $\inf_g\Phi(g;W^{(a)},m)-\mathrm{DS}(W^{(a)};m)\ge\delta'a\ell$.
\item For $r=1$ condition~(ii) holds over every field.  Hence for vectors $z_1,\dots,z_M$ spanning $F^k$ and every $m$ in the base polytope of their matroid, weights $m_i=0$ allowed, $\inf_g\Phi(g)=\max_{c\in\cl(m)}\sum_Bc_B\log|d_B|$: Theorem~\ref{thm:chart}(a) holds over every complete discretely valued field.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(ii)$\Rightarrow$(i).}  Fix $W$ and $m\in\mathcal P_\DS(W)$.  Both $m\mapsto\inf_g\Phi(g;W,m)$, an infimum of affine functions, and $m\mapsto\mathrm{DS}(W;m)$ are concave on $\mathcal P_\DS(W)$, and they are finite there, the first lying between $\mathrm{DS}(W;m)>-\infty$ and $\Phi(g_0)$ for any norm $g_0$.  A concave function that is finite on a polytope is continuous on the relative interior of each of its faces~\cite[Thm.~10.1]{Rockafellar}.  The minimal face of $\mathcal P_\DS(W)$ containing $m$ is a rational polytope with $m$ in its relative interior, where rational points are dense, so it suffices to treat rational $m$.  Let $I_+=\{i:m_i>0\}$.  The charts in the support of any $c\in\mathcal C_\DS(W;m)$ avoid the indices with $m_i=0$, so deleting these indices changes neither $\Phi$ nor $\mathrm{DS}$; and $(W_i)_{i\in I_+}$ with the weights $m_i$ satisfies (BL), since $\mathcal P_\DS\subseteq\mathcal P_{\mathrm{BL}}$.  As $\inf\Phi\ge\mathrm{DS}(W;m)>-\infty$, Lemma~\ref{lem:JH}(4) gives an extension $\tilde F$ with residue field $\kappa$ and an $\mathcal O_{\tilde F}$-lattice $L$ whose norm attains $\inf_{\tilde F}\Phi=\inf_F\Phi$, with $(\bar L;(\bar W_i)_{i\in I_+};m)$ satisfying (BL).  Add the reduced subspaces $\bar W_i$ for $i\notin I_+$, with weight $0$; then $m\in\mathcal P_{\mathrm{BL}}(\bar W_L)$ for the resulting tuple $\bar W_L$ of subspaces of $\bar L\cong\kappa^d$, so by~(ii) there is $c\in\mathcal C_\DS(\bar W_L;m)$.  Write $L=h^{-1}\mathcal O_{\tilde F}^d$ with $h\in\GL_d(\tilde F)$, so that $\|x\|_L=\max_j|(hx)_j|$ and $\|e_1\wedge\dots\wedge e_d\|_L=|\det h|$, and choose $C_i\in\GL_r(\tilde F)$ such that the columns of $\tilde B_i=hB_iC_i$ form an $\mathcal O_{\tilde F}$-basis of $hW_i\cap\mathcal O_{\tilde F}^d$.  Then $\|\omega_i\|_L=|\det C_i|^{-1}$, since a primitive matrix has a unit maximal minor.  For $S$ in the support of $c$ the reductions of the $\tilde B_i$, $i\in S$, form a basis of $\kappa^d$, so $\det[\tilde B_i]_{i\in S}=\det h\prod_{i\in S}\det C_i\cdot d_S$ is a unit and
\[
\log|d_S|=\sum_{i\in S}\log\|\omega_i\|_L-\log\|e_1\wedge\dots\wedge e_d\|_L .
\]
Such $S$ give direct sums over $F$ as well, so $c\in\mathcal C_\DS(W;m)$, and averaging gives $\mathrm{DS}(W;m)\ge\sum_Sc_S\log|d_S|=\Phi(\|\cdot\|_L)=\inf\Phi\ge\mathrm{DS}(W;m)$.

\emph{(2), and (i)$\Rightarrow$(ii).}  Let $m\in\mathcal P_{\mathrm{BL}}(\bar W)\smallsetminus\mathcal P_\DS(\bar W)$ and $\mathcal Z$ the set of $k$-subsets not in $\mathcal B_\DS(\bar W)$.  Condition (BL) for $U=\bar W_i$ gives $m_ir\le r$, so $0\le m_i\le1$ and $\sum m_i=k$; hence $m$ lies in the hypersimplex $\operatorname{conv}\{\mathbf 1_S:|S|=k\}$, the base polytope of the uniform matroid (Edmonds~\cite{Edmonds}), and the polytope $\mathcal C_{\mathrm{full}}(m)$ of non-negative $c$ on all $k$-subsets with marginals $m$ is non-empty and compact.  The linear function $c\mapsto\sum_{S\in\mathcal Z}c_S$ is positive on it, because $\mathcal C_\DS(\bar W;m)=\emptyset$; let $\delta>0$ be its minimum.  Choose matrices $\tilde B_i$ over $\mathcal O$ reducing to bases of the $\bar W_i$; in the second part of~(2) take those of $\tilde W$, put $\mathcal Z'=\{S:d_S(\tilde B)=0\}\subseteq\mathcal Z$, and let $\delta'\le\delta$ be the minimum of $\sum_{S\in\mathcal Z'}c_S$ on $\mathcal C_{\mathrm{full}}(m)$, positive because $\mathcal C_\DS(\tilde W;m)=\emptyset$.  For $a\ge1$ the polynomial $\prod_S\det[\tilde B_i+\varpi^aR_i]_{i\in S}$ in the entries of $R=(R_i)$ is non-zero, since each factor has top homogeneous part $\varpi^{ad}\det[R_i]_{i\in S}$; as $\mathcal O$ is infinite, there is $R$ over $\mathcal O$ at which it does not vanish.  Put $B^{(a)}_i=\tilde B_i+\varpi^aR_i$ and $W^{(a)}_i$ its column span.  Then $\mathcal B_\DS(W^{(a)})$ is the set of all $k$-subsets, so $\mathcal C_\DS(W^{(a)};m)=\mathcal C_{\mathrm{full}}(m)\ne\emptyset$.  The matrices $B^{(a)}_i$ reduce to bases of the $\bar W_i$, so their columns form $\mathcal O$-bases of $W^{(a)}_i\cap\mathcal O^d$, and the reduced subspaces for $L=\mathcal O^d$ are the $\bar W_i$.  By Theorem~\ref{thm:residue} over $F$, applied to the indices with $m_i>0$, for which (BL) still holds, $\|\cdot\|_{\mathcal O^d}$ minimizes $\Phi$, and $\inf\Phi=\Phi(\|\cdot\|_{\mathcal O^d})=0$, because primitive matrices have a unit maximal minor.  Every $d_S(B^{(a)})$ lies in $\mathcal O$; for $a=1$ and $S\in\mathcal Z$, $d_S(B^{(1)})\equiv d_S(\tilde B)\equiv0$ modulo $\varpi$, and in the second case $d_S(B^{(a)})\equiv d_S(\tilde B)=0$ modulo $\varpi^a$ for $S\in\mathcal Z'$.  Hence for every $c\in\mathcal C_{\mathrm{full}}(m)$, $\sum_Sc_S\log|d_S(B^{(1)})|\le-\delta\ell$, and $\sum_Sc_S\log|d_S(B^{(a)})|\le-\delta'a\ell$ in the second case.  This proves~(2); with $a=1$ it contradicts~(i), which proves (i)$\Rightarrow$(ii).  When $\operatorname{char}F=\operatorname{char}\kappa$, $\mathcal O$ contains a field mapping isomorphically onto $\kappa$, by Cohen's structure theorem: $\mathcal O$ has a coefficient ring~\cite[Tag~032A]{Stacks}, and in equal characteristic a coefficient ring is a field mapping isomorphically onto $\kappa$, by its definition~\cite[Tag~0326]{Stacks}; lifting $\bar W$ through this field gives a lift with $d_S(\tilde B)$ equal to the lift of $d_S(\bar W)$, so $\mathcal C_\DS(\tilde W;m)=\mathcal C_\DS(\bar W;m)=\emptyset$.

(3) For $r=1$, $d=k$, and the $\bar W_i$ are lines spanned by vectors $\bar z_i$.  For a set $A$ of indices with span $U_A$, (BL) at $U_A$ gives $\sum_{i\in A}m_i\le\operatorname{rk}A$; conversely $\sum_im_i\dim(\bar W_i\cap U)=\sum_{\bar z_i\in U}m_i\le\operatorname{rk}\{i:\bar z_i\in U\}\le\dim U$.  So $\mathcal P_{\mathrm{BL}}(\bar W)=\{m\ge0:\sum m_i=k,\ \sum_{i\in A}m_i\le\operatorname{rk}A\ \forall A\}$, which is the base polytope of the matroid of the $\bar z_i$ by Edmonds' theorem~\cite{Edmonds}, that is, $\mathcal P_\DS(\bar W)$.  By~(1), (i) holds, and for $r=1$ it is the stated equality.
\end{proof}

\begin{remark}\label{rem:DVF-credit}
Theorem~\ref{thm:residue} is an instance, for subspace configurations and the norms of the building of $\GL_n(F)$, of the principle, in the form given by Maculan~\cite[Prop.~1.5(2) and Thm.~7.8]{Maculan}, that the minimum of local heights in an orbit is attained exactly at points with semistable reduction; see also Burnol~\cite{Burnol} and Zhang~\cite{ZhangGIT}; for a reductive group scheme $G$ acting on a flat projective scheme over the valuation ring $\mathcal O_{L}$ of an algebraically closed, complete, non-trivially valued non-archimedean field $L$, Gotou and Okuyama~\cite[Thm.~1]{GotouOkuyama}, who prove that, for every $L$-point, the minimum locus in $G(\mathcal O_L)\backslash G(L)$ of the order function of an invariant is the locus of semistable reduction; and, for Chow forms over an algebraically closed field, Fang~\cite[Thm.~1.1]{Fang}.  Theorem~\ref{thm:residue} is stated and proved over the discretely valued field $F$ itself, for all ultrametric norms on $F^n$, with any residue field.  Johnsrude~\cite[Thm.~1.6 and Cor.~4.17]{Johnsrude} shows that a Brascamp--Lieb constant over a non-discrete non-archimedean local field is finite if and only if it is attained, with extremizers that may be taken to be indicator functions of lattices.  For one GIT-stable hypersurface over a complete discretely valued field with perfect residue field, Stern and Wewers characterize the semistable models as those whose vertex of the Bruhat--Tits building lies in the minimum locus of a stability function~\cite[Prop.~1.5(iii)]{SternWewers}, and show, in residue characteristic $0$, that a rational minimum which becomes a vertex over a finite extension gives a semistable model over its ring of integers~\cite[Thm.~1.7]{SternWewers}; these are the analogues, for one hypersurface, of Theorem~\ref{thm:residue} and of the ramified-extension step in Lemma~\ref{lem:JH}(4).  Neither~\cite{Fang}, \cite{GotouOkuyama}, \cite{Johnsrude} nor~\cite{SternWewers} contains a comparison of the polytopes $\mathcal P_{\mathrm{BL}}$ and $\mathcal P_\DS$ as in Theorem~\ref{thm:DS}.
\end{remark}

\section{Two applications at all places}
\label{sec:apps}

\subsection{Vandermonde and Mahler matrices}
Let $F$ be a non-archimedean local field, with valuation ring $\mathcal O$, uniformizer $\varpi$ and residue field of $q$ elements, normalized by $|a|=q^{-v(a)}$ with $v:F^\times\to\mathbb Z$ surjective.  Let $1\le n\le M$, let $x_1,\dots,x_M\in\mathcal O$ be distinct, and let $V_n(X)=(x_j^{i-1})_{1\le i\le n,\,1\le j\le M}$, whose $n\times n$ minors are the Vandermonde products $V(x_B)=\prod_{a<b\in B}(x_b-x_a)\ne0$.  Let $m\in[0,1]^M$ with $\sum_jm_j=n$; this is the base polytope of the uniform matroid (Edmonds~\cite{Edmonds}), so $\cl(m)\ne\emptyset$.  Put
\[
\psi(u)=\binom{\lfloor u\rfloor}2+\lfloor u\rfloor\bigl(u-\lfloor u\rfloor\bigr)\qquad(u\ge0),
\]
which is convex, affine on each $[a,a+1]$ with slope $a$, and equal to $\binom u2$ at integers.  For $k\ge1$ and a residue class $D$ of $\mathcal O$ modulo $\varpi^k$ put $m(D)=\sum_{x_j\in D}m_j$, and let
\[
v^{\min}_q(n)=\sum_{k\ge1}q^k\psi\Bigl(\frac n{q^k}\Bigr),\qquad
\mathcal D_q(X,m)=\sum_{k\ge1}\sum_{D\in\mathcal O/\varpi^k}\Bigl(\psi\bigl(m(D)\bigr)-\psi\Bigl(\frac n{q^k}\Bigr)\Bigr),
\]
both finite sums, since $\psi$ vanishes on $[0,1]$ and for large $k$ every class contains at most one node.  Since $q^k\psi(n/q^k)=q^k\binom Q2+QR$ for $n=Qq^k+R$ with $0\le R<q^k$, $v^{\min}_q(n)$ is an integer; let $\tilde M_n(X)=\operatorname{diag}(\varpi^{-s_0},\dots,\varpi^{-s_{n-1}})V_n(X)$ for integers $s_j$ with $\sum_js_j=v^{\min}_q(n)$.

\begin{theorem}[Vandermonde and Mahler matrices]\label{thm:mahler}
In this setting:
\begin{enumerate}[label=(\arabic*)]
\item With the infima over the ultrametric norms on $F^n$,
\[
\inf_g\Phi\bigl(g;V_n(X),m\bigr)=\max_{c\in\cl(m)}\sum_Bc_B\log|V(x_B)|=-\log q\cdot\sum_{k\ge1}\sum_{D\in\mathcal O/\varpi^k}\psi\bigl(m(D)\bigr),
\]
and $\inf_g\Phi\bigl(g;\tilde M_n(X),m\bigr)=-\log q\cdot\mathcal D_q(X,m)\le0$.
\item With $a_k=\lfloor n/q^k\rfloor$,
\[
\mathcal D_q(X,m)=\sum_{k\ge1}\sum_{D\in\mathcal O/\varpi^k}\Bigl[\sum_{s\ge a_k+1}\bigl(m(D)-s\bigr)_++\sum_{s=1}^{a_k}\bigl(s-m(D)\bigr)_+\Bigr]\ \ge\ 0,
\]
and $\mathcal D_q(X,m)=0$ if and only if $\lfloor n/q^k\rfloor\le m(D)\le\lceil n/q^k\rceil$ for every $k\ge1$ and every class $D$ modulo $\varpi^k$; in particular $m(D)=n/q^k$ whenever $q^k\mid n$, and $m(D)\le1$ whenever $q^k>n$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The columns of $V_n(X)$ span $F^n$, so by Remark~\ref{rem:localform} (or Theorem~\ref{thm:DS}(3)) the infimum is $\max_c\sum_Bc_B\log|V(x_B)|=-\log q\cdot\min_c\mathbb E_c[v(V(x_B))]$.  For distinct $x_a,x_b\in\mathcal O$, $v(x_a-x_b)$ is the number of $k\ge1$ with $x_a\equiv x_b\bmod\varpi^k$, so
\[
v\bigl(V(x_B)\bigr)=\sum_{k\ge1}\sum_{D\in\mathcal O/\varpi^k}\binom{|B\cap D|}2 .
\]
For $c\in\cl(m)$, $\mathbb E_c|B\cap D|=m(D)$, so Jensen's inequality for $\psi$ gives $\mathbb E_c\binom{|B\cap D|}2=\mathbb E_c\psi(|B\cap D|)\ge\psi(m(D))$; summing gives the lower bound.  For attainment, let $\mathcal T$ be the set of pairs $(k,D)$, $0\le k\le K_0+1$ with $K_0=\max_{a\ne b}v(x_a-x_b)$, such that $D$ is a class modulo $\varpi^k$ containing a node, and let $P$ be the polytope of $y\in[0,1]^M$ with $\lfloor m(D)\rfloor\le y(D)\le\lceil m(D)\rceil$ for all $(k,D)\in\mathcal T$, where $y(D)=\sum_{x_j\in D}y_j$; it contains $m$.  We show that its vertices are $0/1$ vectors.  Let $y\in P$ have a fractional coordinate, and call $(k,D)$ tight if $y(D)\in\mathbb Z$.  The root $(0,\mathcal O)$ is tight, since $m(\mathcal O)=n$.  Choose a tight $(k^*,D^*)$ of largest level $k^*$ among those with a fractional coordinate in $D^*$.  The classes of level $k^*+1$ inside $D^*$ that contain fractional coordinates are not tight, the others have integer sums, and the sums over all of them add up to $y(D^*)\in\mathbb Z$; so at least two of them, $C_1\ne C_2$, contain fractional coordinates $j_1\in C_1$, $j_2\in C_2$.  Every node of level greater than $k^*$ containing $j_1$ or $j_2$ is not tight, so its constraint is strict, and it contains only one of them; every node of level at most $k^*$ containing one of them contains $D^*$, hence both.  So $y\pm\varepsilon(e_{j_1}-e_{j_2})\in P$ for small $\varepsilon>0$, and $y$ is not a vertex.  Hence $m=\sum_Bc_B\mathbf 1_B$ is a convex combination of vertices $\mathbf 1_B$ of $P$, with $|B|=n$ and $|B\cap D|\in\{\lfloor m(D)\rfloor,\lceil m(D)\rceil\}$ for every node; the coefficients form a chart law $c\in\cl(m)$, and since $\psi$ is affine on $[\lfloor m(D)\rfloor,\lfloor m(D)\rfloor+1]$, $\mathbb E_c\psi(|B\cap D|)=\psi(m(D))$ for every class (classes outside $\mathcal T$ contain at most one node and contribute $0$ to both sides).  This proves the first identity.  For $\tilde M_n(X)=\Delta V_n(X)$, a coordinate change $\Delta$ changes $\Phi$ by $\log|\det\Delta|$: $\Phi(g;\Delta z)=\Phi(g\circ\Delta;z)+\log|\det\Delta|$.  Here $\log|\det\Delta|=v^{\min}_q(n)\log q=\log q\sum_k\sum_D\psi(n/q^k)$, since there are $q^k$ classes modulo $\varpi^k$; this gives the second identity, and $\mathcal D_q\ge0$ by~(2).

(2) For an integer $a\ge0$ and $u\ge0$, integrating $\lfloor t\rfloor-a$ from $a$ to $u$ gives
$\psi(u)-\psi(a)-a(u-a)=\sum_{s\ge a+1}(u-s)_++\sum_{s=1}^a(s-u)_+\ge0$.  Since $n/q^k\in[a_k,a_k+1]$, $\psi(n/q^k)=\psi(a_k)+a_k(n/q^k-a_k)$.  Summing over the $q^k$ classes $D$ modulo $\varpi^k$ and using $\sum_Dm(D)=n=q^k\cdot n/q^k$, the linear terms cancel, which gives the identity.  Each bracket vanishes if and only if $m(D)\in[a_k,a_k+1]$.  If $q^k\nmid n$ this is $\lfloor n/q^k\rfloor\le m(D)\le\lceil n/q^k\rceil$; if $q^k\mid n$, the conditions $m(D)\ge a_k$ for all $D$ and $\sum_Dm(D)=q^ka_k$ force $m(D)=a_k=n/q^k$, which is again the stated condition.
\end{proof}

For $m=\mathbf 1_B$, Theorem~\ref{thm:mahler} gives $v(V(x_B))=v^{\min}_q(n)+\mathcal D_q(X,\mathbf 1_B)\ge v^{\min}_q(n)$ for every $n$-element subset of $\mathcal O$; this lower bound, and the role of well-distributed sequences in it, are classical (Amice~\cite[Ch.~I, \S2.2, Prop.~3 and Cor.~1]{Amice}, Bhargava~\cite{Bhargava}).  Over $F=\mathbb Q_p$ the Mahler matrix $(\binom{x_j}{i-1})_{i,j}$ equals $LV_n(X)$ with $L$ lower triangular with diagonal $1/(i-1)!$, and $v_p(\det L^{-1})=\sum_{j<n}v_p(j!)=\sum_{k\ge1}\sum_{j<n}\lfloor j/p^k\rfloor=v^{\min}_p(n)$ by Legendre's formula and $\sum_{j<n}\lfloor j/p^k\rfloor=p^k\binom Q2+QR$; so it has the same chart-law infima as $\tilde M_n(X)$.

\subsection{Krylov matrices}
Let $K$ be a number field, $n\ge2$, $\varphi\in\GL_n(K)$ with eigenvalues $\alpha_1,\dots,\alpha_n$ in $\bar K$, counted with multiplicity, and $v_0\in K^n$ a cyclic vector: $\det[v_0,\varphi v_0,\dots,\varphi^{n-1}v_0]\ne0$.  For $L\ge1$ let
\[
Z_L=\bigl[v_0,\varphi v_0,\dots,\varphi^{nL-1}v_0\bigr]\in K^{n\times nL},
\]
with the uniform weights $m=\frac1L\mathbf 1$.  At a place $v$ extend $|\cdot|_v$ to a splitting field of the characteristic polynomial over $K_v$ (uniquely, $K_v$ being complete) and order the eigenvalues so that $|\alpha_1|_v\ge\dots\ge|\alpha_n|_v$.  Let $\mathrm{NP}_v:[0,n]\to\mathbb R$ be the concave piecewise linear function with $\mathrm{NP}_v(0)=0$ and slope $\log|\alpha_k|_v$ on $[k-1,k]$, and
\[
I_v=\frac1n\int_0^n\mathrm{NP}_v(x)\,dx=\frac1n\sum_{k=1}^n\bigl(n-k+\tfrac12\bigr)\log|\alpha_k|_v,\qquad
\operatorname{Area}_v=\frac12\sum_{i<k}\bigl|\log|\alpha_i|_v-\log|\alpha_k|_v\bigr| ,
\]
the area between $\mathrm{NP}_v$ and its chord, since $\int_0^n\frac xn\sum_k\log|\alpha_k|_v\,dx=\frac n2\sum_k\log|\alpha_k|_v$ and $\sum_k(\frac{n+1}2-k)\log|\alpha_k|_v=\frac12\sum_{i<k}(\log|\alpha_i|_v-\log|\alpha_k|_v)$.  The statements (1) and (2) below are local and hold also for $\varphi\in\GL_n(K_v)$ over any local field $K_v$, by Theorem~\ref{thm:chart}(b) and Remark~\ref{rem:localform}.

\begin{theorem}[Krylov matrices]\label{thm:krylov}
\begin{enumerate}[label=(\arabic*)]
\item For every $L\ge1$ the weights $\frac1L\mathbf 1$ lie in the base polytope of the matroid of $Z_L$.
\item At every place $v$,
\[
\frac1{nL}\inf_{g_v}\Phi_v\bigl(g_v;Z_L,\tfrac1L\mathbf 1\bigr)=I_v+O_v\Bigl(\frac{\log L}L\Bigr)\qquad(L\to\infty).
\]
\item $\displaystyle\lim_{L\to\infty}\frac1{nL}\capa\bigl(Z_L;\tfrac1L\mathbf 1\bigr)=\frac1n\sum_vn_v\operatorname{Area}_v=\frac1{2n}\sum_vn_v\sum_{i<k}\bigl|\log|\alpha_i|_v-\log|\alpha_k|_v\bigr|\ \ge0$, and the limit is $0$ if and only if every ratio $\alpha_i/\alpha_k$ is a root of unity.  For $K=\mathbb Q$, a prime $p$, and characteristic polynomial $t^2+p$, $\capa(Z_L;\frac1L\mathbf 1)=0$ for all $L\ge1$; for characteristic polynomial $t^2-pt+p^2$, $\capa(Z_{3L};\frac1{3L}\mathbf 1)=\frac12\log\frac43=2h$ for all $L\ge1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $t=0,\dots,L-1$ the consecutive block $B_t=\{tn,\dots,tn+n-1\}$ has $d_{B_t}=(\det\varphi)^{tn}\det[v_0,\dots,\varphi^{n-1}v_0]\ne0$, and the $B_t$ partition $\{0,\dots,nL-1\}$; the uniform law on them has marginals $\frac1L$.

(2) By Theorem~\ref{thm:chart}, $\inf\Phi_v=\max_{c\in\cl(m)}[\ip c{x_v}+T_vH(c)]+T_v\sum_jm_j\log m_j$ with $T_v=0$ at finite and $T_v=\frac12$ at infinite places.  Write $M=nL$.  \emph{Upper bound.}  Over a splitting field $E_v$ put $\varphi=PJP^{-1}$ with $J$ in Jordan form with diagonal $\alpha_1,\dots,\alpha_n$, and $\tilde v_0=P^{-1}v_0$.  The entries of $J^j$ in a Jordan block of $\alpha_k$ are $\binom jt\alpha_k^{j-t}$, so the $k$-th coordinate of $J^j\tilde v_0$ is at most $C_1M^{n-1}|\alpha_k|_v^j$ for $0\le j<M$, with $C_1$ independent of $j$ and $M$ (and without the factor $M^{n-1}$ at finite places).  For a chart $B=\{j_1<\dots<j_n\}$, expanding $\det[J^{j_r}\tilde v_0]_r$ over permutations and applying the rearrangement inequality gives
\[
\log|d_B|_v\le\sum_{r=1}^nj_r\beta_r+C_3+n(n-1)\log M,\qquad\beta_r=\log|\alpha_{n+1-r}|_v,
\]
with $\beta_1\le\dots\le\beta_n$.  By Abel summation $\sum_rj_r\beta_r=\beta_1\sum_rj_r+\sum_{s=1}^{n-1}(\beta_{s+1}-\beta_s)\sum_{r>s}j_r$, and $\sum_{r>s}j_r\le(n-s)sL+\sum_{j\in B}(j-sL)_+$.  For $c\in\cl(m)$, $\Pr_c(j\in B)=\frac1L$ for every $j$, so $\mathbb E_c\sum_rj_r=\frac{n^2}2L-\frac n2$ and $\mathbb E_c\sum_{r>s}j_r\le\frac{n^2-s^2}2L-\frac{n-s}2$.  Since $\frac{n^2-(r-1)^2}2-\frac{n^2-r^2}2=r-\frac12$, summing back gives
\[
\mathbb E_c\log|d_B|_v\le L\sum_{r=1}^n\bigl(r-\tfrac12\bigr)\beta_r+C_4+n(n-1)\log M=nL\,I_v+O(\log L).
\]
At an infinite place $\frac12H(c)+\frac12\sum_jm_j\log m_j\le\frac12\log\binom{nL}n-\frac n2\log L\le\frac n2\log n$.  This gives $\frac1{nL}\inf\Phi_v\le I_v+O(\frac{\log L}L)$.

\emph{Lower bound.}  Group the eigenvalues by their absolute values $R_1>\dots>R_s>0$, with multiplicities $d_1,\dots,d_s$, and let $E_v^n=V_1\oplus\dots\oplus V_s$ be the corresponding $\varphi$-stable decomposition, $\varphi_a=\varphi|_{V_a}$ and $v_0=\sum_av_0^{(a)}$.  The projections onto the $V_a$ commute with $\varphi$, so $v_0^{(a)}$ is cyclic for $\varphi_a$ and $\Delta_a=\det[v_0^{(a)},\dots,\varphi_a^{d_a-1}v_0^{(a)}]\ne0$ in a basis of $V_a$.  Put $S_a=L\sum_{b>a}d_b$, $j_{a,t}=S_a+td_a$, $I_{a,t}=\{j_{a,t},\dots,j_{a,t}+d_a-1\}$ and $B_t=\bigcup_aI_{a,t}$ for $0\le t<L$; the $B_t$ partition $\{0,\dots,nL-1\}$ into sets of size $n$.  In a basis adapted to $\bigoplus V_a$, the generalized Laplace expansion of $\det[\varphi^jv_0]_{j\in B_t}$ along the row blocks has the diagonal term $\prod_a(\det\varphi_a)^{j_{a,t}}\Delta_a$, of absolute value $T(t)=\prod_a|\Delta_a|_v\,R_a^{d_aj_{a,t}}$.  Any other term assigns $N_{ab}$ columns of $I_{b,t}$ to the row block $V_a$, with $\sum_bN_{ab}=d_a=\sum_bN_{ba}$ and $N_{a_0b_0}\ge1$ for some $a_0\ne b_0$; by the entry bounds above it is at most $C_5(nL)^{n(n-1)}\exp\bigl(\sum_{a,b}N_{ab}j_{b,t}\log R_a\bigr)$.  Put $\gamma_u=\log(R_u/R_{u+1})>0$ and $\Delta_w=j_{w,t}-j_{w+1,t}$.  Since the matrix $(d_a\delta_{ab}-N_{ab})$ has zero row and column sums,
\[
\sum_ad_aj_{a,t}\log R_a-\sum_{a,b}N_{ab}j_{b,t}\log R_a=\sum_{u,w=1}^{s-1}\gamma_u\Delta_w\Bigl(\sum_{a\le\min(u,w)}d_a-\sum_{a\le u,\,b\le w}N_{ab}\Bigr).
\]
Every bracket is non-negative, and for $u=w=\min(a_0,b_0)$ it equals $\sum_{a\le u<b}N_{ab}=\sum_{b\le u<a}N_{ab}\ge1$.  Moreover $\Delta_w=d_{w+1}L+t(d_w-d_{w+1})\ge\min(d_w,d_{w+1})L-n\ge L-n$.  So every off-diagonal term is at most $C_5(nL)^{n(n-1)}e^{-(L-n)\min_u\gamma_u}T(t)$, and there is $L_0$ such that for $L\ge L_0$ every $B_t$ is a chart with $|d_{B_t}|_v\ge\frac12C_6T(t)$, where $C_6>0$ is the constant from the change of basis.  The uniform law on the $B_t$ lies in $\cl(m)$, and since $\frac1L\sum_tj_{a,t}=L\sum_{b>a}d_b+\frac{d_a(L-1)}2$,
\[
\frac1L\sum_t\log|d_{B_t}|_v\ge L\sum_ad_a\Bigl(\sum_{b>a}d_b+\frac{d_a}2\Bigr)\log R_a-C_7=nL\,I_v-C_7,
\]
because $\sum_{k=D_{a-1}+1}^{D_a}(n-k+\frac12)=d_a(n-D_a)+\frac{d_a^2}2$ with $D_a=d_1+\dots+d_a$.  At an infinite place the entropy terms add $\frac12\log L-\frac n2\log L$.  This gives the lower bound.

(3) Let $S$ be the finite set of places at which some entry of $\varphi$ or $v_0$ is not $v$-integral, or $\det\varphi$ or $\det[v_0,\dots,\varphi^{n-1}v_0]$ is not a $v$-unit, together with the infinite places.  For $v\notin S$ all minors of $Z_L$ lie in $\mathcal O_v$ and the blocks of~(1) have $|d_{B_t}|_v=1$, so $\inf\Phi_v=0$; and the eigenvalues are $v$-adic units, so $I_v=0$.  By Theorem~\ref{thm:chart}(c) and~(2), $\frac1{nL}\capa\to\sum_vn_vI_v$.  By the product formula for $\det\varphi$, $\sum_vn_v\frac1n\cdot\frac n2\sum_k\log|\alpha_k|_v=\frac12\sum_vn_v\log|\det\varphi|_v=0$, so the limit is $\frac1n\sum_vn_v\operatorname{Area}_v\ge0$.  It vanishes if and only if $|\alpha_i|_v=|\alpha_k|_v$ for all $i,k$ and all $v$.  Every place $w$ of the splitting field $E$ of the characteristic polynomial lies over some $v$, and $|\cdot|_w$ is the absolute value of $E_v$ pulled back by an embedding, which permutes the roots; so the condition says $|\alpha_i/\alpha_k|_w=1$ at every place of $E$, which by Kronecker's theorem, as in the proof of Theorem~\ref{thm:floor}, holds if and only if every $\alpha_i/\alpha_k$ is a root of unity.

For the examples, a change of basis in $\GL_2(\mathbb Q)$ and the scaling of columns by elements of $K^\times$ do not change the capacity, by the product formula; so we may take $v_0=(1,0)$ and $\varphi$ the companion matrix.  For $t^2+p$, $\varphi=\bigl(\begin{smallmatrix}0&-p\\1&0\end{smallmatrix}\bigr)$, the columns $2a$ and $2b+1$ are $(-p)^ae_1$ and $(-p)^be_2$, the charts are the pairs $\{2a,2b+1\}$ with $|d|_v=|p|_v^{a+b}$, and $\mathbb E_c[a+b]=L-1$ for every chart law.  So $\inf\Phi_v=(L-1)\log|p|_v$ at finite places, and also at the infinite place, where the uniform law on the $L^2$ charts gives the entropy term $\frac12\log L^2-\log L=0$; the sum over the places is $0$.  For $t^2-pt+p^2$, $\varphi^3=-p^3$, so the $6L$ columns of $Z_{3L}$ are, up to non-zero rational multiples, $2L$ copies each of $(1,0)$, $(0,1)$ and $(-p,1)$; rescaling the first family by $p$ and applying $\operatorname{diag}(p^{-1},1)$ turns them into $2L$ copies each of $(1,0)$, $(0,1)$, $(-1,1)$, with weights $\frac1{3L}$.  All $12L^2$ charts have $|d|=1$, so the finite local terms vanish, and at the infinite place the uniform law on the charts has marginals $\frac{4L}{12L^2}=\frac1{3L}$ and gives $\frac12\log(12L^2)+\log\frac1{3L}=\frac12\log\frac43$.
\end{proof}

\begin{remark}
The error term in~(2) can be of exact order $\frac{\log L}L$ at an infinite place: for $\varphi=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ and $v_0=e_2$ the columns of $Z_L$ are $(j,1)$, $0\le j<2L$, so $d_{ij}=i-j$, and $I_\infty=0$.  By Theorem~\ref{thm:chart}(b), $\inf\Phi_\infty\le\log(2L)+\frac12\log\binom{2L}2-\log L\le\log L+\frac32\log2$.  The uniform law on all pairs has marginals $\frac1L$; since $\log(d/N)\ge N\int_{(d-1)/N}^{d/N}\log x\,dx$ and $N-d\le N(1-x)$ on that interval, $\sum_{d=1}^{N-1}(N-d)\log\frac dN\ge N^2\int_0^1(1-x)\log x\,dx=-\frac34N^2$ for $N=2L$, so the mean of $\log|i-j|$ over pairs is at least $\log(2L)-3$, and $\inf\Phi_\infty\ge\log(2L)-3+\frac12\log\binom{2L}2-\log L\ge\log L-3$.  Hence $\frac1{2L}\inf\Phi_\infty=\frac{\log L}{2L}+O(\frac1L)$.
\end{remark}

\section{Planes of half dimension at an infinite place}
\label{sec:clifford}

Let $\mathbb K\in\{\mathbb R,\mathbb C\}$, $r\ge1$ and $M\ge2$.  For $M$ pairwise complementary $r$-dimensional subspaces $W_1,\dots,W_M$ of $\mathbb K^{2r}$, with basis matrices $B_i$, and $A\in P_{2r}(\mathbb K)$, put
\[
\Phi_\infty(A;W)=\frac1M\sum_i\log\det(B_i^*AB_i)-\frac12\log\det A,\qquad
\ip{c^*}{x(W)}=\frac2{M(M-1)}\sum_{i<j}\log\bigl|\det[B_i\ B_j]\bigr| ,
\]
the local term of the weights $m_i=\frac2M$ for the norm $A$ and the pairing with the uniform law on the pairs, which are the charts; and let
\[
E^{\mathbb K}(M,r)=\inf_W\Bigl[\inf_A\Phi_\infty(A;W)-\ip{c^*}{x(W)}\Bigr]-\frac r2\log\frac{2(M-1)}M ,
\]
the infimum over all such $W$.  The bracket does not depend on the bases $B_i$.  For $r=1$ and $\mathbb K=\mathbb C$ this is $E_\infty(M)$ of \S\ref{sec:onelaw}, by Theorem~\ref{thm:chart}(b), since $\frac12\log\frac{2(M-1)}M=\frac12\beta$.  Let $\mathrm{Gr}$ be the set of orthogonal projections of rank $r$ in $\Herm_{2r}(\mathbb K)$, and for $P=(P_1,\dots,P_M)\in\mathrm{Gr}^M$ put
\[
\mathcal G_{M,r}(P)=\frac1{M(M-1)}\sum_{i<j}\log\frac1{\det(P_i+P_j)}-\frac r2\log\frac{2(M-1)}M ,
\]
with $\mathcal G_{M,r}=+\infty$ if some $\det(P_i+P_j)=0$.  Write $r=2^{4a+b}u$ with $u$ odd and $0\le b\le3$, and put $\rho_{\mathbb R}(r)=8a+2^b$ and $\rho_{\mathbb C}(r)=2v_2(r)+2$, the real and complex Hurwitz--Radon numbers.

\begin{theorem}[Half-dimensional planes]\label{thm:clifford}
Let $\mathbb K\in\{\mathbb R,\mathbb C\}$, $r\ge1$, $M\ge2$, and $\mu_0=\frac M{2(M-1)}$.
\begin{enumerate}[label=(\arabic*)]
\item $E^{\mathbb K}(M,r)=\min_{\mathrm{Gr}^M}\mathcal G_{M,r}\ge0$.
\item $E^{\mathbb K}(M,r)=0$ if and only if there are orthogonal projections $P_1,\dots,P_M$ of rank $r$ on $\mathbb K^{2r}$ with $\sum_iP_i=\frac M2I$ and $P_iP_jP_i=(1-\mu_0)P_i$ for $i\ne j$; that is, $M$ subspaces forming a tight fusion frame that is equi-isoclinic, with all principal angles $\theta$ satisfying $\sin^2\theta=\mu_0$.  For $M\ge3$ this holds if and only if there are $M-1$ pairwise anticommuting matrices $\Gamma_a\in\Herm_{2r}(\mathbb K)$ with $\Gamma_a^2=I$.
\item $E^{\mathbb K}(M,r)=0$ if and only if $M\le\rho_{\mathbb K}(r)+2$.  In particular the thresholds $\rho_{\mathbb K}(r)+2$ are $3,4$ for $r=1$ (real, complex), $4,6$ for $r=2$, $6,8$ for $r=4$, $10,10$ for $r=8$ and $11,12$ for $r=16$; they depend only on $v_2(r)$, every odd $r$ gives $3$ and $4$; and $\rho_{\mathbb R}(r)\le\rho_{\mathbb C}(r)$, with equality if and only if $v_2(r)\equiv3\pmod4$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For pairwise complementary $W$ and $A$, let $U_i=A^{1/2}B_i(B_i^*AB_i)^{-1/2}$, which has orthonormal columns, and $P_i=U_iU_i^*$, the projection onto $A^{1/2}W_i$.  Since $P_i+P_j=[U_i\ U_j][U_i\ U_j]^*$,
\[
\det(P_i+P_j)=|\det[U_i\ U_j]|^2=\frac{|\det[B_i\ B_j]|^2\det A}{\det(B_i^*AB_i)\det(B_j^*AB_j)} ,
\]
and summing over the pairs, each index lying in $M-1$ of them, gives $\Phi_\infty(A;W)-\ip{c^*}{x(W)}-\frac r2\log\frac{2(M-1)}M=\mathcal G_{M,r}(P)$.  Hence $E^{\mathbb K}(M,r)\ge\inf\mathcal G_{M,r}$; conversely, for $P$ with all $\det(P_i+P_j)>0$ the images $W_i$ are pairwise complementary, and $A=I$ gives $E^{\mathbb K}(M,r)\le\mathcal G_{M,r}(P)$.  With $U_i$ an orthonormal basis of the image of $P_i$, Schur complements give
\[
\det(P_i+P_j)=\det\begin{pmatrix}I&U_i^*U_j\\U_j^*U_i&I\end{pmatrix}=\det\bigl(I_r-U_i^*P_jU_i\bigr)=\prod_{a=1}^rx_{ij,a},
\]
with $x_{ij,a}\in[0,1]$ the eigenvalues of $I_r-U_i^*P_jU_i$.  So each term $-\log\det(P_i+P_j)$ lies in $[0,+\infty]$ and is lower semicontinuous, and $\mathcal G_{M,r}$ attains its infimum on the compact set $\mathrm{Gr}^M$.  It remains to show $\mathcal G_{M,r}\ge0$.  We may assume all $x_{ij,a}>0$.  There are $N=r\binom M2$ numbers $x_{ij,a}$, and by Jensen's inequality
\[
\mathcal G_{M,r}(P)+\frac r2\log\frac{2(M-1)}M=\frac r2\cdot\frac1N\sum_{i<j,\,a}\log\frac1{x_{ij,a}}\ge\frac r2\log\frac1{\bar x},\qquad\bar x=\frac1N\sum_{i<j}\bigl(r-\tr(P_iP_j)\bigr).
\]
With $S=\sum_iP_i$, $\tr S=Mr$, $\sum_{i<j}\tr(P_iP_j)=\frac12(\tr S^2-Mr)$ and, by the Cauchy--Schwarz inequality for the $2r$ eigenvalues of $S$, $\tr S^2\ge\frac{(Mr)^2}{2r}$, with equality if and only if $S=\frac M2I$.  Hence $\bar x\le\frac1N\bigl(r\binom M2-\frac{Mr(M-2)}4\bigr)=\mu_0$, and $\mathcal G_{M,r}\ge\frac r2\log\frac1{\mu_0}-\frac r2\log\frac{2(M-1)}M=0$.

(2) By~(1) and the attainment, $E^{\mathbb K}(M,r)=0$ if and only if $\mathcal G_{M,r}(P)=0$ for some $P$.  By the equality cases of Jensen's and of the Cauchy--Schwarz inequality, this holds if and only if $S=\frac M2I$ and all $x_{ij,a}=\mu_0$, that is, $U_i^*P_jU_i=(1-\mu_0)I_r$, or $P_iP_jP_i=(1-\mu_0)P_i$, for $i\ne j$; the eigenvalues of $U_i^*P_jU_i$ are the squared cosines of the principal angles.  Let $M\ge3$ and $p=M-1$.  Given such $P_i$, put $T_i=2P_i-I$, so $T_i^2=I$ and $\sum_iT_i=0$.  Since $P_iP_jP_i=(1-\mu_0)P_i$ with $1-\mu_0<1$, the images of $P_i$ and $P_j$ meet in $0$, so they are complementary; and $(P_i-P_j)^2=P_i+P_j-P_iP_j-P_jP_i$ satisfies $(P_i-P_j)^2P_i=P_i-P_iP_jP_i=\mu_0P_i$ and likewise $(P_i-P_j)^2P_j=\mu_0P_j$, so $(P_i-P_j)^2=\mu_0I$.  Therefore $T_iT_j+T_jT_i=2I-(T_i-T_j)^2=2(1-2\mu_0)I=-\frac2{M-1}I$.  The $p\times p$ matrix $G$ with $G_{ii}=1$ and $G_{ij}=-\frac1{M-1}$ is positive definite, with eigenvalues $\frac M{M-1}$ and $\frac1{M-1}$, and $\Gamma_a=\sum_{i\le p}(G^{-1/2})_{ai}T_i$ are pairwise anticommuting Hermitian involutions.  Conversely, given $\Gamma_1,\dots,\Gamma_p$, each has trace $0$, since $\Gamma_b\Gamma_a\Gamma_b=-\Gamma_a$ for $b\ne a$.  Let $w_1,\dots,w_M\in\mathbb R^p$ be the vertices of a regular simplex, unit vectors with $\sum_iw_i=0$ and $\ip{w_i}{w_j}=-\frac1{M-1}$ for $i\ne j$, and put $T_i=\sum_a(w_i)_a\Gamma_a$.  Then $T_i^2=I$, $\tr T_i=0$, $\sum T_i=0$ and $(T_i-T_j)^2=(2-2\ip{w_i}{w_j})I=4\mu_0I$, so $P_i=\frac12(I+T_i)$ are projections of rank $r$ with $\sum P_i=\frac M2I$ and, by the computation above, $P_i-P_iP_jP_i=P_i(P_i-P_j)^2P_i=\mu_0P_i$.

(3) For $M=2$, $P_2=I-P_1$ satisfies~(2), and $\rho_{\mathbb K}(r)+2\ge3$.  Let $M\ge3$ and $p=M-1\ge2$, and let $a_{\mathbb K}(N)$ be the largest number of pairwise anticommuting involutions in $\Herm_N(\mathbb K)$; dropping some of them shows that $p$ exist if and only if $p\le a_{\mathbb K}(N)$.  \emph{Block reduction.}  Let $\Gamma_1,\dots,\Gamma_p$ be such involutions on $\mathbb K^{2N'}$, $p\ge2$.  As $\tr\Gamma_1=0$, a unitary (orthogonal) change of basis gives $\Gamma_1=\operatorname{diag}(I_{N'},-I_{N'})$.  Anticommutation with $\Gamma_1$ forces $\Gamma_a=\bigl(\begin{smallmatrix}0&X_a^*\\X_a&0\end{smallmatrix}\bigr)$ for $a\ge2$, with $X_a$ unitary (orthogonal) since $\Gamma_a^2=I$.  Conjugating by $\operatorname{diag}(I,X_2^*)$ replaces $X_a$ by $X_2^*X_a$, so $X_2=I$; then $\{\Gamma_2,\Gamma_a\}=0$ gives $X_a^*=-X_a$, hence $X_a^2=-I$, and $\{\Gamma_a,\Gamma_b\}=0$ gives $X_aX_b+X_bX_a=0$ for $a\ne b\ge3$.  Conversely, $p-2$ pairwise anticommuting unitary (orthogonal) $Y_j$ on $\mathbb K^{N'}$ with $Y_j^*=-Y_j$ give $p$ involutions $\operatorname{diag}(I,-I)$, $\bigl(\begin{smallmatrix}0&I\\I&0\end{smallmatrix}\bigr)$, $\bigl(\begin{smallmatrix}0&-Y_j\\Y_j&0\end{smallmatrix}\bigr)$.

\emph{Complex case.}  The matrices $H_j=iY_j$ are pairwise anticommuting Hermitian involutions, and conversely, so $a_{\mathbb C}(2N')=a_{\mathbb C}(N')+2$.  On $\mathbb C^u$ with $u$ odd, $I_u$ is an involution, while two anticommuting ones $H_1,H_2$ would give $\det H_1\det H_2=\det(-H_2H_1)=-\det H_1\det H_2$, impossible as $\det H_i=\pm1$; so $a_{\mathbb C}(u)=1$.  Hence $a_{\mathbb C}(2r)=2v_2(r)+3=\rho_{\mathbb C}(r)+1$, and $E^{\mathbb C}(M,r)=0$ if and only if $M\le\rho_{\mathbb C}(r)+2$.

\emph{Real case.}  Here $p\ge2$ real symmetric involutions on $\mathbb R^{2r}$ exist if and only if there are $s=p-2$ pairwise anticommuting orthogonal $Y_j$ on $\mathbb R^r$ with $Y_j^t=-Y_j$, hence $Y_j^2=-I$.  Such $Y_j$ make $\mathbb R^r$ a module over the Clifford algebra $C\ell_s$ generated by $f_1,\dots,f_s$ with $f_j^2=-1$ and $f_jf_k=-f_kf_j$.  Conversely, if $\mathbb R^r$ is a $C\ell_s$-module, averaging an inner product over the finite group generated by $-1,f_1,\dots,f_s$ makes every $f_j$ orthogonal, and expressing the module in an orthonormal basis of the averaged inner product gives orthogonal $Y_j$ with $Y_j^2=-I$, hence $Y_j^t=Y_j^{-1}=-Y_j$.  We determine the dimensions of the $C\ell_s$-modules.  For $p,q\ge0$ let $C\ell_{p,q}$ be the real algebra generated by $p$ anticommuting elements of square $1$ and $q$ elements of square $-1$, all pairwise anticommuting, so that $C\ell_s=C\ell_{0,s}$; it is spanned by the $2^{p+q}$ products of distinct generators taken in a fixed order.  Write $A(m)$ for the $m\times m$ matrices over an algebra $A$, so that $\mathbb R(m)\otimes A\cong A(m)$, and let $\mathsf e_1=\operatorname{diag}(1,-1)$, $\mathsf e_2=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ and $\varepsilon=\mathsf e_1\mathsf e_2$ in $\mathbb R(2)$; then $\mathsf e_1^2=\mathsf e_2^2=1$, $\varepsilon^2=-1$, and $\varepsilon$ anticommutes with $\mathsf e_1$ and $\mathsf e_2$.  Clearly $C\ell_{0,0}=\mathbb R$, $C\ell_{1,0}\cong\mathbb R\oplus\mathbb R$ and $C\ell_{0,1}\cong\mathbb C$.  For $n\ge0$,
\[
C\ell_{0,n+2}\cong C\ell_{n,0}\otimes\mathbb H,\qquad C\ell_{n+2,0}\cong C\ell_{0,n}\otimes\mathbb R(2).
\]
Indeed, send the first $n$ generators of $C\ell_{0,n+2}$ to $g_a\otimes k$, where the $g_a$ are the generators of $C\ell_{n,0}$, and the last two to $1\otimes i$ and $1\otimes j$; and send the first $n$ generators of $C\ell_{n+2,0}$ to $h_a\otimes\varepsilon$, where the $h_a$ are the generators of $C\ell_{0,n}$, and the last two to $1\otimes\mathsf e_1$ and $1\otimes\mathsf e_2$.  Since $(g_a\otimes k)^2=-1$, $(h_a\otimes\varepsilon)^2=1$, $k$ anticommutes with $i,j$ and $\varepsilon$ with $\mathsf e_1,\mathsf e_2$, the images satisfy the defining relations; they generate the target, since for instance $g_a\otimes1=(g_a\otimes k)(1\otimes(-k))$.  So they define surjections, and by induction on $n$ the targets have dimension $2^{n+2}$, at least the dimension of the sources; hence these are isomorphisms, and $\dim C\ell_{p,q}=2^{p+q}$ in the cases used.  Next, $\mathbb H\otimes\mathbb H\cong\mathbb R(4)$ and $\mathbb H\otimes\mathbb C\cong\mathbb C(2)$.  For quaternions $\alpha,\beta$ let $T_{\alpha,\beta}(x)=\alpha x\bar\beta$ on $\mathbb H=\mathbb R^4$.  Then $T_{\alpha,\beta}T_{\alpha',\beta'}=T_{\alpha\alpha',\beta\beta'}$, so $\alpha\otimes\beta\mapsto T_{\alpha,\beta}$ is an algebra homomorphism $\mathbb H\otimes\mathbb H\to\operatorname{End}_{\mathbb R}(\mathbb H)$.  On basis elements one checks that $\tr T_{\gamma,\eta}=4\operatorname{Re}(\gamma)\operatorname{Re}(\eta)$; by the cyclic symmetry $i\mapsto j\mapsto k\mapsto i$ it suffices to take $\gamma\in\{1,i\}$, and for instance $T_{i,i}$ maps $1,i,j,k$ to $1,i,-j,-k$.  For $\alpha,\beta,\gamma,\eta\in\{1,i,j,k\}$ the map $T_{\alpha,\beta}$ is orthogonal with inverse $T_{\bar\alpha,\bar\beta}$, so, since $\bar\alpha\gamma$ and $\bar\beta\eta$ are basis elements up to sign, $\tr(T_{\alpha,\beta}^tT_{\gamma,\eta})=\tr T_{\bar\alpha\gamma,\bar\beta\eta}=4\operatorname{Re}(\bar\alpha\gamma)\operatorname{Re}(\bar\beta\eta)=4\delta_{\alpha\gamma}\delta_{\beta\eta}$.  Hence these sixteen maps are linearly independent, and the homomorphism is an isomorphism onto $\operatorname{End}_{\mathbb R}(\mathbb H)\cong\mathbb R(4)$.  Restricting $\beta$ to $\mathbb C=\mathbb R+\mathbb Ri$ gives an injective homomorphism of $\mathbb H\otimes\mathbb C$ into the endomorphisms of $\mathbb H$ that commute with $x\mapsto xi$, which form an algebra isomorphic to $\mathbb C(2)$, of real dimension $8$; by dimension it is onto.  Consequently $C\ell_{0,2}\cong\mathbb H$, $C\ell_{0,3}\cong C\ell_{1,0}\otimes\mathbb H\cong\mathbb H\oplus\mathbb H$, $C\ell_{2,0}\cong\mathbb R(2)$, $C\ell_{0,4}\cong C\ell_{2,0}\otimes\mathbb H\cong\mathbb H(2)$, $C\ell_{3,0}\cong C\ell_{0,1}\otimes\mathbb R(2)\cong\mathbb C(2)$, $C\ell_{0,5}\cong C\ell_{3,0}\otimes\mathbb H\cong\mathbb C(4)$, $C\ell_{4,0}\cong C\ell_{0,2}\otimes\mathbb R(2)\cong\mathbb H(2)$, $C\ell_{0,6}\cong C\ell_{4,0}\otimes\mathbb H\cong\mathbb R(8)$, $C\ell_{5,0}\cong C\ell_{0,3}\otimes\mathbb R(2)\cong\mathbb H(2)\oplus\mathbb H(2)$ and $C\ell_{0,7}\cong C\ell_{5,0}\otimes\mathbb H\cong\mathbb R(8)\oplus\mathbb R(8)$; and applying the two isomorphisms four times, $C\ell_{0,s+8}\cong C\ell_{0,s}\otimes\mathbb R(2)\otimes\mathbb H\otimes\mathbb R(2)\otimes\mathbb H\cong C\ell_{0,s}\otimes\mathbb R(16)$.  Finally, let $A\cong D(m)$ with $D\in\{\mathbb R,\mathbb C,\mathbb H\}$ and matrix units $E_{uv}$.  Every $A$-module $V$ is $\bigoplus_uE_{uu}V$, the maps $E_{uv}$ identify the summands with each other, and $E_{11}V$ is a module over $E_{11}AE_{11}\cong D$, that is, a $D$-vector space; so $\dim_{\mathbb R}V$ is a multiple of $m\dim_{\mathbb R}D$, which is the dimension of the module $D^m$.  For $A\cong D(m)\oplus D(m)$ the two central idempotents split $V$ into two such modules.  Hence the real dimensions of the $C\ell_s$-modules are the multiples of $d(s)$, where $d(s)=1,2,4,4,8,8,8,8$ for $s=0,\dots,7$ and $d(s+8)=16d(s)$; so $\mathbb R^r$ is a $C\ell_s$-module if and only if $d(s)\mid r$.  For $r=2^{4a+b}u$ the largest such $s$ is $8a+2^b-1=\rho_{\mathbb R}(r)-1$: with $s=8a'+c$, $d(s)=2^{4a'+\delta(c)}$ where $\delta(c)=0,1,2,2,3,3,3,3$, and the condition $4a'+\delta(c)\le4a+b$ is maximized by $a'=a$ and $c=0,1,3,7$ for $b=0,1,2,3$.  Hence $a_{\mathbb R}(2r)=\rho_{\mathbb R}(r)+1$, and $E^{\mathbb R}(M,r)=0$ if and only if $M\le\rho_{\mathbb R}(r)+2$.  The listed values and the comparison follow from $\rho_{\mathbb C}(r)=8a+2b+2$ and $2^b\le2b+2$ for $0\le b\le3$, with equality only for $b=3$.
\end{proof}

For $r=1$ and $\mathbb K=\mathbb C$, Theorem~\ref{thm:clifford}(3) gives $E_\infty(M)=0$ exactly for $M\le4$, in agreement with Theorem~\ref{thm:Einf}.  The threshold $\rho_{\mathbb K}(r)+2$ is the maximal number of equi-isoclinic $r$-dimensional subspaces of $\mathbb K^{2r}$, determined by Iverson and O~\cite[Prop.~6.5(a) and Thm.~6.6]{IversonO}, whose formulas for $\rho_{\mathbb K}$ agree with ours~\cite[(9)]{IversonO}; for $\mathbb K=\mathbb R$ see also Lemmens and Seidel~\cite[Thms.~3.6 and 5.1]{LemmensSeidel}, and for equi-isoclinic tight fusion frames Fickus, Gomez-Leos and Iverson~\cite[Thm.~3.2(b)]{FGI}.  Theorem~\ref{thm:clifford} connects that threshold with the archimedean energy $E^{\mathbb K}(M,r)$, through Clifford systems.

\section{The second minimum of the perimeter height}
\label{sec:second}

By Theorem~\ref{thm:four}(3) the least value of the height $\hat h_4$ of Section~\ref{sec:four} on the algebraic numbers $\lambda\ne0,1$ is $\log\frac32$, attained exactly at the two primitive sixth roots of unity $e^{\pm i\pi/3}$.  We call $\log\frac32$ the \emph{first minimum} of $\hat h_4$, and the least value of $\hat h_4$ on the algebraic numbers $\lambda\ne0,1$ that are not primitive sixth roots of unity, if it exists, its \emph{second minimum}.  Theorem~\ref{thm:second} shows that it exists and determines it.  In the notation of Zagier~\cite[\S3A, pp.~488--489]{Zagier}, where $c_0=0$ is the value at the points of height zero and $c_1$ the least value above it, applied to $\hat h_4-\log\frac32$, the second minimum is $\log\frac32+c_1$ (Theorem~\ref{thm:second}).

For $\lambda\in\Qbar\smallsetminus\{0,1\}$ put
\[
\cJ(\lambda)=\frac{(\lambda^2-\lambda+1)^3}{\lambda^2(1-\lambda)^2}.
\]
The maps $\lambda\mapsto1-\lambda$ and $\lambda\mapsto1/\lambda$ generate a group $\mathfrak S$ of six M\"obius transformations, $\lambda,\ 1-\lambda,\ 1/\lambda,\ 1/(1-\lambda),\ 1-1/\lambda,\ \lambda/(\lambda-1)$, which permutes $\{0,1,\infty\}$.  The function $\cJ$ is $\mathfrak S$-invariant: $\lambda^2-\lambda+1$ and $\lambda^2(1-\lambda)^2$ are invariant under $\lambda\mapsto1-\lambda$, and under $\lambda\mapsto1/\lambda$ the numerator is multiplied by $\lambda^{-6}$ and the denominator by $\lambda^{-6}$.  It vanishes exactly at the primitive sixth roots of unity, the roots of $\lambda^2-\lambda+1$.  The number $256\,\cJ(\lambda)$ is the $j$-invariant of the elliptic curve $y^2=x(x-1)(x-\lambda)$~\cite[Ch.~III, Prop.~1.7]{SilvermanAEC}.  With $u=\lambda^2-\lambda$ one has $(u+1)^3-u^2=u^3+2u^2+3u+1$, and hence
\begin{equation}\label{eq:sextic}
(\lambda^2-\lambda+1)^3-\lambda^2(1-\lambda)^2=\lambda^6-3\lambda^5+5\lambda^4-5\lambda^3+5\lambda^2-3\lambda+1 ;
\end{equation}
so $\cJ(\lambda)=1$ exactly at the roots of the sextic polynomial~\eqref{eq:sextic}.

\begin{theorem}[The second minimum of $\hat h_4$]\label{thm:second}
Let $\tau>1$ be the real number with $(\tau^2-1)^3=\tau^2$, and put
\[
\gamma=\log\frac{2+\tau}{3\tau^{1/3}}>0 .
\]
\begin{enumerate}[label=(\arabic*)]
\item For every algebraic number $\lambda\ne0,1$ that is not a primitive sixth root of unity,
\[
\hat h_4(\lambda)\ \ge\ \log\frac32+\gamma\ =\ \log\frac{2+\tau}{2\tau^{1/3}} .
\]
\item Equality holds in~(1) if and only if $\lambda$ is a root of the sextic polynomial~\eqref{eq:sextic}, that is, if and only if $\cJ(\lambda)=1$, equivalently if and only if the curve $y^2=x(x-1)(x-\lambda)$ has $j$-invariant $256$.  The six roots of~\eqref{eq:sextic} are distinct and form one orbit of $\mathfrak S$.
\item There is $\varepsilon>0$ such that $\hat h_4(\lambda)\ge\log\frac32+\gamma+\varepsilon$ for every algebraic number $\lambda\ne0,1$ with $\cJ(\lambda)\ne0,1$.  The proof is not effective: it gives no value of $\varepsilon$.
\end{enumerate}
\end{theorem}

So the second minimum of $\hat h_4$ is $\log\frac32+\gamma=0.42604909049509\ldots$ (Remark~\ref{rem:second}), attained exactly at the six roots of~\eqref{eq:sextic}, and it is an isolated point of the set of values of $\hat h_4$.  The proof follows the auxiliary-function method of Zagier~\cite[Lemma, p.~487]{Zagier}, with the single auxiliary function $\log|\cJ|$; it occupies the rest of this section.  For $\lambda\in K\smallsetminus\{0,1\}$, $K$ a number field, and a place $v$ of $K$ put
\[
g_v(\lambda)=\begin{cases}\log\dfrac{1+|\lambda|_v+|1-\lambda|_v}3-\dfrac13\log|\lambda(1-\lambda)|_v,&v\mid\infty,\\[2ex]
\log\max(1,|\lambda|_v,|1-\lambda|_v)-\dfrac13\log|\lambda(1-\lambda)|_v,&v\nmid\infty,\end{cases}
\]
and for $\mu\in\mathbb C\smallsetminus\{0,1\}$ write $g_\infty(\mu)=\log\frac{1+|\mu|+|1-\mu|}3-\frac13\log|\mu(1-\mu)|$, so that $g_v(\lambda)=g_\infty(\sigma_v\lambda)$ for an embedding $\sigma_v$ of $K$ in $\mathbb C$ defining an infinite place $v$.  Each $g_v(\lambda)$ is a function of the multiset $N_v(\lambda)$ of the three numbers $1,|\lambda|_v,|1-\lambda|_v$ divided by $|\lambda(1-\lambda)|_v^{1/3}$, whose product is $1$: the logarithm of their mean at an infinite place and of their maximum at a finite place.  Likewise $g_\infty(\mu)$ is the logarithm of the mean of the multiset $N(\mu)$ of the numbers $1,|\mu|,|1-\mu|$ divided by $|\mu(1-\mu)|^{1/3}$.

\begin{lemma}[Local terms]\label{lem:locterms}
Let $\lambda\in K\smallsetminus\{0,1\}$.
\begin{enumerate}[label=(\alph*)]
\item $g_v(\lambda)\ge0$ for every $v$, and $\hat h_4(\lambda)=\log\frac32+\sum_vn_vg_v(\lambda)$.
\item $N_v(\phi(\lambda))=N_v(\lambda)$, and hence $g_v(\phi(\lambda))=g_v(\lambda)$, for every $\phi\in\mathfrak S$ and every place $v$.  Likewise $N(\phi(\mu))=N(\mu)$ and $g_\infty(\phi(\mu))=g_\infty(\mu)$ for $\mu\in\mathbb C\smallsetminus\{0,1\}$.
\item At a finite place, $g_v(\lambda)=\frac16\log^+|\cJ(\lambda)|_v$, where $\log^+x=\max(0,\log x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The three numbers of $N_v(\lambda)$ have product $1$, so their mean and their maximum are at least $1$, by the inequality of arithmetic and geometric means.  Comparing with the definition of $\hat h_4$ in Section~\ref{sec:four},
\[
\sum_vn_vg_v(\lambda)=\hat h_4(\lambda)-\log\frac32\sum_{v\mid\infty}n_v-\frac13\sum_vn_v\log|\lambda(1-\lambda)|_v=\hat h_4(\lambda)-\log\frac32,
\]
by $\sum_{v\mid\infty}n_v=1$ and the product formula for $\lambda(1-\lambda)\in K^\times$.

(b) It suffices to treat the generators, and the computation is the same for $N(\mu)$, with $|\cdot|$ in place of $|\cdot|_v$.  Under $\lambda\mapsto1-\lambda$ the numbers $|\lambda|_v$ and $|1-\lambda|_v$ are exchanged and $|\lambda(1-\lambda)|_v$ is unchanged.  Under $\lambda\mapsto1/\lambda$ the three numbers become $1,\ 1/|\lambda|_v,\ |1-\lambda|_v/|\lambda|_v$, that is, $|\lambda|_v^{-1}$ times $|\lambda|_v,\ 1,\ |1-\lambda|_v$, and $|\lambda^{-1}(1-\lambda^{-1})|_v^{1/3}=|1-\lambda|_v^{1/3}|\lambda|_v^{-2/3}$; dividing, the multiset is $\{|\lambda|_v,1,|1-\lambda|_v\}\cdot|\lambda(1-\lambda)|_v^{-1/3}=N_v(\lambda)$.

(c) Since $1=\lambda+(1-\lambda)$, the two largest of the numbers $1,|\lambda|_v,|1-\lambda|_v$ are equal, by the ultrametric inequality.  Let $M$ be their common value and $l$ the smallest of the three.  If $M=l$, the three numbers are equal, hence equal to $1$; then $g_v(\lambda)=0$, and $|\lambda^2-\lambda+1|_v\le1$ gives $|\cJ(\lambda)|_v\le1$.  Let $M>l$.  If $|\lambda|_v<1$, then $|1-\lambda|_v=1$, $M=1$, $l=|\lambda|_v$, and $|\lambda^2-\lambda+1|_v=|1-\lambda(1-\lambda)|_v=1$; the case $|1-\lambda|_v<1$ is the same with $\lambda$ and $1-\lambda$ exchanged; and if $|\lambda|_v>1$, then $|1-\lambda|_v=|\lambda|_v=M$, $l=1$ and $|\lambda^2-\lambda+1|_v=|\lambda|_v^2$.  In each case $|\lambda^2-\lambda+1|_v=M^2$ and $|\lambda(1-\lambda)|_v=M^2l$, so $|\cJ(\lambda)|_v=M^6/(M^4l^2)=(M/l)^2>1$ and $g_v(\lambda)=\log M-\frac13\log(M^2l)=\frac13\log\frac Ml=\frac16\log|\cJ(\lambda)|_v$.
\end{proof}

For $t>1$ put
\[
\mathsf a(t)=\log\frac{2+t}{3t^{1/3}},\qquad \mathsf b(t)=\log\frac{(t^2-1)^3}{t^2}.
\]
Since $\mathsf b'(t)=\frac{6t}{t^2-1}-\frac2t=\frac{2(2t^2+1)}{t(t^2-1)}>0$, $\mathsf b(t)\to-\infty$ as $t\to1$ and $\mathsf b(t)\to+\infty$ as $t\to\infty$, the function $\mathsf b$ is an increasing bijection from $(1,\infty)$ onto $\mathbb R$.  In particular $\tau$ is the unique $t>1$ with $\mathsf b(t)=0$, and $\gamma=\mathsf a(\tau)$.

\begin{lemma}[The archimedean minimum at fixed $|\cJ|$]\label{lem:archmin}
Let $\mu\in\mathbb C\smallsetminus\{0,1\}$ with $\cJ(\mu)\ne0$, and let $t>1$ be the number with $\mathsf b(t)=\log|\cJ(\mu)|$.  Then $g_\infty(\mu)\ge\mathsf a(t)$, with equality if and only if the two smaller of the numbers $1,|\mu|,|1-\mu|$ are equal.  In the case of equality the three numbers divided by $|\mu(1-\mu)|^{1/3}$ are $t^{-1/3},t^{-1/3},t^{2/3}$.
\end{lemma}

\begin{proof}
Put $A=|\mu|^2$, $B=|1-\mu|^2$, and let $u_1=(AB)^{-1/3}$, $u_2=A(AB)^{-1/3}$, $u_3=B(AB)^{-1/3}$ be the squares of the three numbers of $N(\mu)$.  Then $u_1u_2u_3=1$ and $g_\infty(\mu)=\log\frac13\bigl(u_1^{1/2}+u_2^{1/2}+u_3^{1/2}\bigr)$.  Put $X=u_1+u_2+u_3$ and $Y=u_1u_2+u_2u_3+u_3u_1$.  Since $\mu+\bar\mu=1+A-B$, expanding $(\mu^2-\mu+1)(\bar\mu^2-\bar\mu+1)=A^2-A(\mu+\bar\mu)+(\mu+\bar\mu)^2-A-(\mu+\bar\mu)+1$ gives $|\mu^2-\mu+1|^2=1+A^2+B^2-A-B-AB$, and dividing by $(AB)^{2/3}$,
\[
W:=X^2-3Y=\sum_iu_i^2-\sum_{i<j}u_iu_j=|\cJ(\mu)|^{2/3}>0 .
\]
So $u_1,u_2,u_3$ are the roots of $P_X(T)=T^3-XT^2+\frac{X^2-W}3T-1$, for this value of $W$.

Fix $W>0$ and let $I_W$ be the set of real $X$ for which $P_X$ has three positive real roots, counted with multiplicity.  For $X\in I_W$ the roots have positive pairwise products, so $X^2>W$ and $X>\sqrt W$.  For $X>\sqrt W$ the coefficients of $P_X$ alternate in sign, so $P_X$ has no root in $(-\infty,0]$, and the substitution $T=\theta+X/3$ gives the depressed cubic
\[
\theta^3-3a^2\theta+c,\qquad a=\frac{\sqrt W}3,\quad c=\frac{X^3-3WX-27}{27},
\]
whose roots are all real if and only if its discriminant $108a^6-27c^2$ is non-negative, that is, $|c|\le2a^3$.  The function $q(X)=X^3-3WX$ is strictly increasing on $(\sqrt W,\infty)$, with $q(\sqrt W)=-2W^{3/2}$, and $|c|\le2a^3$ means $27-2W^{3/2}\le q(X)\le27+2W^{3/2}$.  Hence $I_W=[X_-,X_+]$ with $q(X_\pm)=27\pm2W^{3/2}$ and $\sqrt W<X_-<X_+$.  Since $\theta^3-3a^2\theta-2a^3=(\theta+a)^2(\theta-2a)$ and $\theta^3-3a^2\theta+2a^3=(\theta-a)^2(\theta+2a)$, and a double root $\theta_0$ of $\theta^3-3a^2\theta+c$ has $3\theta_0^2=3a^2$, so that $\theta_0=a$ and $c=2a^3$, or $\theta_0=-a$ and $c=-2a^3$, the two smaller roots of $P_X$ are equal exactly at $X=X_-$, and the two larger exactly at $X=X_+$.  On the interior of $I_W$ the discriminant is positive, so the roots $u_1(X)<u_2(X)<u_3(X)$ are simple; they are differentiable there, by the implicit function theorem, and continuous on $I_W$.  Differentiating $P_X(u_i(X))=0$, with $\partial_XP_X(T)=-T^2+\frac{2X}3T$, gives
\[
u_i'(X)=\frac{u_i\,(u_i-2X/3)}{P_X'(u_i)} .
\]
Let $p(X)=\sum_iu_i(X)^{1/2}$.  For $X$ in the interior of $I_W$,
\[
2p'(X)=\sum_i\frac{u_i^{3/2}}{P_X'(u_i)}-\frac{2X}3\sum_i\frac{u_i^{1/2}}{P_X'(u_i)}=[u_1,u_2,u_3]f_{3/2}-\frac{2X}3[u_1,u_2,u_3]f_{1/2},
\]
with $f_\alpha(T)=T^\alpha$, where $[u_1,u_2,u_3]f=\sum_if(u_i)/\prod_{j\ne i}(u_i-u_j)$ is the second divided difference, since $P_X'(u_i)=\prod_{j\ne i}(u_i-u_j)$.  For distinct $a,b,c>0$ and $f$ of class $C^2$ on $(0,\infty)$, writing $[a,x]f=\int_0^1f'(a+s(x-a))\,ds$,
\[
[a,b,c]f=\frac{[a,c]f-[a,b]f}{c-b}=\frac1{c-b}\int_b^c\int_0^1s\,f''\bigl(a+s(x-a)\bigr)\,ds\,dx ,
\]
so $[a,b,c]f$ has the sign of $f''$ when $f''$ has constant sign.  As $f_{3/2}''=\frac34T^{-1/2}>0$ and $f_{1/2}''=-\frac14T^{-3/2}<0$, and $X>0$, $p'(X)>0$ on the interior of $I_W$.  So $p$ is strictly increasing on $I_W$, and $g_\infty(\mu)=\log\frac{p(X)}3\ge\log\frac{p(X_-)}3$, with equality if and only if $X=X_-$, that is, if and only if the two smaller of $u_1,u_2,u_3$, equivalently of $1,|\mu|,|1-\mu|$, are equal.

At $X=X_-$ the roots are $s,s,s^{-2}$ with $0<s\le1$; write $s=t'^{-2/3}$ with $t'\ge1$, so that the roots are $t'^{-2/3},t'^{-2/3},t'^{4/3}$.  Then $X=2t'^{-2/3}+t'^{4/3}$, $Y=t'^{-4/3}+2t'^{2/3}$ and $X^2-3Y=t'^{-4/3}(t'^2-1)^2$.  As this equals $W>0$, $t'>1$ and $W^{3/2}=(t'^2-1)^3/t'^2$, that is, $\mathsf b(t')=\log|\cJ(\mu)|$; hence $t'=t$.  Finally $p(X_-)=2t^{-1/3}+t^{2/3}=t^{-1/3}(2+t)$, so $\log\frac{p(X_-)}3=\mathsf a(t)$.
\end{proof}

\begin{lemma}[A supporting line]\label{lem:support}
Put $\kappa_\tau=\dfrac{(\tau-1)(\tau^2-1)}{3(\tau+2)(2\tau^2+1)}$.  Then $1<\tau<2$, $\gamma>0$ and $0<\kappa_\tau<\frac16$, and for every $t>1$
\[
\mathsf a(t)\ge\gamma+\kappa_\tau\,\mathsf b(t),\quad\text{with equality only for }t=\tau,\qquad\text{and}\qquad \mathsf a(t)\ge\tfrac16\mathsf b(t)-\log3 .
\]
Consequently, for $\mu\in\mathbb C\smallsetminus\{0,1\}$ with $\cJ(\mu)\ne0$,
\[
g_\infty(\mu)\ge\gamma+\kappa_\tau\log|\cJ(\mu)|\qquad\text{and}\qquad g_\infty(\mu)\ge\tfrac16\log|\cJ(\mu)|-\log3 ,
\]
and equality holds in the first inequality if and only if $|\cJ(\mu)|=1$ and the two smaller of the numbers $1,|\mu|,|1-\mu|$ are equal.
\end{lemma}

\begin{proof}
As $e^{\mathsf b(t)}\to0$ for $t\to1$ and $e^{\mathsf b(2)}=\frac{27}4>1$, $1<\tau<2$.  By the inequality of arithmetic and geometric means, $\frac{1+1+\tau}3>\tau^{1/3}$ since $\tau\ne1$, so $\gamma=\mathsf a(\tau)>0$.  We have $\mathsf a'(t)=\frac1{2+t}-\frac1{3t}=\frac{2(t-1)}{3t(t+2)}$, and with $\mathsf b'(t)$ as above,
\[
\kappa(t):=\frac{\mathsf a'(t)}{\mathsf b'(t)}=\frac13\cdot\frac{t-1}{t+2}\cdot\frac{t^2-1}{2t^2+1} .
\]
The factors $\frac{t-1}{t+2}=1-\frac3{t+2}$ and $\frac{t^2-1}{2t^2+1}=\frac12-\frac3{2(2t^2+1)}$ are positive and strictly increasing on $(1,\infty)$, with limits $0$ at $t=1$ and $1$ and $\frac12$ at infinity; so $\kappa$ increases strictly from $0$ to $\frac16$, and $\kappa_\tau=\kappa(\tau)\in(0,\frac16)$.  Let $A=\mathsf a\circ\mathsf b^{-1}$ on $\mathbb R$.  Its derivative $\kappa\circ\mathsf b^{-1}$ is strictly increasing, so $A$ is strictly convex and lies above its tangent at $0=\mathsf b(\tau)$, touching it only there: $A(y)\ge A(0)+A'(0)y=\gamma+\kappa_\tau y$, with equality only for $y=0$.  Putting $y=\mathsf b(t)$ gives the first inequality.  For the second, $\mathsf a(t)-\frac16\mathsf b(t)=\log\frac{2+t}{3\sqrt{t^2-1}}>-\log3$, because $2+t>t>\sqrt{t^2-1}$.

For $\mu$ as in the statement let $t$ be as in Lemma~\ref{lem:archmin}; then $g_\infty(\mu)\ge\mathsf a(t)$, and $\mathsf b(t)=\log|\cJ(\mu)|$ gives the two inequalities.  Equality in the first holds if and only if equality holds in Lemma~\ref{lem:archmin} and $t=\tau$, that is, $\log|\cJ(\mu)|=\mathsf b(\tau)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:second}]
We have $\gamma>0$ by Lemma~\ref{lem:support}, and $\log\frac32+\gamma=\log\frac{2+\tau}{2\tau^{1/3}}$.

(1) Let $\lambda$ be as in~(1) and $K=\mathbb Q(\lambda)$.  Then $\cJ(\lambda)\in K^\times$.  At an infinite place $v$, Lemma~\ref{lem:support} applied to $\sigma_v\lambda$ gives $g_v(\lambda)\ge\gamma+\kappa_\tau\log|\cJ(\lambda)|_v$.  At a finite place, Lemma~\ref{lem:locterms}(c) and $0<\kappa_\tau<\frac16$ give $g_v(\lambda)=\frac16\log^+|\cJ(\lambda)|_v\ge\kappa_\tau\log|\cJ(\lambda)|_v$.  Multiplying by $n_v$ and summing, with $\sum_{v\mid\infty}n_v=1$ and the product formula for $\cJ(\lambda)$, gives $\sum_vn_vg_v(\lambda)\ge\gamma$, and Lemma~\ref{lem:locterms}(a) gives~(1).

(2) \emph{The extremal orbit.}  Since $0<\tau<2$ there is $\mu_0\in\mathbb C$ with $|\mu_0|=1$ and $|1-\mu_0|=\tau$; the points of the unit circle at distance $\tau$ from $1$ are $\mu_0$ and $\bar\mu_0=1/\mu_0$.  For $|\mu|=1$ one has $|1-\mu|^2=2-\mu-\bar\mu$, so
\[
\mu^2-\mu+1=\mu(\mu+\bar\mu-1)=\mu\,(1-|1-\mu|^2),\qquad(1-\mu)^2=-\mu\,(1-\mu)(1-\bar\mu)=-\mu\,|1-\mu|^2,
\]
and therefore $\cJ(\mu_0)=\frac{\mu_0^3(1-\tau^2)^3}{\mu_0^2\cdot(-\mu_0\tau^2)}=\frac{(\tau^2-1)^3}{\tau^2}=1$.  The numbers $1,|\mu_0|,|1-\mu_0|$ are $1,1,\tau$, so equality holds at $\mu_0$ in the first inequality of Lemma~\ref{lem:support}, and by Lemma~\ref{lem:locterms}(b) and the $\mathfrak S$-invariance of $\cJ$ at every point of the orbit $\mathfrak S\mu_0$.  Conversely, let $\mu\in\mathbb C\smallsetminus\{0,1\}$, $\cJ(\mu)\ne0$, attain equality.  By Lemma~\ref{lem:support} and the last statement of Lemma~\ref{lem:archmin} with $t=\tau$, the numbers $1,|\mu|,|1-\mu|$ are proportional to $1,1,\tau$ in some order, so $(|\mu|,|1-\mu|)$ is one of $(1,\tau)$, $(\tau,1)$, $(\tau^{-1},\tau^{-1})$.  In the second case $1-\mu$, and in the third case $1-1/\mu$, has absolute value $1$ and distance $\tau$ from $1$ (in the third case $|1/\mu|=\tau$ and $|1-1/\mu|=|1-\mu|/|\mu|=1$, so $1/\mu$ is in the second case).  So some point of $\mathfrak S\mu$ is $\mu_0$ or $\bar\mu_0=1/\mu_0$, and $\mu\in\mathfrak S\mu_0$.  Thus the points of $\mathbb C\smallsetminus\{0,1\}$ with $\cJ\ne0$ attaining equality in Lemma~\ref{lem:support} are exactly the points of $\mathfrak S\mu_0$.

The orbit $\mathfrak S\mu_0$ has six points.  Indeed, a non-identity element of $\mathfrak S$ fixes a point of $\mathbb C\smallsetminus\{0,1\}$ only at $\frac12$ (for $1-\lambda$), at $-1$ (for $1/\lambda$), at $2$ (for $\lambda/(\lambda-1)$) or at the primitive sixth roots of unity (for $1/(1-\lambda)$ and $1-1/\lambda$), as one sees by solving the fixed-point equations, and $\cJ(\frac12)=\cJ(-1)=\cJ(2)=\frac{27}4$ while $\cJ(e^{\pm i\pi/3})=0$; none of these values is $1$.  The six points of $\mathfrak S\mu_0$ are roots of the sextic~\eqref{eq:sextic}, which has degree $6$, so they are its roots, and these are distinct and form one orbit.

\emph{Equality in~(1).}  By the proof of~(1), equality holds if and only if it holds at every place: at every finite place $|\cJ(\lambda)|_v=1$, because $\frac16\log^+x=\kappa_\tau\log x$ only for $x=1$; and at every infinite place $\sigma_v\lambda\in\mathfrak S\mu_0$.  If equality holds, then $\cJ(\sigma_v\lambda)=1$ at an infinite place, so $\cJ(\lambda)=1$.  Conversely, let $\lambda$ be a root of~\eqref{eq:sextic}.  Then $\cJ(\lambda)=1$, so $|\cJ(\lambda)|_v=1$ at every finite place, and every conjugate of $\lambda$ is a root of~\eqref{eq:sextic}, hence lies in $\mathfrak S\mu_0$; so equality holds at every place.

(3) On $\Omega=\{\mu\in\mathbb C\smallsetminus\{0,1\}:\cJ(\mu)\ne0\}$ the function $R(\mu)=g_\infty(\mu)-\gamma-\kappa_\tau\log|\cJ(\mu)|$ is continuous and non-negative, and by~(2) it vanishes exactly on the set $Z$ of the six roots of~\eqref{eq:sextic}.  By Lemma~\ref{lem:support} and $g_\infty\ge0$,
\begin{equation}\label{eq:Rbounds}
R(\mu)\ge\Bigl(\frac16-\kappa_\tau\Bigr)\log|\cJ(\mu)|-\log3-\gamma,\qquad R(\mu)\ge-\gamma-\kappa_\tau\log|\cJ(\mu)| .
\end{equation}
We first fix neighbourhoods and then the auxiliary constant.  Put $\eta_0=\frac12(\frac16-\kappa_\tau)>0$.  Choose $A_0\ge2$ with $\eta_0\log A_0-\log3-\gamma-\eta_0\log2\ge1$, and $\delta\in(0,\frac12)$ with $-\gamma-\kappa_\tau\log\delta-\eta_0\log\frac32\ge1$.  The rational function $\cJ$ has poles at $0$, $1$ and $\infty$, so $\{\mu\in\mathbb C\smallsetminus\{0,1\}:|\cJ(\mu)|\le A_0\}$ is closed and bounded in $\mathbb C$, and
\[
K_0=\Bigl\{\mu\in\mathbb C\smallsetminus\{0,1\}:\ \delta\le|\cJ(\mu)|\le A_0,\ |\cJ(\mu)-1|\ge\tfrac12\Bigr\}
\]
is a compact subset of $\Omega\smallsetminus Z$.  Let $m_0=\min_{K_0}R>0$ ($m_0=1$ if $K_0=\emptyset$).  Now choose $\eta\in(0,\eta_0]$ with $\eta\log(A_0+1)\le m_0/2$, and put $\varepsilon=\min(1,\eta\log2,m_0/2)$.  We claim that
\begin{equation}\label{eq:Rgap}
R(\mu)-\eta\log|\cJ(\mu)-1|\ \ge\ \varepsilon\qquad(\mu\in\Omega\smallsetminus Z).
\end{equation}
If $|\cJ(\mu)|\ge A_0$, then $|\cJ(\mu)-1|\le2|\cJ(\mu)|$, and by~\eqref{eq:Rbounds} the left side is at least $(\frac16-\kappa_\tau-\eta)\log|\cJ(\mu)|-\log3-\gamma-\eta\log2\ge\eta_0\log A_0-\log3-\gamma-\eta_0\log2\ge1$.  If $|\cJ(\mu)|\le\delta$, then $|\cJ(\mu)-1|<\frac32$, and by~\eqref{eq:Rbounds} the left side is at least $-\gamma-\kappa_\tau\log\delta-\eta_0\log\frac32\ge1$.  If $|\cJ(\mu)-1|\le\frac12$, then, as $R\ge0$, the left side is at least $\eta\log2$.  In the remaining case $\mu\in K_0$, $R(\mu)\ge m_0$ and $|\cJ(\mu)-1|\le A_0+1$, so the left side is at least $m_0-\eta\log(A_0+1)\ge m_0/2$.  This proves~\eqref{eq:Rgap}.

At a finite place and for $x\in K^\times$ with $x\ne1$, $\frac16\log^+|x|_v-\kappa_\tau\log|x|_v-\eta\log|x-1|_v\ge0$: if $|x|_v>1$, then $|x-1|_v\le|x|_v$ and the left side is at least $(\frac16-\kappa_\tau-\eta)\log|x|_v\ge0$; if $|x|_v\le1$, then $|x-1|_v\le1$ and each of the three terms is non-negative.  Now let $\lambda\ne0,1$ be algebraic with $\cJ(\lambda)\ne0,1$, and $K=\mathbb Q(\lambda)$.  By the product formula for $\cJ(\lambda)$ and for $\cJ(\lambda)-1$, both in $K^\times$, and Lemma~\ref{lem:locterms},
\[
\begin{aligned}
\hat h_4(\lambda)-\log\frac32-\gamma={}&\sum_{v\mid\infty}n_v\bigl[R(\sigma_v\lambda)-\eta\log|\cJ(\lambda)-1|_v\bigr]\\
&+\sum_{v\nmid\infty}n_v\Bigl[\frac16\log^+|\cJ(\lambda)|_v-\kappa_\tau\log|\cJ(\lambda)|_v-\eta\log|\cJ(\lambda)-1|_v\Bigr],
\end{aligned}
\]
and by~\eqref{eq:Rgap} and the finite-place inequality this is at least $\varepsilon\sum_{v\mid\infty}n_v=\varepsilon$.  The number $m_0$ is the minimum of a continuous function on a compact set, which the argument does not compute; so the proof gives no value of $\varepsilon$.
\end{proof}

\begin{remark}[Values, the extremal orbit, and Zagier's theorem]\label{rem:second}
(i) Interval arithmetic gives $\tau=1.52470257992985\ldots$, $\gamma=0.02058398238692\ldots$, $\log\frac32+\gamma=0.42604909049509\ldots$ and $\kappa_\tau=0.0116355738\ldots$; an ancillary script, \texttt{second\_minimum\_interval.py} (Python~3 with mpmath), encloses these numbers in intervals.  These digits are computer-assisted.  The proof of Theorem~\ref{thm:second} uses only $1<\tau<2$, $\gamma>0$ and $0<\kappa_\tau<\frac16$, which Lemma~\ref{lem:support} proves.

(ii) By the proof of Theorem~\ref{thm:second}(2), the roots of~\eqref{eq:sextic} are the six points of $\mathfrak S\mu_0$: four of them, $\mu_0$, $\bar\mu_0$, $1-\mu_0$ and $1-\bar\mu_0$, have $\{|\lambda|,|1-\lambda|\}=\{1,\tau\}$, and two, $1/(1-\mu_0)$ and $1/(1-\bar\mu_0)$, have $|\lambda|=|1-\lambda|=\tau^{-1}$ and so lie on the line $\operatorname{Re}\lambda=\frac12$.

(iii) Put $P_\lambda=(1:-\lambda:\lambda-1)\in\mathbb P^2(\Qbar)$, a point of the line $x+y+z=0$, and let $h_1(P)=\sum_{v\mid\infty}n_v\log\|P\|_{1,v}+\sum_{v\nmid\infty}n_v\log\|P\|_{\infty,v}$ be the absolute height with the $\ell^1$-norm at the infinite places and the maximum norm at the finite places, which does not depend on the representative of $P$ by the product formula.  Then $\hat h_4(\lambda)=h_1(P_\lambda)-\log2$, since $\|P_\lambda\|_1=1+|\lambda|+|1-\lambda|$ and $\sum_{v\mid\infty}n_v=1$.  So Theorem~\ref{thm:second} concerns the least value of $h_1$ on $x+y+z=0$ outside the five points where $\hat h_4$ is not defined or equals $\log\frac32$, and it is the analogue for $h_1$ of Zagier's Theorem~$1'$~\cite[\S3B, Thm.~1$'$, p.~490]{Zagier}, which treats the Weil height, with the maximum norm at every place: there $H_{\mathbb P^2}(P)\ge\frac12\log\theta$ on $x+y+z=0$, $\theta$ the real root of $\theta^3-\theta^2-1=0$, except at the five points of height $0$, with equality exactly at the six points $(1:\alpha-1:-\alpha)$ with $\alpha^6-3\alpha^5+7\alpha^4-9\alpha^3+7\alpha^2-3\alpha+1=0$, and Zagier shows that this value is isolated~\cite[p.~490]{Zagier}.  For $P=(1:\alpha-1:-\alpha)$ the elementary symmetric functions of the coordinates are $s_1=0$, $s_2=-(\alpha^2-\alpha+1)$ and $s_3=\alpha(1-\alpha)$, so $s_2^3/s_3^2=-\cJ(\alpha)$: Zagier's exceptional points, which he describes as the intersection of the curves $s_1=0$ and $s_2^3=s_3^2$ (in his notation $\sigma_1=0$ and $\sigma_2^3=\sigma_3^2$)~\cite[p.~490]{Zagier}, are those with $\cJ(\alpha)=-1$, and those of Theorem~\ref{thm:second} are those with $\cJ(\lambda)=1$.
\end{remark}

\section{The chart law as a visibility law}
\label{sec:vis}

This section rewrites the identity
\begin{equation}\label{eq:floorid}
\capa(\ell;m)-\tfrac12\beta(m)=\sum_vn_v\Bigl[\max_{\cl(m)}F_v-F_v(c^*)\Bigr],\qquad F_v(c)=\ip c{x_v}+T_vH(c),
\end{equation}
from the proof of Theorem~\ref{thm:floor}, and connects the chart law with visibility.  Each local term of~\eqref{eq:floorid} is the minimum, over displacements and for the maximum-entropy chart law, of an integral of kernel--hull defects: of plane polygons at the infinite places~\cite{BakerC1,BakerVC}, and of unions of cosets of lattices at the finite places~\cite[\S16]{BakerVC}.  Proposition~\ref{prop:visA} is the product-formula form of these identities for arbitrary integral labels, and Proposition~\ref{prop:visB}(2) is~\eqref{eq:floorid} itself; these two are reformulations.  Proposition~\ref{prop:visB}(3) extends the equality criterion of Theorem~\ref{thm:floor} to every $m$ in the base polytope, with the active charts in place of all charts.  Theorem~\ref{thm:visC} proves, for configurations of subspaces of arbitrary rank whose weights satisfy the condition $(\mathrm{BL}_K)$ of~\S\ref{subsec:visC}, the non-negativity of the capacity, criteria for its vanishing and for the attainment of the value~$0$, and a gap.

\subsection{Kernel--hull defects at every place}
\label{subsec:khdefects}

Let $F\subset\mathbb R^2$ be a simple polygonal region with a Euclidean metric.  Its \emph{kernel} is $\{p\in F:[p,x]\subseteq F\text{ for every }x\in F\}$, the set of points that see all of $F$.  With $f$, $k$ and $c$ the areas of $F$, of its kernel and of its convex hull, its \emph{kernel--hull defect} $D(F)=f^2+kf-2kc$ is non-negative~\cite[Thm.~1.1]{BakerC1}; see also~\cite[\S4]{BakerVC}.  The ratios $f/c$, $k/c$ and $D(F)/c^2$ do not depend on the Euclidean metric, since a linear change of the metric multiplies all areas by the same factor.

Let $v$ be a finite place, $\pi$ a uniformizer of $K_v$ and $q$ the number of elements of its residue field.  Following~\cite[\S16]{BakerVC}, for a lattice $L_0\subset K_v^2$ a compact set $F\supseteq L_0$ is an \emph{$L_0$-ideal} if $u+ax\in F$ for all $u\in L_0$, $x\in F$ and $a\in\mathcal O_v$; its \emph{hull} is the smallest lattice containing $F$, and its \emph{kernel} is $\{p\in F:ap+x\in F\text{ for all }a\in\mathcal O_v,\ x\in F\}$, which is a lattice for which $F$ is again an ideal~\cite[Lemma~16.1]{BakerVC}.  With $f$, $k$ and $c$ the Haar measures of $F$, of its kernel and of its hull,
\[
\frac ck\le\Psi_{q,2}\Bigl(\frac fk\Bigr),\qquad \Psi_{q,2}(x)=\max\{q^{u+w}:u,w\in\mathbb Z_{\ge0},\ q^u+q^w\le x+1\},
\]
by~\cite[Thm.~16.3(2)]{BakerVC}.  We call $\delta(F)=\log_q\bigl(\Psi_{q,2}(f/k)/(c/k)\bigr)\ge0$ the \emph{kernel--hull defect} of $F$.

For real $A,B>1$, and for a finite place $v$ and integers $a,b\ge1$, put
\[
\begin{aligned}
F_{A,B}&=\{(x,y)\in\mathbb R^2:A|x|+|y|\le1\}\cup\{(x,y)\in\mathbb R^2:|x|+B|y|\le1\},\\
F_{a,b}&=(L_{a,b}+\mathcal O_ve_1)\cup(L_{a,b}+\mathcal O_ve_2)\subset K_v^2,
\end{aligned}
\]
with $L_{a,b}=\pi^a\mathcal O_v\oplus\pi^b\mathcal O_v$.  Both are instances of one deletion rule.  On $\mathbb R^I$ or $K_v^I$ put $N(z)=\sum_i|z_i|$ or $N(z)=\max_i|z_i|_v$, write $\oplus$ for $+$ or $\max$, and for weights $w_i>0$ let the kernel body be $\{z:N(z)\oplus w_i|z_i|\le1\text{ for all }i\}$ and the region be the union over $i$ of the sets $\{z:N(z)\le1,\ N(z)\oplus w_j|z_j|\le1\text{ for all }j\ne i\}$, each of which deletes one of the restrictions of the kernel body.  For $I=\{1,2\}$ the region is $F_{A,B}$ with $w=(A-1,B-1)$ at an infinite place, and $F_{a,b}$ with $w=(|\pi|_v^{-a},|\pi|_v^{-b})$ at a finite place, the kernel body being $\{A|x|+|y|\le1,\ |x|+B|y|\le1\}$, respectively $L_{a,b}$; and the region for a larger $I$ meets each coordinate plane in the region for that pair, since the restrictions for the other coordinates hold there automatically.

\begin{lemma}[Two deletion regions]\label{lem:deletion}
\begin{enumerate}[label=(\alph*)]
\item $F_{A,B}$ is a simple polygonal region with kernel $\{A|x|+|y|\le1,\ |x|+B|y|\le1\}$ and convex hull $\{|x|+|y|\le1\}$.  In the coordinate metric
\[
\frac fc=\frac{A+B-2}{AB-1},\qquad\frac kc=\frac{2AB-A-B}{AB(AB-1)},\qquad\frac{D(F_{A,B})}{c^2}=\frac{(A-B)^2}{AB(AB-1)} .
\]
\item $F_{a,b}$ is an $L_{a,b}$-ideal with kernel $L_{a,b}$ and hull $\mathcal O_v^2$; $f/k=q^a+q^b-1$, $c/k=q^{a+b}$, and $\delta(F_{a,b})=(|a-b|-2)_+$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $R_1=\{A|x|+|y|\le1\}$ and $R_2=\{|x|+B|y|\le1\}$, two convex polygons containing $K_0=R_1\cap R_2$, which contains a neighbourhood of $0$.  For $p\in K_0$ and $x\in R_i$ the segment $[p,x]$ lies in $R_i$, so $K_0$ lies in the kernel; and $F=R_1\cup R_2$ is the set $\{\rho\le\max(\rho_1(\theta),\rho_2(\theta))\}$ in polar coordinates about $0$, with $\rho_i$ the radial functions of the $R_i$, so its boundary is a simple closed polygon of eight edges.  Let $z\in F\smallsetminus K_0$, say $z\in R_2\smallsetminus R_1$ (the other case is symmetric), so $A|z_1|+|z_2|>1$.  Let $e=(0,\epsilon)$ with $\epsilon=\pm1$ of the sign of $z_2$ (either sign if $z_2=0$); then $e\in R_1\subseteq F$.  For $0<s\le1$ the point $z_s=(1-s)e+sz$ has $|z_{s,1}|=s|z_1|$ and $|z_{s,2}|=1-s+s|z_2|$, so $A|z_{s,1}|+|z_{s,2}|=1+s(A|z_1|+|z_2|-1)>1$ and $z_s\notin R_1$; and $|z_{s,1}|+B|z_{s,2}|\to B>1$ as $s\to0$, so $z_s\notin R_2$ for small $s>0$.  So $[z,e]\not\subseteq F$, and the kernel is $K_0$.  As $A,B>1$, $F$ lies in $C=\{|x|+|y|\le1\}$, and it contains the vertices $(\pm1,0)\in R_2$ and $(0,\pm1)\in R_1$ of $C$; so $C$ is the convex hull.  Now $c=2$, the areas of $R_1$ and $R_2$ are $2/A$ and $2/B$, and in each quadrant $K_0$ is the quadrilateral with vertices $0$, $(1/A,0)$, $M$ and $(0,1/B)$, where $M=\bigl(\frac{B-1}{AB-1},\frac{A-1}{AB-1}\bigr)$ is the intersection of the lines $Ax+y=1$ and $x+By=1$; its area is $\frac12(M_y/A+M_x/B)$.  So $k=2(M_y/A+M_x/B)=\frac{2(2AB-A-B)}{AB(AB-1)}$ and $f=\frac2A+\frac2B-k$, which give $k/c$ and $f/c$.  With $s=A+B$ and $P=AB$, so that $f/c=\frac{s-2}{P-1}$ and $k/c=\frac{2P-s}{P(P-1)}$,
\[
P(P-1)^2\Bigl[\Bigl(\frac fc\Bigr)^2+\frac kc\cdot\frac fc-2\frac kc\Bigr]=P(s-2)^2+(2P-s)(s-2)-2(2P-s)(P-1)=(P-1)(s^2-4P),
\]
and $s^2-4P=(A-B)^2$.

(b) For $u\in L_{a,b}$, $x=x_0+\alpha e_1$ with $x_0\in L_{a,b}$, $\alpha\in\mathcal O_v$, and $a'\in\mathcal O_v$, $u+a'x=(u+a'x_0)+a'\alpha e_1\in L_{a,b}+\mathcal O_ve_1$, and likewise for $e_2$; $F_{a,b}$ is a finite union of cosets of the compact group $L_{a,b}$; so $F_{a,b}$ is an $L_{a,b}$-ideal.  A lattice containing $F_{a,b}$ contains $e_1$ and $e_2$, and $\mathcal O_v^2\supseteq F_{a,b}$, so the hull is $\mathcal O_v^2$.  In $\mathcal O_v^2/L_{a,b}=\mathcal O_v/\pi^a\oplus\mathcal O_v/\pi^b$ the image of $F_{a,b}$ is the union of the two axes, with $q^a$ and $q^b$ elements and meeting only in $0$; so $f/k=q^a+q^b-1$ and $c/k=q^{a+b}$~\cite[Lemma~16.1(iv)]{BakerVC}, once we know that the kernel is $L_{a,b}$.  It contains $L_{a,b}$.  If $p\in F_{a,b}\smallsetminus L_{a,b}$, its class is a non-zero point of one axis, say of $\mathcal O_v\bar e_1$; since $b\ge1$, $\bar e_2\ne0$ and the class of $p+e_2$ has two non-zero coordinates, so $p+e_2\notin F_{a,b}$ although $e_2\in F_{a,b}$, and $p$ is not in the kernel.  For $\delta$, assume $a\ge b$.  For a fixed sum $S=u+w$, replacing $(u,w)$ with $u-w\ge2$ by $(u-1,w+1)$ lowers $q^u+q^w$ by $(q-1)(q^{u-1}-q^w)>0$, so the least value of $q^u+q^w$ is attained at the balanced pair, and it is $2q^{S/2}$ or $q^{(S+1)/2}+q^{(S-1)/2}$, which strictly increases with $S$.  If $a-b\in\{0,1\}$, the pair $(a,b)$ is balanced, so the largest admissible $S$ is $a+b$, $\Psi_{q,2}(f/k)=q^{a+b}$ and $\delta=0$.  If $a-b\ge2$, the pair $(a-1,a-1)$ costs $2q^{a-1}\le q^a<q^a+q^b$, while $S=2a-1$ costs at least $q^a+q^{a-1}>q^a+q^b$; so the largest admissible $S$ is $2a-2$, and $\delta=2a-2-(a+b)=a-b-2$.
\end{proof}

For a finite set $I$, a probability vector $p$ on $I$ with all $p_i>0$, $y\in\mathbb R^I$ and $\rho>0$, put
\[
\Dv_\infty(p,y)=\frac1\rho\log\sum_ip_ie^{\rho y_i}-\sum_ip_iy_i,\qquad \Dv_{\mathrm f}(p,y)=\max_iy_i-\sum_ip_iy_i,
\]
and for a place $v$ write $\Dv_v=\Dv_\infty$ (with the given $\rho$) if $v$ is infinite and $\Dv_v=\Dv_{\mathrm f}$ if $v$ is finite.  Both are non-negative, and vanish if and only if $y$ is constant: for $\Dv_\infty$ by the strict convexity of the exponential and $p_i>0$, and for $\Dv_{\mathrm f}$ because every $p_i>0$.

\begin{proposition}[Visibility traces]\label{prop:trace}
Let $I$, $p$, $y$ and $\rho$ be as above, with $|I|\ge2$.
\begin{enumerate}[label=(\alph*)]
\item Put $r_i=e^{\rho y_i}/\sum_jp_je^{\rho y_j}$, so that $\sum_ip_ir_i=1$.  For $t>0$ give $\mathbb R^I$ the Euclidean metric with Gram matrix $G_t=\frac12\bigl(\mathbf 1\mathbf 1^{\mathsf T}+\operatorname{diag}(r_i/t)\bigr)$, and for $i\ne j$ let $F_{ij}(t)$ be the region $F_{A,B}$, $A=1+r_i/t$, $B=1+r_j/t$, in the coordinate plane of $i,j$ with the metric induced by $G_t$.  Then
\[
D(F_{ij}(t))=\frac{(r_i-r_j)^2}{(t+r_i)(t+r_j)}\qquad\text{and}\qquad \Dv_\infty(p,y)=\frac1\rho\int_0^\infty\sum_{i<j}p_ip_j\,D(F_{ij}(t))\,\frac{dt}{1+t} .
\]
\item Let $v$ be finite, $s_v=-\log|\pi|_v$ and $h_i=y_i/s_v$.  For $\min_ih_i<z<\max_ih_i$ let $S_z=\{i:h_i\ge z\}$, $P_z=\sum_{i\in S_z}p_i$, $a_i(z)=1+3\cdot\mathbf 1[i\in S_z]$, and $F_{ij}(z)=F_{a_i(z),a_j(z)}\subset K_v^2$ for $i\ne j$.  Then $\delta(F_{ij}(z))=1$ if exactly one of $i,j$ lies in $S_z$ and $\delta(F_{ij}(z))=0$ otherwise, $0<P_z<1$, and
\[
\Dv_{\mathrm f}(p,y)=s_v\int_{\min h}^{\max h}\frac1{P_z}\sum_{i<j}p_ip_j\,\delta(F_{ij}(z))\,dz .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The restriction of $G_t$ to the plane of $i,j$ is $\frac12\bigl(\begin{smallmatrix}A&1\\1&B\end{smallmatrix}\bigr)$, of determinant $\frac14(AB-1)$, so the hull of $F_{ij}(t)$, of coordinate area $2$, has area $c$ with $c^2=AB-1$.  By Lemma~\ref{lem:deletion}(a), $D(F_{ij}(t))=c^2(A-B)^2/(AB(AB-1))=(A-B)^2/(AB)$, which is the stated value.  Since
\[
\frac{(r_i-r_j)^2}{(t+r_i)(t+r_j)}=\frac{t+r_i}{t+r_j}+\frac{t+r_j}{t+r_i}-2 ,
\]
we get $\sum_{i<j}p_ip_jD(F_{ij}(t))=\sum_{i,j}p_ip_j\bigl(\frac{t+r_i}{t+r_j}-1\bigr)=(1+t)\sum_jp_j/(t+r_j)-1$, using $\sum_ip_i(t+r_i)=1+t$.  So the integrand is $\sum_jp_j\bigl(\frac1{t+r_j}-\frac1{t+1}\bigr)$, which is bounded near $0$ and $O(t^{-2})$ at infinity, and $\int_0^\infty\bigl(\frac1{t+r}-\frac1{t+1}\bigr)dt=-\log r$.  The integral is therefore $-\sum_jp_j\log r_j=\log\sum_jp_je^{\rho y_j}-\rho\sum_jp_jy_j$.

(b) The depths $a_i(z),a_j(z)$ lie in $\{1,4\}$ and differ, by $3$, exactly when one of $i,j$ lies in $S_z$; so the first statement is Lemma~\ref{lem:deletion}(b).  For $\min h<z<\max h$, $S_z$ contains every index with $h_i=\max h$ and no index with $h_i=\min h$, so $0<P_z<1$.  Hence $\sum_{i<j}p_ip_j\delta(F_{ij}(z))=P_z(1-P_z)$, the integrand is $1-P_z=\sum_ip_i\mathbf 1[h_i<z]$, and $\int_{\min h}^{\max h}\mathbf 1[h_i<z]\,dz=\max h-h_i$.  Multiplying by $s_v$ gives $\max_iy_i-\sum_ip_iy_i$.
\end{proof}

At an infinite place all the regions $F_{ij}(t)$ of Proposition~\ref{prop:trace}(a) lie in the coordinate planes of the one Euclidean space $(\mathbb R^I,G_t)$, and they are the sections of the deletion region on $\mathbb R^I$ with weights $w_i=r_i/t$; at a finite place the $F_{ij}(z)$ are the sections of the deletion region on $K_v^I$ with the depths $a_i(z)$.  At a finite place the depths $1$ and $4$ are a normalization: by Lemma~\ref{lem:deletion}(b) any two depths that differ by $3$ give $\delta=1$, and (b) is the layer-cake formula for $\max_iy_i-\sum_ip_iy_i$ written with these defects.

\subsection{The product formula}
\label{subsec:visA}

Let $I$ be a finite set, $u_i\in\mathbb Z^r$ for $i\in I$, $b_i\in K^\times$, and let $m$ lie in the relative interior of $\operatorname{conv}\{u_i:i\in I\}$; for a point $m$ of the convex hull that is not in its relative interior one replaces $I$ by the set of $i$ for which $u_i$ lies in the smallest face of the hull containing $m$.  Put
\[
\cl_u(m)=\Bigl\{c\in\mathbb R_{\ge0}^I:\sum_ic_i=1,\ \sum_ic_iu_i=m\Bigr\},
\]
and let $p\in\cl_u(m)$ have all $p_i>0$; such $p$ exist, since a point of the relative interior of the convex hull of finitely many points is a combination of all of them with positive coefficients (if $\bar u$ is their average, then $(m-\epsilon\bar u)/(1-\epsilon)$ lies in the hull for small $\epsilon>0$, and adding $\epsilon\bar u$ to a representation of it gives one with all coefficients at least $\epsilon/|I|$).  Write $x_v=(\log|b_i|_v)_{i\in I}$, $U^{\mathsf T}a=(\ip{u_i}a)_{i\in I}$ for $a\in\mathbb R^r$, $\KL(c\|p)=\sum_ic_i\log(c_i/p_i)$, and $T_v=1/\rho$ at the infinite places and $T_v=0$ at the finite places.  The \emph{visibility height} is
\[
\cV_{\rho,p}(b;u)=\inf_{(a_v)}\sum_vn_v\Dv_v\bigl(p,x_v+U^{\mathsf T}a_v\bigr),
\]
the infimum over the families $(a_v)_v$ of vectors $a_v\in\mathbb R^r$ with $a_v=0$ for all but finitely many $v$; the sum is finite, since $x_v=0$ at all but finitely many places.  By Proposition~\ref{prop:trace}, each term is an integral of kernel--hull defects.  Let
\[
\mathcal R=\Bigl\{k\in\mathbb Z^I:\sum_ik_i=0,\ \sum_ik_iu_i=0\Bigr\},\qquad b^k=\prod_ib_i^{k_i}.
\]

\begin{proposition}[Product formula]\label{prop:visA}
\begin{enumerate}[label=(\arabic*)]
\item For every place $v$, the infimum of $\Dv_v(p,x_v+U^{\mathsf T}a)$ over $a\in\mathbb R^r$ is attained, and
\[
\min_{a\in\mathbb R^r}\Dv_v\bigl(p,x_v+U^{\mathsf T}a\bigr)=\max_{c\in\cl_u(m)}\bigl[\ip{c-p}{x_v}-T_v\KL(c\|p)\bigr]\ \ge0 ,
\]
with value $0$ when $x_v=0$.  Hence the infimum defining $\cV_{\rho,p}(b;u)$ is attained, and
\[
\cV_{\rho,p}(b;u)=\sum_vn_v\max_{c\in\cl_u(m)}\bigl[\ip{c-p}{x_v}-T_v\KL(c\|p)\bigr]\ \ge0 .
\]
\item $\cV_{\rho,p}(b;u)$ does not depend on the number field $K$ containing the $b_i$, and it is unchanged when every $b_i$ is replaced by $\alpha b_it^{u_i}$, with $\alpha\in\Qbar^\times$, $t\in(\Qbar^\times)^r$ and $t^{u_i}=\prod_jt_j^{u_{ij}}$.
\item $\cV_{\rho,p}(b;u)=0$ if and only if $b^k$ is a root of unity for every $k\in\mathcal R$, and if and only if there are $N\ge1$, $\alpha\in\Qbar^\times$ and $t\in(\Qbar^\times)^r$ with $b_i^N=\alpha t^{u_i}$ for all $i$.
\end{enumerate}
\end{proposition}

So the product formula is the Gibbs variational principle at the infinite places, linear programming duality at the finite places, and the product formula $\sum_vn_v\ip p{x_v}=0$; the visibility content is Proposition~\ref{prop:trace}.

\begin{proof}
(1) \emph{Infinite places.}  Let $y\in\mathbb R^I$, $Z=\sum_ip_ie^{\rho y_i}$ and $\lambda_i=p_ie^{\rho y_i}/Z$.  For every probability vector $c$ on $I$, $\KL(c\|\lambda)=\KL(c\|p)+\log Z-\rho\ip cy$, and $\KL(c\|\lambda)\ge0$ with equality only for $c=\lambda$ (by $\log x\le x-1$); so
\begin{equation}\label{eq:gibbs}
\frac1\rho\log Z\ \ge\ \ip cy-\frac1\rho\KL(c\|p),\qquad\text{with equality if and only if }c=\lambda .
\end{equation}
For $c\in\cl_u(m)$ and $y=x_v+U^{\mathsf T}a$ we have $\ip{c-p}{U^{\mathsf T}a}=\ip{\sum_i(c_i-p_i)u_i}a=0$, so~\eqref{eq:gibbs} gives $\Dv_\infty(p,x_v+U^{\mathsf T}a)\ge\ip{c-p}{x_v}-\frac1\rho\KL(c\|p)$, and the infimum over $a$ is at least the maximum over $c$.  For the converse, let $N_0$ be the space of $a$ for which $\ip{u_i}a$ does not depend on $i$, and $E$ a complement of $N_0$ in $\mathbb R^r$.  Adding a constant to $y$ does not change $\Dv_\infty(p,y)$, so the infimum over $\mathbb R^r$ equals the infimum over $E$.  For $a\in E\smallsetminus\{0\}$ the numbers $\ip{u_i}a$ are not all equal, and $\ip ma=\sum_ip_i\ip{u_i}a$ with all $p_i>0$, so $\varphi(a)=\max_i\ip{u_i}a-\ip ma>0$; as $\varphi$ is continuous and positively homogeneous, $\varphi(a)\ge\kappa_0\|a\|$ on $E$ for some $\kappa_0>0$.  Since $\frac1\rho\log Z\ge\max_iy_i+\frac1\rho\log\min_ip_i$,
\[
\Dv_\infty(p,x_v+U^{\mathsf T}a)\ge\min_ix_{v,i}-\ip p{x_v}+\tfrac1\rho\log\min_ip_i+\kappa_0\|a\| ,
\]
so the continuous function $a\mapsto\Dv_\infty(p,x_v+U^{\mathsf T}a)$ attains its infimum on $E$, at some $a^*$.  There its gradient $\sum_i\lambda_iu_i-m$ vanishes, with $\lambda$ formed from $y^*=x_v+U^{\mathsf T}a^*$; so $\lambda\in\cl_u(m)$, and equality in~\eqref{eq:gibbs} for $c=\lambda$ gives $\Dv_\infty(p,y^*)=\ip{\lambda-p}{x_v}-\frac1\rho\KL(\lambda\|p)$, which is at most the maximum.

\emph{Finite places.}  Here $\Dv_{\mathrm f}(p,x_v+U^{\mathsf T}a)=\max_i(x_{v,i}+\ip{u_i}a)-\ip ma-\ip p{x_v}$.  The infimum over $a$ of the first two terms is the value of the linear programme $\min\{s-\ip ma:\ s\ge x_{v,i}+\ip{u_i}a\ \forall i\}$ in the variables $(s,a)\in\mathbb R\times\mathbb R^r$, whose dual is $\max\{\ip c{x_v}:c\in\cl_u(m)\}$.  Both programmes are feasible ($p$ is dual feasible), so both have optimal solutions with the same value, by the duality theorem of linear programming.  This gives the identity, with $T_v=0$.

If $x_v=0$, the maximum is $0$, attained at $c=p$, and $a=0$ attains it, since $\Dv_v(p,0)=0$.  Every maximum is non-negative, by $c=p$.  Choosing a minimizing $a_v$ at each of the finitely many places with $x_v\ne0$ and $a_v=0$ elsewhere gives a family attaining the infimum defining $\cV_{\rho,p}(b;u)$, whose value is therefore the sum of the local minima.

(2) If $K\subseteq K'$ and $w$ is a place of $K'$ above $v$, then $x_w=x_v$, $T_w=T_v$ and $\sum_{w\mid v}n_w=n_v$; so the right side of~(1) does not change.  For $\alpha$ and $t$ in a number field $K'\supseteq K$, the substitution adds to $x_w$ the vector $\bigl(\log|\alpha|_w+\sum_ju_{ij}\log|t_j|_w\bigr)_i$, a constant plus a vector of the form $U^{\mathsf T}a$, and $\ip{c-p}{\cdot}$ vanishes on such vectors for $c\in\cl_u(m)$.

(3) By~(1), $\cV=0$ if and only if every local minimum is $0$, and, the minima being attained and $\Dv_v(p,y)$ vanishing exactly for constant $y$, if and only if for every $v$ there is $a$ with $x_v+U^{\mathsf T}a$ constant, that is, $x_v$ lies in the span $A_u$ of $\mathbf 1$ and the vectors $(u_{ij})_{i\in I}$, $1\le j\le r$.  The orthogonal complement of $A_u$ in $\mathbb R^I$ is the space of real solutions of the integral linear equations defining $\mathcal R$, which is spanned by $\mathcal R$.  So $\cV=0$ if and only if $\ip k{x_v}=\log|b^k|_v=0$ for all $v$ and all $k\in\mathcal R$.  An element of $K^\times$ with $|x|_v=1$ at every place is a root of unity, as in the proof of Theorem~\ref{thm:floor} (Kronecker~\cite[Satz~I, p.~173]{Kronecker}); conversely roots of unity have $|x|_v=1$ everywhere.  This is the first equivalence.  For the second, if $b_i^N=\alpha t^{u_i}$ then $b^{Nk}=\alpha^{\sum k_i}t^{\sum k_iu_i}=1$ for $k\in\mathcal R$.  Conversely suppose every $b^k$, $k\in\mathcal R$, is a root of unity.  The homomorphism $\chi:\mathbb Z^I\to\Qbar^\times/\mu_\infty$, $k\mapsto b^k$, vanishes on $\mathcal R$, which is the kernel of $\psi:\mathbb Z^I\to\mathbb Z^{1+r}$, $k\mapsto(\sum_ik_i,\sum_ik_iu_i)$; so $\chi$ factors through $\psi(\mathbb Z^I)$.  The group $\Qbar^\times/\mu_\infty$ is divisible, since $\Qbar$ contains all roots, so the factored map extends to $\mathbb Z^{1+r}$; let $\alpha,t_1,\dots,t_r\in\Qbar^\times$ represent the images of the basis vectors.  Then $b_i\equiv\alpha t^{u_i}$ modulo $\mu_\infty$ for every $i$ (take $k$ the $i$-th basis vector), and a common order $N$ of the roots of unity $b_i/(\alpha t^{u_i})$ gives $b_i^N=\alpha^N(t^N)^{u_i}$.
\end{proof}

\subsection{The excess over the entropy floor}
\label{subsec:visB}

Return to lines $\ell_i=Kz_i$ spanning $V=K^n$, with $m_i>0$ and $m$ in the base polytope $\operatorname{conv}\{\mathbf 1_B:B\in\ch\}$.  Let $\mathcal F_m$ be the smallest face of the base polytope containing $m$, and call a chart $B$ \emph{active} if $\mathbf 1_B\in\mathcal F_m$; let $\ch_m$ be the set of active charts.  If $m$ lies in the relative interior of the base polytope, every chart is active.  Every chart law is supported on $\ch_m$: if $c\in\cl(m)$, a linear functional exposing $\mathcal F_m$ takes its maximum value $\omega_0$ on the base polytope at $m=\sum_Bc_B\mathbf 1_B$, hence at every $\mathbf 1_B$ with $c_B>0$.  The vertices of $\mathcal F_m$ are the $\mathbf 1_B$ with $B\in\ch_m$, and $m$ lies in the relative interior of $\mathcal F_m$; so the setting of~\S\ref{subsec:visA} applies to $I=\ch_m$, $u_B=\mathbf 1_B\in\mathbb Z^M$, $b_B=d_B$, with $\cl_u(m)=\cl(m)$.

\begin{proposition}[The excess over the floor]\label{prop:visB}
Let $c^*$ be the maximum-entropy chart law of~\S\ref{sec:floor}.
\begin{enumerate}[label=(\arabic*)]
\item $c^*_B>0$ for every $B\in\ch_m$, there are $\lambda_0\in\mathbb R$ and $\theta\in\mathbb R^M$ with $\log c^*_B=\lambda_0+\sum_{i\in B}\theta_i$ for $B\in\ch_m$, and $\KL(c\|c^*)=H(c^*)-H(c)$ for every $c\in\cl(m)$.
\item $\capa(\ell;m)-\frac12\beta(m)=\cV_{2,c^*}(d;\mathbf 1)$, where $\cV_{2,c^*}(d;\mathbf 1)$ is the visibility height of~\S\ref{subsec:visA} for $I=\ch_m$, $u_B=\mathbf 1_B$, $b_B=d_B$, $p=c^*$ and $\rho=2$; and the local terms of the two sides agree: for every place $v$,
\[
\max_{\cl(m)}F_v-F_v(c^*)=\min_{a\in\mathbb R^M}\Dv_v\bigl(c^*,x_v+U^{\mathsf T}a\bigr),\qquad (U^{\mathsf T}a)_B=\sum_{i\in B}a_i ,
\]
an integral of kernel--hull defects by Proposition~\ref{prop:trace}.  In particular
\[
\capa(\ell;m)=\tfrac12\beta(m)+\min_{(a_v)}\sum_vn_v\Dv_v\bigl(c^*,x_v+U^{\mathsf T}a_v\bigr).
\]
\item $\capa(\ell;m)=\frac12\beta(m)$ if and only if every torus-invariant monomial $\prod_{B\in\ch_m}d_B^{k_B}$ of active charts, $k\in\mathbb Z^{\ch_m}$ with $\sum_Bk_B\mathbf 1_B=0$, is a root of unity.
\end{enumerate}
\end{proposition}

For $m$ in the relative interior of the base polytope, (3) is the equality criterion of Theorem~\ref{thm:floor}; the remark after Theorem~\ref{thm:floor} shows that for $m$ on the boundary the monomials of all charts may not be used.

\begin{proof}
(1) By~\S\ref{subsec:visA} there is $c^\circ\in\cl(m)$ with $c^\circ_B>0$ for all $B\in\ch_m$.  If $c^*_B=0$ for some $B\in\ch_m$, the derivative of $H$ along $c^*+s(c^\circ-c^*)$ at $s=0^+$ would be $+\infty$, as in the proof of Theorem~\ref{thm:floor}; so $c^*$ is positive on $\ch_m$, and it lies in the relative interior of $\cl(m)$, whose affine span is $c^*+\mathcal K$, with $\mathcal K=\{k\in\mathbb R^{\ch_m}:\sum_Bk_B=0,\ \sum_Bk_B\mathbf 1_B=0\}$.  At the maximum $c^*$ the gradient $(-\log c^*_B-1)_B$ of $H$ is orthogonal to $\mathcal K$, and the orthogonal complement of $\mathcal K$ is spanned by the all-ones vector and the vectors $(\mathbf 1[i\in B])_B$, $1\le i\le M$; this gives $\lambda_0$ and $\theta$.  Then for $c\in\cl(m)$, $\sum_Bc_B\log c^*_B=\lambda_0+\sum_i\theta_im_i$ does not depend on $c$, so it equals $\sum_Bc^*_B\log c^*_B=-H(c^*)$, and $\KL(c\|c^*)=-H(c)+H(c^*)$.

(2) By Proposition~\ref{prop:visA}(1) with $\rho=2$, the local minimum at $v$ is $\max_{c\in\cl(m)}[\ip{c-c^*}{x_v}-T_v\KL(c\|c^*)]$, with $T_v=\frac12$ at the infinite and $0$ at the finite places, and by~(1) this is $\max_{\cl(m)}F_v-F_v(c^*)$.  Summing, Proposition~\ref{prop:visA}(1) and~\eqref{eq:floorid} give the first and the last displayed identities.

(3) By~(2) and Proposition~\ref{prop:visA}(3), $\capa=\frac12\beta$ if and only if $d^k$ is a root of unity for every $k\in\mathbb Z^{\ch_m}$ with $\sum_Bk_B=0$ and $\sum_Bk_B\mathbf 1_B=0$; and the second condition implies the first, since every chart has $n$ elements.
\end{proof}

\begin{remark}[Roof functions]\label{rem:roof}
The product-formula form of Propositions~\ref{prop:visA} and~\ref{prop:visB} has the shape of the toric height formalism of Burgos Gil, Philippon and Sombra: in~\cite[\S3]{BPSminima} the local roof functions are the concave conjugates (Legendre--Fenchel duals) of the local metric functions and the global roof function is their sum over the places with the weights $n_v$, and in the proof of~\cite[Thm.~3.7]{BPSminima} a centring term cancels by the product formula, as $\sum_vn_v\ip p{x_v}$ does here.  The orbit closure of $t\mapsto(b_it^{u_i})_i$ is a translate of a subtorus as in~\cite[Setting~5.6]{BPSminima}; weighted $L^\rho$ metrics, which for $\rho=2$ are the weighted Fubini--Study metrics, are treated in~\cite[\S5.2 and Example~5.3]{BPSminima}; and for the metric induced by the canonical metric of the ambient projective space the local roof function of such a translate is the function parametrizing the upper envelope of the convex hull of the points $(u_i,\log|b_i|_v)$~\cite[Prop.~5.12]{BPSminima}, whose value at $m$ is $\max_{c\in\cl_u(m)}\ip c{x_v}$, the finite-place maximum in Proposition~\ref{prop:visA}(1) before the centring term $\ip p{x_v}$ is subtracted.  We do not claim that the archimedean terms of Proposition~\ref{prop:visA}(1) are values of roof functions in the normalization of~\cite{BPSminima}, and we do not use that formalism in the proofs.  The representation of each local term as an integral of kernel--hull defects, and the version for subspaces of arbitrary rank below, lie outside that toric setting.
\end{remark}

\subsection{Subspaces of arbitrary rank}
\label{subsec:visC}

Let $X$ be a $K$-vector space of dimension $e\ge1$.  A \emph{position} $g$ on $X$ is a family of norms $g_v$ on $X_v=X\otimes K_v$, Euclidean or Hermitian at the infinite places and ultrametric at the finite places, such that at all but finitely many places $g_v$ is the maximum norm in a $K$-basis of $X$; since two $K$-bases differ by a matrix in $\GL_e(\mathcal O_v)$ at all but finitely many $v$, the basis does not matter, and for $X=K^n$ this is the notion of \S\ref{subsec:positions}.  A position on $X$ induces positions on the subspaces of $X$, by restriction, and on its quotients, by the quotient norms, and so on all subquotients; at the places where $g_v$ is the maximum norm in a $K$-basis adapted to a subspace $X'$, the restriction and the quotient norm are the maximum norms in the induced bases.  For a subquotient $Y$ we write $\Delta_g(Y)=\sum_vn_v\log\|\omega_Y\|_v$, with $\omega_Y$ the wedge of a $K$-basis of $Y$ and the determinant norms of the induced norms; it does not depend on the basis, by the product formula.  If $X'\subseteq Y$ is a subspace, a basis of $X'$ is extended to a basis of $Y$, and $\omega_{Y/X'}$ is the wedge of the images of the added vectors, then
\begin{equation}\label{eq:quotientnorm}
\|\omega_Y\|_v=\|\omega_{X'}\|_v\,\|\omega_{Y/X'}\|_v\quad\text{at every place, and hence}\quad\Delta_g(Y)=\Delta_g(X')+\Delta_g(Y/X') .
\end{equation}
At an infinite place, replacing the added vectors by their components orthogonal to $X'_v$ does not change the left side, and these components have the quotient norms; at a finite place this is shown in the proof of Lemma~\ref{lem:JH}(1), using an orthogonal basis of $Y_v$ that extends one of $X'_v$ (Lemma~\ref{lem:orthDV}(a)).

\begin{lemma}[Spectral visibility height]\label{lem:spectral}
Let $v$ be a place and $T:E\to E'$ a linear isomorphism of $K_v$-vector spaces of dimension $b\ge1$, both with Euclidean or Hermitian norms if $v$ is infinite and both with ultrametric norms if $v$ is finite.  There is a basis $\epsilon_1,\dots,\epsilon_b$ of $E$, orthonormal if $v$ is infinite and orthogonal if $v$ is finite, such that $T\epsilon_1,\dots,T\epsilon_b$ is orthogonal in $E'$.  With $\sigma_j=\|T\epsilon_j\|/\|\epsilon_j\|$ one has $\|T\|_{\mathrm{op}}=\max_j\sigma_j$ and $\|\det T\|=\prod_j\sigma_j$, where $\|\det T\|=\|T\omega\|/\|\omega\|$ for $0\ne\omega\in\wedge^bE$ and the determinant norms, and $\|T\|_{\mathrm{HS}}^2=\sum_j\sigma_j^2$ if $v$ is infinite.  The \emph{spectral visibility height}
\[
\Dv_v(T)=\Dv_v\Bigl(\tfrac1b\mathbf 1,\ (\log\sigma_j)_{j\le b}\Bigr),\qquad\rho=2\text{ at the infinite places},
\]
is therefore $\log\frac{\|T\|_{\mathrm{HS}}}{\sqrt b}-\frac1b\log\|\det T\|$ if $v$ is infinite and $\log\|T\|_{\mathrm{op}}-\frac1b\log\|\det T\|$ if $v$ is finite.  It does not depend on the basis, it is non-negative, it vanishes exactly when all $\sigma_j$ are equal, and for $b\ge2$ it is an integral of kernel--hull defects, by Proposition~\ref{prop:trace}.
\end{lemma}

\begin{proof}
If $v$ is infinite, let $\epsilon_j$ be an orthonormal basis of eigenvectors of the positive definite operator $T^*T$ on $E$, with eigenvalues $\sigma_j^2$; then $\langle T\epsilon_j,T\epsilon_k\rangle=\langle T^*T\epsilon_j,\epsilon_k\rangle=\sigma_j^2\delta_{jk}$.  Let $v$ be finite; we argue by induction on $b$, the case $b=1$ being clear.  Every $x\ne0$ has a multiple $\pi^kx$ with $1\le\|\pi^kx\|\le|\pi|_v^{-1}$, and the set of such vectors is compact, since $K_v$ is locally compact; so the continuous function $x\mapsto\|Tx\|/\|x\|$, which is invariant under scaling, attains its supremum $\sigma_1$ at some $\epsilon_1$.  By Lemma~\ref{lem:orthDV}(a) there is an orthogonal basis of $E'$ containing $T\epsilon_1$; let $C'$ be the span of its other vectors, so that $\|\alpha T\epsilon_1+y'\|=\max(|\alpha|\|T\epsilon_1\|,\|y'\|)$ for $y'\in C'$, and let $C=T^{-1}C'$.  For $\alpha\in K_v$ and $y\in C$,
\[
\|\alpha\epsilon_1+y\|\ge\frac{\|T(\alpha\epsilon_1+y)\|}{\sigma_1}=\frac{\max(|\alpha|\|T\epsilon_1\|,\|Ty\|)}{\sigma_1}\ge|\alpha|\,\|\epsilon_1\| ,
\]
so $\|y\|\le\max(\|\alpha\epsilon_1+y\|,|\alpha|\|\epsilon_1\|)=\|\alpha\epsilon_1+y\|$, and with the ultrametric inequality $\|\alpha\epsilon_1+y\|=\max(|\alpha|\|\epsilon_1\|,\|y\|)$.  The induction hypothesis for $T|_C:C\to C'$ gives an orthogonal basis $\epsilon_2,\dots,\epsilon_b$ of $C$ with $T\epsilon_2,\dots,T\epsilon_b$ orthogonal in $C'$; then $\epsilon_1,\dots,\epsilon_b$ is orthogonal in $E$ and $T\epsilon_1,\dots,T\epsilon_b$ is orthogonal in $E'$.  In both cases $\|T\sum_j\beta_j\epsilon_j\|$ is $\max_j|\beta_j|\sigma_j\|\epsilon_j\|$, respectively $(\sum_j|\beta_j|^2\sigma_j^2)^{1/2}$, which gives $\|T\|_{\mathrm{op}}=\max_j\sigma_j$; the determinant norm of an orthogonal basis is the product of the lengths (\S\ref{subsec:positions}), which gives $\|\det T\|=\prod_j\sigma_j$; and $\|T\|_{\mathrm{HS}}^2=\sum_j\|T\epsilon_j\|^2$.  The closed forms follow from the definitions of $\Dv_\infty$ with $\rho=2$ and of $\Dv_{\mathrm f}$; they do not involve the basis.  The remaining statements are those of~\S\ref{subsec:khdefects} and Proposition~\ref{prop:trace}.
\end{proof}

\begin{lemma}[Addition maps]\label{lem:addition}
Let $g$ be a position on a $K$-vector space $X$, let $U,W\subseteq X$ be $K$-subspaces, $I=U\cap W$ and $b=\dim\bigl((U+W)/I\bigr)$.  At a place $v$ let
\[
T_v:(U/I)_v\oplus(W/I)_v\longrightarrow\bigl((U+W)/I\bigr)_v,\qquad(x,y)\mapsto x+y ,
\]
with the norms induced by $g_v$ on the three subquotients and the orthogonal direct-sum norm on the source (the orthogonal sum at an infinite place, $\max(\|x\|,\|y\|)$ at a finite place).  Choose a $K$-basis of $I$ and extend it to $K$-bases of $U$ and of $W$; their union is a basis of $U+W$.  With the wedges $\omega$ of these four bases put
\[
s_v(U,W)=\log\|\omega_U\|_v+\log\|\omega_W\|_v-\log\|\omega_I\|_v-\log\|\omega_{U+W}\|_v .
\]
Then $T_v$ is an isomorphism, $s_v(U,W)=-\log\|\det T_v\|$, which does not depend on the bases, $s_v(U,W)=b\,\Dv_v(T_v)\ge0$ if $b\ge1$ and $s_v(U,W)=0$ if $b=0$, $s_v(U,W)=0$ for all but finitely many $v$, and
\[
\Delta_g(U)+\Delta_g(W)-\Delta_g(I)-\Delta_g(U+W)=\sum_vn_vs_v(U,W)=b\sum_vn_v\Dv_v(T_v)\qquad(b\ge1).
\]
\end{lemma}

\begin{proof}
If $x+y=0$ with $x=u+I$, $y=w+I$, then $u+w\in I\subseteq U$, so $w\in U\cap W=I$ and $y=0=x$; and $\dim(U/I)+\dim(W/I)=\dim(U+W)-\dim I$.  So $T_v$ is an isomorphism.  By~\eqref{eq:quotientnorm} applied to $I\subseteq U$, $I\subseteq W$ and $I\subseteq U+W$, $s_v(U,W)=\log\|\omega_{U/I}\|+\log\|\omega_{W/I}\|-\log\|\omega_{(U+W)/I}\|$, where $\omega_{(U+W)/I}$ is the wedge of the images of the added vectors of both bases.  In the source of $T_v$ the wedge $\omega_{U/I}\wedge\omega_{W/I}$ has norm $\|\omega_{U/I}\|\,\|\omega_{W/I}\|$, because the norm is an orthogonal direct sum (at an infinite place the Gram matrix is block diagonal, and at a finite place the union of orthogonal bases of the summands is orthogonal), and $T_v$ maps it to $\omega_{(U+W)/I}$.  So $s_v(U,W)=-\log\|\det T_v\|$, which is intrinsic.  The norm of $u+I$ in $U/I$ is $\inf_{i\in I}\|u+i\|$, which is also the norm of its image in $(U+W)/I$; so $T_v$ is isometric on each summand.  At an infinite place an orthonormal basis of the source is the union of orthonormal bases of the two summands, each of whose vectors is mapped to a unit vector, so $\|T_v\|_{\mathrm{HS}}^2=b$; at a finite place $\|x+y\|\le\max(\|x\|,\|y\|)$ with equality for $y=0$, so $\|T_v\|_{\mathrm{op}}=1$ if $b\ge1$.  By Lemma~\ref{lem:spectral}, $b\Dv_v(T_v)=-\log\|\det T_v\|$ in both cases.  At all but finitely many places $g_v$ is the maximum norm in a fixed $K$-basis $\beta$ of $X$, the coordinates in $\beta$ of the chosen basis vectors are $v$-integral, and each of the four coordinate matrices has a maximal minor that is a $v$-unit, since there are finitely many such numbers in $K^\times$; at such $v$ each of the four determinant norms is $1$, by Lemma~\ref{lem:detsub} with all weights $1$, and $s_v(U,W)=0$.  Summing over the places gives the last identity, by the definition of $\Delta_g$.
\end{proof}

Let $V$ be a $K$-vector space of dimension $d\ge1$, $W_1,\dots,W_M$ non-zero $K$-subspaces of dimensions $r_i$, and $m_i>0$ with $\sum_im_ir_i=d$ and
\[
\textstyle(\mathrm{BL}_K)\qquad\sum_im_i\dim(W_i\cap U)\le\dim U\quad\text{for every $K$-subspace }U\subseteq V .
\]
A $K$-subspace $U$ is \emph{tight} if equality holds.  For a position $g$ on $V$ put
\[
J_g(W;m)=\sum_im_i\Delta_g(W_i)-\Delta_g(V),\qquad\capa(W;m)=\inf_gJ_g(W;m);
\]
for lines and $V=K^n$ these are $J_g$ and $\capa(\ell;m)$ of~\S\ref{subsec:positions}.

\begin{theorem}[Subspaces of arbitrary rank]\label{thm:visC}
Let $(V;W;m)$ be as above.
\begin{enumerate}[label=(\arabic*)]
\item There are finitely many triples $(X_\alpha,U_\alpha,Z_\alpha)$, with $X_\alpha$ a subquotient of $V$ and $U_\alpha,Z_\alpha$ $K$-subspaces of $X_\alpha$ with $\dim\bigl((U_\alpha+Z_\alpha)/(U_\alpha\cap Z_\alpha)\bigr)\ge1$, and numbers $c_\alpha>0$, all independent of $g$, such that for every position $g$ on $V$
\[
J_g(W;m)=\sum_\alpha c_\alpha\sum_vn_v\Dv_v(T_{\alpha,v}),
\]
where $T_\alpha$ is the addition map of Lemma~\ref{lem:addition} for $U_\alpha,Z_\alpha\subseteq X_\alpha$ and the position induced by $g$, and $\Dv_v$ is the spectral visibility height of Lemma~\ref{lem:spectral}.  In particular $J_g(W;m)\ge0$ and $\capa(W;m)\ge0$.
\item $\capa(W;m)=0$ if and only if there is a complete flag $0=F_0\subset F_1\subset\dots\subset F_d=V$ of tight $K$-subspaces.
\item There is a position $g$ with $J_g(W;m)=0$ if and only if there is a $K$-basis of $V$ such that every $W_i$ is spanned by a subset of it.
\item If $D\ge1$ is an integer with $Dm_i\in\mathbb Z$ for every $i$, and $\capa(W;m)>0$, then
\[
\capa(W;m)\ \ge\ \frac1{16\,D\,d^{d+7}} .
\]
\item For every integer $D\ge3$, the lines $\mathbb Qe_1$, $\mathbb Qe_2$, $\mathbb Q(e_1+e_2)$ of $\mathbb Q^2$ with the weights $1-\frac1D$, $1-\frac1D$, $\frac2D$ satisfy the hypotheses, with $Dm_i\in\mathbb Z$, and $0<\capa\le\frac{\log2}D$.  So the order $1/D$ in~(4) cannot be improved.
\end{enumerate}
\end{theorem}

By Lemma~\ref{lem:complex}(a) below, $(\mathrm{BL}_K)$ implies the same inequality for every complex subspace $U$ of $V\otimes_{K,\sigma}\mathbb C$, for every embedding $\sigma$ of $K$ in $\mathbb C$.  For lines and rational weights, $\capa\ge0$ is the bound of Rabindranath and Sawin~\cite[Thm.~3.5]{RabindranathSawin}, recalled in~\S\ref{subsec:credit}.  They also prove $\capa>0$ for stable zero-cycles~\cite[Thm.~3.6]{RabindranathSawin}, without a numerical bound: since the positive slacks have bounded denominators, a small multiple of a basis can be subtracted from a stable configuration so that it stays semistable~\cite[proof of Thm.~3.6]{RabindranathSawin}.  Step~7 uses the same device, with the weights $\bar c$ in place of a basis.  For rational $m$, write $m_i=a_i/q_0$ with integers $a_i,q_0\ge1$; then $(\mathrm{BL}_K)$ is the Hilbert--Mumford criterion for the semistability of the point $(W_i)_i$ of $\prod_i\mathrm{Gr}(r_i,V)$ under $\mathrm{SL}(V)$, for the line bundle that is $\mathcal O(a_i)$ on the Pl\"ucker embedding of the $i$-th factor: the weights of the one-parameter subgroups at this point are computed as in the proof of Lemma~\ref{lem:JH}(3) (the one-parameter subgroup with the weights $d-\dim U$ on a basis of a subspace $U$ and $-\dim U$ on a complement has the weight $q_0d\bigl[\sum_im_i\dim(W_i\cap U)-\dim U\bigr]$), and by Lemma~\ref{lem:complex}(a) the condition over $K$ is the condition over $\bar K$ (for zero-cycles this is~\cite[Prop.~3.4]{MFK}, as quoted in~\cite[Prop.~3.4]{RabindranathSawin}).  So, for rational $m$, the inequality $\capa\ge0$ is a lower bound without error term of the kind studied for the heights of semistable points by Burnol and Zhang~\cite{Burnol,ZhangGIT}.  The general lower bounds of Zhang~\cite[p.~78]{ZhangGIT}, Gasbarri~\cite[Thm.~1]{Gasbarri} and Maculan~\cite[Thm.~1.11]{Maculan} carry error terms, and Maculan conjectures the bound without them~\cite[Conj.~1.12]{Maculan}.  Ferretti gave a proof, in a preprint, that Zhang's normalized height is non-negative for semistable irreducible varieties~\cite[Thm.~1.1]{Ferretti}.  Chen and Yuan proved the slope inequality without error term for subspaces of a tensor product $\bigotimes_jE_j$ whose Pl\"ucker point is geometrically semistable under $\prod_j\mathrm{SL}(E_j)$~\cite[Thm.~6.2]{ChenYuan}; this does not cover the diagonal action of $\mathrm{SL}(V)$ used here.  The inequality $J_g(W;m)\ge0$ alone also follows from the argument of the Harder--Narasimhan filtration of $V$ for the position $g$, by summation by parts with $(\mathrm{BL}_K)$ (Remark~\ref{rem:HN}); the content of~(1) beyond this inequality is the decomposition.  At a real place, $(\mathrm{BL}_K)$ is the finiteness condition of Bennett, Carbery, Christ and Tao~\cite[Thm.~1.15]{BCCT} (\S\ref{sec:DVF}).  Step~2 is the adelic form of their splitting of Brascamp--Lieb constants along critical subspaces~\cite[Lemma~4.8]{BCCT}.  Assertion~(3) corresponds to their characterization of the data with Gaussian extremizers, by the simplicity of the indecomposable components~\cite[Thm.~1.19]{BCCT}; in~(3) the configuration is the direct sum of its restrictions to the lines of the basis, so its indecomposable components are lines.  The identity $\sum_im_iP_i=I$ of Lemma~\ref{lem:complex}(b) is the identity that defines geometric Brascamp--Lieb data~\cite[Def.~2.1 and Example~1.6]{BCCT}, for which the Brascamp--Lieb constant is $1$~\cite[Prop.~2.8]{BCCT}; in rank one it is Ball's condition $\sum_ic_iu_i\otimes u_i=I$~\cite[\S3.1, Thm.~5]{Barthe}.  For quiver representations over $\mathbb R$, Chindris and Derksen proved~\cite[Thm.~1, Thm.~16 and Thm.~2(4)]{ChindrisDerksen} that the capacity is positive exactly for semistable data, that it factors along subrepresentations of slope zero, and that Gaussian extremizers exist exactly for polystable data.  At one place, the bound of Garg, Gurvits, Oliveira and Wigderson for the Brascamp--Lieb constants of rational data depends on the bit length of the data~\cite[Thm.~1.4]{GGOW}; the bound~(4) does not, and it is uniform in $K$.  Lemma~\ref{lem:vertex} is a bound of Cramer type, like the general lower bound for weight margins of B\"urgisser, Franks, Garg, Oliveira, Walter and Wigderson~\cite[Thm.~6.10]{BFGOWW}.  For special weights the gap is much larger: three distinct lines of $K^2$ with the weights $\frac23$ have capacity $\frac12\log\frac43$ (Example~\ref{ex:diamond}), and $k\ge3$ distinct points of $\mathbb P^1(K)$ with the weights $\frac2k$ have capacity at least $\frac12\log\frac{2(k-1)}k+E_\infty(k)$ (Theorem~\ref{thm:onelaw}).

\begin{lemma}[Complex embeddings, balanced position and compression]\label{lem:complex}
Let $(V;W;m)$ be as in Theorem~\ref{thm:visC}, $\sigma:K\to\mathbb C$ an embedding, $V_\sigma=V\otimes_{K,\sigma}\mathbb C$ and $W_{i,\sigma}=W_i\otimes_{K,\sigma}\mathbb C$.
\begin{enumerate}[label=(\alph*)]
\item $\sum_im_i\dim(W_{i,\sigma}\cap U)\le\dim U$ for every complex subspace $U\subseteq V_\sigma$.
\item Suppose $d\ge2$ and that no $K$-subspace $U$ with $0\ne U\ne V$ is tight.  Then there is a positive definite Hermitian form on $V_\sigma$ with $\sum_im_iP_i=I$, where $P_i$ is the orthogonal projection onto $W_{i,\sigma}$.
\item Under the hypotheses of~(b) there are a set $J\subseteq\{1,\dots,M\}$ with $|J|\le2d^2$ and numbers $c_i>0$, $i\in J$, with $\sum_{i\in J}c_ir_i=d$, $\sum_{i\in J}c_i\dim(W_i\cap U)\le\dim U$ for every $K$-subspace $U$, with strict inequality if $0\ne U\ne V$, and $\sum_{i\in J}c_iP_i=I$ for the form of~(b).
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\bar K\subset\mathbb C$ be the algebraic closure of $\sigma(K)$, and for a subspace $U$ of $V_{\bar K}=V\otimes_{K,\sigma}\bar K$ or of $V_\sigma$ put $\phi(U)=\sum_im_i\dim(W_i\cap U)-\dim U$, with $W_i$ extended to the same field.  Since $(W_i\cap A)+(W_i\cap B)\subseteq W_i\cap(A+B)$ and $(W_i\cap A)\cap(W_i\cap B)=W_i\cap A\cap B$,
\begin{equation}\label{eq:supermod}
\begin{gathered}
\dim(W_i\cap(A+B))+\dim(W_i\cap A\cap B)\ge\dim(W_i\cap A)+\dim(W_i\cap B),\\
\text{and so}\quad\phi(A+B)+\phi(A\cap B)\ge\phi(A)+\phi(B) .
\end{gathered}
\end{equation}

(a) Over $\bar K$: by~\eqref{eq:supermod} the subspaces at which $\phi$ attains its maximum are closed under sums, so there is a largest one, $U^*$.  Every $\tau\in\operatorname{Gal}(\bar K/\sigma K)$ maps the $W_i$ to themselves, so it permutes the maximizers and fixes $U^*$; the reduced row echelon basis of $U^*$ is then fixed by the Galois group, so $U^*$ is defined over $K$, and $\phi(U^*)$ is computed by the same dimensions over $K$.  By $(\mathrm{BL}_K)$, $\phi\le0$ on the subspaces of $V_{\bar K}$.  Over $\mathbb C$: suppose $\phi(U)>0$ for a complex subspace $U$ of dimension $k$, and put $\delta_i=\dim(W_{i,\sigma}\cap U)$.  Writing $U$ as the column span of a $d\times k$ matrix $Y$, in a $K$-basis of $V$, which has the identity matrix in some set of $k$ rows, the conditions $\dim(W_i\cap U)\ge\delta_i$ say that the $d\times(k+r_i)$ matrices $[Y\ B_i]$, with $B_i$ basis matrices of the $W_i$, have rank at most $k+r_i-\delta_i$, that is, that their minors of order $k+r_i-\delta_i+1$ vanish.  These are polynomial equations in the entries of $Y$ with coefficients in $\sigma(K)$; they have a solution in $\mathbb C$, so they have one in $\bar K$, by Hilbert's Nullstellensatz (otherwise $1$ would lie in the ideal they generate over $\bar K$, hence over $\mathbb C$).  It gives a subspace $U'$ of $V_{\bar K}$ of dimension $k$ with $\phi(U')\ge\sum_im_i\delta_i-k=\phi(U)>0$, a contradiction.

(b) By~(a), $\phi\le0$ on the subspaces of $V_{\bar K}$; call a subspace with $\phi=0$ tight.  By~\eqref{eq:supermod}, sums and intersections of tight subspaces are tight, and for tight $A,B$ equality holds in~\eqref{eq:supermod} for every $i$, since all $m_i>0$; that is, $W_i\cap(A+B)=(W_i\cap A)+(W_i\cap B)$.  The group $\operatorname{Gal}(\bar K/\sigma K)$ permutes the minimal non-zero tight subspaces, so their sum, which is tight and non-zero, is defined over $K$ as in~(a), and it is a tight $K$-subspace; by hypothesis it is $V$.  Choose minimal non-zero tight subspaces $M_1,M_2,\dots$ successively, each not contained in the sum of the previous ones, until the sum is $V$.  The intersection of $M_{k+1}$ with $M_1+\dots+M_k$ is tight and a proper subspace of $M_{k+1}$, hence $0$; so $V_{\bar K}=M_1\oplus\dots\oplus M_s$, and by the equality in~\eqref{eq:supermod}, applied to $M_1\oplus\dots\oplus M_k$ and $M_{k+1}$, every $W_i$ is the direct sum of the $W_i\cap M_k$.

Fix an index $\ell\in\{1,\dots,s\}$ and put $N=M_\ell\otimes_{\bar K}\mathbb C$, $e=\dim N$ and $W'_i=W_i\cap N$; then $\sum_im_i\dim W'_i=e$.  We claim that $\sum_im_i\dim(W'_i\cap U)<\dim U$ for every complex subspace $0\ne U\subsetneq N$.  By~(a) the left side is at most $\dim U$.  If equality held, the argument of~(a), applied with coefficients in $\bar K$ to the subspaces of $N$ of dimension $\dim U$, would give a subspace $U'$ of $M_\ell$ over $\bar K$ with $\dim U'=\dim U$ and $\phi(U')\ge\phi(U)=0$, hence tight, contradicting the minimality of $M_\ell$.  If $e=1$, every non-zero $W'_i$ is $N$, and $\sum_im_iP'_i=I_N$ for any Hermitian form, $P'_i$ the projection onto $W'_i$.  Let $e\ge2$.  Fix a Hermitian form $A_0$ on $N$, a basis of $N$ orthonormal for $A_0$ with wedge $\omega_N$, and for each $i$ with $W'_i\ne0$ the wedge $\omega_i$ of a basis of $W'_i$.  For positive definite Hermitian $A$ put
\[
\Phi(A)=\sum_im_i\log\|\omega_i\|_A-\log\|\omega_N\|_A ,
\]
which is unchanged when $A$ is multiplied by a positive number, since $\sum_im_i\dim W'_i=e$.  Write $A=Q\operatorname{diag}(e^{2a_1},\dots,e^{2a_e})Q^*$ with $Q$ unitary for $A_0$, $a_1\le\dots\le a_e$ and, after scaling, $\sum_ja_j=0$, so that $\|\omega_N\|_A=1$.  By the Cauchy--Binet formula $\|\omega_i\|_A^2=\sum_Je^{2a_J}|p_J(Q^*\omega_i)|^2$, the sum over the sets $J$ of $\dim W'_i$ indices, with $a_J=\sum_{j\in J}a_j$ and $p_J(Q^*\omega_i)$ the Pl\"ucker coordinate of $\omega_i$ on the rows $J$ in the frame $Q$.  Let $A^{(n)}$ be such forms, with frames $Q^{(n)}$ and exponents $a^{(n)}_j$, and with $a^{(n)}_e-a^{(n)}_1\to\infty$.  Passing to a subsequence, $Q^{(n)}\to Q$; let $E_j$ be the span of the first $j$ columns of $Q$.  By the proof of~\eqref{eq:greedy}, with the order of the basis reversed, there are sets $J_i$ with $p_{J_i}(Q^*\omega_i)\ne0$ and $|J_i\cap\{1,\dots,j\}|=\dim(W'_i\cap E_j)$ for every $j$.  Then $|p_{J_i}(Q^{(n)*}\omega_i)|\ge c_0>0$ for large $n$, so $\log\|\omega_i\|_{A^{(n)}}\ge a^{(n)}_{J_i}+\log c_0$, and with $\nu_j=\sum_im_i\dim(W'_i\cap E_j)$, $\nu_0=0$, $\nu_e=e$, summation by parts and $\sum_ja^{(n)}_j=0$ give
\[
\Phi(A^{(n)})\ \ge\ C+\sum_{j=1}^ea^{(n)}_j(\nu_j-\nu_{j-1})=C+\sum_{j=1}^{e-1}(a^{(n)}_{j+1}-a^{(n)}_j)(j-\nu_j)\ \ge\ C+\kappa'\,(a^{(n)}_e-a^{(n)}_1)\longrightarrow\infty ,
\]
where $\kappa'=\min_{0<j<e}(j-\nu_j)>0$ by the claim; $\kappa'$ depends on the limit frame $Q$, that is, on the subsequence.  So every sequence of forms with $\sum_ja_j=0$ and $a_e-a_1\to\infty$ has a subsequence along which $\Phi\to\infty$; hence on each sublevel set of $\Phi$ on the forms with $\sum_ja_j=0$ the number $a_e-a_1$ is bounded by some $R$, so that $|a_j|\le R$ for all $j$ and the eigenvalues of the forms lie in $[e^{-2R},e^{2R}]$; the sublevel sets are therefore compact, $\Phi$ being continuous, and $\Phi$ attains its minimum at some $A$.  Since $\Phi$ is unchanged by scaling, $A$ minimizes $\Phi$ over all positive definite Hermitian forms.  In coordinates orthonormal for $A$, put $A_s=e^{2sH}$ for a Hermitian $H$.  With $R_i$ an $A$-orthonormal basis matrix of $W'_i$, $\frac d{ds}\big|_{s=0}\log\|\omega_i\|_{A_s}=\frac12\frac d{ds}\big|_{s=0}\log\det(R_i^*e^{2sH}R_i)=\tr(R_i^*HR_i)=\tr(P'_iH)$, and $\frac d{ds}\big|_{s=0}\log\|\omega_N\|_{A_s}=\tr H$.  So $\tr\bigl((\sum_im_iP'_i-I)H\bigr)=0$ for every Hermitian $H$, and $\sum_im_iP'_i=I_N$.  Finally give $V_\sigma=\bigoplus_\ell(M_\ell\otimes\mathbb C)$ the orthogonal sum of these forms.  As $W_{i,\sigma}$ is the direct sum of its intersections with the summands, which are orthogonal, $P_i$ is the sum of the projections onto these intersections, and $\sum_im_iP_i=\sum_\ell I_{M_\ell\otimes\mathbb C}=I$.

(c) Let $\mathcal S$ be the real span of the $P_i$ in the space of Hermitian operators on $V_\sigma$, of real dimension at most $d^2$, and $J_0$ a set of indices for which $(P_i)_{i\in J_0}$ is a basis of $\mathcal S$.  The operator $I-\frac12\sum_{i\in J_0}m_iP_i=\sum_{i\notin J_0}m_iP_i+\frac12\sum_{i\in J_0}m_iP_i$ is a combination of the $P_i$ with positive coefficients; if the operators used in such a combination are linearly dependent, moving the coefficients along a dependence until one of them vanishes removes one operator, so it is a combination with positive coefficients of at most $\dim\mathcal S\le d^2$ of them, indexed by $J_1$.  This gives $I=\sum_{i\in J}c_iP_i$ with $J=J_0\cup J_1$, $|J|\le2d^2$ and all $c_i>0$, and the $P_i$, $i\in J$, span $\mathcal S$.  Taking traces gives $\sum_{i\in J}c_ir_i=d$.  Let $U$ be a $K$-subspace and $P_U$ the orthogonal projection onto $U_\sigma$.  For an orthonormal basis of $W_{i,\sigma}$ extending one of $(U\cap W_i)_\sigma$, $\tr(P_UP_i)$ is the sum of the squared lengths of the projections to $U_\sigma$ of its vectors, the first $\dim(U\cap W_i)$ of which are $1$; so $\tr(P_UP_i)\ge\dim(U\cap W_i)$, and $\dim U=\tr P_U=\sum_{i\in J}c_i\tr(P_UP_i)\ge\sum_{i\in J}c_i\dim(U\cap W_i)$.  Suppose equality holds for some $U$ with $0\ne U\ne V$.  Then $\tr(P_UP_i)=\dim(U\cap W_i)$ for every $i\in J$, so the remaining basis vectors are orthogonal to $U_\sigma$, $W_{i,\sigma}=(U\cap W_i)_\sigma\oplus(W_{i,\sigma}\cap U_\sigma^\perp)$, and $P_i$ commutes with $P_U$.  As these $P_i$ span $\mathcal S$, every $P_j$ commutes with $P_U$, so $P_UP_j$ is the projection onto $(U\cap W_j)_\sigma$ and $\tr(P_UP_j)=\dim(U\cap W_j)$; then~(b) gives $\dim U=\sum_jm_j\tr(P_UP_j)=\sum_jm_j\dim(U\cap W_j)$, so $U$ is tight, contrary to the hypothesis.
\end{proof}

\begin{lemma}[Vertex denominators]\label{lem:vertex}
Let $X$ be a $K$-vector space of dimension $d\ge2$ and $Z_1,\dots,Z_N$ non-zero $K$-subspaces, and let $\mathcal P$ be the set of $c\in\mathbb R_{\ge0}^N$ with $\sum_ic_i\dim Z_i=d$ and $\sum_ic_i\dim(Z_i\cap U)\le\dim U$ for every $K$-subspace $U$.  Then $\mathcal P$ is a polytope, every vertex of $\mathcal P$ has at most $d$ positive coordinates, and for every vertex $c$ every positive coordinate of $c$ and every positive number $\dim U-\sum_ic_i\dim(Z_i\cap U)$ is at least $d^{-d/2}$.
\end{lemma}

\begin{proof}
For $U=Z_i$ the inequality gives $c_i\dim Z_i\le\dim Z_i$, so $c_i\le1$; and the constraints have finitely many distinct rows, since $(\dim U,(\dim(Z_i\cap U))_i)$ takes finitely many values.  So $\mathcal P$ is a polytope.  Let $c$ be a vertex, $S$ its support, $s=|S|$, and call $U$ tight for $c$ if $\sum_ic_i\dim(Z_i\cap U)=\dim U$; $0$ and $X$ are tight.  For tight $U$ put $a(U)=(\dim(Z_i\cap U))_{i\in S}\in\mathbb Z^S$.  As in the proof of Lemma~\ref{lem:complex}(b), sums and intersections of tight subspaces are tight, and $a(A+B)+a(A\cap B)=a(A)+a(B)$ for tight $A,B$, by equality in~\eqref{eq:supermod} for $i\in S$.  If the vectors $a(U)$, $U$ tight, did not span $\mathbb R^S$, a non-zero $\xi\in\mathbb R^S$ orthogonal to all of them would give points $c\pm\epsilon\xi$ of $\mathcal P$ for small $\epsilon>0$ (the finitely many non-tight constraints have positive slack, and $c_i>0$ on $S$), contradicting that $c$ is a vertex.  Choose a maximal chain $0=F_0\subset F_1\subset\dots\subset F_k=X$ of tight subspaces; $k\le d$.  For tight $U$, $U\cap F_j$ and $F_{j-1}+(U\cap F_j)$ are tight, and the latter lies between $F_{j-1}$ and $F_j$, so it is one of them; the identity for $A=F_{j-1}$, $B=U\cap F_j$, with $A\cap B=U\cap F_{j-1}$, gives
\[
a(U\cap F_j)-a(U\cap F_{j-1})=a\bigl(F_{j-1}+(U\cap F_j)\bigr)-a(F_{j-1})\in\{0,\ a(F_j)-a(F_{j-1})\}.
\]
Summing over $j$, every $a(U)$ lies in the span of the increments $\delta_j=a(F_j)-a(F_{j-1})$.  So the $\delta_j$ span $\mathbb R^S$, and $s\le k\le d$.  Choose $s$ linearly independent increments $\delta_{j_1},\dots,\delta_{j_s}$, put $q_j=\dim F_j-\dim F_{j-1}$, and let $\Delta$ be the $s\times s$ matrix with rows $\delta_{j_t}$.  As $F_j$ and $F_{j-1}$ are tight, $\delta_j\cdot c|_S=q_j$, so $c|_S$ is the unique solution of $\Delta x=(q_{j_t})_t$, and by Cramer's rule every $c_i$ lies in $|\det\Delta|^{-1}\mathbb Z$; so does every number $\dim U-\sum_ic_i\dim(Z_i\cap U)$.  The entries of $\delta_j$ are integers in $[0,q_j]$, since $\dim(Z_i\cap F_j)-\dim(Z_i\cap F_{j-1})\le q_j$.  By Hadamard's inequality and the inequality of arithmetic and geometric means, with $\sum_tq_{j_t}\le d$,
\[
|\det\Delta|\le\prod_t\sqrt s\,q_{j_t}\le s^{s/2}\Bigl(\frac ds\Bigr)^s=\frac{d^s}{s^{s/2}}\le d^{d/2} :
\]
for $d\ge3$ the function $s\mapsto s\log d-\frac12s\log s$ has derivative $\log d-\frac12\log s-\frac12\ge\frac12(\log d-1)>0$ on $[1,d]$, and for $d=2$ both values $s=1,2$ give $2$.  Since $\det\Delta$ is a non-zero integer, every positive number in $|\det\Delta|^{-1}\mathbb Z$ is at least $d^{-d/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:visC}]
\emph{Step 1: splitting along a tight subspace.}  Let $U$ be a tight $K$-subspace, $W'_i=W_i\cap U\subseteq U$ and $W''_i=(W_i+U)/U\subseteq V/U$, with the weights $m_i$ and the zero subspaces omitted.  By the argument of the proof of Lemma~\ref{lem:JH}(1), which uses only linear algebra over the ground field, $(U;W';m)$ and $(V/U;W'';m)$ satisfy the hypotheses of the theorem; in particular $\sum_im_i\dim W'_i=\dim U$, and every $K$-subspace of $U$ that is tight for $W'$ is tight for $W$.  By~\eqref{eq:quotientnorm}, $\Delta_g(W''_i)=\Delta_g(U+W_i)-\Delta_g(U)$ and $\Delta_g(V)=\Delta_g(U)+\Delta_g(V/U)$, and by Lemma~\ref{lem:addition} applied to $U$ and $W_i$, $\Delta_g(W_i)=\Delta_g(W'_i)+\Delta_g(W''_i)+\sum_vn_vs_v(U,W_i)$.  Multiplying by $m_i$ and summing, for every position $g$ on $V$,
\begin{equation}\label{eq:split}
J_g(W;m)=J_{g_U}(W';m)+J_{g_{V/U}}(W'';m)+\sum_im_i\sum_vn_vs_v(U,W_i),
\end{equation}
with $g_U$ and $g_{V/U}$ the induced positions; the last sum is a combination with positive coefficients of the $\sum_vn_v\Dv_v(T_{U,W_i,v})$ with $\dim((U+W_i)/(U\cap W_i))\ge1$.  Moreover the preimage $Z$ in $V$ of a tight subspace $\bar Z$ of $V/U$ is tight, since by the modular law $\dim(W_i\cap Z)=\dim(W''_i\cap\bar Z)+\dim(W_i\cap U)$.

\emph{Step 2: exact splitting of the capacity.}  We show $\capa(W;m)=\capa(W';m)+\capa(W'';m)$.  By~\eqref{eq:split} and $s_v\ge0$, $J_g(W;m)\ge\capa(W';m)+\capa(W'';m)$ for every $g$.  Conversely let $h'$ and $h''$ be positions on $U$ and $V/U$, choose a $K$-subspace $C$ with $V=U\oplus C$, and identify $C$ with $V/U$.  Let $g$ be the position whose norm at each place is the orthogonal direct sum of $h'_v$ on $U_v$ and $h''_v$ on $C_v$; it is a position, since at almost all places $h'_v$ and $h''_v$ are maximum norms in $K$-bases of $U$ and $C$.  For each place $v$ and $\tau\in K_v^\times$ let $D_\tau(u+x)=\tau u+x$ ($u\in U_v$, $x\in C_v$) and $g_{\tau,v}=g_v\circ D_\tau$.  The restriction of $g_{\tau,v}$ to $U_v$ is $|\tau|_vh'_v$, which does not change $J(W';m)$ because $\sum_im_i\dim W'_i=\dim U$, and its quotient norm on $V_v/U_v$ is $h''_v$.  Fix $i$, a $K$-basis of $W_i\cap U$, vectors $u_1,\dots,u_p$ completing it to a basis of $U$, and vectors $w_j=u'_j+x_j$ ($u'_j\in U$, $x_j\in C$) completing it to a basis of $W_i$; the $x_j$ are linearly independent.  Since $\|\omega\|_{g_v\circ D_\tau}=\|(\wedge D_\tau)\omega\|_{g_v}$, the slack $s_v(U,W_i)$ for $g_{\tau,v}$ is computed with the basis of $W_i\cap U$, the vectors $u_k$, and the vectors $\tau u'_j+x_j$ in place of the $w_j$, up to factors $|\tau|_v^{\dim(W_i\cap U)}$, $|\tau|_v^{\dim U}$ that cancel in $s_v$.  These wedges are polynomial in $\tau$ and converge, as $\tau\to0$ in $K_v$, to non-zero wedges in which the $w_j$ are replaced by the $x_j\in C_v$; for these, $W_i\cap U$ plus the span of the $x_j$ meets $U_v$ in $(W_i\cap U)_v$ and is the orthogonal sum of $(W_i\cap U)_v$ and a subspace of $C_v$, so its slack is $\log\|\omega_U\|+\log\|\omega_{W_i\cap U}\|+\log\|\omega_x\|-\log\|\omega_{W_i\cap U}\|-\log\|\omega_U\|-\log\|\omega_x\|=0$, the determinant norm of a wedge of a $U$-part and a $C$-part being the product.  As determinant norms are continuous, $s_v(U,W_i)$ for $g_{\tau,v}$ tends to $0$ as $\tau\to0$.  By Lemma~\ref{lem:addition}, $s_v(U,W_i)=0$ for $g$ outside a finite set $\Sigma$ of places.  Given $\epsilon>0$, choose $\tau_v$ for $v\in\Sigma$ with $s_v(U,W_i)\le\epsilon$ for every $i$, and $\tau_v=1$ for $v\notin\Sigma$; the resulting $g_\tau$ is a position and, by~\eqref{eq:split}, $J_{g_\tau}(W;m)\le J_{h'}(W';m)+J_{h''}(W'';m)+\epsilon\sum_im_i\sum_{v\in\Sigma}n_v$, where $\Sigma$ depends on $h'$, $h''$ and $C$ but not on $\epsilon$.  Taking the infimum over $h',h''$ and letting $\epsilon\to0$ gives $\capa(W;m)\le\capa(W';m)+\capa(W'';m)$.

\emph{Step 3: assertion~(1).}  Let $\mathcal P$ be the polytope of Lemma~\ref{lem:vertex} for the $W_i$ in $V$ (for $d=1$ the definition is the same); it contains $m$, and $J_g(W;c)=\sum_ic_i\Delta_g(W_i)-\Delta_g(V)$ is affine in $c$.  We prove~(1) for every $c\in\mathcal P$, for the subspaces $W_i$ with $c_i>0$, by induction on $d$.  For $d=1$ every $W_i$ is $V$, $\sum_ic_i=1$ and $J_g\equiv0$.  Let $d\ge2$ and write $c$ as a convex combination of vertices of $\mathcal P$; by affinity it suffices to treat a vertex $c$.  If $c$ has a single positive coordinate $c_i$, then $c_ir_i=d$ and $c_i\le1$ force $W_i=V$, $c_i=1$ and $J_g\equiv0$.  If $c$ has at least two positive coordinates, some $K$-subspace $U$ with $0\ne U\ne V$ is tight for $c$: otherwise, as the constraints have finitely many distinct rows, all constraints other than the coordinates outside the support and $\sum_ic_ir_i=d$ would have positive slack at $c$, and moving $c$ within the support along the line of solutions of $\sum_ic_ir_i=d$, which has dimension at least one, would stay in $\mathcal P$ in both directions.  Apply~\eqref{eq:split} to $U$ and the weights $c$, and the induction hypothesis to the two pieces, of dimensions less than $d$; their subquotients are subquotients of $V$, with the induced positions.  This gives~(1) for $c$, with $X_\alpha,U_\alpha,Z_\alpha,c_\alpha$ determined by the configuration and the weights only.  By Lemma~\ref{lem:spectral}, $J_g(W;m)\ge0$.

\emph{Step 4: a gap for stable configurations.}  Let $c\in\mathcal P$ and $g$ a position.  At an infinite place $v$ let $P_{i,v}$ be the orthogonal projection onto $W_{i,v}$ and $S_{c,v}=\sum_ic_iP_{i,v}$.  The $W_i$ with $c_i>0$ span $V$ (their span $U$ satisfies $\sum_ic_i\dim(W_i\cap U)=d$), so $S_{c,v}$ is positive definite, with trace $d$, and $\det S_{c,v}\le1$.  We claim
\begin{equation}\label{eq:logdet}
J_g(W;c)\ \ge\ -\frac12\sum_{v\mid\infty}n_v\log\det S_{c,v} .
\end{equation}
Replace, at each infinite place, the Gram matrix of $g_v$, in $g_v$-orthonormal coordinates, by $S_{c,v}^{-1}$, and keep $g_v$ at the finite places; call the result $g'$.  With $R_i$ a $g_v$-orthonormal basis matrix of $W_{i,v}$, twice the change of the local term at $v$ is $\sum_ic_i\log\det(R_i^*S_{c,v}^{-1}R_i)+\log\det S_{c,v}$, and by $\log\det B\le\tr B-\dim B$ the first sum is at most $\tr(S_{c,v}^{-1}\sum_ic_iR_iR_i^*)-\sum_ic_ir_i=\tr(S_{c,v}^{-1}S_{c,v})-d=0$.  So $0\le J_{g'}(W;c)\le J_g(W;c)+\frac12\sum_{v\mid\infty}n_v\log\det S_{c,v}$, by Step~3 for $c$.  Now suppose that $d\ge2$ and that no $K$-subspace $U$ with $0\ne U\ne V$ is tight for $m$.  Some $W_i$ is a proper subspace, since otherwise $\sum_im_i=1$ and every subspace would be tight; fix such an $i$ and put $r=r_i$,
\[
\eta=\min\Bigl(m_i,\ \min_{0\ne U\ne V}\Bigl[\dim U-\sum_jm_j\dim(W_j\cap U)\Bigr]\Bigr)>0,\qquad t=\frac\eta d,\qquad c_\pm=m\pm t\Bigl(\frac drE_i-m\Bigr),
\]
with $E_i$ the $i$-th basis vector, the inner minimum being over finitely many values.  Then $\sum_j(c_\pm)_jr_j=d$; for $0\ne U\ne V$ the change of $\sum_jm_j\dim(W_j\cap U)$ is $t$ times the difference of two numbers in $[0,d]$, hence at most $td=\eta$ in absolute value; $(c_+)_i\ge m_i$ and $(c_-)_i\ge m_i-td/r\ge m_i-\eta\ge0$; and the other coordinates are $m_j(1\mp t)\ge0$, as $t\le m_i/d\le1/d$.  So $c_\pm\in\mathcal P$.  At an infinite place put $S=S_{m,v}$, $B=S^{-1/2}\frac drP_{i,v}S^{-1/2}$; then $S_{c_\pm,v}=S^{1/2}(I\pm t(B-I))S^{1/2}$, both factors $I\pm t(B-I)$ are positive definite, and
\[
\det S_{c_+,v}\det S_{c_-,v}=(\det S)^2\det\bigl(I-t^2(B-I)^2\bigr)\le(1-t^2)^{d-r},
\]
since $B$ has the eigenvalue $0$ with multiplicity $d-r$, each other factor $1-t^2(\beta-1)^2$ lies in $(0,1]$, and $\det S\le1$.  As $m=\frac12(c_++c_-)$ and $J_g$ is affine in the weights,~\eqref{eq:logdet} gives
\begin{equation}\label{eq:stablegap}
J_g(W;m)\ \ge\ -\frac{d-r}4\log(1-t^2)\ \ge\ \frac{t^2}4\qquad\text{for every position }g .
\end{equation}

\emph{Step 5: assertion~(2).}  We argue by induction on $d$; for $d=1$ the flag $0\subset V$ is tight and $J\equiv0$.  Let $d\ge2$.  If $\capa(W;m)=0$, then by~\eqref{eq:stablegap} some $K$-subspace $U$ with $0\ne U\ne V$ is tight; by Step~2 and~(1) both pieces have capacity $0$, so by induction they have complete flags of tight subspaces, and the flag of $U$ followed by the preimages of the flag of $V/U$ is a complete flag of $V$ of tight subspaces, by Step~1.  Conversely, given such a flag, Step~2 applied to $F_1$ writes $\capa(W;m)$ as the sum of the capacity of a configuration of dimension $1$, which is $0$, and of the capacity of the configuration in $V/F_1$, for which the images $F_j/F_1$ form a complete flag of tight subspaces (by the modular law, as in Step~1, $\dim(W''_i\cap F_j/F_1)=\dim(W_i\cap F_j)-\dim(W_i\cap F_1)$); by induction the latter capacity is $0$.  For later use, note that splitting $V$ along tight $K$-subspaces $U$ with $0\ne U\ne V$, and repeating on the pieces as long as one of them has such a subspace, ends, as the dimensions decrease, with pieces of dimension $1$, of capacity $0$, or of dimension at least $2$ without such subspaces; by Step~2, $\capa(W;m)$ is the sum of the capacities of these final pieces, which keep the weights $m_i$.

\emph{Step 6: assertion~(3).}  If $e_1,\dots,e_d$ is a $K$-basis such that each $W_i$ is spanned by $\{e_j:j\in A_i\}$, let $\alpha_j=\sum_{i:\,j\in A_i}m_i$; then $(\mathrm{BL}_K)$ for $U=Ke_j$ gives $\alpha_j\le1$, and $\sum_j\alpha_j=\sum_im_ir_i=d$, so every $\alpha_j=1$.  For the position $g$ in which the $e_j$ are orthogonal with arbitrary lengths $\ell_{j,v}$, equal to $1$ at almost all places, $J_g(W;m)=\sum_vn_v\sum_j(\alpha_j-1)\log\ell_{j,v}=0$.  Conversely, let $J_g(W;m)=0$.  Then $\capa(W;m)=0$, and by~(2) there is a tight line $U$.  In~\eqref{eq:split} the three terms are non-negative, by Step~3, so all vanish, and every $s_v(U,W_i)=0$.  At an infinite place $v$, $s_v(U,W_i)=-\log|\det T_v|=0$ with $\|T_v\|_{\mathrm{HS}}^2=b$ forces all singular values of $T_v$ to be $1$, so $T_v$ is an isometry; for $U\not\subseteq W_i$ this says that $U_v\perp W_{i,v}$.  So the $g_v$-orthogonal projection onto $U_v$ maps every $W_{i,v}$ into itself.  The existence of a linear projection $V\to U$ that is the identity on $U$ and maps every $W_i$ into itself is a system of linear equations with coefficients in $K$; it has a solution over $K_v$, hence over $K$.  Its kernel $C$ is a $K$-complement of $U$ with $W_i=(W_i\cap U)\oplus(W_i\cap C)$ for every $i$, and $W_i\cap C$ maps isomorphically onto $W''_i$.  Also $J_{g_{V/U}}(W'';m)=0$, so by induction on $d$ there is a $K$-basis of $V/U$, lifted to $C$, in which every $W''_i$ is spanned by basis vectors; together with a basis vector of $U$ it is the required basis.

\emph{Step 7: assertion~(4).}  By the end of Step~5, $\capa(W;m)$ is the sum of the non-negative capacities of final pieces, which keep the weights $m_i$; if it is positive, one final piece, of some dimension $d'$ with $2\le d'\le d$, has positive capacity and no tight $K$-subspace other than $0$ and itself, and $\capa(W;m)$ is at least its capacity.  As $d^{d+7}\ge d'^{d'+7}$, it suffices to prove~(4) for such a piece; so assume that $d\ge2$ and that no $K$-subspace $U$ with $0\ne U\ne V$ is tight for $m$.  Fix an embedding $\sigma$ of $K$ in $\mathbb C$ and let $J$ and $(c_i)_{i\in J}$ be as in Lemma~\ref{lem:complex}(c).  Let $\mathcal P_J$ be the polytope of Lemma~\ref{lem:vertex} for the $W_i$, $i\in J$; its affine span has dimension at most $|J|-1$, so it is spanned by $N\le|J|\le2d^2$ affinely independent vertices $c^{(1)},\dots,c^{(N)}$.  Let $\bar c=\frac1N\sum_\nu c^{(\nu)}$.  If $\bar c_i=0$ for some $i\in J$, then $c^{(\nu)}_i=0$ for all $\nu$, so the affine function $c\mapsto c_i$ vanishes on $\mathcal P_J$, which contains the law $(c_i)_{i\in J}$ of Lemma~\ref{lem:complex}(c) with all $c_i>0$; and likewise for the slack of a $K$-subspace $U$ with $0\ne U\ne V$, which is positive at that law.  So every coordinate of $\bar c$ on $J$, and every such slack at $\bar c$, is at least $\frac1N$ times a positive coordinate or slack of some vertex, hence by Lemma~\ref{lem:vertex} at least $\frac1{2d^2}d^{-d/2}$.  By~\eqref{eq:stablegap}, applied to the $W_i$, $i\in J$, with the weights $\bar c$, for which no proper non-zero $K$-subspace is tight, with $t=\eta/d\ge\frac1{2d^{3+d/2}}$,
\[
J_g(W;\bar c)\ \ge\ \frac{t^2}4\ \ge\ \frac1{16\,d^{d+6}}\qquad\text{for every position }g,
\]
where $\bar c$ is extended by $0$ outside $J$.  Every positive $m_i$ and every slack $\dim U-\sum_jm_j\dim(W_j\cap U)$, $0\ne U\ne V$, lies in $\frac1D\mathbb Z$ and is positive, so it is at least $\frac1D$.  Put $\lambda=\frac1{Dd}$ and $m'=(m-\lambda\bar c)/(1-\lambda)$.  As $\bar c_i\le1$, $m'\ge0$; $\sum_jm'_jr_j=d$; and for $0\ne U\ne V$, $(1-\lambda)\bigl[\dim U-\sum_jm'_j\dim(W_j\cap U)\bigr]=\bigl[\dim U-\sum_jm_j\dim(W_j\cap U)\bigr]-\lambda\bigl[\dim U-\sum_j\bar c_j\dim(W_j\cap U)\bigr]\ge\frac1D-\lambda d=0$.  So $m'\in\mathcal P$ and $J_g(W;m')\ge0$ by Step~3.  Since $m=\lambda\bar c+(1-\lambda)m'$ and $J_g$ is affine in the weights,
\[
J_g(W;m)\ \ge\ \lambda J_g(W;\bar c)\ \ge\ \frac1{Dd}\cdot\frac1{16\,d^{d+6}}=\frac1{16\,D\,d^{d+7}}
\]
for every position $g$, which gives~(4).

\emph{Step 8: assertion~(5).}  The weights sum to $2$, and every line other than the three has intersection dimension $0$ with them; for the three lines the left side of $(\mathrm{BL}_K)$ is $1-\frac1D$, $1-\frac1D$ and $\frac2D$, all less than $1$ for $D\ge3$.  So the hypotheses hold, no line is tight, and $\capa>0$ by~(2); and $Dm_i\in\{D-1,2\}$.  For the position with the standard Euclidean norm at the real place and the maximum norms at the primes, $\Delta_g(\mathbb Qe_1)=\Delta_g(\mathbb Qe_2)=\Delta_g(\mathbb Q^2)=0$ and $\Delta_g(\mathbb Q(e_1+e_2))=\log\sqrt2$, so $J_g=\frac2D\log\sqrt2=\frac{\log2}D$.  In fact the capacity of this configuration is $\frac12\beta(m)$, by Theorem~\ref{thm:floor}: the three indicator vectors are linearly independent, so the equality criterion is vacuous (Example~\ref{ex:diamond}), and the weights lie in the relative interior of the base polytope for $D\ge3$.
\end{proof}

\begin{remark}\label{rem:visC}
A configuration can have capacity $0$ without attaining it.  For the lines $Ke_1,Ke_2,K(e_1+e_2)$ of $K^2$ with the weights $1,\frac12,\frac12$ the line $Ke_1$ is tight, so the capacity is $0$ by Theorem~\ref{thm:visC}(2); for $K=\mathbb Q$, the position with $e_1,e_2$ orthogonal of lengths $\varepsilon$ and $1$ at the real place and the maximum norms at the primes has $J_g=\log\varepsilon+\frac12\log\sqrt{1+\varepsilon^2}-\log\varepsilon=\frac14\log(1+\varepsilon^2)\to0$; but no basis of $K^2$ contains generators of three distinct lines, so by Theorem~\ref{thm:visC}(3) the value $0$ is not attained.
\end{remark}

\begin{remark}\label{rem:HN}
The inequality $J_g(W;m)\ge0$ of Theorem~\ref{thm:visC}(1) also follows from the argument of the Harder--Narasimhan filtration, by summation by parts with $(\mathrm{BL}_K)$.  We use approximate maxima of slopes, so that only the bound~(a) below is needed.  Fix a position $g$ on $V$.  For a non-zero subquotient $Y$ of $V$, with the induced position, put $\mu(Y)=-\Delta_g(Y)/\dim Y$, and let $\mu_{\max}(Y)$ be the supremum of $\mu(Y')$ over the non-zero $K$-subspaces $Y'$ of $Y$; these subspaces, and the quotients of $Y$, are subquotients of $V$, with the induced positions, the quotient norm of a quotient norm being a quotient norm.

(a) \emph{$\mu_{\max}(Y)<\infty$.}  Fix a $K$-basis $f$ of $Y$ and a finite set $\Sigma$ of places, containing the infinite places, such that at every $v\notin\Sigma$ the norm on $Y_v$ is the maximum norm in $f$.  For $v\in\Sigma$ let $\|\cdot\|_{f,v}$ be the maximum norm in $f$ if $v$ is finite and the Euclidean or Hermitian norm in which $f$ is orthonormal if $v$ is infinite, and choose $c_v>0$ with $\|y\|_v\ge c_v\|y\|_{f,v}$ for $y\in Y_v$; for $v\notin\Sigma$ put $\|\cdot\|_{f,v}=\|\cdot\|_v$.  Let $Y'\subseteq Y$ be a $K$-subspace of dimension $k\ge1$, $\omega$ the wedge of a $K$-basis of $Y'$, and $p_J\in K$ the $k\times k$ minors of the coordinate matrix of this basis in $f$.  At $v\in\Sigma$ the numbers $\sigma_j$ of Lemma~\ref{lem:spectral} for the identity map from $Y'_v$, with the restriction of $\|\cdot\|_{f,v}$, to $Y'_v$, with the restriction of $\|\cdot\|_v$, are at least $c_v$, so $\|\omega\|_v\ge c_v^k\|\omega\|_{f,v}$ for the determinant norms.  At every place $\|\omega\|_{f,v}\ge\max_J|p_J|_v$: at a finite place this is an equality, by Lemma~\ref{lem:detsub} with all weights $1$, and at an infinite place $\|\omega\|_{f,v}^2=\sum_J|p_J|_v^2$, by the Cauchy--Binet formula.  With $J_0$ such that $p_{J_0}\ne0$, the product formula gives
\[
\begin{aligned}
\Delta_g(Y')&\ \ge\ \sum_vn_v\log\max_J|p_J|_v+k\sum_{v\in\Sigma}n_v\log c_v\\
&\ \ge\ \sum_vn_v\log|p_{J_0}|_v+k\sum_{v\in\Sigma}n_v\log c_v\ =\ k\sum_{v\in\Sigma}n_v\log c_v ,
\end{aligned}
\]
so that $\mu(Y')\le-\sum_{v\in\Sigma}n_v\log c_v$.

(b) \emph{An approximate filtration.}  Let $\varepsilon>0$.  Put $V_0=0$ and, as long as $V_{j-1}\ne V$, put $\hat\mu_j=\mu_{\max}(V/V_{j-1})$, which is finite by~(a), and choose a $K$-subspace $V_j\supsetneq V_{j-1}$ with $\mu(V_j/V_{j-1})\ge\hat\mu_j-\varepsilon$.  This gives a chain $0=V_0\subsetneq V_1\subsetneq\dots\subsetneq V_s=V$ with $s\le d$.  Put $q_j=\dim(V_j/V_{j-1})$ and $\mu_j=\mu(V_j/V_{j-1})$.  (i) Every non-zero $K$-subspace $Y'$ of $V_j/V_{j-1}$ is a subspace of $V/V_{j-1}$, with the same norms, so $\mu(Y')\le\hat\mu_j\le\mu_j+\varepsilon$.  (ii) For $j<s$, $\mu_{j+1}\le\mu_j+d\varepsilon$.  Indeed, by~\eqref{eq:quotientnorm} applied to $V_j/V_{j-1}\subseteq V_{j+1}/V_{j-1}$, $\Delta_g(V_{j+1}/V_{j-1})=\Delta_g(V_j/V_{j-1})+\Delta_g(V_{j+1}/V_j)$, and $V_{j+1}/V_{j-1}$ is a subspace of $V/V_{j-1}$, so $q_j\mu_j+q_{j+1}\mu_{j+1}\le(q_j+q_{j+1})\hat\mu_j\le(q_j+q_{j+1})(\mu_j+\varepsilon)$; that is, $q_{j+1}\mu_{j+1}\le q_{j+1}\mu_j+(q_j+q_{j+1})\varepsilon$, and $q_j+q_{j+1}\le d\,q_{j+1}$.

(c) \emph{The pieces of the $W_i$.}  For each $i$ and $j$ let $G_{ij}=(W_i\cap V_j)/(W_i\cap V_{j-1})$, a subquotient of $V$, and $b_{ij}=\dim G_{ij}$.  By~\eqref{eq:quotientnorm}, applied along the chain $W_i\cap V_0\subseteq\dots\subseteq W_i\cap V_s=W_i$, $\Delta_g(W_i)=\sum_j\Delta_g(G_{ij})$, with $\Delta_g(0)=0$.  The map $T_{ij}:G_{ij}\to V_j/V_{j-1}$, $x+(W_i\cap V_{j-1})\mapsto x+V_{j-1}$, is injective, since $(W_i\cap V_j)\cap V_{j-1}=W_i\cap V_{j-1}$, and it does not increase norms, since the quotient norm on $V_j/V_{j-1}$ is an infimum over the space $(V_{j-1})_v$, which contains $(W_i\cap V_{j-1})_v$.  Let $b_{ij}\ge1$ and let $Y_{ij}$ be the image of $T_{ij}$, with the norms induced from $V_j/V_{j-1}$.  At each place the numbers $\sigma_k$ of Lemma~\ref{lem:spectral} for $T_{ij}:G_{ij}\to Y_{ij}$ are at most $1$, so $\|\det T_{ij,v}\|\le1$.  As $T_{ij}$ maps a $K$-basis of $G_{ij}$ to a $K$-basis of $Y_{ij}$, $\Delta_g(Y_{ij})=\Delta_g(G_{ij})+\sum_vn_v\log\|\det T_{ij,v}\|\le\Delta_g(G_{ij})$, and by~(i), $-\Delta_g(G_{ij})\le-\Delta_g(Y_{ij})\le b_{ij}(\mu_j+\varepsilon)$.  This inequality also holds if $b_{ij}=0$.

(d) \emph{Summation by parts.}  Put $a_j=\sum_im_i\dim(W_i\cap V_j)$.  Then $a_0=0$, $a_s=\sum_im_ir_i=d$, $\sum_im_ib_{ij}=a_j-a_{j-1}$, and $0\le\dim V_j-a_j\le d$, by $(\mathrm{BL}_K)$ and $a_j\ge0$.  By~(c), as all $m_i>0$,
\[
-\sum_im_i\Delta_g(W_i)\ \le\ \sum_{j=1}^s(a_j-a_{j-1})(\mu_j+\varepsilon)\ =\ d\varepsilon+d\mu_s+\sum_{j=1}^{s-1}a_j(\mu_j-\mu_{j+1}) .
\]
By~(ii), $(\dim V_j-a_j)(\mu_{j+1}-\mu_j)\le d^2\varepsilon$, so $a_j(\mu_j-\mu_{j+1})\le\dim V_j(\mu_j-\mu_{j+1})+d^2\varepsilon$; and by~\eqref{eq:quotientnorm} along the chain, $-\Delta_g(V)=\sum_jq_j\mu_j=d\mu_s+\sum_{j=1}^{s-1}\dim V_j(\mu_j-\mu_{j+1})$.  Hence $-\sum_im_i\Delta_g(W_i)\le-\Delta_g(V)+(d+d^3)\varepsilon$, that is, $J_g(W;m)\ge-(d+d^3)\varepsilon$.  As $\varepsilon>0$ is arbitrary, $J_g(W;m)\ge0$.
\end{remark}

\section{Packing of four-line defects}
\label{sec:packing}

In this section $\ell_i=Kz_i$ ($1\le i\le M$) are lines spanning $V=K^n$, $m_i>0$, $m$ lies in the base polytope, and $\ch_m$, $c^*$ are as in~\S\ref{subsec:visB}.  Every index $i$ lies in an active chart, since $m_i=\sum_{B\ni i}c^*_B>0$ and $c^*$ is supported on $\ch_m$.  Theorem~\ref{thm:packing} bounds the excess $\capa(\ell;m)-\frac12\beta(m)$ below by four-line configurations inside the active charts, through Theorem~\ref{thm:second}.

\begin{lemma}[Active representation]\label{lem:active}
Fix $B_0\in\ch_m$.  There is a matrix $A_0\in K^{n\times M}$ whose maximal minors are $\det(A_0)_B=d_B/d_{B_0}$ for $B\in\ch_m$ and $0$ for every other $n$-element set $B$.  In particular $\ch_m$ is the set of bases of a matroid on $\{1,\dots,M\}$ of rank $n$, the \emph{active matroid}.
\end{lemma}

\begin{proof}
The face $\mathcal F_m$ of the rational polytope $\operatorname{conv}\{\mathbf 1_B\}$ is exposed by a rational, hence after scaling by an integral, vector $w\in\mathbb Z^M$: $\ip w{\mathbf 1_B}=\omega_0$ for $B\in\ch_m$ and $\ip w{\mathbf 1_B}<\omega_0$ for the other charts.  Let $Z$ be the matrix of the $z_i$, $Z_{B_0}$ its columns in $B_0$, and $\tilde A=Z_{B_0}^{-1}Z$, with rows indexed by $B_0$; by Cramer's rule $\det\tilde A_B=d_B/d_{B_0}$ for every $n$-set $B$, and $\tilde A_{ij}=\pm\det\tilde A_{B_0-i+j}$, which is non-zero only if $B_0-i+j$ is a chart.  Over the field $K(T)$ put $A(T)=\operatorname{diag}(T^{-w_i})_{i\in B_0}\,\tilde A\,\operatorname{diag}(T^{w_j})_j$, so that $A(T)_{ij}=\tilde A_{ij}T^{w_j-w_i}$ and $\det A(T)_B=\det\tilde A_B\,T^{\ip w{\mathbf 1_B}-\omega_0}$.  If $\tilde A_{ij}\ne0$, then $B_0-i+j$ is a chart and $w_j-w_i=\ip w{\mathbf 1_{B_0-i+j}}-\omega_0\le0$; so the entries of $A(T)$ lie in $K[T^{-1}]$.  Let $A_0$ be the image of $A(T)$ under the ring homomorphism $K[T^{-1}]\to K$, $T^{-1}\mapsto0$.  Then $\det(A_0)_B$ is the image of $(d_B/d_{B_0})T^{\ip w{\mathbf 1_B}-\omega_0}$, which is $d_B/d_{B_0}$ if $B\in\ch_m$ and $0$ otherwise (for a chart outside $\ch_m$ the exponent is negative, and for a non-chart $d_B=0$).
\end{proof}

A \emph{six-chart set} is a pair $(C,D)$ of disjoint subsets of $\{1,\dots,M\}$ with $|C|=n-2$ and $|D|=4$ such that the six sets $C\cup\{a,b\}$, $\{a,b\}\subset D$, are active charts; we write $Q$ both for the pair and for the set of these six charts.  The two charts $C\cup\{a,b\}$ and $C\cup(D\smallsetminus\{a,b\})$ are \emph{complementary}, and the three pairs of complementary charts are the \emph{matchings} of $Q$.  Order $D=\{a_1,a_2,a_3,a_4\}$, write $d_{ab}=\det(z_c\ (c\in C),z_a,z_b)$ in a fixed order of $C$, and put
\[
P_1=d_{a_1a_2}d_{a_3a_4},\qquad P_2=d_{a_1a_3}d_{a_2a_4},\qquad P_3=d_{a_1a_4}d_{a_2a_3},\qquad\lambda_Q=P_3/P_2 .
\]

\begin{lemma}[Six-chart sets]\label{lem:sixchart}
\begin{enumerate}[label=(\alph*)]
\item $P_1-P_2+P_3=0$, so $(P_1,P_2,P_3)=P_2(1-\lambda_Q,1,\lambda_Q)$ and $\lambda_Q\in K\smallsetminus\{0,1\}$.  Another order of $D$ replaces $\lambda_Q$ by an element of $\mathfrak S\lambda_Q$.
\item For $s>0$ and a place $v$ put $g_{s,v}(\lambda)=\frac1s\log\bigl(\frac13\sum_{x\in N_v(\lambda)}x^s\bigr)$ if $v$ is infinite and $g_{s,v}(\lambda)=\log\max N_v(\lambda)$ if $v$ is finite, with $N_v(\lambda)$ as in~\S\ref{sec:second}, and $G_s(\lambda)=\sum_vn_vg_{s,v}(\lambda)\ge0$.  Then $G_s$ is $\mathfrak S$-invariant, $G_1=\hat h_4-\log\frac32$, and for the uniform law $u_Q$ on the six charts of $Q$,
\[
\cV_{2s,u_Q}(d;\mathbf 1)=\tfrac12G_s(\lambda_Q),
\]
the visibility height of~\S\ref{subsec:visA} for $I=Q$, $u_B=\mathbf 1_B$, $b_B=d_B$, $p=u_Q$ and $\rho=2s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The vectors $z_c$, $c\in C$, are independent, since $C\cup\{a_1,a_2\}$ is a chart; let $\bar x$ be the image of $x$ in $V/\operatorname{span}(z_C)\cong K^2$, for a fixed isomorphism.  Then $d_{ab}=\kappa\det(\bar z_a,\bar z_b)$ with $\kappa\ne0$ independent of $a,b$, and $\det(x,y)\det(z,w)-\det(x,z)\det(y,w)+\det(x,w)\det(y,z)=0$ for vectors of a plane.  This gives $P_1-P_2+P_3=0$, and $P_1,P_2,P_3\ne0$ gives $\lambda_Q\ne0,1$.  Exchanging $a_1,a_2$ replaces $(P_1,P_2,P_3)$ by $(-P_1,P_3,P_2)$, exchanging $a_2,a_3$ by $(P_2,P_1,-P_3)$, and exchanging $a_3,a_4$ by $(-P_1,P_3,P_2)$; so $\lambda_Q$ becomes $1/\lambda_Q$, $\lambda_Q/(\lambda_Q-1)$ and $1/\lambda_Q$, and these transpositions generate all orders.

(b) $G_s\ge0$ because the three numbers of $N_v(\lambda)$ have product $1$, and $G_s$ is $\mathfrak S$-invariant by Lemma~\ref{lem:locterms}(b); $G_1=\hat h_4-\log\frac32$ is Lemma~\ref{lem:locterms}(a).  The point $m_Q=\frac16\sum_{B\in Q}\mathbf 1_B$ lies in the relative interior of $\operatorname{conv}\{\mathbf 1_B:B\in Q\}$.  A law $c$ on $Q$ has marginals $m_Q$, that is $\frac12$ at each element of $D$, if and only if $c$ takes the same value on complementary charts: writing $c_{ab}$ for $c_{C\cup\{a,b\}}$, the sum of the equations at $a_1$ and $a_2$ minus those at $a_3$ and $a_4$ is $2c_{a_1a_2}-2c_{a_3a_4}=0$, and similarly for the other matchings; the converse is clear.  So the laws are $c_B=\alpha_k/2$ for $B$ in the matching $k$, with $\alpha$ a probability vector on $\{1,2,3\}$, and then $\ip c{x_v}=\frac12\sum_k\alpha_k\log|P_k|_v$, $\ip{u_Q}{x_v}=\frac16\log|P_1P_2P_3|_v$, $H(c)=H(\alpha)+\log2$ and $\KL(c\|u_Q)=\log6-H(c)=\log3-H(\alpha)$.  The multiset of the numbers $|P_k|_v/|P_1P_2P_3|_v^{1/3}$ is $N_v(\lambda_Q)$, by~(a).  At an infinite place, with $T_v=1/(2s)$ and the Gibbs formula $\max_\alpha[\ip\alpha y+H(\alpha)]=\log\sum_ke^{y_k}$, the local maximum of Proposition~\ref{prop:visA}(1) is
\[
\begin{aligned}
\frac1{2s}\max_\alpha\Bigl[\sum_k\alpha_ks\log|P_k|_v+H(\alpha)\Bigr]-\frac1{2s}\log3-\frac16\log|P_1P_2P_3|_v
&=\frac1{2s}\log\Bigl(\frac13\sum_k\Bigl(\frac{|P_k|_v}{|P_1P_2P_3|_v^{1/3}}\Bigr)^s\Bigr)\\
&=\tfrac12g_{s,v}(\lambda_Q),
\end{aligned}
\]
and at a finite place it is $\frac12\max_k\log|P_k|_v-\frac16\log|P_1P_2P_3|_v=\frac12g_{s,v}(\lambda_Q)$.  Summing with Proposition~\ref{prop:visA}(1) gives the formula.
\end{proof}

For a place $v$ let $x_v=(\log|d_B|_v)_{B\in\ch_m}$, let $A_m\subseteq\mathbb R^{\ch_m}$ be the span of the all-ones vector and the vectors $(\mathbf 1[i\in B])_B$, $1\le i\le M$, and let
\[
d_v=\min_{\varphi\in A_m}\max_{B\in\ch_m}|x_{v,B}-\varphi_B|,\qquad M_v=\max_Q\Bigl(\max_k\log|P_k|_v-\min_k\log|P_k|_v\Bigr),
\]
the maximum over the six-chart sets, with $M_v=0$ if there is none.  The spread $\max_k\log|P_k|_v-\min_k\log|P_k|_v$ does not depend on the order of $D$, by the proof of Lemma~\ref{lem:sixchart}(a).

\begin{proposition}[The six-chart test]\label{prop:sixtest}
Let $r=\min(n,M-n)$.  If $r\ge1$, then $\frac14M_v\le d_v\le\frac{r^2-1}2M_v$ at every place $v$; if $r=0$, then $d_v=0$.
\end{proposition}

\begin{proof}
If $r=0$ there is one active chart and $d_v=0$.  Let $r\ge1$.  \emph{Lower bound.}  For a six-chart set, $\log|P_1|_v-\log|P_2|_v=x_{v,C\cup a_1a_2}+x_{v,C\cup a_3a_4}-x_{v,C\cup a_1a_3}-x_{v,C\cup a_2a_4}$, and every $\varphi\in A_m$ gives $0$ in the same combination, since both pairs of charts contain each element the same number of times; so $|\log|P_1|_v-\log|P_2|_v|\le4\max_B|x_{v,B}-\varphi_B|$, and likewise for the other differences.  Hence $M_v\le4d_v$.

\emph{Upper bound.}  Let $A_0$ be as in Lemma~\ref{lem:active}.  Its columns in $B_0$ form the identity matrix, by its construction; so, listing $B_0$ first, $A_0=[\,\mathrm I\mid A\,]$ with $A\in K^{B_0\times E_0}$, $E_0=\{1,\dots,M\}\smallsetminus B_0$.  For $R\subseteq B_0$ and $C'\subseteq E_0$ with $|R|=|C'|$, the maximal minor of $A_0$ on $(B_0\smallsetminus R)\cup C'$ is $\pm$ the minor of $A$ on the rows $R$ and the columns $C'$, by Laplace expansion along the identity columns.  Put $g(B)=\log|\det(A_0)_B|_v=x_{v,B}-x_{v,B_0}$ for $B\in\ch_m$.  Let $G$ be the bipartite graph on $B_0\sqcup E_0$ with an edge $\{i,j\}$ when $A_{ij}\ne0$, that is, when $B_0-i+j\in\ch_m$, with weight $w_{ij}=\log|A_{ij}|_v=g(B_0-i+j)$.  For a cycle of $G$ through the rows $i_1,\dots,i_h$ and the columns $j_1,\dots,j_h$, with edges $\{i_t,j_t\}$ and $\{i_{t+1},j_t\}$ (indices modulo $h$, $h\ge2$), put $\Lambda=\sum_t(w_{i_tj_t}-w_{i_{t+1}j_t})$, and $a_t=A_{i_tj_t}$, $b_t=A_{i_{t+1}j_t}$.

\emph{(i) Chordless cycles.}  If the cycle has no chord, the submatrix $S$ of $A$ on its rows and columns has the non-zero entries $a_t$, $b_t$ only, and the only permutations contributing to $\det S$ are the two perfect matchings of the cycle; so $\det S=\pm\prod_ta_t\pm\prod_tb_t$.  If $\det S=0$, then $\Lambda=0$.  Otherwise let $C=(B_0\smallsetminus\{i_1,\dots,i_h\})\cup\{j_3,\dots,j_h\}$ and $D=\{i_1,i_2,j_1,j_2\}$.  The maximal minors of $A_0$ on $C\cup\{x,y\}$, $\{x,y\}\subset D$, are, up to sign, the minors of $S$ on the corresponding rows and columns: for $\{j_1,j_2\}$ it is $\det S$; for $\{i_1,i_2\}$ the minor on the rows $i_3,\dots,i_h$ and columns $j_3,\dots,j_h$, which is triangular, $\prod_{t\ge3}a_t$; for $\{i_1,j_2\}$ the triangular minor $\prod_{t\ge2}a_t$; for $\{i_2,j_1\}$, expanding along the column $j_1$, $a_1\prod_{t\ge3}a_t$; for $\{i_1,j_1\}$, along the column $j_1$, $b_1\prod_{t\ge3}a_t$; and for $\{i_2,j_2\}$, where each column $j_2,\dots,j_h$ in turn has only one available row, $\prod_{t\ge2}b_t$.  All six are non-zero, so $(C,D)$ is a six-chart set; its matchings $\{i_1j_2\mid i_2j_1\}$ and $\{i_1j_1\mid i_2j_2\}$ have products $\pm(\prod_ta_t)\prod_{t\ge3}a_t$ and $\pm(\prod_tb_t)\prod_{t\ge3}a_t$, up to the common factor $d_{B_0}^{-2}$, so $|\Lambda|$ is at most the spread of $(C,D)$, and $|\Lambda|\le M_v$.

\emph{(ii) All cycles.}  We show $|\Lambda|\le(h-1)M_v$ for every simple cycle of length $2h$, by induction on $h$; for a chordless cycle it follows from~(i).  A chord splits the cycle into two simple cycles of lengths $2h_1,2h_2$ with $h_1+h_2=h+1$ and $2\le h_1,h_2<h$; traversing them in the directions induced by the original cycle, the chord occurs with opposite signs, so $\Lambda$ is the sum of their alternating sums, and $|\Lambda|\le(h_1-1+h_2-1)M_v=(h-1)M_v$.

\emph{(iii) Potentials.}  Put $\epsilon=\frac{r-1}{2r}M_v$.  A simple cycle of $G$ has $h\le r$, since it uses $h$ rows and $h$ columns, so $(h-1)M_v\le2h\epsilon$.  Let $\Gamma$ be the directed graph on $B_0\sqcup E_0$ with arcs $i\to j$ of weight $w_{ij}+\epsilon$ and $j\to i$ of weight $-w_{ij}+\epsilon$ for every edge $\{i,j\}$.  A simple directed cycle of $\Gamma$ either uses one edge in both directions, of weight $2\epsilon\ge0$, or traverses a simple cycle of $G$, of weight $\pm\Lambda+2h\epsilon\ge0$; every closed directed walk decomposes into simple directed cycles, so $\Gamma$ has no cycle of negative weight.  Adding a vertex with arcs of weight $0$ to all vertices, the least weight $s_x$ of a path from it to $x$ exists and satisfies $s_y\le s_x+(\text{weight of }x\to y)$ for every arc; so $|s_j-s_i-w_{ij}|\le\epsilon$ for every edge.  Put $\varphi(B)=\sum_{e\in B}s_e-\sum_{e\in B_0}s_e$, an element of $A_m$, and $\hat g=g-\varphi$.  Then $\hat g(B_0)=0$ and $|\hat g(B_0-i+j)|\le\epsilon$ for every edge.

\emph{(iv) Approximate exchange.}  We show: for $X,Y\in\ch_m$ with $h=|X\smallsetminus Y|\ge1$ and every $i\in X\smallsetminus Y$ there is $j\in Y\smallsetminus X$ with $X-i+j$, $Y-j+i\in\ch_m$ and
\begin{equation}\label{eq:approxexch}
|g(X)+g(Y)-g(X-i+j)-g(Y-j+i)|\le(h-1)M_v .
\end{equation}
The same holds for $\hat g$, since elements of $A_m$ vanish in this combination.  For $h=1$, take the element $j$ of $Y\smallsetminus X$; then $X-i+j=Y$ and $Y-j+i=X$.  Let $h\ge2$ and choose $k\in X\smallsetminus Y$, $k\ne i$.  By the exchange property of the bases of a matroid there is $l\in Y\smallsetminus X$ with $X-k+l\in\ch_m$; we choose such an $l$ with $X-i+l\notin\ch_m$ if one exists.  Put $X'=X-k+l$; then $|X'\smallsetminus Y|=h-1$ and $i\in X'\smallsetminus Y$, so by induction there is $j\in Y\smallsetminus X'$, hence $j\in Y\smallsetminus X$ and $j\ne l$, with $X'-i+j$, $Y-j+i\in\ch_m$ and~\eqref{eq:approxexch} for $X',Y$ with $(h-2)M_v$.  The six sets with common part $X\smallsetminus\{i,k\}$ and labels $i,k,l,j$ have the three matching products $\det X\det(X'-i+j)$, $\det X'\det(X-i+j)$ and $\det(X-k+j)\det(X-i+l)$, with $\det$ the maximal minors of $A_0$, related by the three-term relation of Lemma~\ref{lem:sixchart}(a), with signs.  The first is non-zero.  If the third vanishes, the second is $\pm$ the first, so $X-i+j\in\ch_m$ and the first two have equal absolute values.  If the third is non-zero, then $X-k+j\in\ch_m$, so $j$ is an admissible choice for $l$, and $X-i+l\in\ch_m$; by the rule for choosing $l$, $X-i+j\in\ch_m$ as well; then all six sets are active charts and form a six-chart set, so the logarithms of the absolute values of the first two products differ by at most $M_v$.  In both cases $|g(X)+g(X'-i+j)-g(X')-g(X-i+j)|\le M_v$, and adding the induction estimate gives~\eqref{eq:approxexch}.

\emph{(v) Conclusion.}  We show $|\hat g(X)|\le h\epsilon+\frac{h(h-1)}2M_v$ for $X\in\ch_m$ with $h=|X\smallsetminus B_0|$, by induction on $h$; for $h=0$, $\hat g(B_0)=0$.  For $h\ge1$ take $i\in X\smallsetminus B_0$ and $j$ as in~(iv) for $Y=B_0$; then $B_0-j+i$ is joined to $B_0$ by an edge, so $|\hat g(B_0-j+i)|\le\epsilon$, and $|(X-i+j)\smallsetminus B_0|=h-1$, so by~(iv) and induction $|\hat g(X)|\le(h-1)\epsilon+\frac{(h-1)(h-2)}2M_v+\epsilon+(h-1)M_v$, as claimed.  As $h\le r$, $|\hat g(X)|\le r\epsilon+\frac{r(r-1)}2M_v=\frac{r^2-1}2M_v$.  Since $x_v-\hat g=\varphi+x_{v,B_0}\mathbf 1\in A_m$, $d_v\le\frac{r^2-1}2M_v$.
\end{proof}

\begin{theorem}[Packing of four-line defects]\label{thm:packing}
Let the lines, $m$, $\ch_m$ and $c^*$ be as above, and let $\gamma$ be as in Theorem~\ref{thm:second}.
\begin{enumerate}[label=(\arabic*)]
\item Let $p\in\cl(m)$ with $p_B>0$ for every $B\in\ch_m$, let $s>0$, and let $\theta_Q\ge0$, indexed by the six-chart sets, satisfy $\sum_{Q\ni B}\theta_Q\le p_B$ for every $B\in\ch_m$.  Then
\[
\cV_{2s,p}(d;\mathbf 1)\ \ge\ 3\sum_Q\theta_Q\,G_s(\lambda_Q),
\]
where $\cV_{2s,p}(d;\mathbf 1)$ is the visibility height of~\S\ref{subsec:visA} for $I=\ch_m$, $u_B=\mathbf 1_B$, $b_B=d_B$, $p$ and $\rho=2s$.
\item Let $p_{\min}=\min_{B\in\ch_m}c^*_B$.  If $\capa(\ell;m)>\frac12\beta(m)$, then
\[
\capa(\ell;m)-\tfrac12\beta(m)\ \ge\ 3\,p_{\min}\,\gamma .
\]
\item Equality holds in~(2) if and only if there are disjoint sets $C,D$ with $C\cup D=\{1,\dots,M\}$, $|C|=n-2$ and $|D|=4$, such that $\ch_m$ consists of the six charts $C\cup\{a,b\}$, $\{a,b\}\subset D$ (so that the active matroid is the direct sum of the uniform matroid of rank $2$ on $D$ and the $n-2$ coloops $C$), $m_i=1$ for $i\in C$ and $m_i=\frac12$ for $i\in D$, and $\cJ(\lambda_Q)=1$ for $Q=(C,D)$.  In that case $c^*$ is uniform on $\ch_m$ and $p_{\min}=\frac16$.  In particular the constant $3\gamma$ in~(2) cannot be increased.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In this proof $\Dv_\infty(q,y)$ and $\Dv_{\mathrm f}(q,y)$ are given by the formulas of~\S\ref{subsec:khdefects} for every probability vector $q$ on $\ch_m$, the maximum in $\Dv_{\mathrm f}$ always running over all of $\ch_m$; both are non-negative.  At fixed $y$, $q\mapsto\Dv_\infty(q,y)$ is concave, the logarithm being concave, and $q\mapsto\Dv_{\mathrm f}(q,y)$ is affine.  Put $r_B=p_B-\sum_{Q\ni B}\theta_Q\ge0$.  Then $p=\sum_Q6\theta_Q\,u_Q+\sum_Br_B\,\delta_B$, a convex combination ($\sum_Q6\theta_Q+\sum_Br_B=1$), where $u_Q$ is extended by $0$ and $\delta_B$ is the point mass.  Hence, for every $y$ and every place,
\[
\Dv_v(p,y)\ \ge\ \sum_Q6\theta_Q\,\Dv_v(u_Q,y)+\sum_Br_B\,\Dv_v(\delta_B,y)\ \ge\ \sum_Q6\theta_Q\,\Dv^Q_v(u_Q,y|_Q),
\]
where $\Dv^Q_v$ is computed on the index set $Q$: at an infinite place $\Dv_\infty(u_Q,y)=\Dv^Q_\infty(u_Q,y|_Q)$, and at a finite place $\max_{\ch_m}y\ge\max_Qy$.  For a family $(a_v)$ put $y_v=x_v+U^{\mathsf T}a_v$; then $y_v|_Q$ is the corresponding vector for $Q$, and summing,
\[
\sum_vn_v\Dv_v(p,y_v)\ \ge\ \sum_Q6\theta_Q\sum_vn_v\Dv^Q_v(u_Q,y_v|_Q)\ \ge\ \sum_Q6\theta_Q\,\cV_{2s,u_Q}(d;\mathbf 1)=3\sum_Q\theta_QG_s(\lambda_Q),
\]
by Lemma~\ref{lem:sixchart}(b).  Taking the infimum over $(a_v)$ gives~(1).

(2) By Proposition~\ref{prop:visB}(2), $\capa(\ell;m)-\frac12\beta(m)=\cV_{2,c^*}(d;\mathbf 1)>0$, so by Proposition~\ref{prop:visA}(1) some local minimum is positive: at some place $v$ no vector $x_v+U^{\mathsf T}a$ is constant on $\ch_m$, that is, $x_v\notin A_m$ and $d_v>0$.  By Proposition~\ref{prop:sixtest}, $M_v>0$, so there is a six-chart set $Q$ whose three numbers $|P_k|_v$ are not all equal.  Then $\lambda_Q$ is not a primitive sixth root of unity, for which $|\lambda|_v=|1-\lambda|_v=1$, and $\lambda_Q\ne0,1$; by Theorem~\ref{thm:second}(1), $G_1(\lambda_Q)=\hat h_4(\lambda_Q)-\log\frac32\ge\gamma$.  With $\theta_Q=p_{\min}$ and all other $\theta$ equal to $0$, (1) for $p=c^*$ and $s=1$ gives $\cV_{2,c^*}(d;\mathbf 1)\ge3p_{\min}G_1(\lambda_Q)\ge3p_{\min}\gamma$.

(3) \emph{Sufficiency.}  If $\ch_m$ and $m$ are as stated, then $\cl(m)$ is the set of laws on the six charts with marginals $\frac12$ on $D$; by the proof of Lemma~\ref{lem:sixchart}(b) these are $c_B=\alpha_k/2$, with entropy $H(\alpha)+\log2$, so $c^*$ is uniform and $p_{\min}=\frac16$.  By Proposition~\ref{prop:visB}(2), Lemma~\ref{lem:sixchart}(b) and Theorem~\ref{thm:second}(2), $\capa(\ell;m)-\frac12\beta(m)=\frac12G_1(\lambda_Q)=\frac12\gamma=3\cdot\frac16\cdot\gamma>0$.

\emph{Necessity.}  Suppose $\capa(\ell;m)-\frac12\beta(m)=3p_{\min}\gamma$, and let $Q=(C,D)$ and $\theta_Q=p_{\min}$ be as in the proof of~(2).  Then the inequalities of that proof are equalities; in particular $G_1(\lambda_Q)=\gamma$, so $\cJ(\lambda_Q)=1$ by Theorem~\ref{thm:second}(2).  Let $(a_v)$ attain $\cV_{2,c^*}(d;\mathbf 1)$ (Proposition~\ref{prop:visA}(1)) and $y_v=x_v+U^{\mathsf T}a_v$.  Equality in the chain of~(1), whose two steps are sums over the places of inequalities between non-negative terms, forces equality at every place in the first step, and at every place $y_v|_Q$ minimizes $a\mapsto\Dv^Q_v(u_Q,(x_v+U^{\mathsf T}a)|_Q)$.  Fix an infinite place $v$ and write $y=y_v$.

(a) At the minimum the gradient vanishes, so, as in the proof of Proposition~\ref{prop:visA}, the law proportional to $(e^{2y_B})_{B\in Q}$ lies in $\cl_u(m_Q)$; by the proof of Lemma~\ref{lem:sixchart}(b) it takes equal values on complementary charts, so $e^{y_B}=e^{y_{B'}}$ for complementary $B,B'$.  Let $\ell_k$ be this common value on the matching $k$.  Since $\mathbf 1_B+\mathbf 1_{B'}=2\cdot\mathbf 1_C+\mathbf 1_D$ for every matching, $\ell_k^2=|P_k|_ve^{\ip{2\mathbf 1_C+\mathbf 1_D}{a_v}}$, so $(\ell_1^2,\ell_2^2,\ell_3^2)$ is proportional to $(|P_1|_v,|P_2|_v,|P_3|_v)$, whose multiset is proportional to $N_v(\lambda_Q)$.  As $\cJ(\lambda_Q)=1$, the conjugate $\sigma_v\lambda_Q$ is a root of~\eqref{eq:sextic}, and by the proof of Theorem~\ref{thm:second}(2) the numbers $1,|\sigma_v\lambda_Q|,|1-\sigma_v\lambda_Q|$ are proportional to $1,1,\tau$ in some order.  So two of the $\ell_k$ are equal to some $S>0$ and the third is $L$ with $L^2/S^2=\tau$; as $1<\tau<2$, $L\ne S$ and $L^2\ne2S^2$.

(b) Equality in the first step at $v$ is equality in the concavity of the logarithm: $\frac12\log\bigl(6\theta_Q\cdot\frac16\sum_{B\in Q}e^{2y_B}+\sum_Br_Be^{2y_B}\bigr)\ge6\theta_Q\cdot\frac12\log\bigl(\frac16\sum_{B\in Q}e^{2y_B}\bigr)+\sum_Br_By_B$ is an equality only if $e^{2y_B}=\frac16\sum_{B'\in Q}e^{2y_{B'}}=\frac16(4S^2+2L^2)$ whenever $r_B>0$.  This number, $R^2$, lies strictly between $S^2$ and $L^2$.  So no $B\in Q$ has $r_B>0$, that is, $c^*_B=p_{\min}$ for $B\in Q$; and every $B\in\ch_m\smallsetminus Q$ has $r_B=c^*_B>0$, hence $e^{y_B}=R$.

(c) Let $A_0$ be as in Lemma~\ref{lem:active}, embedded in $\mathbb C^{n\times M}$ by $\sigma_v$, and let $z'_e=e^{a_{v,e}}A_0e_e$ be its tilted columns.  Then $|\det(z'_e)_{e\in B}|=e^{y_B}/|d_{B_0}|_v$ for $B\in\ch_m$, and $\det(z'_e)_{e\in B}=0$ for other $n$-sets $B$.  Let $E=\{1,\dots,M\}\smallsetminus(C\cup D)$, and $\pi$ the projection of $\mathbb C^n$ onto $\mathbb C^n/\operatorname{span}(z'_c:c\in C)\cong\mathbb C^2$; as in Lemma~\ref{lem:sixchart}(a), $\det(z'_C,z'_a,z'_b)=\kappa\det(\pi z'_a,\pi z'_b)$ with $\kappa\ne0$.  Suppose some $e\in E$ has $\pi z'_e\ne0$.  If $\pi z'_e=\mu\,\pi z'_a$ for some $a\in D$, the three sets $C\cup\{e,b\}$, $b\in D\smallsetminus\{a\}$, have determinants of absolute value $|\mu|$ times those of $C\cup\{a,b\}$, which are non-zero; so they are active charts outside $Q$, with the common tilted modulus $R$; but the three charts $C\cup\{a,b\}$ lie in the three different matchings, so their tilted moduli are $\ell_1,\ell_2,\ell_3$, which take both values $S\ne L$; a contradiction.  Otherwise $\det(\pi z'_e,\pi z'_a)\ne0$ for all $a\in D$, the four sets $C\cup\{e,a\}$ are active charts outside $Q$, and the four numbers $|\det(\pi z'_e,\pi z'_a)|$ are equal.  After a linear change of coordinates of $\mathbb C^2$, which multiplies all these determinants by one constant, $\pi z'_e=(1,0)$, and then the second coordinates of the $\pi z'_a$, $a\in D$, have a common absolute value $\rho>0$.  Multiplying each $\pi z'_a$ by a complex number of absolute value $1/\rho$ we get vectors $(\zeta_a,1)$ with $|\det((\zeta_a,1),(\zeta_b,1))|=|\zeta_a-\zeta_b|$ proportional to the tilted moduli of the charts $C\cup\{a,b\}$.  So the six distances between the four points $\zeta_a\in\mathbb C$ are $L'$ on one matching $\{a,b\},\{c,d\}$ and $S'$ on the other four pairs, with $L'^2/S'^2=\tau$.  The points $\zeta_c\ne\zeta_d$ are at distance $S'$ from both $\zeta_a$ and $\zeta_b$, which are at distance $L'$; so they are the two intersection points of the circles of radius $S'$ about $\zeta_a$ and $\zeta_b$, and $|\zeta_c-\zeta_d|^2=4S'^2-L'^2$.  This is $L'^2$, so $L'^2=2S'^2$, a contradiction.  Hence $\pi z'_e=0$ for every $e\in E$: in the active matroid, the rank of $C\cup E$ is $n-2$.

(d) List $B_0$ first, so that $A_0=[\,\mathrm I\mid A\,]$ as in the proof of Proposition~\ref{prop:sixtest}, and let $A'_0=[\,-A^{\mathsf T}\mid\mathrm I\,]$.  For an $n$-set $B=(B_0\smallsetminus R)\cup C'$, $R\subseteq B_0$, $C'\subseteq E_0$, the maximal minor of $A'_0$ on the complement $R\cup(E_0\smallsetminus C')$ of $B$ is, by Laplace expansion along its identity columns, $\pm\det(-A^{\mathsf T})_{C',R}=\pm\det A_{R,C'}=\pm\det(A_0)_B$.  So the columns of $A'_0$ represent the dual of the active matroid, whose bases are the complements of the active charts, and for the tilted columns $e^{-a_{v,e}}A'_0e_e$ the absolute values of the maximal minors on complements of active charts are $e^{-\sum_ea_{v,e}}$ times those of the tilted columns $z'_e$.  The complements of the six charts of $Q$ are the six sets $E\cup\{c,d\}$, $\{c,d\}\subset D$, with the same matchings; by~(a) and~(b), their tilted moduli take two values in the ratio $L/S$ on the matchings as before, and all other complements of active charts have one common tilted modulus.  The argument of~(c), which used only these facts, with $(C,E)$ replaced by $(E,C)$, shows that in the dual matroid the rank of $E\cup C$ is $|E|$.  For a matroid of rank $n$ on $\{1,\dots,M\}$ the dual rank of a set $Y$ is $|Y|-n+\operatorname{rk}(Y^c)$: the bases of the dual are the complements of the bases $B$, $|Y\smallsetminus B|=|Y|-|Y\cap B|$, and the least value of $|Y\cap B|$ is $n-\operatorname{rk}(Y^c)$, since $B\cap Y^c$ is independent and a maximal independent subset of $Y^c$ extends to a basis.  With $Y=C\cup E$, $|E|=(n-2+|E|)-n+\operatorname{rk}(D)$, so $\operatorname{rk}(D)=2$.

(e) So the tilted columns of $D$ span a plane $\Pi_D$, those of $C\cup E$ span the $(n-2)$-dimensional space $\Pi_C=\operatorname{span}(z'_c:c\in C)$, and $\mathbb C^n=\Pi_D\oplus\Pi_C$.  An $n$-set $B$ is therefore an active chart if and only if $B\cap D$ consists of two independent columns of $\Pi_D$ and $B\cap(C\cup E)$ is a basis of $\Pi_C$; all six pairs in $D$ are independent.  Suppose $C'\ne C$ is another basis of $\Pi_C$ contained in $C\cup E$.  Then $Q'=(C',D)$ is a six-chart set; the charts of $Q$ and of $Q'$ are distinct, as their intersections with $C\cup E$ are; and the matching products of $Q'$ are a common non-zero multiple of those of $Q$, since $\det(z'_{C'},z'_a,z'_b)=\kappa'\det(\pi z'_a,\pi z'_b)$ with the same projection $\pi$, so that $\lambda_{Q'}=\lambda_Q$ and $G_1(\lambda_{Q'})=\gamma$.  Then $\theta_Q=\theta_{Q'}=p_{\min}$ is admissible in~(1), which gives $\capa(\ell;m)-\frac12\beta(m)\ge6p_{\min}\gamma>3p_{\min}\gamma$, a contradiction.  So $C$ is the only basis of $\Pi_C$ inside $C\cup E$, and every $e\in E$ lies in no active chart; as every index lies in an active chart, $E=\emptyset$.  Hence $\ch_m$ consists of the six charts of $Q$, which all have $c^*_B=p_{\min}$ by~(b), so $p_{\min}=\frac16$, $c^*$ is uniform, $m_i=\sum_{B\ni i}c^*_B$ is $1$ on $C$ and $\frac12$ on $D$, and $\cJ(\lambda_Q)=1$.  Finally, equality in~(2) occurs for such configurations, for instance for four lines in a plane whose cross-ratio is a root of~\eqref{eq:sextic}, with weights $\frac12$; so $3\gamma$ cannot be replaced by a larger constant.
\end{proof}

For four lines in a plane with weights $\frac12$, (2) and~(3) are Theorem~\ref{thm:second} for $\hat h_4=2\capa(\ell;\frac12,\frac12,\frac12,\frac12)$, with $p_{\min}=\frac16$ and $\frac12\beta=\frac12\log\frac32$.

\section{The adelic Brascamp--Lieb constant}
\label{sec:adelicBL}

\subsection{Setting}
\label{subsec:adelicsetting}
Throughout this section $K$ is a number field, $V=K^d$ with $d\ge1$ and standard basis $e_1,\dots,e_d$, $W_1,\dots,W_M$ are non-zero subspaces of $V$ of dimensions $r_i$, whose $K$-bases are written as the columns of matrices $Z_i\in K^{d\times r_i}$, and $m_i>0$ are weights with $\sum_im_ir_i=d$ and $(\mathrm{BL}_K)$, as in Theorem~\ref{thm:visC}.  Put $B_i=Z_i^{\mathsf T}$, a surjective linear map $K^d\to K^{r_i}$; under the identification of $K^d$ with $V^*$ by the dual basis, $B_i$ is the restriction map $V^*\to W_i^*$ in the basis dual to the columns of $Z_i$.  For lines, $r_i=1$, $Z_i=z_i$ and $B_ix=\ip{z_i}x$.  Taking $U=W_1+\dots+W_M$ in $(\mathrm{BL}_K)$ gives $d=\sum_im_ir_i\le\dim U$, so the $W_i$ span $V$ and $\bigcap_i\ker B_i=0$; taking $U=W_i$ gives $m_i\le1$.

\emph{Local terms.}  At a place $v$ and for a norm $g$ on $K_v^d$, Euclidean or Hermitian if $v\mid\infty$ and ultrametric if $v\nmid\infty$, put
\[
\Phi_v(g;W,m)=\sum_im_i\log\|\omega_i\|_g-\log\|e_1\wedge\dots\wedge e_d\|_g ,
\]
where $\omega_i$ is the wedge of the columns of $Z_i$ and $\|\omega_i\|_g$ is the determinant norm of the restriction of $g$ to $W_i\otimes K_v$.  At an infinite place, if $\|x\|_g^2=x^*Gx$ with $G$ positive definite Hermitian (real symmetric at a real place), then $\|\omega_i\|_g^2=\det(Z_i^*GZ_i)$ and $\|e_1\wedge\dots\wedge e_d\|_g^2=\det G$.  For lines, $\Phi_v(g;W,m)$ is the local term $\Phi_v(g)$ of~\S\ref{subsec:positions}, and at a finite place it is the function $\Phi(g;W,m)$ of~\S\ref{sec:DVF}.  For a position $g$ on $V$ (\S\ref{subsec:visC}), the definitions of $\Delta_g$ and $J_g(W;m)$ give $J_g(W;m)=\sum_vn_v\Phi_v(g_v;W,m)$, a sum with finitely many non-zero terms.

\emph{Measures.}  At a place $v$ give $K_v$ the Haar measure $dx_v$ that is Lebesgue measure if $K_v=\mathbb R$, Lebesgue measure on $\mathbb C=\mathbb R^2$ if $K_v=\mathbb C$, and has $\operatorname{vol}(\mathcal O_v)=1$ if $v$ is finite, and give $K_v^k$ the product measure.  Then $\operatorname{vol}(AE)=|\det A|_v^{[K_v:\mathbb Q_v]}\operatorname{vol}(E)$ for $A\in\GL_k(K_v)$, with $|\cdot|_v$ as in~\S1.4.  At an infinite place this is the change of variables formula, the real determinant of a complex matrix $A$ being $|\det A|^2$.  At a finite place, write $A=PDQ$ with $P,Q\in\GL_k(\mathcal O_v)$ and $D$ diagonal (elementary divisors over the principal ideal domain $\mathcal O_v$); $P$ and $Q$ preserve $\mathcal O_v^k$ and hence the measure, and for a diagonal entry $a$, $\operatorname{vol}(a\mathcal O_v)=[\mathcal O_v:a\mathcal O_v]^{-1}=q^{-\operatorname{ord}(a)}=|a|_v^{[K_v:\mathbb Q_v]}$, where $q$ is the order of the residue field, because $|\varpi|_v=p^{-1/e}$ for a uniformizer $\varpi$ and $q=p^f$ with $ef=[K_v:\mathbb Q_p]$.  On $\mathbb A_K^k$ we take the product measure $\prod_vdx_v$: for every finite set $S$ of places containing the infinite places, its restriction to the open subgroup
\[
\mathbb A_S^k=\prod_{v\in S}K_v^k\times\prod_{v\notin S}\mathcal O_v^k
\]
is the product of the measures on the $K_v^k$, $v\in S$, and of the Haar probability measures on the $\mathcal O_v^k$, $v\notin S$.  We write $K_S^k=\prod_{v\in S}K_v^k$, with the product measure.  Since $\sum_im_ir_i=d$, multiplying the Haar measure of $F$ by a constant multiplies both sides of the inequality defining $C_F(Z;m)$ below by the same factor, so $C_v$ and $C_{\mathbb A}$ do not depend on the normalization of the Haar measures; the normalization $\operatorname{vol}(\mathcal O_v)=1$ at almost all finite places is needed only to define the product measure on $\mathbb A_K$.

\emph{Constants.}  For $F=K_v$, $F=K_S$ or $F=\mathbb A_K$ put
\[
C_F(Z;m)=\sup_{f}\frac{\displaystyle\int_{F^d}\prod_if_i(B_ix)^{m_i}\,dx}{\displaystyle\prod_i\Bigl(\int_{F^{r_i}}f_i\Bigr)^{m_i}},
\]
the supremum over measurable functions $f_i:F^{r_i}\to[0,\infty)$ with $0<\int f_i<\infty$, and write $C_v=C_{K_v}(Z;m)$ and $C_{\mathbb A}=C_{\mathbb A_K}(Z;m)$.  As $0<m_i\le1$, putting $F_i=f_i^{m_i}$ turns $C_F$ into the best constant in $\int\prod_iF_i(B_ix)\,dx\le C\prod_i\|F_i\|_{L^{1/m_i}}$, the usual form of a Brascamp--Lieb inequality~\cite{BCCT}.  In each case $B_i$ pulls null sets back to null sets.  Indeed, choose $h\in\GL_d(K)$ with $B_ih=[\,\mathrm I_{r_i}\mid0\,]$; then $B_i\circ h$ is a coordinate projection, whose preimages of null sets are null by Tonelli's theorem, and $x\mapsto hx$ multiplies the measure on $K_v^d$ by $|\det h|_v^{[K_v:\mathbb Q_v]}>0$, and preserves the measure on $\mathbb A_K^d$: for $S$ containing the places at which $h$ or $h^{-1}$ has a non-integral entry, $h$ preserves $\mathbb A_S^d$ and multiplies its measure by $\prod_{v\in S}|\det h|_v^{[K_v:\mathbb Q_v]}=\prod_v|\det h|_v^{[K_v:\mathbb Q_v]}=1$, by the product formula.  Consequently changing an $f_i$ on a null set changes neither side of the ratio, and we may take the $f_i$ to be Borel functions.  With the conventions $0\cdot\infty=0$ and $a\cdot\infty=\infty$ for $a>0$, the inequality $\int\prod_if_i(B_ix)^{m_i}dx\le C_F\prod_i(\int f_i)^{m_i}$ then holds for all Borel functions $f_i$ with values in $[0,\infty]$: if some $\int f_i=0$, then $f_i=0$ almost everywhere and the left side is $0$; otherwise, if some $\int f_i=\infty$, the right side is $\infty$; and if every $\int f_i$ is finite and positive, each $f_i$ is finite almost everywhere and may be changed on a null set.

\begin{theorem}[Adelic Brascamp--Lieb constant]\label{thm:adelicBL}
In the setting of~\S\ref{subsec:adelicsetting}:
\begin{enumerate}[label=(\arabic*)]
\item For every place $v$,
\[
C_v=\exp\Bigl(-[K_v:\mathbb Q_v]\inf_g\Phi_v(g;W,m)\Bigr),\qquad\text{that is,}\qquad\log C_v^{-1/[K_v:\mathbb Q_v]}=\inf_g\Phi_v(g;W,m),
\]
the infimum over the Euclidean or Hermitian norms on $K_v^d$ if $v\mid\infty$ and over the ultrametric norms on $K_v^d$ if $v\nmid\infty$.  In particular $0<C_v<\infty$, and $C_v=1$ for all but finitely many $v$.  At a finite place $v$ there is an $\mathcal O_v$-lattice $\Lambda\subset K_v^d$ such that the indicator functions of the lattices $B_i\Lambda$ attain $C_v$ and the lattice norm of $\Lambda^\vee=\{x\in K_v^d:x^{\mathsf T}\Lambda\subseteq\mathcal O_v\}$ attains $\inf_g\Phi_v(g;W,m)$.
\item $C_{\mathbb A}=\prod_vC_v=\exp\bigl(-[K:\mathbb Q]\capa(W;m)\bigr)$.  Equivalently $\sum_vn_v\log C_v^{-1/[K_v:\mathbb Q_v]}=\capa(W;m)$; and $\capa(W;m)=\sum_vn_v\inf_g\Phi_v(g;W,m)$.  The constant $C_{\mathbb A}$ does not depend on the bases $Z_i$ or on the coordinates of $V$.
\item $C_{\mathbb A}\le1$.  Equality $C_{\mathbb A}=1$ holds if and only if $\capa(W;m)=0$, and if and only if $V$ has a complete flag of tight $K$-subspaces.  If $C_{\mathbb A}<1$ and $D\ge1$ is an integer with $Dm_i\in\mathbb Z$ for all $i$, then $C_{\mathbb A}\le\exp\bigl(-[K:\mathbb Q]/(16\,D\,d^{d+7})\bigr)$.
\item For lines, where the hypotheses say that $z_1,\dots,z_M$ span $K^d$ and that $m$ lies in the base polytope, $-\log C_v=[K_v:\mathbb Q_v]\max_{c\in\cl(m)}\ip c{x_v}$ at a finite place, and
\[
-\log C_v=[K_v:\mathbb R]\Bigl(\max_{c\in\cl(m)}\bigl[\ip c{x_v}+\tfrac12H(c)\bigr]+\tfrac12\sum_im_i\log m_i\Bigr)
\]
at an infinite place; and $C_{\mathbb A}\le\exp\bigl(-[K:\mathbb Q]\,\tfrac12\beta(m)\bigr)$, with equality if and only if every torus-invariant monomial $\prod_{B\in\ch_m}d_B^{k_B}$ of active charts is a root of unity.
\end{enumerate}
\end{theorem}

The normalization in~(1) cannot be dropped: the root $C_v^{-1/[K_v:\mathbb Q_v]}$ is forced by Lebesgue measure on $\mathbb C=\mathbb R^2$, under which multiplication by $a$ scales areas by $|a|^2$, and $\sum_vn_v\log C_v$ is not $-\capa(W;m)$ in general: over $\mathbb Q(\mathrm i)$ it is $-2\capa$ for the datum of Young's inequality (Example~\ref{ex:adelicBL}).  The bound in~(4) is an upper bound for $C_{\mathbb A}$, and $C_{\mathbb A}$ has no positive lower bound depending only on the matroid and the weights (Example~\ref{ex:adelicBL}).  At a real place, (1) is Lieb's theorem~\cite{Lieb} (see~\cite[Thm.~1.9]{BCCT}) after the elimination of the input covariances in the proof below, and for lines it is Barthe's formula~\cite{Barthe} in the form of Theorem~\ref{thm:chart}(b); for rational weights and real data, the capacity of Garg, Gurvits, Oliveira and Wigderson is $C_v^{-2}$~\cite[Def.~2.6 and Lemma~4.4]{GGOW}.  At a finite place, Johnsrude proved that, for data whose kernels have trivial intersection, as here, a Brascamp--Lieb constant over a non-discrete non-archimedean local field is finite if and only if it is attained, with extremizers that may be taken to be indicator functions of the images of one lattice~\cite[Thm.~1.6 and Cor.~4.17]{Johnsrude}; our proof of~(1) at a finite place uses instead the theorem of Christ on finite abelian groups~\cite[Thm.~1.1]{Christ}, which also gives the finiteness.  For locally compact abelian groups, Bennett and Cowling factor the Brascamp--Lieb constant into a vector-group part and a totally disconnected part, among others~\cite[Thm.~1.4]{BennettCowling}, and their Example~2.6 is the ring of adeles of $\mathbb Q$~\cite[Ex.~2.6]{BennettCowling}; the product over the finite places in~(2) and the identification with the capacity are not made there.  For the datum $(x,y)\mapsto(x,y,x-y)$ of Young's inequality, Wu and Yang computed the sharp constant on every second countable locally compact group~\cite[Thm.~1.1]{WuYang}; on $\mathbb A_K$ their constant is the Euclidean constant raised to the power $[K:\mathbb Q]$, which is the case of~(2) in which every finite factor is $1$ (Example~\ref{ex:adelicBL}).  For lines and rational weights, $C_{\mathbb A}\le1$ is the bound $\capa\ge0$ of Rabindranath and Sawin~\cite[Thm.~3.5]{RabindranathSawin}, and $C_{\mathbb A}<1$ for stable zero-cycles is~\cite[Thm.~3.6]{RabindranathSawin}.

\begin{lemma}[Local terms in every rank]\label{lem:localglobal}
For every place $v$ the number $\inf_g\Phi_v(g;W,m)$ is finite.  There is a finite set $S_0$ of places, containing the infinite places, such that for every $v\notin S_0$: the matrices $Z_i$ have entries in $\mathcal O_v$ and a maximal minor in $\mathcal O_v^\times$; the maximum norm in $e_1,\dots,e_d$ attains $\inf_g\Phi_v(g;W,m)=0$; $B_i(\mathcal O_v^d)=\mathcal O_v^{r_i}$ for every $i$; and $\bigcap_iB_i^{-1}(\mathcal O_v^{r_i})=\mathcal O_v^d$.  Moreover
\[
\capa(W;m)=\sum_vn_v\inf_g\Phi_v(g;W,m).
\]
\end{lemma}

\begin{proof}
For each $i$ fix a non-zero maximal minor $\mu_i$ of $Z_i$, on a set $I_i$ of rows, and, since the $W_i$ span $V$, choose $d$ columns among the columns of all the $Z_i$ forming a basis of $K^d$, with determinant $\delta_0\ne0$.

\emph{Reduction of the dimension condition.}  Let $\bar K$ be an algebraic closure of $K$.  By the first part of the proof of Lemma~\ref{lem:complex}(a), which applies to any algebraic closure of $K$, $\sum_im_i\dim(W_i\otimes\bar K\cap U)\le\dim U$ for every $\bar K$-subspace $U$ of $\bar K^d$.  For integers $1\le k\le d-1$, $\delta_i$ with $0\le\delta_i\le\min(k,r_i)$ and $\sum_im_i\delta_i>k$, and a $k$-subset $P$ of $\{1,\dots,d\}$, let $Y$ be the $d\times k$ matrix whose rows indexed by $P$ form the identity matrix and whose other entries are independent variables, and let $I_{k,\delta,P}\subseteq K[Y]$ be the ideal generated by the minors of order $k+r_i-\delta_i+1$ of the $d\times(k+r_i)$ matrices $[\,Y\mid Z_i\,]$, for all $i$.  A zero of this ideal over a field $F\supseteq K$ gives the $k$-dimensional subspace $U$ spanned by the columns of $Y$, with $\dim(U\cap W_i\otimes F)=k+r_i-\operatorname{rk}[\,Y\mid Z_i\,]\ge\delta_i$ for all $i$, so that $\sum_im_i\dim(U\cap W_i\otimes F)>\dim U$; and every $k$-dimensional subspace is spanned by the columns of such a matrix $Y$ for some $P$ (its reduced column echelon form).  So the ideal has no zero over $\bar K$, and by Hilbert's Nullstellensatz $1$ lies in the ideal it generates in $\bar K[Y]$; as the generators have coefficients in $K$, a solution over $\bar K$ of the linear equations expressing $1=\sum_ja_jf_j$ in a fixed degree gives one over $K$, so $1=\sum_ja_jf_j$ with $a_j\in K[Y]$ and $f_j$ the generating minors.  Let $S_0$ consist of the infinite places, the finite places at which some entry of some $Z_i$ or some coefficient of some $a_j$ (for the finitely many triples $(k,\delta,P)$) is not $v$-integral, and the finite places at which some $\mu_i$ or $\delta_0$ is not a unit.  For $v\notin S_0$ let $\kappa_v$ be the residue field and $\bar Z_i$ the reduction of $Z_i$, of rank $r_i$ because $\bar\mu_i\ne0$, with column span $\bar W_i\subseteq\kappa_v^d$.  Reducing the identities $1=\sum_ja_jf_j$ modulo $v$ shows that no $k$-dimensional subspace $U$ of $\kappa_v^d$ has $\dim(U\cap\bar W_i)\ge\delta_i$ for all $i$, for any of the tuples above.  As $\dim(U\cap\bar W_i)\le\min(k,r_i)$, and as the cases $k=0$ and $k=d$ are equalities, $(\kappa_v^d;\bar W_1,\dots,\bar W_M;m)$ satisfies (BL) over $\kappa_v$.

\emph{Places outside $S_0$.}  Let $v\notin S_0$.  The columns of $Z_i$ form an $\mathcal O_v$-basis of $W_i\otimes K_v\cap\mathcal O_v^d$, since $Z_iy\in\mathcal O_v^d$ gives $y=((Z_i)_{I_i})^{-1}(Z_iy)_{I_i}\in\mathcal O_v^{r_i}$; so the reduced subspaces of~\S\ref{sec:DVF} for the lattice $\mathcal O_v^d$ are the $\bar W_i$.  By Lemma~\ref{lem:detsub} with all weights $1$, the determinant norm of $\omega_i$ for the maximum norm is the largest absolute value of a maximal minor of $Z_i$, which is $1$, and $\|e_1\wedge\dots\wedge e_d\|=1$; so the maximum norm has $\Phi_v=0$, and by Theorem~\ref{thm:residue} it minimizes $\Phi_v(\cdot;W,m)$, since the reduced configuration satisfies (BL).  The matrix $((Z_i)_{I_i})^{\mathsf T}$ lies in $\GL_{r_i}(\mathcal O_v)$, so $B_i$ maps the vectors of $\mathcal O_v^d$ supported on $I_i$ onto $\mathcal O_v^{r_i}$.  If $B_ix\in\mathcal O_v^{r_i}$ for all $i$, then $z^{\mathsf T}x\in\mathcal O_v$ for every column $z$ of every $Z_i$, in particular for the $d$ chosen columns, whose matrix lies in $\GL_d(\mathcal O_v)$; so $x\in\mathcal O_v^d$.

\emph{Finiteness.}  Clearly $\inf_g\Phi_v<\infty$.  Let $v_0$ be a place and $g_0$ a norm on $K_{v_0}^d$ of the required kind, and let $g$ be the position that is $g_0$ at $v_0$, the maximum norm at the finite places $v\ne v_0$, and the standard Euclidean or Hermitian norm at the infinite places $v\ne v_0$.  By Theorem~\ref{thm:visC}(1), $0\le J_g(W;m)=n_{v_0}\Phi_{v_0}(g_0;W,m)+\sum_{v\in S_0\smallsetminus\{v_0\}}n_v\Phi_v(g_v;W,m)$, the terms at $v\notin S_0$ being $0$.  This bounds $\Phi_{v_0}(g_0;W,m)$ below independently of $g_0$.

\emph{The decomposition.}  For every position $g$, $J_g(W;m)=\sum_vn_v\Phi_v(g_v;W,m)\ge\sum_vn_v\inf\Phi_v$, a sum with finitely many non-zero terms.  Conversely, given $\varepsilon>0$, choose $g_v$ with $\Phi_v(g_v;W,m)\le\inf\Phi_v+\varepsilon$ for $v\in S_0$ and the maximum norm for $v\notin S_0$; this is a position, and $J_g(W;m)\le\sum_vn_v\inf\Phi_v+\varepsilon\sum_{v\in S_0}n_v$.
\end{proof}

For lines, Lemma~\ref{lem:localglobal} is Theorem~\ref{thm:chart}(c).  For rational weights, the decomposition is of the form of Maculan's fundamental formula for heights on quotients~\cite[Thm.~1.6 and Cor.~1.7]{Maculan}, after Burnol~\cite{Burnol} and Zhang~\cite{ZhangGIT}, for the Pl\"ucker embeddings of the Grassmannians, with the norms induced by the norms in the definition of $\Phi_v$, up to the division by a common denominator of the weights; we do not use that formalism.

\begin{lemma}[Finite places]\label{lem:finiteBL}
Let $v$ be a finite place, $\varpi$ a uniformizer, $\kappa$ the residue field and $q=|\kappa|$.  For an $\mathcal O_v$-lattice $\Lambda\subset K_v^d$ put $\Lambda_i=B_i\Lambda$,
\[
R(\Lambda)=\frac{\operatorname{vol}(\Lambda)}{\prod_i\operatorname{vol}(\Lambda_i)^{m_i}},\qquad\Lambda^\vee=\{x\in K_v^d:x^{\mathsf T}\Lambda\subseteq\mathcal O_v\},
\]
and let $\bar B_i:\Lambda/\varpi\Lambda\to\Lambda_i/\varpi\Lambda_i$ be the reductions of $B_i$.
\begin{enumerate}[label=(\alph*)]
\item $R(\Lambda)=\exp\bigl(-[K_v:\mathbb Q_v]\,\Phi_v(\|\cdot\|_{\Lambda^\vee};W,m)\bigr)$.
\item $R$ attains its supremum over the $\mathcal O_v$-lattices.  If $\Lambda$ attains it, then $\Lambda=\bigcap_iB_i^{-1}(\Lambda_i)$; $\dim_\kappa T\le\sum_im_i\dim_\kappa\bar B_i(T)$ for every $\kappa$-subspace $T$ of $\Lambda/\varpi\Lambda$; $|A|\le\prod_i|\bar B_i(A)|^{m_i}$ for every additive subgroup $A$ of $\Lambda/\varpi\Lambda$; and the lattice norm of $\Lambda^\vee$ minimizes $\Phi_v(\cdot;W,m)$ over all ultrametric norms on $K_v^d$.
\end{enumerate}
In particular $\sup_\Lambda R(\Lambda)=\exp\bigl(-[K_v:\mathbb Q_v]\inf_g\Phi_v(g;W,m)\bigr)$.
\end{lemma}

\begin{proof}
(a) Write $\Lambda=A\mathcal O_v^d$ with $A\in\GL_d(K_v)$.  Then $\Lambda^\vee=A^{-\mathsf T}\mathcal O_v^d$, whose lattice norm is $x\mapsto\max_j|(A^{\mathsf T}x)_j|$, with the orthogonal basis formed by the columns of $A^{-\mathsf T}$, all of length $1$.  By~\eqref{eq:plucker-norm}, $\log\|\omega_i\|_{\Lambda^\vee}=\max_I\log|p_I(A^{\mathsf T}Z_i)|$ and $\log\|e_1\wedge\dots\wedge e_d\|_{\Lambda^\vee}=\log|\det A|$.  On the other side $\operatorname{vol}(\Lambda)=|\det A|^{[K_v:\mathbb Q_v]}$.  Write $B_iA=Z_i^{\mathsf T}A=P[\,D\mid0\,]Q$ with $P\in\GL_{r_i}(\mathcal O_v)$, $Q\in\GL_d(\mathcal O_v)$ and $D$ diagonal; then $\Lambda_i=PD\mathcal O_v^{r_i}$ has volume $|\det D|^{[K_v:\mathbb Q_v]}$, and $|\det D|$ is the largest absolute value of an $r_i\times r_i$ minor of $Z_i^{\mathsf T}A$, since by the Cauchy--Binet formula multiplication by matrices over $\mathcal O_v$ on either side does not increase this largest absolute value, and it is $|\det D|$ for $[\,D\mid0\,]$.  So $\operatorname{vol}(\Lambda_i)=\|\omega_i\|_{\Lambda^\vee}^{[K_v:\mathbb Q_v]}$, and (a) follows.

(b) \emph{The dimension condition over $K_v$.}  The proof of Lemma~\ref{lem:complex}(a) applies verbatim with $\mathbb C$ replaced by an algebraically closed field $\Omega$ containing $K_v$ and with $\bar K$ the algebraic closure of $K$ in $\Omega$; so $\sum_im_i\dim(W_i\otimes\Omega\cap U)\le\dim U$ for every subspace $U$ of $\Omega^d$, and, since intersections commute with extension of scalars, $(K_v^d;(W_i\otimes K_v)_i;m)$ satisfies (BL) over $K_v$.  Let $\mathcal P_v$ be the set of $c\in\mathbb R_{\ge0}^M$ with $\sum_ic_ir_i=d$ and $\sum_ic_i\dim(W_i\otimes K_v\cap U)\le\dim U$ for every $K_v$-subspace $U$.  As in the proof of Lemma~\ref{lem:vertex}, $\mathcal P_v$ is a polytope defined by finitely many distinct inequalities with integer coefficients, so its vertices are rational; and $m\in\mathcal P_v$.

\emph{Existence of a maximizer.}  Write $m=\sum_k\theta_kc^{(k)}$ with vertices $c^{(k)}$ of $\mathcal P_v$ and $\theta_k>0$, $\sum_k\theta_k=1$, and for $c\in\mathbb R^M$ put $\log R_c(\Lambda)=\log\operatorname{vol}(\Lambda)-\sum_ic_i\log\operatorname{vol}(\Lambda_i)$, which is affine in $c$; so $\log R(\Lambda)=\sum_k\theta_k\log R_{c^{(k)}}(\Lambda)$.  By~(a), applied to the subspaces $W_i$ with $c^{(k)}_i>0$, $\log R_{c^{(k)}}(\Lambda)=-[K_v:\mathbb Q_v]\Phi_v(\|\cdot\|_{\Lambda^\vee};W,c^{(k)})$, and these subspaces with the weights $c^{(k)}_i$ satisfy (BL) over $K_v$, so by Lemma~\ref{lem:JH}(2) the numbers $\log R_{c^{(k)}}(\Lambda)$ are bounded above by some $M_k$.  The volumes of $\mathcal O_v$-lattices are integral powers of $q$, so $\log R_{c^{(k)}}(\Lambda)\in\frac{\log q}{N_k}\mathbb Z$, with $N_k$ a common denominator of the coordinates of $c^{(k)}$.  Let $\Lambda^{(j)}$ be lattices with $\log R(\Lambda^{(j)})\to\sup\log R\le\sum_k\theta_kM_k$.  Then for each $k$, $\log R_{c^{(k)}}(\Lambda^{(j)})\ge\theta_k^{-1}\bigl(\log R(\Lambda^{(j)})-\sum_{k'\ne k}\theta_{k'}M_{k'}\bigr)$ is bounded below for large $j$; so it takes finitely many values, some tuple of values occurs for infinitely many $j$, and $\log R(\Lambda^{(j)})$ equals the supremum for those $j$.

\emph{Saturation.}  Let $\Lambda$ attain the supremum and $\Lambda'=\bigcap_iB_i^{-1}(\Lambda_i)\supseteq\Lambda$.  As $x\mapsto(B_ix)_i$ is injective, $\Lambda'$ is bounded, hence a lattice, and $B_i\Lambda'=\Lambda_i$; so $R(\Lambda')=[\Lambda':\Lambda]\,R(\Lambda)$, and maximality gives $\Lambda'=\Lambda$.

\emph{Residue subspaces.}  Let $T\subseteq\Lambda/\varpi\Lambda$ be a $\kappa$-subspace and $\Lambda^T=\{x\in\varpi^{-1}\Lambda:\varpi x+\varpi\Lambda\in T\}$, a lattice with $\Lambda^T/\Lambda\cong T$, so that $\operatorname{vol}(\Lambda^T)=q^{\dim T}\operatorname{vol}(\Lambda)$.  Its image $B_i\Lambda^T$ is the set of $y\in\varpi^{-1}\Lambda_i$ with $\varpi y+\varpi\Lambda_i\in\bar B_i(T)$, so $\operatorname{vol}(B_i\Lambda^T)=q^{\dim\bar B_i(T)}\operatorname{vol}(\Lambda_i)$.  Hence $\log R(\Lambda^T)-\log R(\Lambda)=\bigl(\dim T-\sum_im_i\dim\bar B_i(T)\bigr)\log q$, and maximality gives $\dim T\le\sum_im_i\dim\bar B_i(T)$.

\emph{Additive subgroups.}  For an additive subgroup $A$ of $\Lambda/\varpi\Lambda$ put $\phi(A)=\log|A|-\sum_im_i\log|\bar B_i(A)|$.  For subgroups $A,A'$, $|A+A'|\,|A\cap A'|=|A|\,|A'|$, $\bar B_i(A+A')=\bar B_i(A)+\bar B_i(A')$ and $\bar B_i(A\cap A')\subseteq\bar B_i(A)\cap\bar B_i(A')$, so $|\bar B_i(A+A')|\,|\bar B_i(A\cap A')|\le|\bar B_i(A)|\,|\bar B_i(A')|$, and $\phi(A+A')+\phi(A\cap A')\ge\phi(A)+\phi(A')$.  Hence the maximizers of $\phi$ are closed under sums, and there is a largest one, $A^*$.  For $c\in\kappa^\times$, $\bar B_i(cA)=c\bar B_i(A)$, so $\phi(cA^*)=\phi(A^*)$ and $cA^*\subseteq A^*$; so $A^*$ is a $\kappa$-subspace, and $\max\phi=\phi(A^*)=(\dim A^*-\sum_im_i\dim\bar B_i(A^*))\log q\le0$.

\emph{All ultrametric norms.}  The pairing $(x,y)\mapsto x^{\mathsf T}y$ modulo $\varpi$ identifies $\Lambda^\vee/\varpi\Lambda^\vee$ with the $\kappa$-dual of $\Lambda/\varpi\Lambda$.  Let $\bar W_i\subseteq\Lambda^\vee/\varpi\Lambda^\vee$ be the reduced subspaces of~\S\ref{sec:DVF} for the lattice $\Lambda^\vee$.  If $x=Z_iy\in W_i\otimes K_v$, then $x\in\Lambda^\vee$ if and only if $y^{\mathsf T}\Lambda_i\subseteq\mathcal O_v$; so for $x\in W_i\otimes K_v\cap\Lambda^\vee$ and $t\in\Lambda$ with $B_it\in\varpi\Lambda_i$ we get $x^{\mathsf T}t=y^{\mathsf T}B_it\in\varpi\mathcal O_v$.  Hence $\bar W_i\subseteq(\ker\bar B_i)^\perp$, and both have dimension $r_i$, as $\bar B_i$ is surjective onto a space of dimension $r_i$; so $\bar W_i=(\ker\bar B_i)^\perp$ and $\ker\bar B_i=\bar W_i^\perp$.  For a subspace $U$ of $\Lambda^\vee/\varpi\Lambda^\vee$ put $T=U^\perp$.  Then $T\cap\ker\bar B_i=(U+\bar W_i)^\perp$ has dimension $d-\dim U-r_i+\dim(U\cap\bar W_i)$, so $\dim\bar B_i(T)=\dim T-\dim(T\cap\ker\bar B_i)=r_i-\dim(U\cap\bar W_i)$, and the inequality for $T$ reads $d-\dim U\le d-\sum_im_i\dim(U\cap\bar W_i)$.  So the reduced configuration of $\Lambda^\vee$ satisfies (BL) over $\kappa$, and by Theorem~\ref{thm:residue} the lattice norm of $\Lambda^\vee$ minimizes $\Phi_v(\cdot;W,m)$ over all ultrametric norms.  With~(a) this gives the last assertion, since every ultrametric norm $g$ has $\Phi_v(g;W,m)\ge\Phi_v(\|\cdot\|_{\Lambda^\vee};W,m)$ and every lattice norm is the norm of some $\Lambda'^\vee$.
\end{proof}

Lemma~\ref{lem:finiteBL}(b) shows that the local infimum at a finite place is attained by a lattice norm over $K_v$ itself; Lemma~\ref{lem:JH}(4), which holds over every complete discretely valued field but only for rational weights, reaches a lattice only after a totally ramified extension.

\begin{lemma}[Approximation]\label{lem:approxBL}
Let $X,X_1,\dots,X_M$ be second countable locally compact abelian groups with Haar measures, $\beta_i:X\to X_i$ continuous homomorphisms such that $\beta_i^{-1}(N)$ is a null set for every null set $N\subseteq X_i$, and $C\ge0$.  For each $i$ let $\mathcal E_i$ be a set of non-negative integrable functions on $X_i$ such that every non-negative continuous function with compact support on $X_i$ is a limit in $L^1(X_i)$ of functions in $\mathcal E_i$.  If $\int_X\prod_if_i(\beta_ix)^{m_i}dx\le C\prod_i(\int f_i)^{m_i}$ for all $f_i\in\mathcal E_i$, then this inequality holds for all non-negative Borel functions $f_i$ on $X_i$ with $\int f_i<\infty$.
\end{lemma}

\begin{proof}
The Haar measure of a second countable locally compact group is a regular Borel measure, so the continuous functions with compact support are dense in $L^1(X_i)$~\cite[Thm.~3.14]{Rudin}, and replacing such a function $\varphi$ by $\max(\varphi,0)$ does not increase $\|\varphi-f_i\|_1$, as $f_i\ge0$.  So there are $f_i^{(n)}\in\mathcal E_i$ with $\|f_i^{(n)}-f_i\|_1\to0$, and after passing to a subsequence $f_i^{(n)}\to f_i$ almost everywhere on $X_i$~\cite[Thm.~3.12]{Rudin}, for every $i$.  By the hypothesis on $\beta_i$, $f_i^{(n)}(\beta_ix)\to f_i(\beta_ix)$ for almost every $x\in X$.  By Fatou's lemma,
\[
\int_X\prod_if_i(\beta_ix)^{m_i}dx\le\liminf_n\int_X\prod_if_i^{(n)}(\beta_ix)^{m_i}dx\le C\liminf_n\prod_i\Bigl(\int f_i^{(n)}\Bigr)^{m_i}=C\prod_i\Bigl(\int f_i\Bigr)^{m_i}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:adelicBL}]
\emph{(1) at a real place.}  For a positive definite real symmetric $d\times d$ matrix $H$ let $g_H$ be the norm $\|x\|^2=x^{\mathsf T}Hx$, so that $2\Phi_v(g_H;W,m)=\sum_im_i\log\det(B_iHB_i^{\mathsf T})-\log\det H$, as $B_iHB_i^{\mathsf T}=Z_i^{\mathsf T}HZ_i$.  For positive definite $A_i$ and $f_i(y)=\exp(-\pi y^{\mathsf T}A_iy)$ on $\mathbb R^{r_i}$ we have $\int f_i=(\det A_i)^{-1/2}$ and $\prod_if_i(B_ix)^{m_i}=\exp(-\pi x^{\mathsf T}S_Ax)$ with $S_A=\sum_im_iB_i^{\mathsf T}A_iB_i$, which is positive definite because $\bigcap_i\ker B_i=0$; so the ratio defining $C_v$ is $\bigl(\prod_i(\det A_i)^{m_i}/\det S_A\bigr)^{1/2}$.  By Lieb's theorem~\cite{Lieb}, in the form~\cite[Thm.~1.9]{BCCT}, the Brascamp--Lieb constant is the supremum of this ratio over the centred Gaussian inputs, so
\[
-2\log C_v=\inf_{A_1,\dots,A_M>0}\Bigl[\log\det S_A-\sum_im_i\log\det A_i\Bigr].
\]
For positive definite $S$, $\log\det S=\inf_{H>0}[\tr(HS)-\log\det H-d]$, attained at $H=S^{-1}$: the bracket is $\tr X-\log\det X+\log\det S$ with $X=S^{1/2}HS^{1/2}$, and $t-\log t\ge1$ for $t>0$, with equality only at $t=1$.  For fixed $H$ and $X_i=B_iHB_i^{\mathsf T}$, which is positive definite since $B_i$ is surjective, $\tr(HS_A)=\sum_im_i\tr(A_iX_i)$ and $\inf_{A_i>0}[\tr(A_iX_i)-\log\det A_i]=r_i+\log\det X_i$, by the same identity.  Exchanging the infima and using $\sum_im_ir_i=d$,
\[
-2\log C_v=\inf_{H>0}\Bigl[\sum_im_i\log\det(B_iHB_i^{\mathsf T})-\log\det H\Bigr]=2\inf_g\Phi_v(g;W,m).
\]

\emph{(1) at a complex place.}  Identify $\mathbb C^k$ with $\mathbb R^{2k}$ by $x\mapsto(\operatorname{Re}x,\operatorname{Im}x)$; this identifies the measures, so $C_v$ is the real Brascamp--Lieb constant of the realified maps $B_i^{\mathbb R}:\mathbb R^{2d}\to\mathbb R^{2r_i}$, and by the real case
\[
-2\log C_v=\inf_{H>0}F(H),\qquad F(H)=\sum_im_i\log\det(B_i^{\mathbb R}HB_i^{\mathbb R\mathsf T})-\log\det H,
\]
the infimum over the positive definite real symmetric $2d\times2d$ matrices.  The realification $X\mapsto X^{\mathbb R}$ of complex matrices, as $\mathbb R$-linear maps, is multiplicative and satisfies $(X^*)^{\mathbb R}=(X^{\mathbb R})^{\mathsf T}$ and $\det(X^{\mathbb R})=|\det X|^2$ for square $X$.  Let $\mathsf J=(\mathrm i\,\mathrm I_d)^{\mathbb R}$, an orthogonal matrix with $\mathsf J^2=-\mathrm I$.  A real matrix commutes with $\mathsf J$ if and only if it is the realification of a complex matrix, and the positive definite real symmetric matrices commuting with $\mathsf J$ are exactly the $G^{\mathbb R}$ with $G$ positive definite Hermitian ($x^*Gx=(x^{\mathbb R})^{\mathsf T}G^{\mathbb R}x^{\mathbb R}$, where $x^{\mathbb R}$ is the real vector of $x$).  For such $H=G^{\mathbb R}$,
\[
\begin{aligned}
F(G^{\mathbb R})&=2\Bigl[\sum_im_i\log\det(B_iGB_i^*)-\log\det G\Bigr]\\
&=2\Bigl[\sum_im_i\log\det(Z_i^*\bar GZ_i)-\log\det\bar G\Bigr]=4\Phi_v(g;W,m),
\end{aligned}
\]
where $g$ is the Hermitian norm $\|x\|^2=x^*\bar Gx$, because $B_iGB_i^*=Z_i^{\mathsf T}G\bar Z_i$ is the complex conjugate of $Z_i^*\bar GZ_i$, and both determinants are positive.  As $G$ runs over the positive definite Hermitian matrices so does $\bar G$, so the infimum of $F$ over the matrices commuting with $\mathsf J$ is $4\inf_g\Phi_v(g;W,m)$.  It remains to show that $F(H)\ge F(H_1)$ for some $H_1$ commuting with $\mathsf J$, for every $H$.

First, $F(\mathsf J^{\mathsf T}H\mathsf J)=F(H)$: since $B_i$ is complex linear, $B_i^{\mathbb R}\mathsf J^{\mathsf T}=\mathsf J_i^{\mathsf T}B_i^{\mathbb R}$ with $\mathsf J_i=(\mathrm i\,\mathrm I_{r_i})^{\mathbb R}$, so $B_i^{\mathbb R}\mathsf J^{\mathsf T}H\mathsf JB_i^{\mathbb R\mathsf T}=\mathsf J_i^{\mathsf T}(B_i^{\mathbb R}HB_i^{\mathbb R\mathsf T})\mathsf J_i$, and $\det\mathsf J=1$.  Second, $F$ is convex along the curves $t\mapsto H_0^{1/2}e^{tY}H_0^{1/2}$, $Y$ real symmetric: writing $Y=Q\operatorname{diag}(\lambda)Q^{\mathsf T}$ with $Q$ orthogonal and $B'_i=B_i^{\mathbb R}H_0^{1/2}Q$, the Cauchy--Binet formula gives $\det(B_i^{\mathbb R}H_0^{1/2}e^{tY}H_0^{1/2}B_i^{\mathbb R\mathsf T})=\sum_Ie^{t\lambda_I}\det(B'_{i,I})^2$, the sum over the $2r_i$-subsets $I$ of the columns, with $\lambda_I=\sum_{k\in I}\lambda_k$ and at least one non-zero term since $B'_i$ has rank $2r_i$; the logarithm of a positive combination of exponentials of linear functions of $t$ is convex, by H\"older's inequality; and $\log\det(H_0^{1/2}e^{tY}H_0^{1/2})=\log\det H_0+t\tr Y$ is affine.  For positive definite $H,H'$ let $H\#H'=H^{1/2}(H^{-1/2}H'H^{-1/2})^{1/2}H^{1/2}$, the point $t=\frac12$ of the curve with $H_0=H$ and $e^Y=H^{-1/2}H'H^{-1/2}$, which joins $H$ and $H'$; so $F(H\#H')\le\frac12(F(H)+F(H'))$.  The matrix $X=H\#H'$ is the unique positive definite solution of $XH^{-1}X=H'$, because this equation says $(H^{-1/2}XH^{-1/2})^2=H^{-1/2}H'H^{-1/2}$ and positive definite square roots are unique; since $XH^{-1}X=H'$ implies $XH'^{-1}X=H$, it follows that $H'\#H=H\#H'$.  Put $H'=\mathsf J^{\mathsf T}H\mathsf J$ and $X=H\#H'$.  Then $\mathsf J^{\mathsf T}X\mathsf J$ is positive definite and solves $Y(\mathsf J^{\mathsf T}H\mathsf J)^{-1}Y=\mathsf J^{\mathsf T}H'\mathsf J=H$, as $\mathsf J$ is orthogonal with $\mathsf J^2=-\mathrm I$; so $\mathsf J^{\mathsf T}X\mathsf J=H'\#H=X$, that is, $X$ commutes with $\mathsf J$, and $F(X)\le\frac12(F(H)+F(H'))=F(H)$.  Hence $-2\log C_v=4\inf_g\Phi_v(g;W,m)$, which is~(1), as $[K_v:\mathbb Q_v]=2$.

\emph{(1) at a finite place.}  Let $\Lambda$ attain the supremum of $R$ (Lemma~\ref{lem:finiteBL}(b)), $\Lambda_i=B_i\Lambda$ and $q=|\kappa|$.  The indicator functions $f_i=\mathbf 1_{\Lambda_i}$ give $\int\prod_if_i(B_ix)^{m_i}dx=\operatorname{vol}\bigl(\bigcap_iB_i^{-1}(\Lambda_i)\bigr)=\operatorname{vol}(\Lambda)$ by Lemma~\ref{lem:finiteBL}(b), so $C_v\ge R(\Lambda)$, with equality as soon as $C_v\le R(\Lambda)$.  For integers $a,b\ge0$ let $G=\varpi^{-a}\Lambda/\varpi^b\Lambda$, $G_i=\varpi^{-a}\Lambda_i/\varpi^b\Lambda_i$, and $\tilde B_i:G\to G_i$ the maps induced by $B_i$.  We claim that $|H|\le\prod_i|\tilde B_i(H)|^{m_i}$ for every subgroup $H$ of $G$.  Let $G^{(j)}=\varpi^j\Lambda/\varpi^b\Lambda$ and $G_i^{(j)}=\varpi^j\Lambda_i/\varpi^b\Lambda_i$ for $-a\le j\le b$, and identify $G^{(j)}/G^{(j+1)}$ with $\Lambda/\varpi\Lambda$ by multiplication by $\varpi^{-j}$, and likewise $G_i^{(j)}/G_i^{(j+1)}$ with $\Lambda_i/\varpi\Lambda_i$; these identifications carry the maps induced by $B_i$ to $\bar B_i$.  Let $A_j$ be the image of $H\cap G^{(j)}$ in $G^{(j)}/G^{(j+1)}$, so that $|H|=\prod_j|A_j|$.  The image of $\tilde B_i(H)\cap G_i^{(j)}$ in $G_i^{(j)}/G_i^{(j+1)}$ contains $\bar B_i(A_j)$, as $\tilde B_i(H\cap G^{(j)})\subseteq\tilde B_i(H)\cap G_i^{(j)}$, so $|\tilde B_i(H)|\ge\prod_j|\bar B_i(A_j)|$.  By Lemma~\ref{lem:finiteBL}(b), $|A_j|\le\prod_i|\bar B_i(A_j)|^{m_i}$, and multiplying over $j$ gives the claim.  By the theorem of Christ~\cite[Thm.~1.1]{Christ}, for finite abelian groups the best constant in $\sum_{x\in G}\prod_iF_i(\tilde B_ix)^{m_i}\le C\prod_i(\sum_{y\in G_i}F_i(y))^{m_i}$, over non-negative $F_i$ and for exponents $m_i\in[0,1]$, is $\max_{H\le G}|H|\prod_i|\tilde B_i(H)|^{-m_i}$, which by the claim is $1$ (attained at $H=0$).  Now let $f_i$ be non-negative functions on $K_v^{r_i}$ that vanish outside $\varpi^{-a}\Lambda_i$ and are constant on the cosets of $\varpi^b\Lambda_i$, and let $F_i$ be the induced functions on $G_i$.  If $\prod_if_i(B_ix)\ne0$, then $x\in\bigcap_iB_i^{-1}(\varpi^{-a}\Lambda_i)=\varpi^{-a}\Lambda$, and the function $x\mapsto\prod_if_i(B_ix)^{m_i}$ is constant on the cosets of $\varpi^b\Lambda$.  Hence, as $\operatorname{vol}(\varpi^b\Lambda)=q^{-bd}\operatorname{vol}(\Lambda)$, $\operatorname{vol}(\varpi^b\Lambda_i)=q^{-br_i}\operatorname{vol}(\Lambda_i)$ and $\sum_im_ir_i=d$,
\[
\begin{aligned}
\int\prod_if_i(B_ix)^{m_i}dx&=\operatorname{vol}(\varpi^b\Lambda)\sum_{x\in G}\prod_iF_i(\tilde B_ix)^{m_i}\\
&\le\operatorname{vol}(\varpi^b\Lambda)\prod_i\Bigl(\frac{\int f_i}{\operatorname{vol}(\varpi^b\Lambda_i)}\Bigr)^{m_i}=R(\Lambda)\prod_i\Bigl(\int f_i\Bigr)^{m_i}.
\end{aligned}
\]
Let $\mathcal E_i$ be the set of such functions, for all $a,b\ge0$; a tuple $(f_i)\in\prod_i\mathcal E_i$ has a common pair $(a,b)$, since a function in $\mathcal E_i$ for $(a,b)$ is in $\mathcal E_i$ for every $(a',b')\ge(a,b)$.  A non-negative continuous function $\varphi$ with compact support on $K_v^{r_i}$ vanishes outside some $\varpi^{-a}\Lambda_i$ and is uniformly continuous, so for large $b$ the function that is constant on each coset of $\varpi^b\Lambda_i$, with the value of $\varphi$ at a chosen point, is uniformly close to $\varphi$ and vanishes outside $\varpi^{-a}\Lambda_i$; so it is close to $\varphi$ in $L^1$.  By Lemma~\ref{lem:approxBL}, $C_v\le R(\Lambda)$.  Hence $C_v=R(\Lambda)=\sup R=\exp(-[K_v:\mathbb Q_v]\inf_g\Phi_v)$ by Lemma~\ref{lem:finiteBL}, the indicators of the $B_i\Lambda$ attain $C_v$, and the lattice norm of $\Lambda^\vee$ attains $\inf_g\Phi_v$.

By Lemma~\ref{lem:localglobal}, $\inf_g\Phi_v$ is finite at every place and $0$ for $v\notin S_0$; so $0<C_v<\infty$, and $C_v=1$ for $v\notin S_0$.  This proves~(1).

\emph{(2), finitely many places.}  Let $X',X''$ be finite products of the spaces $K_v^d$, with the maps $B'_i$, $B''_i$ given by $B_i$ in each factor, and suppose that the inequality $\int\prod_if_i(B'_ix')^{m_i}dx'\le C'\prod_i(\int f_i)^{m_i}$ holds for all non-negative Borel functions on the targets of the $B'_i$, and likewise with $C''$ for $X''$.  For non-negative Borel functions $f_i$ on the products of the targets, and fixed $x'$, apply the inequality on $X''$ to the functions $y''\mapsto f_i(B'_ix',y'')$; then, with $g_i(y')=\int f_i(y',y'')\,dy''$, which is a Borel function by Tonelli's theorem, apply the inequality on $X'$:
\[
\int_{X'\times X''}\prod_if_i(B'_ix',B''_ix'')^{m_i}dx'dx''\le C''\int_{X'}\prod_ig_i(B'_ix')^{m_i}dx'\le C'C''\prod_i\Bigl(\int f_i\Bigr)^{m_i}.
\]
By induction, $C_{K_S}\le\prod_{v\in S}C_v$ for every finite set $S$ of places; and tensor products $f_i=\bigotimes_{v\in S}f_{i,v}$ of local test functions give $C_{K_S}\ge\prod_{v\in S}C_v$.

\emph{(2), the lower bound.}  Let $S\supseteq S_0$ be finite, let $f_{i,v}$ be test functions on $K_v^{r_i}$ for $v\in S$, and let $f_i$ be the function on $\mathbb A_K^{r_i}$ equal to $\prod_{v\in S}f_{i,v}(y_v)$ on $\mathbb A_S^{r_i}$ and to $0$ outside it.  Then $\int f_i=\prod_{v\in S}\int f_{i,v}$, and, since $\bigcap_iB_i^{-1}(\mathcal O_v^{r_i})=\mathcal O_v^d$ for $v\notin S_0$ (Lemma~\ref{lem:localglobal}), $\prod_if_i(B_ix)^{m_i}$ vanishes outside $\mathbb A_S^d$ and equals $\prod_{v\in S}\prod_if_{i,v}(B_ix_v)^{m_i}$ on it; so the ratio for the $f_i$ is the product over $v\in S$ of the local ratios.  Hence $C_{\mathbb A}\ge\prod_{v\in S}C_v=\prod_vC_v$.

\emph{(2), the upper bound.}  Let $\mathcal E_i$ be the set of non-negative functions on $\mathbb A_K^{r_i}$ of the form $f(y)=\varphi(y_S)\prod_{v\notin S}\mathbf 1_{\mathcal O_v^{r_i}}(y_v)$, with $S\supseteq S_0$ finite, $y_S$ the component of $y$ in $K_S^{r_i}$, and $\varphi$ a non-negative integrable Borel function on $K_S^{r_i}$.  For $f_i\in\mathcal E_i$ we may take the same $S$ for all $i$, and as in the lower bound
\[
\int_{\mathbb A_K^d}\prod_if_i(B_ix)^{m_i}dx=\int_{K_S^d}\prod_i\varphi_i(B_ix_S)^{m_i}dx_S\le C_{K_S}\prod_i\Bigl(\int\varphi_i\Bigr)^{m_i}\le\prod_vC_v\prod_i\Bigl(\int f_i\Bigr)^{m_i}.
\]
Let $\psi$ be a non-negative continuous function with compact support on $\mathbb A_K^{r_i}$, and $\varepsilon>0$.  Its support is covered by the increasing open sets $\mathbb A_S^{r_i}$, so it lies in one of them, for some $S\supseteq S_0$, and $\psi$ is uniformly continuous: there is a neighbourhood of $0$ containing $N_0\times\prod_{v\notin S\cup T}\mathcal O_v^{r_i}$, for a finite set $T$ of places outside $S$ and a neighbourhood $N_0$ of $0$ in $K_{S\cup T}^{r_i}$, on whose translates $\psi$ varies by less than $\varepsilon$.  Let $f(y)=\int\psi(y_{S\cup T},z)\,dz\cdot\prod_{v\notin S\cup T}\mathbf 1_{\mathcal O_v^{r_i}}(y_v)$, the integral over $z\in\prod_{v\notin S\cup T}\mathcal O_v^{r_i}$ with the Haar probability measure; then $f\in\mathcal E_i$, with $S\cup T$ in place of $S$, $|f-\psi|<\varepsilon$ on $\mathbb A_S^{r_i}$, and both vanish outside the compact set formed by the points of $\mathbb A_S^{r_i}$ whose component in $K_S^{r_i}$ lies in the projection of the support of $\psi$.  So $\psi$ is an $L^1$-limit of functions in $\mathcal E_i$.  The maps $B_i$ pull null sets back to null sets (\S\ref{subsec:adelicsetting}), and $\mathbb A_K^k$ is a second countable locally compact abelian group.  By Lemma~\ref{lem:approxBL}, $C_{\mathbb A}\le\prod_vC_v$.

\emph{(2), the capacity.}  By~(1) and Lemma~\ref{lem:localglobal},
\[
-\log C_{\mathbb A}=-\sum_v\log C_v=\sum_v[K_v:\mathbb Q_v]\inf_g\Phi_v=[K:\mathbb Q]\sum_vn_v\inf_g\Phi_v=[K:\mathbb Q]\capa(W;m).
\]
The capacity is defined by the position and the subspaces alone (\S\ref{subsec:visC}), and so does not depend on the bases $Z_i$ or on the coordinates of $V$; hence neither does $C_{\mathbb A}$.

\emph{(3).}  By~(2), $C_{\mathbb A}\le1$ is $\capa(W;m)\ge0$, which is Theorem~\ref{thm:visC}(1); $C_{\mathbb A}=1$ is $\capa(W;m)=0$, which by Theorem~\ref{thm:visC}(2) holds if and only if there is a complete flag of tight $K$-subspaces; and if $C_{\mathbb A}<1$, then $\capa(W;m)>0$ and Theorem~\ref{thm:visC}(4) gives $\capa(W;m)\ge1/(16Dd^{d+7})$.

\emph{(4).}  For lines, $\sum_im_i\dim(\ell_i\cap U)=\sum_{i:z_i\in U}m_i$; as in the proof of Theorem~\ref{thm:DS}(3), $(\mathrm{BL}_K)$ together with $\sum_im_i=d$ says that $m$ lies in the base polytope of the matroid of the $z_i$, and the $z_i$ span $K^d$ since the $W_i$ do.  Also $\Phi_v(g;W,m)$ is the local term of~\S\ref{subsec:positions}, and $\capa(W;m)=\capa(\ell;m)$.  So the local formulas follow from~(1) and Theorem~\ref{thm:chart}(a) and~(b), with $[K_v:\mathbb Q_v]=[K_v:\mathbb R]$ at the infinite places.  By~(2), $C_{\mathbb A}\le\exp(-[K:\mathbb Q]\frac12\beta(m))$ is $\capa(\ell;m)\ge\frac12\beta(m)$, which is Theorem~\ref{thm:floor}, and equality holds if and only if $\capa(\ell;m)=\frac12\beta(m)$, which by Proposition~\ref{prop:visB}(3) holds if and only if every torus-invariant monomial of active charts is a root of unity.
\end{proof}

\begin{example}\label{ex:adelicBL}
\emph{Young's inequality.}  Take the lines $Ke_1$, $Ke_2$, $K(e_1+e_2)$ of $K^2$ with the weights $\frac23$, so that $B_1(x,y)=x$, $B_2(x,y)=y$, $B_3(x,y)=x+y$.  All chart volumes are $\pm1$, so $x_v=0$ at every place, and by Example~\ref{ex:diamond} and Theorem~\ref{thm:chart} the local infimum is $0$ at the finite places and $\frac12\log3+\log\frac23=\frac12\log\frac43$ at the infinite places, with $\capa=\frac12\log\frac43$ for every $K$.  By Theorem~\ref{thm:adelicBL}(1), $C_v=1$ at the finite places, $C_v=\sqrt3/2$ at a real place and $C_v=\frac34$ at a complex place.  With $F_i=f_i^{2/3}$, the value at a real place is the sharp constant in $\int\!\!\int F_1(x)F_2(y)F_3(x+y)\,dx\,dy\le C\prod_i\|F_i\|_{3/2}$, which is that of Beckner and of Brascamp and Lieb~\cite{Beckner,BrascampLieb}.  If $K$ has $r_1$ real and $r_2$ complex places, then
\[
C_{\mathbb A}=\bigl(\tfrac{\sqrt3}2\bigr)^{r_1}\bigl(\tfrac34\bigr)^{r_2}=\bigl(\tfrac34\bigr)^{[K:\mathbb Q]/2}=\exp\bigl(-[K:\mathbb Q]\capa\bigr).
\]
For $K=\mathbb Q(\mathrm i)$ this is $C_{\mathbb A}=\frac34$, while $\exp(-\capa)=\frac{\sqrt3}2$; so $C_{\mathbb A}$ depends on $K$ although the capacity does not (by Theorem~\ref{thm:adelicBL}(2) and Lemma~\ref{lem:basechange}, $C_{\mathbb A_L}(Z;m)=C_{\mathbb A_K}(Z;m)^{[L:K]}$ for every finite extension $L/K$ and every configuration over $K$), and $\sum_vn_v\log C_v=\log\frac34=-2\capa$, not $-\capa$.  These are the constants for Young's inequality on $\mathbb A_K$ given by Wu and Yang~\cite[Thm.~1.1]{WuYang}.  For the same lines with arbitrary weights $m_1,m_2,m_3\in(0,1]$ summing to $2$, which is Young's inequality with general exponents, the chart volumes are again $\pm1$, so by Theorem~\ref{thm:adelicBL}(4) $C_v=1$ at every finite place and $C_v=C_{\mathbb R}^{[K_v:\mathbb R]}$ at the infinite places, with $C_{\mathbb R}$ the constant of the same datum over $\mathbb R$, and $C_{\mathbb A}=C_{\mathbb R}^{[K:\mathbb Q]}$.

\emph{Abc triples.}  Over $\mathbb Q$ take the lines spanned by $(1,0)$, $(0,1)$, $(1,1)$, $(a,-b)$, with $a,b$ coprime positive integers, $c=a+b$, and the weights $\frac12$.  By Theorem~\ref{thm:four}(4), $\capa=\frac12\capa_4=\frac12\log c$, so $C_{\mathbb A}=c^{-1/2}$.  As $c\to\infty$ with the matroid and the weights fixed, $C_{\mathbb A}\to0$; so no positive number depending only on the matroid and the weights bounds $C_{\mathbb A}$ below, and the entropy bound of Theorem~\ref{thm:adelicBL}(4), here $C_{\mathbb A}\le(\frac23)^{1/2}$, is strict for every such triple.
\end{example}

\section{The chart law at every rank}
\label{sec:rankchart}

In this section $(V;W;m)$, with $V=K^d$, the frames $Z_i$ and the maps $B_i=Z_i^{\mathsf T}$, is as in~\S\ref{subsec:adelicsetting}, and for weights $c\in\mathbb R_{\ge0}^M$ with $\sum_ic_ir_i=d$ we write
\[
\Phi^\circ_v(W;c)=\inf_g\Phi_v(g;W,c),
\]
the infimum over the norms of Theorem~\ref{thm:adelicBL}(1), the subspaces with $c_i=0$ being omitted.  Let $\mathcal P_K$ be the set of $c\in\mathbb R_{\ge0}^M$ with $\sum_ic_ir_i=d$ and $\sum_ic_i\dim(W_i\cap U)\le\dim U$ for every $K$-subspace $U$; as in the proof of Lemma~\ref{lem:vertex}, it is a polytope defined by finitely many inequalities with integer coefficients, and $m\in\mathcal P_K$.

\subsection{Auxiliary determinants}
\label{subsec:auxdet}
For an integer $N\ge1$ and $a\in\mathbb Z_{\ge0}^M$ with $\sum_ir_ia_i=dN$, let $T_i$ be an $N\times a_i$ matrix of independent variables ($T_i$ is empty if $a_i=0$), and put
\[
\mathscr D_{N,a}(Z;T)=\det\bigl[\,Z_1\otimes T_1\mid Z_2\otimes T_2\mid\dots\mid Z_M\otimes T_M\,\bigr],
\]
a determinant of order $dN$; the columns of $Z_i\otimes T_i$ are the vectors $z_{ij}\otimes t_{ib}$, with $z_{ij}$ the columns of $Z_i$ and $t_{ib}$ those of $T_i$, taken in a fixed order.  Expand $\mathscr D_{N,a}(Z;T)=\sum_\alpha A_{a,\alpha}(Z)\,T^\alpha$ over the exponent vectors $\alpha$ of the monomials in the entries of the $T_i$; each $A_{a,\alpha}$ is a polynomial with integer coefficients in the entries of the $Z_i$.  A \emph{chart of level $N$} is a pair $s=(a,\alpha)$ with $A_s(Z)=A_{a,\alpha}(Z)\ne0$.  We write $\alpha!=\prod\alpha_\mu!$ over the entries of $\alpha$, and
\[
L_{r,b}=\prod_{j=0}^{r-1}\frac{(b+j)!}{j!}\qquad(r,b\ge0),
\]
so $L_{r,0}=L_{0,b}=1$.  If $a_i>N$, the $r_ia_i$ columns of $Z_i\otimes T_i$ lie in the space $W_i\otimes K(T)^N$ of dimension $r_iN$, so $\mathscr D_{N,a}=0$; hence every chart has $0\le a_i\le N$.  For $g\in\GL_d$ and $h_i\in\GL_{r_i}$ we have $(gZ_ih_i)\otimes T_i=(g\otimes\mathrm I_N)(Z_i\otimes T_i)(h_i\otimes\mathrm I_{a_i})$, and therefore
\begin{equation}\label{eq:auxtransf}
A_{a,\alpha}(gZh)=(\det g)^N\prod_i(\det h_i)^{a_i}A_{a,\alpha}(Z),
\end{equation}
where $gZh$ stands for the frames $gZ_ih_i$.  For lines, $N=1$ and $a=\mathbf 1_B$ with $|B|=d$, $\mathscr D_{1,a}=d_B\prod_{i\in B}t_i$ up to sign, so the charts of level one are the charts $B$ of~\S\ref{subsec:positions}, with $A_s=\pm d_B$.

\begin{lemma}[Non-vanishing]\label{lem:nonvanish}
Let $k$ be an algebraically closed field, $Z_i\in k^{d\times r_i}$ matrices of rank $r_i\ge1$ with column spaces $W_i$, $m_i>0$ with $\sum_im_ir_i=d$, $D\ge1$ an integer with $Dm_i\in\mathbb Z$ for all $i$, $N$ a positive multiple of $D$, and $a=Nm$.
\begin{enumerate}[label=(\alph*)]
\item If $\mathscr D_{N,a}(Z;T)\ne0$ in $k[T]$, then $\sum_im_i\dim(W_i\cap U)\le\dim U$ for every subspace $U$ of $k^d$.
\item If $\sum_im_i\dim(W_i\cap U)\le\dim U$ for every subspace $U$ of $k^d$, and
\[
N\ \ge\ D\min\Bigl\{\lfloor d^2/4\rfloor,\ \sum_i\lfloor r_i^2/4\rfloor\Bigr\},
\]
then $\mathscr D_{N,a}(Z;T)\ne0$.
\end{enumerate}
\end{lemma}

The threshold in~(b) is sufficient; we do not claim that it is sharp.

\begin{proof}
Regard the matrix of $\mathscr D_{N,a}$ as the linear map $\mathcal M_T:\bigoplus_ik^{r_i\times a_i}\to k^{d\times N}$, $(X_i)_i\mapsto\sum_iZ_iX_iT_i^{\mathsf T}$, between spaces of dimension $\sum_ir_ia_i=dN$.  Then $\mathscr D_{N,a}(Z;T_0)\ne0$ for a specialization $T_0$ if and only if $\mathcal M_{T_0}$ is injective.

(a) Let $U$ be a subspace with $\sum_im_i\dim(W_i\cap U)>\dim U$.  The tuples $(X_i)$ such that the columns of every $Z_iX_i$ lie in $U$ form a space of dimension $\sum_ia_i\dim(W_i\cap U)=N\sum_im_i\dim(W_i\cap U)>N\dim U$, and $\mathcal M_T$ maps it into $\{Y:\text{columns in }U\}$, of dimension $N\dim U$.  So $\mathcal M_T$ is never injective, and $\mathscr D_{N,a}=0$.

(b) We argue by induction on $d$.  For $d=1$ every $Z_i$ is a non-zero scalar $\zeta_i$, $\sum_ia_i=N$, and $\mathscr D_{N,a}=\pm\prod_i\zeta_i^{a_i}\det[\,T_1\mid\dots\mid T_M\,]\ne0$.  Let $d\ge2$.

\emph{A tight subspace.}  Suppose $0\ne U\ne k^d$ has $\sum_im_i\dim(W_i\cap U)=\dim U$.  Change coordinates so that $U$ is spanned by the first $u=\dim U$ basis vectors, and the frames so that the first $s_i=\dim(W_i\cap U)$ columns of $Z_i$ span $W_i\cap U$; by~\eqref{eq:auxtransf} this multiplies $\mathscr D_{N,a}$ by a non-zero constant.  Then $Z_i=\bigl(\begin{smallmatrix}Z'_i&*\\0&Z''_i\end{smallmatrix}\bigr)$, with $Z'_i$ a frame of $W_i\cap U$ in $U$ and $Z''_i$ a frame of $(W_i+U)/U$ in $k^d/U$.  Ordering the rows of the matrix of $\mathscr D_{N,a}$ with those of $U\otimes k^N$ first, and its columns with those of the $Z'_i\otimes T_i$ first, makes it block upper triangular, with diagonal blocks $[Z'_i\otimes T_i]_i$, of size $uN\times\sum_is_ia_i$, and $[Z''_i\otimes T_i]_i$; as $\sum_is_ia_i=N\sum_im_is_i=Nu$, both are square.  Their determinants are the auxiliary determinants of the configurations $(W_i\cap U)_i$ in $U$ and $((W_i+U)/U)_i$ in $k^d/U$, with the same weights and the zero subspaces omitted, which satisfy the dimension condition by the argument of the proof of Lemma~\ref{lem:JH}(1).  Their dimensions and ranks do not exceed $d$ and the $r_i$, so the threshold holds for them, and by induction both determinants are non-zero; as $k[T]$ is a domain, so is $\mathscr D_{N,a}$.

\emph{No tight subspace.}  Suppose now that $\sum_im_i\dim(W_i\cap U)<\dim U$ for $0\ne U\ne k^d$; as all $m_i\in D^{-1}\mathbb Z$, the slack $\dim U-\sum_im_i\dim(W_i\cap U)$ is then at least $1/D$.  Suppose $\mathscr D_{N,a}=0$.  Then the closed incidence set $\mathcal I$ of pairs $([X],T)$, with $[X]$ in the projective space of non-zero tuples $X=(X_i)$ and $T$ in the affine space $\mathbb A$ of the $T$-variables, of dimension $n_T=N\sum_ia_i$, such that $\sum_iZ_iX_iT_i^{\mathsf T}=0$, projects onto $\mathbb A$; since the projection is a closed map and the dimension of the image of a variety is at most its dimension, $\dim\mathcal I\ge n_T$~\cite[Ex.~II.3.22(c)]{Hartshorne}.  For a tuple $X$ put $q_i=\operatorname{rk}X_i$ and $U_X=\sum_iZ_i\operatorname{im}X_i$, of dimension $u\ge1$.  For fixed $X$, the condition on $T$ says that for each of the $N$ rows $(t_{i,\nu})_i$ of the $T_i$, the vector $\sum_iZ_iX_it_{i,\nu}^{\mathsf T}$ vanishes; the map $(t_{i,\nu})_i\mapsto\sum_iZ_iX_it_{i,\nu}^{\mathsf T}$ has image $U_X$, so these are $Nu$ independent linear conditions, and the fibre of $\mathcal I$ over $[X]$ is a linear space of dimension $n_T-Nu$.  Stratify the tuples by $(q_i)_i$ and $u$, and in the second count below also by the tuple $(\dim(W_i\cap U_X))_i$; there are finitely many strata, and by the dimension of fibres~\cite[Ex.~II.3.22(c)]{Hartshorne} the part of $\mathcal I$ over a stratum $\Sigma$ has dimension at most $\dim\Sigma+n_T-Nu$.  So it suffices to show that $\dim\Sigma-Nu<0$ for every stratum.

\emph{First count.}  The $r\times a$ matrices of rank $q$ form a variety of dimension $q(r+a-q)$, so the stratum with ranks $(q_i)$ and dimension $u$ has projective dimension at most $\sum_iq_i(r_i+a_i-q_i)-1$, and
\[
\dim\Sigma-Nu\le\sum_iq_i(r_i-q_i)-1-N\Bigl(u-\sum_im_iq_i\Bigr).
\]
Since $Z_i\operatorname{im}X_i\subseteq W_i\cap U_X$ has dimension $q_i$, $u-\sum_im_iq_i\ge u-\sum_im_i\dim(W_i\cap U_X)$, which is at least $1/D$ if $u<d$.  If $u=d$, then $u-\sum_im_iq_i=\sum_im_i(r_i-q_i)$, which is at least $1/D$ unless $q_i=r_i$ for all $i$, in which case the bound is $-1$.  As $q(r-q)\le\lfloor r^2/4\rfloor$, the bound is negative in all cases if $N\ge D\sum_i\lfloor r_i^2/4\rfloor$.

\emph{Second count.}  The subspaces $U$ of dimension $u$ with given $\delta_i=\dim(W_i\cap U)$ form a subvariety of the Grassmannian, of dimension at most $u(d-u)$, and for fixed $U$ the tuples with $U_X=U$ form an open subset of the space of $X$ with $Z_i\operatorname{im}X_i\subseteq W_i\cap U$, of dimension $\sum_ia_i\delta_i$.  So
\[
\dim\Sigma-Nu\le u(d-u)-1-N\Bigl(u-\sum_im_i\delta_i\Bigr),
\]
which is $-1$ for $u=d$ and negative for $0<u<d$ if $N\ge D\lfloor d^2/4\rfloor$.  In either case of the threshold we reach a contradiction, so $\mathscr D_{N,a}\ne0$.
\end{proof}

\subsection{Gaussian identities}
\label{subsec:gauss}
A \emph{standard complex Gaussian} variable has density $\pi^{-1}e^{-|z|^2}$ on $\mathbb C$; for independent such variables, distinct monomials are orthogonal in $L^2$, and $\mathbf E|z^k|^2=k!$.  So if the entries of the $T_i$ are independent standard complex Gaussians, then for complex frames $Z_i$
\begin{equation}\label{eq:gaussmoment}
\mathbf E\,|\mathscr D_{N,a}(Z;T)|^2=\sum_\alpha\alpha!\,|A_{a,\alpha}(Z)|^2 .
\end{equation}
For $u_1,\dots,u_r\in\mathbb C^d$ we embed $u_1\wedge\dots\wedge u_r$ in $(\mathbb C^d)^{\otimes r}$ as $(r!)^{-1/2}\sum_{\sigma\in S_r}\operatorname{sgn}(\sigma)\,u_{\sigma(1)}\otimes\dots\otimes u_{\sigma(r)}$; this is isometric for the Hermitian norms in which $\|u_1\wedge\dots\wedge u_r\|^2$ is the Gram determinant.  Put
\[
Y_{N,a}=\bigotimes_i\omega_i^{\otimes a_i}\in(\mathbb C^d)^{\otimes dN},
\]
and let $P_{dN}$ be the orthogonal projection of $(\mathbb C^d)^{\otimes dN}$ onto the subspace $I_{dN}$ of vectors fixed by the diagonal action of $\SL_d(\mathbb C)$.  The space $I_{dN}$ is also the space of vectors fixed by $\mathrm{SU}(d)$: a vector fixed by $\mathrm{SU}(d)$ is killed by its Lie algebra, hence by the complexified Lie algebra $\mathfrak{sl}_d(\mathbb C)$, and so fixed by the connected group $\SL_d(\mathbb C)$.  The orthogonal complement of $I_{dN}$ is stable under $\mathrm{SU}(d)$, hence under $\mathfrak{sl}_d(\mathbb C)$ and $\SL_d(\mathbb C)$; so $P_{dN}\circ g^{\otimes dN}=P_{dN}$ for $g\in\SL_d(\mathbb C)$.  Also $P_{dN}=\int_{\mathrm{SU}(d)}\kappa^{\otimes dN}\,d\kappa$ for the Haar probability measure.

\begin{lemma}[Gaussian identities]\label{lem:gaussid}
\begin{enumerate}[label=(\alph*)]
\item For an $n\times n$ matrix $G$ of independent standard complex Gaussians and an integer $r\ge0$, $\mathbf E|\det G|^{2r}=L_{r,n}$.
\item For complex frames $Z_i$ and $a$ with $\sum_ir_ia_i=dN$,
\[
\sum_\alpha\alpha!\,|A_{a,\alpha}(Z)|^2=L_{d,N}\,\|P_{dN}Y_{N,a}\|^2 .
\]
\item Let $U_i\in\mathbb C^{d\times r_i}$ have orthonormal columns and $\mathsf B=[\,\sqrt{m_1}U_1\mid\dots\mid\sqrt{m_M}U_M\,]$.  For every $N\ge1$,
\[
\sum_s\varrho_s\,|A_s(U)|^2\le\det(\mathsf B\mathsf B^*)^N\le1,\qquad\varrho_s=\frac{\alpha!\prod_im_i^{r_ia_i}}{\prod_iL_{r_i,a_i}}\quad(s=(a,\alpha)),
\]
the sum over all charts $s$ of level $N$ of the frames $U_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $|\det G|^2=\prod_{k=1}^n\varrho_k^2$, where $\varrho_k$ is the distance of the $k$-th column to the span of the earlier ones.  Conditionally on the earlier columns, $\varrho_k^2$ is the squared norm of a standard complex Gaussian vector in a space of dimension $n-k+1$, a sum of $n-k+1$ independent exponential variables of mean one; so the $\varrho_k^2$ are independent with $\mathbf E\varrho_k^{2r}=(n-k+r)!/(n-k)!$.  Hence $\mathbf E|\det G|^{2r}=\prod_{j=1}^n\frac{(j+r-1)!}{(j-1)!}=\prod_{j=1}^n\prod_{\ell=0}^{r-1}(j+\ell)=\prod_{\ell=0}^{r-1}\frac{(n+\ell)!}{\ell!}=L_{r,n}$.

(b) Order the $dN$ columns of the matrix of $\mathscr D_{N,a}$ by the pairs $(i,b)$, $1\le b\le a_i$, each pair carrying the $r_i$ columns $z_{ij}\otimes t_{ib}$.  Let $\epsilon$ be the determinant tensor of $\mathbb C^d\otimes\mathbb C^N$ in its standard orthonormal basis, $\epsilon=\sum_\sigma\operatorname{sgn}(\sigma)f_{\sigma(1)}\otimes\dots\otimes f_{\sigma(dN)}$, so that $\det[u_1,\dots,u_{dN}]=\ip\epsilon{u_1\otimes\dots\otimes u_{dN}}$, the inner product being linear in the second variable.  Regrouping the slots, $\epsilon\in(\mathbb C^d)^{\otimes dN}\otimes(\mathbb C^N)^{\otimes dN}$ and $\mathscr D_{N,a}=\ip\epsilon{z\otimes t}$, with $z=\bigotimes_{(i,b)}(z_{i1}\otimes\dots\otimes z_{ir_i})$ and $t=\bigotimes_{(i,b)}t_{ib}^{\otimes r_i}$.  For a standard complex Gaussian vector $\tau\in\mathbb C^N$, $\mathbf E\,|\tau^{\otimes r}\rangle\langle\tau^{\otimes r}|=\sum_{\sigma\in S_r}U_\sigma$, with $U_\sigma$ the permutation of the $r$ factors: the entry of the left side at a pair of index lists vanishes unless the lists have the same multiplicities, and is then the product of the factorials of the multiplicities, which is the number of permutations carrying one list to the other.  Hence $\mathbf E\,|t\rangle\langle t|=\sum_\sigma U^{\mathrm{aux}}_\sigma$, the sum over $\sigma\in\prod_{(i,b)}S_{r_i}$ acting on the auxiliary slots.  Since $(U_\sigma\otimes U_\sigma)\epsilon=\operatorname{sgn}(\sigma)\epsilon$ for every permutation $\sigma$ of the $dN$ slots, $(\mathrm I\otimes U_\sigma)\epsilon=\operatorname{sgn}(\sigma)(U_{\sigma^{-1}}\otimes\mathrm I)\epsilon$.  With $R=\operatorname{Tr}_{\mathrm{aux}}|\epsilon\rangle\langle\epsilon|$, an operator on $(\mathbb C^d)^{\otimes dN}$, this gives
\[
\mathbf E|\mathscr D_{N,a}|^2=\sum_\sigma\ip\epsilon{(|z\rangle\langle z|\otimes U_\sigma)\epsilon}=\Bigl\langle z,\Bigl(\sum_\sigma\operatorname{sgn}(\sigma)U_\sigma\Bigr)Rz\Bigr\rangle .
\]
Conjugating by $U_\pi\otimes\mathrm I$ and using $(U_\pi\otimes\mathrm I)\epsilon=\operatorname{sgn}(\pi)(\mathrm I\otimes U_\pi^{-1})\epsilon$, together with the invariance of the partial trace under conjugation by operators on the auxiliary slots, shows that $R$ commutes with every permutation $U_\pi$ of the ambient slots.  The operator $\sum_\sigma\operatorname{sgn}(\sigma)U_\sigma$ is $\prod_i(r_i!)^{a_i}$ times the orthogonal projection $\mathscr A$ onto the tensors that are alternating within each pair $(i,b)$, and $\mathscr Az=\prod_i(r_i!)^{-a_i/2}Y_{N,a}$ by the normalization of the embedding.  As $R$ commutes with $\mathscr A$, we get $\mathbf E|\mathscr D_{N,a}|^2=\ip{Y_{N,a}}{RY_{N,a}}$.

For $g\in\SL_d(\mathbb C)$, $\det(g\otimes\mathrm I_N)=1$, so $((g\otimes\mathrm I_N)^{\otimes dN})\epsilon=\epsilon$, that is, $(g^{\otimes dN}\otimes\mathrm I)\epsilon=\epsilon$.  Hence each slice $\epsilon_\mu=(\mathrm I\otimes\langle f'_\mu|)\epsilon$, for an orthonormal basis $(f'_\mu)$ of the auxiliary factor, lies in $I_{dN}$, and $R=\sum_\mu|\epsilon_\mu\rangle\langle\epsilon_\mu|=P_{dN}RP_{dN}$.  An operator on $(\mathbb C^d)^{\otimes dN}$ commuting with all permutations of the slots is a linear combination of operators $\mathsf X^{\otimes dN}$ with $\mathsf X\in\GL_d(\mathbb C)$: under $\operatorname{End}((\mathbb C^d)^{\otimes dN})=\operatorname{End}(\mathbb C^d)^{\otimes dN}$ such operators are the symmetric tensors, which are spanned by the powers $\mathsf X^{\otimes dN}$ by polarization, and the invertible $\mathsf X$ span the same space, being dense.  On $I_{dN}$, $\mathsf X^{\otimes dN}=(\det\mathsf X)^N$, writing $\mathsf X=\lambda g$ with $g\in\SL_d(\mathbb C)$ and $\lambda^d=\det\mathsf X$.  So $R=\lambda_{d,N}P_{dN}$ for a number $\lambda_{d,N}$ depending only on $d$ and $N$, and $\sum_\alpha\alpha!|A_{a,\alpha}(Z)|^2=\lambda_{d,N}\|P_{dN}Y_{N,a}\|^2$ by~\eqref{eq:gaussmoment}.  For $M=1$, $Z_1=\mathrm I_d$ and $a_1=N$ we have $\mathscr D=\det(\mathrm I_d\otimes T_1)=\det(T_1)^d$, and $Y=\omega_1^{\otimes N}$ is an invariant unit vector; so $\lambda_{d,N}=\mathbf E|\det T_1|^{2d}=L_{d,N}$ by~(a).

(c) The second inequality is the inequality of arithmetic and geometric means for the eigenvalues of $\mathsf B\mathsf B^*=\sum_im_iU_iU_i^*$, whose trace is $\sum_im_ir_i=d$.  Let $E_i=\mathbb C^{r_i}\otimes\mathbb C^N$ and let $\varkappa\in\wedge^{dN}(\bigoplus_iE_i)$ be the wedge of the $dN$ rows of $\mathsf B\otimes\mathrm I_N$, so that $\|\varkappa\|^2=\det((\mathsf B\otimes\mathrm I_N)(\mathsf B\otimes\mathrm I_N)^*)=\det(\mathsf B\mathsf B^*)^N$.  Its components $\varkappa_k$ in the orthogonal summands $\bigotimes_i\wedge^{k_i}E_i$, $\sum_ik_i=dN$, satisfy $\sum_k\|\varkappa_k\|^2=\|\varkappa\|^2$.  For $T_i\in\mathbb C^{N\times a_i}$ let $u_{T_i}\in\wedge^{r_ia_i}E_i$ be the wedge of the columns of $\mathrm I_{r_i}\otimes T_i$.  Pairing the wedge of the complex conjugates of the rows of a matrix with the wedge of a set of column vectors gives the determinant of their product, so, if $\varkappa$ is formed from the conjugated rows, $|\ip{\varkappa_k}{\bigotimes_iu_{T_i}}|=\prod_im_i^{r_ia_i/2}|\mathscr D_{N,a}(U;T)|$ for $k_i=r_ia_i$.

Fix $i$, write $r=r_i$, $a=a_i$, $u_T=u_{T_i}$, and let $C=\mathbf E|u_T\rangle\langle u_T|$ for a standard complex Gaussian $T$, and $\Sigma$ the span of the $u_T$.  If $T=SQ$ with $S\in\mathbb C^{N\times a}$ having orthonormal columns and $Q\in\GL_a(\mathbb C)$, then $u_T=\det(Q)^ru_S$, and $u_T=0$ if $T$ has rank less than $a$; so $\Sigma$ is spanned by the $u_S$.  For a unitary $\mathsf V$ of $\mathbb C^N$, $u_{\mathsf VT}=\wedge^{ra}(\mathrm I\otimes\mathsf V)u_T$, and $\mathsf VT$ is again standard Gaussian, so $C$ commutes with $\wedge^{ra}(\mathrm I\otimes\mathsf V)$.  Let $\mathsf V$ be the identity on $\operatorname{im}S$ and multiplication by $e^{\mathrm i\theta}$ on its orthogonal complement.  Then $\mathsf VS=S$, so $\wedge^{ra}(\mathrm I\otimes\mathsf V)Cu_S=Cu_S$; as $\wedge^{ra}(\mathrm I\otimes\mathsf V)$ acts by $e^{\mathrm ij\theta}$ on the summand $\wedge^{ra-j}(\mathbb C^r\otimes\operatorname{im}S)\otimes\wedge^j(\mathbb C^r\otimes(\operatorname{im}S)^\perp)$, the vector $Cu_S$ lies in $\wedge^{ra}(\mathbb C^r\otimes\operatorname{im}S)$, which is spanned by $u_S$.  Hence $Cu_S=\ip{u_S}{Cu_S}u_S=\mathbf E|\ip{u_S}{u_T}|^2\,u_S=\mathbf E|\det(S^*T)|^{2r}u_S=L_{r,a}u_S$ by~(a), since $S^*T$ is an $a\times a$ standard Gaussian matrix.  Also $\ip w{Cw}=\mathbf E|\ip{u_T}w|^2=0$ for $w\perp\Sigma$, and $C\ge0$; so $C=L_{r,a}\Pi_\Sigma$, with $\Pi_\Sigma$ the orthogonal projection onto $\Sigma$.

By independence over $i$, for $k_i=r_ia_i$,
\[
\prod_im_i^{r_ia_i}\sum_\alpha\alpha!|A_{a,\alpha}(U)|^2=\mathbf E\Bigl|\Bigl\langle\varkappa_k,\bigotimes_iu_{T_i}\Bigr\rangle\Bigr|^2=\prod_iL_{r_i,a_i}\Bigl\langle\varkappa_k,\Bigl(\bigotimes_i\Pi_{\Sigma_i}\Bigr)\varkappa_k\Bigr\rangle\le\prod_iL_{r_i,a_i}\|\varkappa_k\|^2,
\]
using~\eqref{eq:gaussmoment}.  Distinct $a$ give distinct $k$; summing over $a$ gives the first inequality.
\end{proof}

\begin{lemma}[A Laplace lower bound]\label{lem:laplace}
Let $G_0$ be a compact connected Lie group with Haar probability measure, acting unitarily on a finite-dimensional complex inner product space $E$, and let $y\in E$ be a unit vector with $\ip y{\mathsf Ay}=0$ for every $\mathsf A$ in the Lie algebra $\mathfrak g_0$ of $G_0$.  Put $\varphi(\kappa)=\ip y{\kappa y}$, and suppose that $\int_{G_0}\varphi^{k_0}\ne0$ for some integer $k_0\ge1$.  Then there are $c>0$ and an integer $\ell_0\ge0$ such that $\int_{G_0}\varphi(\kappa)^k\,d\kappa\ge c\,k^{-\ell_0/2}$ for all sufficiently large multiples $k$ of $k_0$.
\end{lemma}

\begin{proof}
We have $|\varphi|\le1$, with equality exactly on the closed subgroup $\Lambda_0=\{\kappa:\kappa y\in\mathbb C y\}$, on which $\kappa y=\chi(\kappa)y$ for a continuous character $\chi:\Lambda_0\to\mathrm U(1)$.  For $l\in\Lambda_0$, $\varphi(l\kappa)=\ip{l^{-1}y}{\kappa y}=\chi(l)\varphi(\kappa)$; by the invariance of the Haar measure, $\int\varphi^{k_0}=\chi(l)^{k_0}\int\varphi^{k_0}$, so $\chi^{k_0}=1$ on $\Lambda_0$, and $\varphi(l\kappa)^k=\varphi(\kappa)^k$ for every multiple $k$ of $k_0$.  The Lie algebra of $\Lambda_0$ is $\mathfrak l=\{\mathsf A\in\mathfrak g_0:\mathsf Ay\in\mathrm i\mathbb Ry\}$; if $\mathsf Ay=\mathrm ity$ then $\mathrm it=\ip y{\mathsf Ay}=0$, so $\mathfrak l=\{\mathsf A:\mathsf Ay=0\}$.  Fix an inner product on $\mathfrak g_0$, let $\mathfrak m=\mathfrak l^\perp$ and $\ell_0=\dim\mathfrak m$.  The quadratic form $\mathsf A\mapsto\|\mathsf Ay\|^2$ is positive definite on $\mathfrak m$, so $\|\mathsf Ay\|^2\ge2c_0|\mathsf A|^2$ there for some $c_0>0$.  As $\mathsf A$ acts by a skew-Hermitian operator, $\varphi(e^{\mathsf A})=1+\ip y{\mathsf Ay}+\frac12\ip y{\mathsf A^2y}+\mathcal E(\mathsf A)=1-\frac12\|\mathsf Ay\|^2+\mathcal E(\mathsf A)$ with $|\mathcal E(\mathsf A)|\le C_1|\mathsf A|^3$ for $|\mathsf A|\le1$.

Since $\mathfrak l\oplus\mathfrak m=\mathfrak g_0$, the map $\mathfrak m\to\Lambda_0\backslash G_0$, $\mathsf A\mapsto\Lambda_0e^{\mathsf A}$, is a diffeomorphism from a ball $\mathfrak m_\varepsilon=\{|\mathsf A|<\varepsilon\}$ onto an open neighbourhood of the base point, and $\Psi:\Lambda_0\times\mathfrak m_\varepsilon\to G_0$, $(l,\mathsf A)\mapsto le^{\mathsf A}$, is a diffeomorphism onto an open neighbourhood $\mathcal T$ of $\Lambda_0$.  In these coordinates the Haar measure is $J(\mathsf A)\,dl\,d\mathsf A$, with $dl$ a Haar measure on $\Lambda_0$ and $J$ continuous and positive, independent of $l$ by left invariance; shrinking $\varepsilon$, $0<J_0\le J\le J_1$ on $\mathfrak m_\varepsilon$, and we may take $\varepsilon\le\min(1,c_0/(2C_1))$.  The set $G_0\smallsetminus\mathcal T$ is compact and disjoint from $\Lambda_0$, so $|\varphi|\le1-\delta$ on it for some $\delta>0$.  For $\mathsf A\in\mathfrak m_\varepsilon$, $|\varphi(e^{\mathsf A})|\le1-c_0|\mathsf A|^2+C_1|\mathsf A|^3\le e^{-c_0|\mathsf A|^2/2}$.  Let $R>0$.  For $|\mathsf A|\le Rk^{-1/2}$ and $k$ large, $k\log\varphi(e^{\mathsf A})=-\frac k2\|\mathsf Ay\|^2+O(R^3k^{-1/2})$ (principal branch), so $\operatorname{Re}\varphi(e^{\mathsf A})^k\ge\frac12e^{-k\|\mathsf Ay\|^2/2}$.  For multiples $k$ of $k_0$, substituting $\mathsf A=\mathsf B/\sqrt k$,
\[
\operatorname{Re}\int_{G_0}\varphi^k\ \ge\ |\Lambda_0|\,k^{-\ell_0/2}\Bigl[\frac{J_0}2\int_{|\mathsf B|\le R}e^{-\|\mathsf By\|^2/2}d\mathsf B-J_1\int_{|\mathsf B|\ge R}e^{-c_0|\mathsf B|^2/2}d\mathsf B\Bigr]-(1-\delta)^k,
\]
with $|\Lambda_0|$ the total mass of $dl$.  For $R$ large the bracket is positive, and the lemma follows, since $\int\varphi^k$ is real: it is $\ip{y^{\otimes k}}{P y^{\otimes k}}\ge0$ for the projection $P=\int\kappa^{\otimes k}d\kappa$ onto the invariants of $E^{\otimes k}$.  (If $\ell_0=0$, then $\Lambda_0=G_0$ and $\varphi^k=1$ for multiples $k$ of $k_0$.)
\end{proof}

\subsection{Rational weights}

\begin{theorem}[Chart law at every rank]\label{thm:rankchart}
Let $(V;W;m)$ be as in~\S\ref{subsec:adelicsetting} with $m$ rational, let $D\ge1$ be an integer with $Dm_i\in\mathbb Z$ for all $i$, and for a positive multiple $N$ of $D$ put $a=Nm$.
\begin{enumerate}[label=(\alph*)]
\item If $v$ is finite and $N\ge D\min\{\lfloor d^2/4\rfloor,\sum_i\lfloor r_i^2/4\rfloor\}$, then
\[
\Phi^\circ_v(W;m)=\frac1N\max_\alpha\log|A_{a,\alpha}(Z)|_v ,
\]
the maximum over the charts $(a,\alpha)$ of level $N$ and degree $a$.
\item If $v$ is infinite, then for every positive multiple $N$ of $D$
\[
\frac1{2N}\log\frac{\sum_\alpha\alpha!\,|A_{a,\alpha}(Z)|_v^2}{L_{d,N}}\ \le\ \Phi^\circ_v(W;m),
\]
with $\log0=-\infty$, and the left side tends to $\Phi^\circ_v(W;m)$ as $N\to\infty$ through the multiples of $D$.  Equivalently,
\[
\Phi^\circ_v(W;m)=\lim_{\substack{N\to\infty\\D\mid N}}\frac1N\max_c\Bigl[\sum_\alpha c_\alpha\log|A_{a,\alpha}(Z)|_v+\frac12\Bigl(H(c)+\sum_\alpha c_\alpha\log\alpha!-\log L_{d,N}\Bigr)\Bigr],
\]
the maximum over the probability laws $c$ on the charts of degree $a$; it is attained at $c_\alpha=\alpha!|A_{a,\alpha}|_v^2/\sum_\gamma\gamma!|A_{a,\gamma}|_v^2$.
\end{enumerate}
\end{theorem}

With Lemma~\ref{lem:localglobal}, $\capa(W;m)=\sum_vn_v\Phi^\circ_v(W;m)$, a sum with finitely many non-zero terms, and Theorem~\ref{thm:adelicBL}(1) turns~(a) and~(b) into formulas for the local Brascamp--Lieb constants.

\begin{proof}
(a) \emph{Lower bound.}  By Lemma~\ref{lem:finiteBL}(b) the infimum is attained by a lattice norm, $\|x\|=\max_j|(gx)_j|$ with $g\in\GL_d(K_v)$.  Choose $h_i\in\GL_{r_i}(K_v)$ such that the columns of $gZ_ih_i$ form an $\mathcal O_v$-basis of $gW_i\cap\mathcal O_v^d$.  These frames are integral, so every $A_{a,\alpha}(gZh)$ is integral, and they have a maximal minor in $\mathcal O_v^\times$, so $\|\omega_i\|=|\det h_i|^{-1}$; also $\|e_1\wedge\dots\wedge e_d\|=|\det g|$.  By~\eqref{eq:auxtransf}, $1\ge|A_{a,\alpha}(gZh)|=|\det g|^N\prod_i|\det h_i|^{a_i}|A_{a,\alpha}(Z)|$, and taking logarithms, with $a_i=Nm_i$, $\Phi_v(\|\cdot\|;W,m)\ge\frac1N\log|A_{a,\alpha}(Z)|$ for every $\alpha$.

\emph{Upper bound.}  For the minimizing lattice norm of Lemma~\ref{lem:finiteBL}(b) the reduced configuration satisfies (BL) over the residue field $\kappa$; it is the configuration of column spaces of the reductions $\overline{gZ_ih_i}$, which have rank $r_i$.  By the first part of the proof of Lemma~\ref{lem:JH}(3) ($\kappa$ is perfect), (BL) holds over an algebraic closure $\bar\kappa$.  By Lemma~\ref{lem:nonvanish}(b) over $\bar\kappa$, $\mathscr D_{N,a}(\overline{gZh};T)\ne0$; its coefficients are the reductions of the $A_{a,\alpha}(gZh)$, so one of these is a unit, and for it $\frac1N\log|A_{a,\alpha}(Z)|=\Phi_v(\|\cdot\|;W,m)=\Phi^\circ_v(W;m)$.

(b) Let $k=N/D$ and $x=Y_{D,Dm}$; after a permutation of the slots, which commutes with $P_{dN}$ and is unitary, $Y_{N,a}=x^{\otimes k}$.  For $g\in\SL_d(\mathbb C)$, $g^{\otimes dD}x=\bigotimes_i((\wedge^{r_i}g)\omega_i)^{\otimes Dm_i}$, so $\log\|g^{\otimes dD}x\|=D\sum_im_i\log\|\omega_i\|_G=D\,\Phi_v(\|\cdot\|_G;W,m)$ for the Hermitian norm $\|y\|_G=\|gy\|$, whose Gram matrix $G=g^*g$ has determinant $1$.  Every positive definite Hermitian $G$ of determinant $1$ is of this form, and $\Phi_v$ is unchanged by scaling the norm, as $\sum_im_ir_i=d$.  So $\log\mu=D\inf_G\Phi_v(\|\cdot\|_G;W,m)$ for $\mu=\inf_{g\in\SL_d(\mathbb C)}\|g^{\otimes dD}x\|$, the infimum over all Hermitian norms on $\mathbb C^d$.  At a complex place this is $D\,\Phi^\circ_v(W;m)$.  At a real place it is also $D\,\Phi^\circ_v(W;m)$: real Gram matrices are Hermitian, and conversely, for a positive definite Hermitian $G$, the function $F(G)=\sum_im_i\log\det(Z_i^*GZ_i)-\log\det G$ satisfies $F(\bar G)=F(G)$, as the $Z_i$ are real, and it is midpoint convex along the curves $G_0^{1/2}e^{tY}G_0^{1/2}$, $Y$ Hermitian, by the argument in the proof of Theorem~\ref{thm:adelicBL}(1) at a complex place (with $\mathsf J$ replaced by complex conjugation); so the real matrix $G\#\bar G$, fixed by complex conjugation by the uniqueness argument given there, has $F(G\#\bar G)\le F(G)$.

\emph{Upper bound.}  By Lemma~\ref{lem:gaussid}(b) and $P_{dN}\circ g^{\otimes dN}=P_{dN}$,
\[
\frac1{2N}\log\frac{\sum_\alpha\alpha!|A_{a,\alpha}|^2}{L_{d,N}}=\frac1N\log\|P_{dN}x^{\otimes k}\|=\frac1N\log\|P_{dN}(g^{\otimes dD}x)^{\otimes k}\|\le\frac kN\log\|g^{\otimes dD}x\|
\]
for every $g\in\SL_d(\mathbb C)$, and the infimum over $g$ gives $\le\frac1D\log\mu=\Phi^\circ_v(W;m)$.

\emph{Limit.}  By Lemma~\ref{lem:complex}(a), the complexified configuration satisfies the dimension condition over $\mathbb C$, so by Lemma~\ref{lem:nonvanish}(b) and Lemma~\ref{lem:gaussid}(b), $s_k=\log\|P_{dkD}x^{\otimes k}\|$ is finite for all $k\ge k_1$, for some $k_1$.  Let $g_j\in\SL_d(\mathbb C)$ with $\|g_j^{\otimes dD}x\|\to\mu$; passing to a subsequence, $g_j^{\otimes dD}x\to y$ with $\|y\|=\mu$, and $P_{dkD}y^{\otimes k}=P_{dkD}x^{\otimes k}$ for all $k$, by continuity; in particular $\mu>0$.  For a traceless Hermitian $\mathsf H$, $\|e^{t\mathsf H}y\|=\lim_j\|(e^{t\mathsf H}g_j)^{\otimes dD}x\|\ge\mu=\|y\|$ for all real $t$, where $e^{t\mathsf H}$ acts on $(\mathbb C^d)^{\otimes dD}$ diagonally; so the derivative $2\ip y{\mathsf Hy}$ at $t=0$ vanishes, and $\ip y{\mathsf Ay}=0$ for $\mathsf A=\mathrm i\mathsf H$ in the Lie algebra of $\mathrm{SU}(d)$.  By Lemma~\ref{lem:laplace} for $G_0=\mathrm{SU}(d)$, the unit vector $y/\mu$ and $k_0=k_1$, $s_k\ge k\log\mu+\frac12\log c-\frac{\ell_0}4\log k$ for all large multiples $k$ of $k_1$.  Since the tensor product of invariant vectors is invariant, $P_{d(k+l)D}\ge P_{dkD}\otimes P_{dlD}$, and so $s_{k+l}\ge s_k+s_l$.  Every large $k$ is $qk_1+j$ with $q$ large and $k_1\le j<2k_1$, so $s_k\ge s_{qk_1}+\min_{k_1\le j<2k_1}s_j$, and $\liminf_ks_k/k\ge\log\mu$.  With the upper bound, $s_k/k\to\log\mu$, that is, the left side in~(b) tends to $\frac1D\log\mu=\Phi^\circ_v(W;m)$.  The entropy form follows from the Gibbs variational formula $\log\sum_\alpha e^{y_\alpha}=\max_c[\sum_\alpha c_\alpha y_\alpha+H(c)]$, attained at $c_\alpha\propto e^{y_\alpha}$, with $y_\alpha=\log(\alpha!|A_{a,\alpha}|^2)$.
\end{proof}

\subsection{Real weights}

For real weights, all degrees are used at once.  For $N\ge1$ and a chart $s=(a,\alpha)$ of level $N$ put
\[
\varrho_s=\frac{\alpha!\prod_im_i^{r_ia_i}}{\prod_iL_{r_i,a_i}},\qquad\mathcal C_N(m)=\Bigl\{c\ge0\ \text{on the charts of level }N:\ \sum_sc_s=1,\ \sum_sc_s\,a_s=Nm\Bigr\},
\]
with $a_s$ the degree of $s$; call $N$ \emph{feasible} if $\mathcal C_N(m)\ne\emptyset$, and for feasible $N$ put
\[
\Xi_{N,v}=\frac1N\max_{c\in\mathcal C_N(m)}\Bigl[\sum_sc_s\log|A_s(Z)|_v+\frac{\mathbf 1_{v\mid\infty}}2\Bigl(H(c)+\sum_sc_s\log\varrho_s\Bigr)\Bigr].
\]
For lines and $N=1$ the charts are the charts $B$ of~\S\ref{subsec:positions}, $\varrho_B=\prod_{i\in B}m_i$, $\mathcal C_1(m)=\cl(m)$, and $\Xi_{1,v}$ is the right side of Theorem~\ref{thm:chart}(a) or~(b).

\begin{theorem}[Chart law for real weights]\label{thm:rankreal}
Let $(V;W;m)$ be as in~\S\ref{subsec:adelicsetting}.
\begin{enumerate}[label=(\arabic*)]
\item $\Xi_{N,v}\le\Phi^\circ_v(W;m)$ for every place $v$ and every feasible $N$.
\item There are integers $L_0,N_0\ge1$, depending only on $d$, $M$ and the $r_i$, such that every multiple $N\ge N_0$ of $L_0$ is feasible and $\Xi_{N,v}=\Phi^\circ_v(W;m)$ at every finite place $v$.
\item At every place, $\Phi^\circ_v(W;m)=\sup_N\Xi_{N,v}=\lim\Xi_{N,v}$ as $N\to\infty$ through the feasible levels.
\item $\capa(W;m)=\lim\sum_vn_v\Xi_{N,v}$ as $N\to\infty$ through the feasible levels, each sum having finitely many non-zero terms.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $v$ be finite and $g$ a lattice norm, normalized as in the proof of Theorem~\ref{thm:rankchart}(a).  For every chart $s$, $\log|A_s(Z)|\le\sum_ia_{s,i}\log\|\omega_i\|_g-N\log\|e_1\wedge\dots\wedge e_d\|_g$, by~\eqref{eq:auxtransf} and the integrality of the normalized frames, and averaging with $c\in\mathcal C_N(m)$ gives $\sum_sc_s\log|A_s(Z)|\le N\Phi_v(g;W,m)$; as lattice norms attain $\Phi^\circ_v$ (Lemma~\ref{lem:finiteBL}(b)), $\Xi_{N,v}\le\Phi^\circ_v$.  Let $v$ be infinite and $g$ a Hermitian norm, $\|x\|_g=|hx|$ with $h\in\GL_d(\mathbb C)$.  Write $hZ_i=U_iQ_i$ with $U_i$ having orthonormal columns and $Q_i\in\GL_{r_i}(\mathbb C)$, so that $|\det Q_i|=\|\omega_i\|_g$ and $|\det h|=\|e_1\wedge\dots\wedge e_d\|_g$.  By~\eqref{eq:auxtransf}, $\log|A_s(U)|=\log|A_s(Z)|+N\log\|e_1\wedge\dots\wedge e_d\|_g-\sum_ia_{s,i}\log\|\omega_i\|_g$, so $\sum_sc_s\log|A_s(U)|=\sum_sc_s\log|A_s(Z)|-N\Phi_v(g;W,m)$ for $c\in\mathcal C_N(m)$.  By the Gibbs variational formula and Lemma~\ref{lem:gaussid}(c),
\[
\max_{c\in\mathcal C_N(m)}\Bigl[H(c)+\sum_sc_s\log\bigl(\varrho_s|A_s(U)|^2\bigr)\Bigr]\le\log\sum_s\varrho_s|A_s(U)|^2\le0,
\]
which gives $\Xi_{N,v}\le\Phi_v(g;W,m)$.  At a real place the infimum over Hermitian norms is $\Phi^\circ_v$, as in the proof of Theorem~\ref{thm:rankchart}(b).

\emph{Two constructions.}  (i) If $s=(a,\alpha)$ and $s'=(a',\alpha')$ are charts of levels $N'$ and $N''$, then setting to zero the variables of $\mathscr D_{N'+N'',a+a'}$ outside the diagonal blocks of sizes $N'\times a_i$ and $N''\times a'_i$ of each $T_i$ gives $\pm\mathscr D_{N',a}\mathscr D_{N'',a'}$ in disjoint variables, so the monomial $T^\alpha T'^{\alpha'}$ has coefficient $\pm A_sA_{s'}$ in $\mathscr D_{N'+N'',a+a'}$, and defines a chart $s\oplus s'$ of level $N'+N''$; distinct pairs give distinct charts, and $(\alpha,\alpha')!=\alpha!\,\alpha'!$.  For $c'\in\mathcal C_{N'}(m)$ and $c''\in\mathcal C_{N''}(m)$ the law of $s\oplus s'$ under $c'\otimes c''$ lies in $\mathcal C_{N'+N''}(m)$, with entropy $H(c')+H(c'')$; so the feasible levels are closed under addition.  Since $L_{r,a}L_{r,a'}/L_{r,a+a'}\ge\prod_{j<r}(a+j)!/(a+a'+j)!\ge(a+a'+r)^{-ra'}$, we obtain, for feasible $N',N''$ and $N=N'+N''$,
\begin{equation}\label{eq:superadd}
N\,\Xi_{N,v}\ \ge\ N'\,\Xi_{N',v}+N''\,\Xi_{N'',v}-\mathbf 1_{v\mid\infty}\,\tfrac12\Bigl(\sum_ir_i\Bigr)N''\log(N+d).
\end{equation}
(ii) For $b\in\mathcal P_K$ with all $b_i>0$ and rational, and $N$ divisible by a denominator of $b$, let $\Gamma_{N,v}(b)$ be the maximum of $\sum_sc_s\log|A_s|_v+\frac{\mathbf 1_{v\mid\infty}}2(H(c)+\sum_sc_s\log\varrho_s)$ over the laws $c$ on the charts of degree $Nb$ (with $\varrho_s$ formed with the weights $m$).

(2) The reduced configurations of~\S\ref{sec:DVF}, for all lattices at all finite places, have dimension $d$, $M$ subspaces of dimensions $r_i$, and dimension condition polytopes $\{c\ge0:\sum_ic_ir_i=d,\ \sum_ic_i\dim(\bar W_i\cap U)\le\dim U\ \forall U\}$, each defined by a set of rows drawn from the finitely many vectors $(\dim U;(\delta_i)_i)$ with $0\le\delta_i\le\min(r_i,\dim U)\le d$; so there are finitely many such polytopes.  Let $L_0$ be a common multiple of the denominators of all their vertices and $N_0=L_0\lfloor d^2/4\rfloor+L_0$.  Let $v$ be finite and $\|x\|=\max_j|(gx)_j|$ a lattice norm attaining $\Phi^\circ_v(W;m)$ (Lemma~\ref{lem:finiteBL}(b)), with frames $gZ_ih_i$ as above; its reduced configuration satisfies (BL) at the weights $m$, so $m$ lies in its polytope and is a convex combination $\sum_j\theta_jb_j$ of vertices $b_j$, which satisfy (BL) over $\kappa$ and hence over $\bar\kappa$.  For $N\ge N_0$ divisible by $L_0$, Lemma~\ref{lem:nonvanish}(b) over $\bar\kappa$, applied to the subspaces with $b_{j,i}>0$, gives for each $j$ a coefficient $A_{Nb_j,\alpha_j}(gZh)$ that is a unit (a coefficient of the subconfiguration, with the variables of the omitted blocks absent, is a coefficient of the full configuration, since $\mathscr D_{N,Nb_j}$ has no columns from those blocks).  The law $\sum_j\theta_j\delta_{(Nb_j,\alpha_j)}$ lies in $\mathcal C_N(m)$, and by~\eqref{eq:auxtransf} its value is $\sum_j\theta_jN\Phi_v(\|\cdot\|;W,b_j)=N\Phi_v(\|\cdot\|;W,m)$, as $\Phi_v$ is affine in the weights on $\sum_ic_ir_i=d$.  With~(1), $\Xi_{N,v}=\Phi^\circ_v(W;m)$.

(3) At a finite place, (2) and~\eqref{eq:superadd}, with $N''$ fixed in each residue class modulo $L_0$ as in the proof of~(4), give $\Xi_{N,v}\to\Phi^\circ_v$ along all feasible $N$; so it remains to show $\liminf\Xi_{N,v}\ge\Phi^\circ_v$ at an infinite place $v$.  The function $c\mapsto\Phi^\circ_v(W;c)$ is an infimum of affine functions, so it is concave on $\mathcal P_K$, and it is finite there by Lemma~\ref{lem:localglobal}; hence it is continuous on the relative interior of every face~\cite[Thm.~10.1]{Rockafellar}.  Let $F$ be the smallest face of $\mathcal P_K$ containing $m$, a rational polytope with $m$ in its relative interior, and let $\epsilon>0$.  There are rational $b_1,\dots,b_q\in F$ with all coordinates positive, arbitrarily close to $m$, with $m=\sum_j\theta_jb_j$ for some $\theta_j>0$.  For $N$ divisible by a common denominator $L$ of the $b_j$, mixing laws $c^{(j)}$ attaining $\Gamma_{N,v}(b_j)$ with the weights $\theta_j$ gives a law in $\mathcal C_N(m)$, with entropy at least $\sum_j\theta_jH(c^{(j)})$, so $N\Xi_{N,v}\ge\sum_j\theta_j\Gamma_{N,v}(b_j)$.  By the Gibbs formula,
\[
\frac1N\Gamma_{N,v}(b)=\frac1{2N}\log\frac{\sum_\alpha\alpha!|A_{Nb,\alpha}|^2}{L_{d,N}}+\frac1{2N}\Bigl[\log L_{d,N}-\sum_i\log L_{r_i,Nb_i}+N\sum_ir_ib_i\log m_i\Bigr].
\]
The first term tends to $\Phi^\circ_v(W;b)$, by Theorem~\ref{thm:rankchart}(b) for the weights $b$, which satisfy its hypotheses.  By Stirling's formula, $\log L_{r,n}=rn\log n-rn+O_r(\log(n+2))$, and as $\sum_ir_ib_i=d$ the bracket is $-N\sum_ir_ib_i\log(b_i/m_i)+O(\log N)$.  So
\[
\liminf_{N\to\infty,\ L\mid N}\Xi_{N,v}\ge\sum_j\theta_j\Bigl[\Phi^\circ_v(W;b_j)-\frac12\sum_ir_ib_{j,i}\log\frac{b_{j,i}}{m_i}\Bigr],
\]
which exceeds $\Phi^\circ_v(W;m)-\epsilon$ if the $b_j$ are close enough to $m$, by the continuity of $\Phi^\circ_v$ on the relative interior of $F$.  Now let $N$ be feasible and large.  For each residue class modulo $L$ containing a feasible level let $N''$ be the least feasible level in it; there are finitely many such $N''$.  For $N\equiv N''$ modulo $L$, $N'=N-N''$ is a large multiple of $L$, and by~\eqref{eq:superadd}, $\Xi_{N,v}\ge\frac{N'}N\Xi_{N',v}+\frac{N''}N\Xi_{N'',v}-O(\log N/N)$.  Hence $\liminf\Xi_{N,v}\ge\Phi^\circ_v-\epsilon$ along all feasible $N$, for every $\epsilon>0$.  With~(1) this gives the limit, and the supremum formula.

(4) By~(1), $\Xi_{N,v}\le\Phi^\circ_v=0$ for $v\notin S_0$ (Lemma~\ref{lem:localglobal}); and for a fixed feasible $N$, the finitely many non-zero $A_s(Z)$ are $v$-units at almost all $v$, so $\Xi_{N,v}\ge0$, hence $\Xi_{N,v}=0$, at almost all $v$.  By~(2), for multiples $N'\ge N_0$ of $L_0$, $\Xi_{N',v}=\Phi^\circ_v$ at every finite place.  Fix, for each residue class modulo $L_0$ containing a feasible level, the least feasible level $N''$ in it.  For feasible $N=N'+N''$ as above, \eqref{eq:superadd} at the finite places gives
\[
0\le\sum_{v\nmid\infty}n_v\bigl(\Phi^\circ_v-\Xi_{N,v}\bigr)\le\frac{N''}N\sum_{v\nmid\infty}n_v\bigl(\Phi^\circ_v-\Xi_{N'',v}\bigr),
\]
where the last sum is finite and depends only on $N''$.  So the finite part of $\sum_vn_v\Xi_{N,v}$ tends to $\sum_{v\nmid\infty}n_v\Phi^\circ_v$, the infinite part tends to $\sum_{v\mid\infty}n_v\Phi^\circ_v$ by~(3), and the sum of the two is $\capa(W;m)$ by Lemma~\ref{lem:localglobal}.
\end{proof}

For lines and $N=1$, Theorem~\ref{thm:rankreal}(1) is the inequality of Theorem~\ref{thm:chart}, which is an equality there.  The factorials in Lemma~\ref{lem:gaussid}(b) are visible already for the plane $V=K^2$ with the weight $1$ and $N=2$: the coefficients of $\mathscr D_{2,(2)}=(t_{11}t_{22}-t_{12}t_{21})^2$ are $1,-2,1$, at monomials with $\alpha!=4,1,4$, and the identity reads $4+4+4=12=L_{2,2}$.

\section{Entropy floors in higher rank}
\label{sec:rankfloor}

In this section $(V;W;m)$ is as in~\S\ref{subsec:adelicsetting}, and $\Phi^\circ_v(W;m)$ is as in Section~\ref{sec:rankchart}.

\subsection{Direct-sum charts of different ranks}
A \emph{direct-sum chart} is a set $B\subseteq\{1,\dots,M\}$ with $V=\bigoplus_{i\in B}W_i$; then $\sum_{i\in B}r_i=d$, and we put $d_B=\det[Z_i]_{i\in B}$, the columns taken in increasing order of $i$.  Let $\cl_\oplus(m)$ be the set of probability laws $c$ on the direct-sum charts with $\sum_{B\ni i}c_B=m_i$ for every $i$; as $\sum_im_ir_i=d$, every non-negative $c$ with these marginals has total mass $1$.  A direct-sum chart is \emph{active} if some $c\in\cl_\oplus(m)$ gives it positive mass.  For $c\in\cl_\oplus(m)$ and $\ell\ge1$ let $H_\ell(c)$ be the entropy of the random set $B\cap\{i:r_i\ge\ell\}$ when $B$ has law $c$, and
\[
\mathcal H(c)=\sum_{\ell\ge1}H_\ell(c),
\]
a finite sum, as $H_\ell=0$ for $\ell>\max_ir_i$.  For lines, $\mathcal H(c)=H(c)$, the direct-sum charts are the charts of~\S\ref{subsec:positions} and $\cl_\oplus(m)=\cl(m)$; if all $r_i$ equal $r$, then $\mathcal H(c)=rH(c)$.

\begin{theorem}[Descending-rank entropy]\label{thm:descrank}
Suppose that $\cl_\oplus(m)$ is non-empty.
\begin{enumerate}[label=(\arabic*)]
\item For every place $v$ and every $c\in\cl_\oplus(m)$,
\[
\Phi^\circ_v(W;m)\ \ge\ \sum_Bc_B\log|d_B|_v+\frac{\mathbf 1_{v\mid\infty}}2\Bigl(\mathcal H(c)+\sum_ir_im_i\log m_i\Bigr).
\]
\item $\capa(W;m)\ge\frac12\bigl(\max_{c\in\cl_\oplus(m)}\mathcal H(c)+\sum_ir_im_i\log m_i\bigr)$.
\item Let $c^\natural$ be the maximizer of $\mathcal H$ on $\cl_\oplus(m)$.  It is unique and positive on every active direct-sum chart, and equality holds in~(2) if and only if (i) every monomial $\prod_Bd_B^{k_B}$ of active direct-sum charts with $k\in\mathbb Z^{\{\text{active}\}}$ and $\sum_Bk_B\mathbf 1_B=0$ is a root of unity, and (ii) at every place $v$, $\Phi^\circ_v(W;m)$ equals the maximum over $c\in\cl_\oplus(m)$ of the right side of~(1).
\item Let $L\ge1$ and $\gamma_1,\dots,\gamma_L\in\mathbb R$.  The inequality
\[
\Phi^\circ_v(W;m)\ \ge\ \sum_Bc_B\log|d_B|_v+\sum_{\ell=1}^L\gamma_\ell H_\ell(c)+\frac12\sum_ir_im_i\log m_i
\]
holds for all number fields, all configurations as in~\S\ref{subsec:adelicsetting} with all $r_i\le L$, all $c\in\cl_\oplus(m)$ and all infinite places $v$ if and only if $\sum_{\ell\le r}\gamma_\ell\le r/2$ for $1\le r\le L$.  The inequality $\Phi^\circ_v(W;m)\ge\sum_Bc_B\log|d_B|_v+\sum_{\ell=1}^L\gamma_\ell H_\ell(c)$ holds for all such data and all finite places $v$ if and only if $\sum_{\ell\le r}\gamma_\ell\le0$ for $1\le r\le L$.
\end{enumerate}
\end{theorem}

For lines, (1) is the inequality of Theorem~\ref{thm:chart}(a), (b), where it is an equality after the maximum over $c$; (2) is Theorem~\ref{thm:floor}; and in~(3), (ii) holds by Theorem~\ref{thm:chart}, and (i) is the criterion of Proposition~\ref{prop:visB}(3).  For equal ranks $r$, (2) reads $\capa(W;m)\ge\frac r2(\max_cH(c)+\sum_im_i\log m_i)$.  Example~\ref{ex:rankfloor}(b) shows that (ii) can fail although every $d_B$ is a unit.

\begin{lemma}\label{lem:blockdet}
Let $F$ be a positive semidefinite Hermitian operator on a finite-dimensional complex inner product space $E$, and $X:\mathbb C^r\to E$ linear, $r\ge1$.  Let $\Pi$ be the orthogonal projection onto $(\operatorname{im}X)^\perp$ and $\det_\perp(F)$ the determinant of $\Pi F\Pi$ on $(\operatorname{im}X)^\perp$ ($=1$ if this space is $0$).  Then
\[
\det(F+XX^*)^{1/r}\ \ge\ \det(F)^{1/r}+\bigl(\det(X^*X)\,{\det}_\perp(F)\bigr)^{1/r}.
\]
\end{lemma}

\begin{proof}
If $X$ has rank less than $r$, then $\det(X^*X)=0$ and the inequality is $\det(F+XX^*)\ge\det F$, which holds as $XX^*\ge0$.  Let $X$ have rank $r$, and suppose first that $F$ is positive definite.  Then $\det(F+XX^*)=\det F\,\det(\mathrm I_r+X^*F^{-1}X)=\det F\prod_j(1+\lambda_j)$, with $\lambda_j\ge0$ the eigenvalues of $X^*F^{-1}X$.  In an orthonormal basis adapted to $E=\operatorname{im}X\oplus(\operatorname{im}X)^\perp$, write $F=\bigl(\begin{smallmatrix}F_{11}&F_{12}\\F_{21}&F_{22}\end{smallmatrix}\bigr)$ and $X=\bigl(\begin{smallmatrix}X_1\\0\end{smallmatrix}\bigr)$ with $X_1$ invertible; then $(F^{-1})_{11}=(F_{11}-F_{12}F_{22}^{-1}F_{21})^{-1}$ and $\det F=\det F_{22}\det(F_{11}-F_{12}F_{22}^{-1}F_{21})$, so $\det F\prod_j\lambda_j=\det F\det(X_1^*(F^{-1})_{11}X_1)=\det(X^*X)\det F_{22}$.  So the inequality is $\prod_j(1+\lambda_j)^{1/r}\ge1+\prod_j\lambda_j^{1/r}$, which follows from the inequality of arithmetic and geometric means: $\prod_j(1+\lambda_j)^{-1/r}+\prod_j(\lambda_j/(1+\lambda_j))^{1/r}\le\frac1r\sum_j\frac1{1+\lambda_j}+\frac1r\sum_j\frac{\lambda_j}{1+\lambda_j}=1$.  For singular $F$ apply this to $F+\varepsilon\mathrm I$ and let $\varepsilon\to0$; both sides are continuous.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:descrank}]
(1) \emph{Finite places.}  For a direct-sum chart $B$ and an ultrametric norm $g$, the Laplace expansion argument at the end of~\S\ref{sec:DVF}, which does not use that the ranks are equal, gives $|d_B|\,\|e_1\wedge\dots\wedge e_d\|_g\le\prod_{i\in B}\|\omega_i\|_g$; averaging with $c$ gives $\Phi_v(g;W,m)\ge\sum_Bc_B\log|d_B|$.

\emph{Infinite places.}  It suffices to treat Hermitian norms $g$, as Euclidean norms are among them at a real place.  Write $\|x\|_g=|hx|$ with $h\in\GL_d(\mathbb C)$ and $hZ_i=U_iQ_i$ with $U_i^*U_i=\mathrm I$, so that $|\det Q_i|=\|\omega_i\|_g$ and $|\det h|=\|e_1\wedge\dots\wedge e_d\|_g$.  Then $\det(h)d_B=\det[U_i]_{i\in B}\prod_{i\in B}\det Q_i$, and averaging with $c$,
\[
\sum_Bc_B\log|\det[U_i]_{i\in B}|=\sum_Bc_B\log|d_B|-\Phi_v(g;W,m).
\]
So it suffices to show
\begin{equation}\label{eq:decisiontree}
\mathcal H(c)+\sum_ir_im_i\log m_i+\sum_Bc_B\log|\det[U_i]_{i\in B}|^2\le0 .
\end{equation}
Number the subspaces so that $r_1\ge r_2\ge\dots\ge r_M$, and let $I_i$ be the indicator of the event $i\in B$.  For $\ell\ge1$ the set $\{i:r_i\ge\ell\}$ is an initial segment $\{1,\dots,M_\ell\}$, so by the chain rule $H_\ell(c)=\sum_{i\le M_\ell}H(I_i\mid I_1,\dots,I_{i-1})$, and summing over $\ell$,
\[
\mathcal H(c)=\sum_ir_i\,H(I_i\mid I_1,\dots,I_{i-1}).
\]
For $S\subseteq\{1,\dots,i-1\}$ let $E_S$ be the orthogonal complement in $\mathbb C^d$ of $\sum_{j\in S}\operatorname{im}U_j$, $\Pi_S$ the orthogonal projection onto it, $X_j^S=\sqrt{m_j}\,\Pi_SU_j$, and
\[
\Psi_i(S)=\log\det\nolimits_{E_S}\Bigl(\sum_{j\ge i}X_j^SX_j^{S*}\Bigr),
\]
the determinant on $E_S$ (equal to $1$ if $E_S=0$).  Call $S$ a prefix at step $i$ if $\Pr_c(B\cap\{1,\dots,i-1\}=S)>0$, and let $p_i(S)$ be the conditional probability of $I_i=1$ given this event.  Fix a prefix $S$ at step $i$, and apply Lemma~\ref{lem:blockdet} on $E_S$ with $F=\sum_{j>i}X_j^SX_j^{S*}$ and $X=X_i^S$.  If $i\notin B$ is possible after $S$, then some direct-sum chart $B\supseteq S$ with $B\cap\{1,\dots,i\}=S$ exists, whose subspaces with index greater than $i$ project onto $E_S$; so $\det_{E_S}F>0$.  If $i\in B$ is possible after $S$, then a direct-sum chart $B\supseteq S\cup\{i\}$ exists; so $X_i^S$ has rank $r_i$, $\det(X_i^{S*}X_i^S)=m_i^{r_i}\det(U_i^*\Pi_SU_i)>0$, and the compression of $F$ to $E_{S\cup\{i\}}=E_S\cap(\operatorname{im}X_i^S)^\perp$ is $\sum_{j>i}X_j^{S\cup\{i\}}X_j^{S\cup\{i\}*}$, with positive determinant, so that $\det_\perp(F)=e^{\Psi_{i+1}(S\cup\{i\})}$.  With $p=p_i(S)$, $\mathcal A=e^{\Psi_{i+1}(S)/r_i}$, $\mathcal B=(\det(X_i^{S*}X_i^S)e^{\Psi_{i+1}(S\cup\{i\})})^{1/r_i}$, and the concavity of the logarithm in the form $\log(\mathcal A+\mathcal B)\ge(1-p)\log\frac{\mathcal A}{1-p}+p\log\frac{\mathcal B}p$ (a term with coefficient $0$ is omitted), Lemma~\ref{lem:blockdet} gives
\[
\Psi_i(S)\ \ge\ r_ih(p)+(1-p)\Psi_{i+1}(S)+p\bigl[r_i\log m_i+\log\det(U_i^*\Pi_SU_i)+\Psi_{i+1}(S\cup\{i\})\bigr],
\]
with $h(p)=-p\log p-(1-p)\log(1-p)$.  By induction on $M-i$, starting from $\Psi_{M+1}(B)=0$ for a direct-sum chart $B$ (then $E_B=0$),
\[
\Psi_1(\emptyset)\ \ge\ \sum_ir_iH(I_i\mid I_1,\dots,I_{i-1})+\sum_ir_im_i\log m_i+\mathbf E_c\sum_{i\in B}\log\det(U_i^*\Pi_{B\cap\{1,\dots,i-1\}}U_i).
\]
The last sum is $\log|\det[U_i]_{i\in B}|^2$, by Gram--Schmidt in blocks.  Finally $\Psi_1(\emptyset)=\log\det(\sum_im_iU_iU_i^*)\le0$, by the inequality of arithmetic and geometric means, as the trace is $\sum_im_ir_i=d$.  This proves~\eqref{eq:decisiontree}.

(2) For $c\in\cl_\oplus(m)$, multiply~(1) by $n_v$ and sum over the places: by Lemma~\ref{lem:localglobal} the left side gives $\capa(W;m)$, the terms $\sum_vn_v\log|d_B|_v$ vanish by the product formula, and $\sum_{v\mid\infty}n_v=1$.

(3) The function $H_1(c)=H(c)$ is strictly concave, and each $H_\ell$ is concave, being the entropy of the image of $c$ under a map, which is linear in $c$; so $\mathcal H$ is strictly concave and $c^\natural$ is unique.  Let $c^\circ\in\cl_\oplus(m)$ be positive on every active chart (an average of laws charging each of them).  If $c^\natural_B=0$ for an active $B$, the derivative of $\mathcal H$ along $c^\natural+t(c^\circ-c^\natural)$ at $t=0^+$ is $+\infty$, since the derivative of $H_1$ is $+\infty$ and the derivatives of the $H_\ell$ are finite or $+\infty$; so $c^\natural$ is positive on the active charts, which form the support of $\cl_\oplus(m)$, and $c^\natural$ lies in its relative interior, whose tangent space is $\mathcal K=\{k\in\mathbb R^{\{\text{active}\}}:\sum_Bk_B\mathbf 1_B=0\}$ (then $\sum_Bk_B=0$, since $\sum_{i\in B}r_i=d$ for every $B$).  Let $M_v$ be the maximum in~(ii) and $T_v=\frac12$ at the infinite and $0$ at the finite places.  As in the proof of~(2),
\[
\capa(W;m)=\sum_vn_v\Phi^\circ_v(W;m)\ \ge\ \sum_vn_vM_v\ \ge\ \sum_vn_v\Bigl[\sum_Bc^\natural_B\log|d_B|_v+T_v\Bigl(\mathcal H(c^\natural)+\sum_ir_im_i\log m_i\Bigr)\Bigr],
\]
and the right side is the bound of~(2).  So equality holds in~(2) if and only if $\Phi^\circ_v=M_v$ at every place, which is~(ii), and $c^\natural$ maximizes $c\mapsto\sum_Bc_B\log|d_B|_v+T_v\mathcal H(c)$ at every place.  As in the proof of Theorem~\ref{thm:floor}, a relative interior point maximizes a linear function on a polytope only if the function is constant on it, and, $\mathcal H$ being differentiable at $c^\natural$ and maximized there, $c^\natural$ maximizes the function at an infinite place if and only if $\ip k{x_v}=0$ for all $k\in\mathcal K$, with $x_v=(\log|d_B|_v)_B$; and then it maximizes it at a finite place as well.  So the second condition is $\ip k{x_v}=0$ for all $v$ and all integral $k\in\mathcal K$, which span $\mathcal K$, that is, $|\prod_Bd_B^{k_B}|_v=1$ for all $v$; and an element of $K^\times$ of absolute value $1$ at every place is a root of unity, as in the proof of Theorem~\ref{thm:floor}.

(4) \emph{Sufficiency.}  For $c\in\cl_\oplus(m)$, $H_1(c)\ge H_2(c)\ge\dots$, since $B\cap\{r_i\ge\ell+1\}$ is a function of $B\cap\{r_i\ge\ell\}$.  With $\Gamma_\ell=\sum_{j\le\ell}\gamma_j$ and $H_{L+1}=0$, summation by parts gives $\sum_{\ell\le L}\gamma_\ell H_\ell=\sum_{\ell\le L}\Gamma_\ell(H_\ell-H_{\ell+1})$, which is at most $\sum_\ell\frac\ell2(H_\ell-H_{\ell+1})=\frac12\mathcal H(c)$ if $\Gamma_\ell\le\ell/2$, and at most $0$ if $\Gamma_\ell\le0$, for all $\ell\le L$; by~(1) the inequalities follow.  \emph{Necessity.}  For $1\le r\le L$ and $0<t<1$ take $V=K^r$, $W_1=W_2=V$ with $Z_1=Z_2=\mathrm I_r$, and the weights $t$ and $1-t$.  The hypotheses hold, $\Phi_v(g;W,m)=t\log\|e\|+(1-t)\log\|e\|-\log\|e\|=0$ for every norm, the direct-sum charts are $\{1\}$ and $\{2\}$, with $d_B=1$, $\cl_\oplus(m)$ consists of the law $(t,1-t)$, and $H_\ell(c)=h(t)>0$ for $\ell\le r$ and $0$ for $\ell>r$.  The first inequality reads $0\ge\Gamma_rh(t)+\frac r2(t\log t+(1-t)\log(1-t))=(\Gamma_r-\frac r2)h(t)$, and the second $0\ge\Gamma_rh(t)$.
\end{proof}

\subsection{Finite extensions}

\begin{lemma}[Finite extensions]\label{lem:basechange}
Let $L/K$ be a finite extension, $w$ a place of $L$ above the place $v$ of $K$, and $W\otimes L=(W_i\otimes_KL)_i$ in $L^d$.  Then $\Phi^\circ_w(W\otimes L;m)=\Phi^\circ_v(W;m)$, the left side computed over $L_w$ with $|\cdot|_w$ as in~\S1.4, and $\capa_L(W\otimes L;m)=\capa(W;m)$.
\end{lemma}

The hypotheses of~\S\ref{subsec:adelicsetting} hold over $L$, by the first part of the proof of Lemma~\ref{lem:complex}(a).

\begin{proof}
For $x\in K_v$, $|x|_w=|x|_v$, as both extend the absolute value of $\mathbb Q_p$.  Let $v$ be finite and $\Lambda^\vee\subset K_v^d$ as in Lemma~\ref{lem:finiteBL}(b), whose lattice norm attains $\Phi^\circ_v(W;m)$ and whose reduced configuration satisfies (BL) over the residue field $\kappa_v$.  The $\mathcal O_w$-lattice $\Lambda^\vee\otimes\mathcal O_w$ has as reduced configuration the extension of scalars of that of $\Lambda^\vee$ to $\kappa_w$ (an $\mathcal O_v$-basis of $W_i\otimes K_v\cap\Lambda^\vee$ is an $\mathcal O_w$-basis of $W_i\otimes L_w\cap(\Lambda^\vee\otimes\mathcal O_w)$, by the unit maximal minor), which satisfies (BL) over $\kappa_w$, by the first part of the proof of Lemma~\ref{lem:JH}(3) and since intersections commute with extension of scalars; so by Theorem~\ref{thm:residue} over $L_w$ its lattice norm attains $\Phi^\circ_w(W\otimes L;m)$, and by~\eqref{eq:plucker-norm} the value is the same, the minors and $|\cdot|$ being the same.  At infinite places the infimum over Hermitian norms equals the infimum over Euclidean norms at a real place, as in the proof of Theorem~\ref{thm:rankchart}(b).  Finally $\sum_{w\mid v}n_w=n_v$, so by Lemma~\ref{lem:localglobal} over $L$ and over $K$, $\capa_L(W\otimes L;m)=\sum_v\sum_{w\mid v}n_w\Phi^\circ_v(W;m)=\capa(W;m)$.
\end{proof}

\subsection{Intersections and sums}

\begin{theorem}[Intersections and sums]\label{thm:intsum}
Let $(V;W;m)$ be as in Theorem~\ref{thm:visC}, with $d\ge2$ and no $W_i$ equal to $V$, and let $\bar K$ be an algebraic closure of $K$; suppose that $\sum_im_i\dim(W_i\otimes\bar K\cap U)<\dim U$ for every subspace $U$ of $V\otimes\bar K$ with $0\ne U\ne V\otimes\bar K$.  For a pair $e=\{i,j\}$ of distinct indices put $\iota_e=\dim(W_i\cap W_j)$, $b_e=\min(r_i,r_j)-\iota_e$, $\eta_e=m_im_jb_e$, and
\[
S=\frac12\Bigl(d-\sum_im_i^2r_i-2\sum_{i<j}m_im_j\iota_{\{i,j\}}\Bigr),\qquad R=\sum_e\eta_e-S .
\]
Let $t_e\ge0$, with $t_e=0$ if $b_e=0$, be such that $m'_i=m_i-\sum_{e\ni i}t_e\ge0$ for every $i$, and such that the configuration $W'$ formed by the $W_i$ with the weights $m'_i$ and, for every pair $e=\{i,j\}$, the subspaces $W_i\cap W_j$ and $W_i+W_j$ with the weight $t_e$ (subspaces equal to $0$ and members of weight $0$ omitted) satisfies $(\mathrm{BL}_K)$.  Put $T=\sum_et_eb_e$, and if $T>0$ put $p_e=t_eb_e/T$.  If $T>0$, then $R>0$ and
\[
\capa(W;m)\ \ge\ \capa(W';m')+\frac T2\Bigl[H(p)+\sum_ep_e\log\eta_e-\log R\Bigr],
\]
the sums over the pairs with $p_e>0$ for $H(p)$ and $\sum_ep_e\log\eta_e$.  There is a position $g$ with $J_g(W;m)=\capa(W;m)$; for every such $g$, equality holds if and only if: $J_g(W';m')=\capa(W';m')$; $s_v(W_i,W_j)=0$ at every finite place for every pair with $t_e>0$ (Lemma~\ref{lem:addition}); at every infinite place, for every pair with $t_e>0$, the principal angles between the orthogonal complements of $W_i\cap W_j$ in $W_i$ and in $W_j$ are all equal; and at every infinite place $p_e=\eta_ey_{e,v}/R$ for every pair with $b_e>0$, where $y_{e,v}$ is the mean of the squared sines of those angles.  In particular equality forces $t_e>0$ for every pair with $b_e>0$.
\end{theorem}

Here $\sum_im'_ir_i+\sum_et_e(\dim(W_i\cap W_j)+\dim(W_i+W_j))=\sum_im_ir_i=d$, so $W'$ has the normalization of Theorem~\ref{thm:visC}.  Subspaces equal to $V$ can be removed.  Let $(V;W;m)$ be as in Theorem~\ref{thm:visC}, let $a$ be the total weight of the $W_i$ equal to $V$, and suppose that some $W_j$ is not $V$; then $a<1$, since otherwise $(\mathrm{BL}_K)$ fails at $U=W_j$.  For the configuration $W^\circ$ of the other subspaces with the weights $m_j/(1-a)$, $J_g(W;m)=(1-a)J_g(W^\circ;m/(1-a))$ for every position $g$; $W^\circ$ satisfies $(\mathrm{BL}_K)$, strictly at the $K$-subspaces $U$ at which $W$ does, and $\capa(W;m)=(1-a)\capa(W^\circ;m/(1-a))$.

\begin{proof}
\emph{A minimizing position.}  At an infinite place $v$, let $A$ be the positive definite Hermitian form on $V\otimes_{K,\sigma}\mathbb C$ with $\sum_im_iP_i=\mathrm I$ of Lemma~\ref{lem:complex}(b), $\sigma$ an embedding defining $v$; the lemma applies, since by hypothesis no $K$-subspace $U$ with $0\ne U\ne V$ is tight.  The function $\Phi_v$ of Hermitian norms is convex along the curves $A^{1/2}e^{tY}A^{1/2}$ (proof of Theorem~\ref{thm:rankchart}(b)), and its derivative at $t=0$, in $A$-orthonormal coordinates, is $\frac12\tr((\sum_im_iP_i-\mathrm I)Y)$ for $Y$ Hermitian, as in the proof of Lemma~\ref{lem:complex}(b); so $A$ minimizes $\Phi_v$ over the Hermitian norms, every Hermitian norm lying on such a curve.  At a real place, the real form $A\#\bar A$ of the proof of Theorem~\ref{thm:rankchart}(b) also minimizes, and so has vanishing derivative, that is, $\sum_im_iP_i=\mathrm I$ for it.  So at every infinite place there is a norm $g_v$ of the required kind attaining $\Phi^\circ_v(W;m)$ with $\sum_im_iP_{i,v}=\mathrm I$, $P_{i,v}$ the orthogonal projections onto $W_i\otimes K_v$.  At the finite places of the set $S_0$ of Lemma~\ref{lem:localglobal} (for a basis of $V$) take lattice norms attaining $\Phi^\circ_v$ (Lemma~\ref{lem:finiteBL}(b)), and maximum norms elsewhere.  Then $J_g(W;m)=\sum_vn_v\Phi^\circ_v=\capa(W;m)$ by Lemma~\ref{lem:localglobal}.  Fix any position $g$ with $J_g(W;m)=\capa(W;m)$; then $g_v$ attains $\Phi^\circ_v$ at every place, and at an infinite place it has vanishing derivative, so $\sum_im_iP_{i,v}=\mathrm I$.

\emph{The identity.}  By the definition of $m'$, $J_g(W;m)-J_g(W';m')=\sum_et_e\bigl[\Delta_g(W_i)+\Delta_g(W_j)-\Delta_g(W_i\cap W_j)-\Delta_g(W_i+W_j)\bigr]$, with $\Delta_g(0)=0$, so by Lemma~\ref{lem:addition}
\begin{equation}\label{eq:intsum}
\capa(W;m)=J_g(W';m')+\sum_et_e\sum_vn_vs_v(W_i,W_j),
\end{equation}
with $s_v\ge0$ at every place.  Let $v$ be infinite, $e=\{i,j\}$ with $b_e>0$, $I=W_i\cap W_j$, and $W_i^\flat$, $W_j^\flat$ the orthogonal complements of $I_v$ in $W_{i,v}$, $W_{j,v}$.  They meet only in $0$, so their principal angles $\theta_{e,1},\dots,\theta_{e,b_e}$ lie in $(0,\pi/2]$.  The addition map $T_v$ of Lemma~\ref{lem:addition} is, after identifying $W_i/I$ with $W_i^\flat$ isometrically, $(x,y)\mapsto x+y$ on $W_i^\flat\oplus W_j^\flat$, and $\|\det T_v\|^2$ is the Gram determinant of orthonormal bases of $W_i^\flat$ and $W_j^\flat$ together, which is $\prod_k\sin^2\theta_{e,k}$, the off-diagonal block having singular values $\cos\theta_{e,k}$ and the remaining ones $0$.  So $s_v(W_i,W_j)=-\frac12\sum_k\log\sin^2\theta_{e,k}\ge-\frac{b_e}2\log y_{e,v}$, by the concavity of the logarithm, with equality if and only if the $\theta_{e,k}$ are equal.

\emph{The trace identity.}  At an infinite place, $\tr(P_iP_j)$ is the sum of the squared cosines of all principal angles between $W_{i,v}$ and $W_{j,v}$, that is, $\iota_e+b_e(1-y_{e,v})$ for $i\ne j$ (with $b_e(1-y_{e,v})=0$ if $b_e=0$), and $\tr(P_i^2)=r_i$.  Squaring $\sum_im_iP_i=\mathrm I$ and taking traces gives $d=\sum_im_i^2r_i+2\sum_{i<j}m_im_j(\iota_e+b_e(1-y_{e,v}))$, that is, $\sum_e\eta_e(1-y_{e,v})=S$, and so
\[
\sum_e\eta_ey_{e,v}=R .
\]
If $T>0$, some $b_e>0$, and as $\eta_e>0$ and $y_{e,v}>0$ for such $e$, $R>0$; then $q_{e,v}=\eta_ey_{e,v}/R$ is a probability law on the pairs with $b_e>0$.

\emph{The bound.}  For $T>0$ and an infinite place $v$,
\[
\begin{aligned}
\sum_et_es_v(W_i,W_j)\ &\ge\ -\frac T2\sum_ep_e\log y_{e,v}=\frac T2\Bigl[H(p)+\KL(p\|q_v)+\sum_ep_e\log\eta_e-\log R\Bigr]\\
&\ge\ \frac T2\Bigl[H(p)+\sum_ep_e\log\eta_e-\log R\Bigr],
\end{aligned}
\]
since $-\sum_ep_e\log y_{e,v}=-\sum_ep_e\log q_{e,v}+\sum_ep_e\log\eta_e-\log R$ and $-\sum_ep_e\log q_{e,v}=H(p)+\KL(p\|q_v)$.  By~\eqref{eq:intsum}, $s_v\ge0$ at the finite places, $J_g(W';m')\ge\capa(W';m')$ and $\sum_{v\mid\infty}n_v=1$, the inequality follows.  The terms discarded are $J_g(W';m')-\capa(W';m')$, the finite-place terms $t_e\,n_vs_v$, the gaps in the concavity of the logarithm, and $\frac T2\KL(p\|q_v)$ at each infinite place, all non-negative; so equality holds if and only if all vanish, which are the stated conditions.  If $p=q_v$, then $p_e=q_{e,v}>0$, hence $t_e>0$, for every pair with $b_e>0$.
\end{proof}

\begin{example}\label{ex:rankfloor}
(a) \emph{A positive floor without direct-sum charts.}  Let $V=\{x\in\mathbb Q^4:\sum_jx_j=0\}$, $W_i=V\cap\{x_i=0\}$ for $i=1,\dots,4$, and $m_i=\frac38$; so $d=3$, $r_i=2$, $\sum_im_ir_i=3$, and no direct sum of the $W_i$ is $V$, so that Theorem~\ref{thm:descrank} gives nothing.  The computation below of the reduced configurations is valid over every field, and over $\bar{\mathbb Q}$ it shows that the dimension condition holds with strict inequality for $0\ne U\ne V\otimes\bar{\mathbb Q}$, so Theorem~\ref{thm:intsum} applies.  Then
\[
\capa(W;m)=\tfrac14\log\tfrac{27}{16},
\]
and Theorem~\ref{thm:intsum} with all $t_e=\frac18$ gives this value.  \emph{The capacity.}  Let $\Lambda=V\cap\mathbb Z^4$, with the Euclidean norm of $\mathbb R^4$ at the real place.  Each $W_i\cap\Lambda$ has a basis of two differences $e_k-e_l$ with Gram determinant $3$, and $\Lambda$ has the basis $e_1-e_4,e_2-e_4,e_3-e_4$, with Gram matrix $\mathrm I+\mathbf 1\mathbf 1^{\mathsf T}$ of determinant $4$; so the real local term of this position is $4\cdot\frac38\log\sqrt3-\log2=\frac14\log\frac{27}{16}$, and its finite local terms vanish, the bases being primitive.  The unit normals $\hat n_i$ of the $W_i$ in $V$ satisfy $\sum_i\hat n_i\hat n_i^{\mathsf T}=\frac43\mathrm I_V$, as $\hat n_i=(e_i-\frac14\mathbf 1)/\sqrt{3/4}$, so $\sum_i\frac38P_i=\frac38(4\mathrm I-\frac43\mathrm I)=\mathrm I$, and the real norm attains the real local infimum, by the argument at the beginning of the proof of Theorem~\ref{thm:intsum}.  For every prime $p$ the reduced configuration of $\Lambda$ satisfies (BL) over $\mathbb F_p$: a line lies in at most two of the $\bar W_i$ (three of the equations $x_i=0$ and $\sum_jx_j=0$ force $x=0$), so lines give at most $\frac34\le1$, and a plane meets each $\bar W_i$ in dimension at most $2$, and in dimension $2$ only if it is that $\bar W_i$, so planes give at most $\frac38(2+3)\le2$.  By Theorem~\ref{thm:residue} the lattice norm attains every finite local infimum, and by Lemma~\ref{lem:localglobal} the capacity is $\frac14\log\frac{27}{16}$.  \emph{The bound.}  The intersections $W_i\cap W_j$ are the six lines $\mathbb Q(e_k-e_l)$, $\{k,l\}=\{1,2,3,4\}\smallsetminus\{i,j\}$, the sums are $V$, $\iota_e=1$, $b_e=1$, $\eta_e=\frac9{64}$, $S=\frac12(3-\frac{72}{64}-\frac{108}{64})=\frac3{32}$ and $R=\frac{54}{64}-\frac3{32}=\frac34$.  With $t_e=\frac18$, $m'_i=0$, and $W'$ is $V$ with the weight $\frac34$ together with the six lines with the weight $\frac18$, which satisfies $(\mathrm{BL}_K)$ (a plane contains at most three of the lines); $T=\frac34$ and $p$ is uniform.  Removing $V$ as after Theorem~\ref{thm:intsum}, $\capa(W';m')=\frac14\capa(\ell;\frac12,\dots,\frac12)$ for the six lines spanned by the roots of $A_3$, which is $\frac14\cdot\frac12\log2$ by Example~\ref{ex:diamond} (root lattices, $n=3$) and Theorem~\ref{thm:floor}.  The correction is $\frac38[\log6+\log\frac9{64}-\log\frac34]=\frac38\log\frac98$, and $\frac18\log2+\frac38\log\frac98=\frac18\log\frac{729}{256}=\frac14\log\frac{27}{16}$.

(b) \emph{Unit direct-sum determinants and a strict floor.}  In $V=\mathbb Q^2\oplus\mathbb Q^2$ let $W_1=\mathbb Q^2\oplus0$, $W_2=0\oplus\mathbb Q^2$, $W_3=\{(x,x)\}$ and $W_4=\{(x,Ax)\}$ with $A=\bigl(\begin{smallmatrix}0&-1\\1&3\end{smallmatrix}\bigr)$, all with the weight $\frac12$.  The six pairs are direct-sum charts, with determinants $\pm1,\pm1,\pm1,\pm1,\pm\det A=\pm1$ and $\pm\det(A-\mathrm I)=\pm1$, so condition~(i) of Theorem~\ref{thm:descrank}(3) holds, and, as in the proof of Theorem~\ref{thm:four}(1), the chart laws are the laws $\alpha/2$ on the three pairs of complementary pairs, so $\max\mathcal H=2\log6$ and the bound of Theorem~\ref{thm:descrank}(2) is $\frac12(2\log6-4\log2)=\log\frac32$.  The uniform law shows $(\mathrm{BL}_{\mathbb Q})$ (averaging $\sum_{i\in B}\dim(W_i\cap U)\le\dim U$ over the direct-sum charts).  The matrix $A$ has the eigenvalues $\lambda_\pm=\frac{3\pm\sqrt5}2$, with $\lambda_+\lambda_-=1$; over $L=\mathbb Q(\sqrt5)$, with eigenvectors $u_\pm$, the planes $E_\pm=\operatorname{span}\{(u_\pm,0),(0,u_\pm)\}$ meet each $W_i$ in a line, so they are tight, and $V\otimes L=E_+\oplus E_-$.  In the bases $(u_\pm,0),(0,u_\pm)$ the four lines in $E_\pm$, and in $V/E_+\cong E_-$, are spanned by $(1,0),(0,1),(1,1),(1,\lambda_\pm)$.  By Lemma~\ref{lem:basechange}, Step~2 of the proof of Theorem~\ref{thm:visC} and Theorem~\ref{thm:four}(1),(2),
\[
\capa(W;m)=\tfrac12\hat h_4(\lambda_+)+\tfrac12\hat h_4(\lambda_-)=\hat h_4(\lambda_+)=\tfrac12\log\tfrac{3+\sqrt5}2=0.48121\ldots>\log\tfrac32 ,
\]
as $\lambda_+$ and $1-\lambda_+=-\frac{1+\sqrt5}2$ are units and at the two real places $\frac{1+|\lambda|+|1-\lambda|}2$ is $\lambda_+$ and $1$.  At every prime the given frames are primitive and the six pairs reduce to direct sums, so the reduced configuration of $\mathbb Z^4$ satisfies (BL) (average over the pairs, as above), and by Theorem~\ref{thm:residue} the maximum norm gives $\Phi^\circ_p=0=\max_c\sum_Bc_B\log|d_B|_p$.  So condition~(ii) of Theorem~\ref{thm:descrank}(3) fails at the infinite place.
\end{example}

\section{The second minimum at every exponent}
\label{sec:transition}

For $0<s<\infty$ the height $G_s$ of Lemma~\ref{lem:sixchart}(b) satisfies $G_1=\hat h_4-\log\frac32$, and Theorem~\ref{thm:second} determines its second minimum.  This section determines the second minimum of $G_s$ for every $s$; the extremal orbit changes once, from $\cJ=1$ to $\cJ=-1$.

For $0<s<\infty$ and $\mu\in\mathbb C\smallsetminus\{0,1\}$ put $\mathsf g_s(\mu)=\frac1s\log\bigl(\frac13\sum_{x\in N(\mu)}x^s\bigr)$, and put $\mathsf g_\infty(\mu)=\log\max N(\mu)$, with $N(\mu)$ as in Section~\ref{sec:second}; so $\mathsf g_1$ is the function $g_\infty$ of Section~\ref{sec:second}, and $g_{s,v}(\lambda)=\mathsf g_s(\sigma_v\lambda)$ at an infinite place $v$.  For $\lambda\in K\smallsetminus\{0,1\}$, $K$ a number field, put $g_{\infty,v}(\lambda)=\log\max N_v(\lambda)$ at every place $v$ and $G_\infty(\lambda)=\sum_vn_vg_{\infty,v}(\lambda)$.  For every $0<s\le\infty$, $g_{s,v}(\lambda)=\frac16\log^+|\cJ(\lambda)|_v$ at a finite place, by Lemma~\ref{lem:locterms}(c); $G_s\ge0$, since the three numbers of $N_v(\lambda)$ have product $1$; $G_s$ is $\mathfrak S$-invariant, by Lemma~\ref{lem:locterms}(b); and $G_s(\lambda)=0$ if and only if $\lambda$ is a primitive sixth root of unity, since a local term vanishes exactly when the three numbers of $N_v(\lambda)$ are $1$, which at an infinite place means $|\sigma_v\lambda|=|1-\sigma_v\lambda|=1$.  By the product formula $G_\infty(\lambda)$ is the absolute logarithmic Weil height of the point $P_\lambda=(1:-\lambda:\lambda-1)$ of the line $x+y+z=0$ of $\mathbb P^2$, with the maximum norm at every place.

Let $\rho_+>1$ and $\rho_->1$ be the real roots of $x^3-x-1$ and of $x^3-x^2-1$, and for $0<s<\infty$ put
\begin{equation}\label{eq:ABs}
A_s=\frac1s\log\frac{\rho_+^{\,s}+2\rho_+^{-s/2}}3,\qquad B_s=\frac1s\log\frac{2\rho_-^{\,s/2}+\rho_-^{-s}}3,\qquad A_\infty=\log\rho_+,\qquad B_\infty=\tfrac12\log\rho_- .
\end{equation}
With $\tau$ as in Theorem~\ref{thm:second}, $\rho_+=\tau^{2/3}$ (since $(\tau^2-1)^3=\tau^2$ says $\tau^2-1=\tau^{2/3}$), so $A_1=\log\frac{2+\tau}{3\tau^{1/3}}=\gamma$.  By the inequality of arithmetic and geometric means $A_s>0$ and $B_s>0$.

\begin{theorem}[The second minimum of $G_s$]\label{thm:transition}
\begin{enumerate}[label=(\arabic*)]
\item There is a unique $s_*\in(0,\infty)$ with $A_{s_*}=B_{s_*}$.  One has $A_s<B_s$ for $0<s<s_*$ and $A_s>B_s$ for $s_*<s\le\infty$, and $6.465872076<s_*<6.465872082$.
\item Let $0<s\le\infty$ and $\gamma_s=\min(A_s,B_s)$.  For every algebraic number $\lambda\ne0,1$ that is not a primitive sixth root of unity, $G_s(\lambda)\ge\gamma_s$.  Equality holds if and only if either $s\le s_*$ and $\cJ(\lambda)=1$, or $s\ge s_*$ and $\cJ(\lambda)=-1$.
\item For every $0<s\le\infty$ the value $\gamma_s$ is isolated in the set of values of $G_s$ on the algebraic numbers $\lambda\ne0,1$: there is $\varepsilon_s>0$ such that no such $\lambda$ has $\gamma_s<G_s(\lambda)<\gamma_s+\varepsilon_s$.
\end{enumerate}
\end{theorem}

At $s=1$, (2) and (3) are Theorem~\ref{thm:second}, since $\gamma_1=A_1=\gamma$ and $G_1=\hat h_4-\log\frac32$.  At $s=\infty$, $\gamma_\infty=B_\infty=\frac12\log\rho_-$, and (2) and (3) are Zagier's theorem on the line $x+y+z=0$~\cite[\S3B, Thm.~1$'$, p.~490]{Zagier}: $\rho_-$ is his $\theta$, and his exceptional points are those with $\cJ=-1$ (Remark~\ref{rem:second}(iii)).  Zagier omits the proof of his Theorem~1$'$~\cite[p.~490]{Zagier}; the proof below for $8\le s\le\infty$ covers the case $s=\infty$, with the isolation in the form~(3) rather than with his explicit constant.  The equation $\cJ(\lambda)=-1$ is $(\lambda^2-\lambda+1)^3+\lambda^2(1-\lambda)^2=0$, that is, $\lambda^6-3\lambda^5+7\lambda^4-9\lambda^3+7\lambda^2-3\lambda+1=0$, as one sees with $u=\lambda^2-\lambda$ as in~\eqref{eq:sextic}.  The proof of (2) and (3) for $0<s\le6$ and for $8\le s\le\infty$, and of the existence and uniqueness of $s_*$, uses no computation.  For $6<s<8$ the proof uses the finite inequalities (C1)--(C3) of Lemma~\ref{lem:certificates}, which are verified by interval arithmetic in the ancillary file \texttt{transition\_interval.py}; the enclosure of $s_*$ in~(1) is (C1).

\subsection{Three numbers of product one}

For $\mu\in\mathbb C\smallsetminus\{0,1\}$ let $x_1,x_2,x_3$ be the squares of the three numbers of $N(\mu)$, that is, $1,|\mu|^2,|1-\mu|^2$ divided by $|\mu(1-\mu)|^{2/3}$, so that $x_1x_2x_3=1$, and put $p=\sum_ix_i$, $q=\sum_{i<j}x_ix_j$.

\begin{lemma}[Parameters]\label{lem:triples}
Let $\mu\in\mathbb C\smallsetminus\{0,1\}$ with $\cJ(\mu)\ne0$, put $t=\log|\cJ(\mu)|$, $R=e^{t/3}$, $y_i=(3x_i-p)/R$ and $u=\frac12y_1y_2y_3$.
\begin{enumerate}[label=(\alph*)]
\item $y_1,y_2,y_3$ are the roots of $y^3-3y-2u$, and $-1\le u\le1$.
\item $p^3-3pR^2+2R^3u=27$ and $p\ge2R$.
\item $4|\cJ(\mu)-\frac{27}4|=27-4e^tu$, and $\cos\arg\cJ(\mu)=u+\frac{2e^t}{27}(1-u^2)$.
\item Let $t\in\mathbb R$, $R=e^{t/3}$, $u\in[-1,1]$, and let $y_1(u)\le y_2(u)\le y_3(u)$ be the roots of $y^3-3y-2u$.  There is a unique real number $p(t,u)$ with $p(t,u)+Ry_1(u)>0$ and $\prod_i(p(t,u)+Ry_i(u))=27$; it satisfies $p(t,u)>R$, the numbers $x_i(t,u)=(p(t,u)+Ry_i(u))/3$ are positive with product $1$, $p$ is a smooth function of $(t,u)\in\mathbb R\times[-1,1]$, and $\partial_up=-2R^3/(3(p^2-R^2))<0$.  In the situation of (a)--(c) the multiset $\{x_i\}$ is $\{x_i(t,u)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\sum_iy_i=0$, and $\sum_iy_i^2=(9\sum_ix_i^2-3p^2)/R^2=6(p^2-3q)/R^2$.  The proof of Lemma~\ref{lem:archmin} shows $X^2-3Y=|\cJ(\mu)|^{2/3}$ for $X=p$, $Y=q$, so $p^2-3q=R^2$ and $\sum_iy_i^2=6$.  Hence $\sum_{i<j}y_iy_j=-3$, and the $y_i$ are the roots of $y^3-3y-2u$.  This cubic has three real roots, so its discriminant $108(1-u^2)$ is non-negative.

(b) Since $x_i=(p+Ry_i)/3$, $27=\prod_i(p+Ry_i)=p^3+p^2R\sum y_i+pR^2\sum_{i<j}y_iy_j+R^3y_1y_2y_3=p^3-3pR^2+2R^3u$.  The numbers $\sqrt{x_i}$ are the side lengths $1,|\mu|,|1-\mu|$ of the triangle with vertices $0,1,\mu$, divided by one positive number, so by Heron's formula $2\sum_{i<j}x_ix_j-\sum_ix_i^2=4q-p^2\ge0$; with $3q=p^2-R^2$ this is $p^2\ge4R^2$.

(c) Put $\kappa=|\mu(1-\mu)|^{2/3}$.  From $|1-\mu|^2=1-2\operatorname{Re}\mu+|\mu|^2$ one gets $2p-3x_i=|2\mu-1|^2/\kappa$, $|2-\mu|^2/\kappa$ and $|1+\mu|^2/\kappa$ for $x_i=1/\kappa$, $|\mu|^2/\kappa$ and $|1-\mu|^2/\kappa$.  Expanding both sides gives $4(\mu^2-\mu+1)^3-27\mu^2(1-\mu)^2=(\mu+1)^2(\mu-2)^2(2\mu-1)^2$, so $4|\cJ(\mu)-\frac{27}4|=|(\mu+1)(\mu-2)(2\mu-1)|^2/|\mu(1-\mu)|^2=\prod_i(2p-3x_i)$, as $\kappa^3=|\mu(1-\mu)|^2$.  On the other hand $2p-3x_i=p-Ry_i$, and $\prod_i(p-Ry_i)=p^3-3pR^2-2R^3u=27-4R^3u$ by (b).  With $\cJ(\mu)=e^{t+i\theta}$, squaring $4|\cJ(\mu)-\frac{27}4|=27-4e^tu$ gives $16e^{2t}-216e^t\cos\theta+729=729-216e^tu+16e^{2t}u^2$, which is the second formula.

(d) For $|u|<1$ the roots $y_i(u)$ are distinct; $y^3-3y-2=(y+1)^2(y-2)$ and $y^3-3y+2=(y-1)^2(y+2)$.  The function $p\mapsto\prod_i(p+Ry_i(u))$ increases strictly from $0$ to $\infty$ on $(-Ry_1(u),\infty)$, which gives $p(t,u)$; then the $x_i(t,u)$ are positive with product $1$, $p(t,u)=\sum x_i(t,u)\ge3$, and $\sum_{i<j}x_ix_j=(p^2-R^2)/3>0$, so $p>R$.  The function $(p,t,u)\mapsto p^3-3pe^{2t/3}+2e^tu-27$ is smooth with $p$-derivative $3(p^2-R^2)>0$ at $p=p(t,u)$, so $p$ is smooth by the implicit function theorem, with the stated $\partial_up$.  In the situation of (a)--(c), $\{y_i\}=\{y_i(u)\}$ by (a), and $p$ has the two defining properties of $p(t,u)$ by (b) and $3x_i>0$.
\end{proof}

For $(t,u)\in\mathbb R\times[-1,1]$ write $x(t,u)$ for the triple of Lemma~\ref{lem:triples}(d), and for $0<k<\infty$ and a triple $x$ of positive numbers of product $1$ put
\[
U_k(x)=\frac1{2k}\log\Bigl(\frac13\sum_ix_i^k\Bigr),\qquad U_\infty(x)=\frac12\log\max_ix_i,\qquad U_k(t,u)=U_k(x(t,u)).
\]
By Lemma~\ref{lem:triples}, $\mathsf g_{2k}(\mu)=U_k(t,u)$ whenever $\cJ(\mu)\ne0$, where $(t,u)$ are the parameters of $\mu$.  Each $U_k$ is non-negative, and $U_k(x)$ is non-decreasing in $k$ (it is the logarithm of a power mean of the $\sqrt{x_i}$); for $k<\infty$, $\partial_kU_k(x)=(\log3-H(w))/(2k^2)$ with $w_i=x_i^k/\sum_jx_j^k$, as a direct differentiation shows, so $0\le\partial_kU_k\le\log3/(2k^2)$.  Let $\mathcal A=\{(t,u):p(t,u)\ge2R\}$; by Lemma~\ref{lem:triples}(b) the parameters of every $\mu$ lie in $\mathcal A$.  Since $\partial_up<0$, the set of $u$ with $(t,u)\in\mathcal A$ is an interval containing $u=-1$, because $p(t,-1)+Ry_1(-1)=p(t,-1)-2R>0$.  It contains $u=1$ if and only if $e^t\le\frac{27}4$: $x(t,1)=((p-R)/3,(p-R)/3,(p+2R)/3)$, so $(p(t,1)-R)^2(p(t,1)+2R)=27$, and as the left side increases with $p>R$, $p(t,1)\ge2R$ if and only if $4R^3\le27$.  For $w>0$ put $x^+(w)=(e^{2w},e^{-w},e^{-w})$ and $x^-(w)=(e^w,e^w,e^{-2w})$, and
\[
A_k(w)=U_k(x^+(w)),\qquad B_k(w)=U_k(x^-(w))\qquad(0<k\le\infty).
\]
For $k<\infty$ these are $\frac1{2k}\log\frac{e^{2kw}+2e^{-kw}}3$ and $\frac1{2k}\log\frac{2e^{kw}+e^{-2kw}}3$, and $A_\infty(w)=w$, $B_\infty(w)=w/2$; they are increasing bijections from $(0,\infty)$ onto itself.  Since $x(t,-1)=((p-2R)/3,(p+R)/3,(p+R)/3)$ has two equal larger entries, $x(t,-1)=x^-(w)$ for some $w>0$; at $t=0$ the relation $e^w-e^{-2w}=R=1$ gives $e^w=\rho_-$.  Likewise $x(0,1)=x^+(w)$ with $e^{2w}-e^{-w}=1$, that is $e^w=\rho_+$.  Writing $a=\log\rho_+$, $b=\log\rho_-$ and $k=s/2$,
\begin{equation}\label{eq:endpoints}
U_k(0,1)=A_k(a)=A_s,\qquad U_k(0,-1)=B_k(b)=B_s .
\end{equation}

\begin{lemma}[Radial convexity]\label{lem:radial}
Let $u\in[-1,1]$ and $0<k\le\infty$.  The function $t\mapsto U_k(t,u)$ is strictly convex on $\mathbb R$, and its derivative lies in $(0,\frac16)$.  For $k<\infty$,
\[
\partial_tU_k(t,u)=\frac16\Bigl(1-\frac{9\sum_ix_i^{k-1}}{(p^2-R^2)\sum_ix_i^k}\Bigr),\qquad x_i=x_i(t,u),\ p=p(t,u).
\]
\end{lemma}

\begin{proof}
Put $v_i=x_i/R=(p/R+y_i(u))/3$.  The differences $v_i-v_j$ do not depend on $t$, so $v_i'=v'$ is the same for all $i$ (primes denote $\partial_t$), and $\prod_iv_i=e^{-t}$ gives $v'\sum_i1/v_i=-1$.  Put $M=\sum_i1/v_i$, $N=\sum_i1/v_i^2$, so $v'=-1/M$ and $M'=N/M$.  The $v_i$ are not all equal, since the $y_i(u)$ are not (their squares sum to $6$ and their sum is $0$).  Let $k<\infty$, let $E$ denote the mean with weights $v_i^k/\sum_jv_j^k$ and $\operatorname{Var}$ the corresponding variance.  Then $U_k=\frac t6+\frac1{2k}\log(\frac13\sum_iv_i^k)$, so
\[
U_k'=\frac16-\frac{E(1/v)}{2M},\qquad 2M^2U_k''=(k-1)\operatorname{Var}(1/v)+E(1/v)\Bigl(\frac NM-E(1/v)\Bigr),
\]
the second by differentiating $E(1/v)$, whose weights have logarithmic derivatives $-k/(Mv_i)$, and $M$.  Since $M=R\sum_i1/x_i=Rq=R(p^2-R^2)/3$ and $E(1/v)=R\sum_ix_i^{k-1}/\sum_ix_i^k$, the first identity is the stated formula.  By Chebyshev's sum inequality, the mean of the decreasing function $1/v$ with the increasing weights $v^k$ is smaller than its unweighted mean: $E(1/v)<M/3$, strictly as the $v_i$ are not all equal.  So $0<U_k'<\frac16$.  If $k\ge1$, then $N/M\ge M/3>E(1/v)$ by the Cauchy--Schwarz inequality, so $U_k''>0$.  If $0<k<1$, then $2M^2U_k''=k\operatorname{Var}(1/v)+E(1/v)\bigl(N/M-E(1/v^2)/E(1/v)\bigr)$; here $N/M$ and $E(1/v^2)/E(1/v)$ are the means of $1/v$ with the weights $v^{-1}$ and $v^{k-1}=v^{-1}\cdot v^k$, so by Chebyshev's inequality again $E(1/v^2)/E(1/v)\le N/M$, while $\operatorname{Var}(1/v)>0$; so $U_k''>0$.  For $k=\infty$ the index of the largest $v_i$ does not depend on $t$, $U_\infty=\frac t6+\frac12\log v_{\max}$, $U_\infty'=\frac16-\frac1{2Mv_{\max}}\in(0,\frac16)$ because $Mv_{\max}=\sum_iv_{\max}/v_i>3$, and $U_\infty''=((N/M)v_{\max}-1)/(2(Mv_{\max})^2)>0$ because $N/M$ is a weighted mean of the $1/v_i$, not all equal, and so exceeds $1/v_{\max}$.
\end{proof}

\begin{lemma}[Angular comparison]\label{lem:angular}
Let $t\in\mathbb R$.
\begin{enumerate}[label=(\alph*)]
\item For $0<k\le3$, $u\mapsto U_k(t,u)$ is strictly decreasing on $[-1,1]$.
\item For $3<k<4$, $U_k(t,u)$ is a strictly concave function of $p=p(t,u)$ on the set of $u$ with $(t,u)\in\mathcal A$.  Consequently, if $[u_1,u_2]$ is contained in that set, then $U_k(t,u)>\min(U_k(t,u_1),U_k(t,u_2))$ for $u_1<u<u_2$.
\item If $(t,u)\in\mathcal A$ and $u>-1$, then $U_4(t,u)>U_4(t,-1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $t$.  By Lemma~\ref{lem:triples}(d), $u\mapsto p(t,u)$ is a strictly decreasing bijection of $[-1,1]$ onto an interval, so we regard $x$, $q=(p^2-R^2)/3$ and $S_k=\sum_ix_i^k$ as functions of $p$ there; the $x_i$ are the roots of $X^3-pX^2+qX-1$.  Put $D(y)=\prod_i(y+x_i)=y^3+py^2+qy+1$ and $D_p=\partial_pD=y^2+\frac{2p}3y$.  By Newton's identities $S_1=p$, $S_2=(p^2+2R^2)/3$, $S_3=pR^2+3$, so $S_1'=1$, $S_2'=2p/3$, $S_3'=R^2$, $S_2''=\frac23$, $S_1''=S_3''=0$ (primes denote $\partial_p$).  For an integer $n\ge0$ and $\epsilon>0$ let $r_n(\epsilon)=\log(1+\epsilon)-\sum_{j=1}^n(-1)^{j+1}\epsilon^j/j=(-1)^n\int_0^\epsilon\sigma^n(1+\sigma)^{-1}\,d\sigma$.  For $n<k<n+1$ and $x>0$, the substitution $y=xy'$ gives
\[
\int_0^\infty y^{k-1}(-1)^nr_n(x/y)\,dy=c_{n,k}\,x^k,\qquad c_{n,k}=\int_0^\infty y^{k-1}(-1)^nr_n(1/y)\,dy\in(0,\infty),
\]
the integral converging at $\infty$ because $0\le(-1)^nr_n(\epsilon)\le\epsilon^{n+1}/(n+1)$ and $k<n+1$, and at $0$ because $|r_n(\epsilon)|=O(\epsilon^n)$ as $\epsilon\to\infty$ for $n\ge1$ (and $O(\log\epsilon)$ for $n=0$) and $k>n$.  Summing over the three $x_i$ and using $\sum_i\log(1+x_i/y)=\log(D(y)/y^3)$,
\[
c_{n,k}S_k=\int_0^\infty y^{k-1}(-1)^n\Bigl[\log\frac{D(y)}{y^3}-\sum_{j=1}^n\frac{(-1)^{j+1}}j\frac{S_j}{y^j}\Bigr]dy .
\]
For $y>\max_ix_i$ the bracket equals $\sum_{j>n}(-1)^{j+1}S_jy^{-j}/j$, so the bracket and its first two $p$-derivatives are $O(y^{-n-1})$ as $y\to\infty$ and $O(y^{-n})$ as $y\to0$ ($O(1+|\log y|)$ for the bracket itself when $n=0$), locally uniformly in $p$; so we may differentiate under the integral.

(a) For $k=1,2,3$ the formulas for $S_k'$ show $S_k'>0$.  For $0<k<1$ ($n=0$) the $p$-derivative of the integrand is $y^{k-1}D_p/D>0$.  For $1<k<2$ it is $-y^{k-1}(D_p/D-1/y)=y^{k-2}(\frac p3y^2+qy+1)/D>0$.  For $2<k<3$ it is $y^{k-1}(D_p/D-1/y+\frac p{3y^2})$, and $D_p-D/y+pD/(3y^2)=\frac{R^2}3+\frac{pq/3-1}y+\frac p{3y^2}>0$, because $p^2/3-q=R^2/3$ and $pq\ge9$ (both $p$ and $q$ are at least $3$, by the inequality of arithmetic and geometric means).  So $S_k$ is strictly increasing in $p$ for $0<k\le3$, hence so is $U_k=\frac1{2k}\log(S_k/3)$, and $U_k$ is strictly decreasing in $u$.

(b) For $3<k<4$ ($n=3$) the second $p$-derivative of the integrand is $-y^{k-1}\bigl[(\frac23yD-D_p^2)/D^2+\frac1{3y^2}\bigr]=y^{k-3}(3y^2D_p^2-2y^3D-D^2)/(3D^2)$, and expanding,
\[
3y^2D_p^2-2y^3D-D^2=\Bigl(\frac{p^2}3-4q\Bigr)y^4-(4+2pq)y^3-(q^2+2p)y^2-2qy-1 .
\]
If $p\ge2R$, then $\frac{p^2}3-4q=(4R^2-3p^2)/3<0$, so every coefficient is negative, $S_k''<0$, and $S_k$ and $U_k=\frac1{2k}\log(S_k/3)$ are strictly concave in $p$.  A strictly concave function of $p$ on an interval exceeds the smaller of its endpoint values at every interior point, and $u\mapsto p$ is monotone.

(c) Newton's identities give $S_4=pS_3-qS_2+S_1=-\frac{p^4}9+\frac{8p^2R^2}9+\frac{2R^4}9+4p$.  Let $P=p(t,-1)$, so $(P-2R)(P+R)^2=27$ by Lemma~\ref{lem:triples}(b), and $P>p$ for $u>-1$.  Then
\[
S_4(p)-S_4(P)=(P-p)\Bigl[\frac{(p+P)(p^2+P^2-8R^2)}9-4\Bigr].
\]
For $2R\le p\le P$ the product $(p+P)(p^2+P^2-8R^2)$ is non-decreasing in $p$ (both factors are non-negative and non-decreasing), so it is at least $(P+2R)^2(P-2R)=27\bigl(\frac{P+2R}{P+R}\bigr)^2$.  If $P\le5R$ this is at least $27\cdot\frac{49}{36}>36$.  If $P>5R$, then, as $p,P\ge3$, the product is at least $6\cdot(P^2-8R^2)>6\cdot\frac{17}{25}P^2\ge6\cdot\frac{153}{25}>36$.  So the bracket is positive and $S_4(p)>S_4(P)$.
\end{proof}

\begin{lemma}[Two shapes]\label{lem:shapes}
Let $0<l<\infty$, $0<k\le\infty$, $k\ne l$, and let $x$ be a triple of positive numbers of product $1$, not all equal.  Let $w,w'>0$ be defined by $A_l(w)=U_l(x)=B_l(w')$.  If $k<l$, then $U_k(x)\ge A_k(w)$; if $k>l$, then $U_k(x)\ge B_k(w')$.  In each case equality holds if and only if $x$ is a permutation of $x^+(w)$, respectively of $x^-(w')$.
\end{lemma}

\begin{proof}
We use the following count of zeros: a function $f(\kappa)=\sum_{j=1}^nc_je^{\lambda_j\kappa}$ with distinct real $\lambda_j$ and not all $c_j$ zero has at most $n-1$ real zeros, counted with multiplicity.  For $n=1$ it has none; for $n>1$ and $c_2,\dots,c_n$ not all zero, the derivative of $e^{-\lambda_1\kappa}f(\kappa)$ is such a function with $n-1$ terms, so has at most $n-2$ zeros by induction, and by Rolle's theorem (applied with multiplicities) $f$ has at most $n-1$.

Let $k<\infty$.  In logarithmic coordinates $\xi_i=\log x_i$ the triples of product $1$ with $U_l=U_l(x)$ form the set $X=\{\xi:\sum_i\xi_i=0,\ \sum_ie^{l\xi_i}=c\}$, $c=\sum_ix_i^l>3$, a compact set on which the gradients $(1,1,1)$ and $(le^{l\xi_i})_i$ of the constraints are independent, since $\xi$ is not constant.  So $\sum_ie^{k\xi_i}$ attains its minimum and its maximum on $X$ at points with $ke^{k\xi_i}=\alpha+\beta le^{l\xi_i}$ for $i=1,2,3$ and some $\alpha,\beta$.  The function $\varphi(\xi)=ke^{k\xi}-\beta le^{l\xi}-\alpha$ has derivative $e^{l\xi}(k^2e^{(k-l)\xi}-\beta l^2)$, which vanishes at most once, so $\varphi$ has at most two zeros and the $\xi_i$ take at most two values.  A two-valued triple with sum $0$ is a permutation of $(2v,-v,-v)$ or of $(v,v,-2v)$ with $v>0$; on $X$ these are $x^+(w)$ and $x^-(w')$.  Now let $\Delta(\kappa)=\sum_ix^+_i(w)^\kappa-\sum_ix^-_i(w')^\kappa=e^{2w\kappa}+2e^{-w\kappa}-2e^{w'\kappa}-e^{-2w'\kappa}$.  Then $\Delta(0)=\Delta'(0)=0$ and $\Delta(l)=0$.  To find the sign of $\Delta$ for large $\kappa$, let $\mathsf M=e^{2w}$: the triple $x^-(2w)$ has the same largest entry $\mathsf M$ as $x^+(w)$, and $\sum_ix^-_i(2w)^l-\sum_ix^+_i(w)^l=\mathsf M^l+\mathsf M^{-2l}-2\mathsf M^{-l/2}=\mathsf M^l(1-\mathsf M^{-3l/2})^2>0$, so $B_l(2w)>A_l(w)=B_l(w')$ and $2w>w'$; hence $\Delta(\kappa)\to+\infty$ as $\kappa\to\infty$, and $\Delta$ is not identically zero.  It has at most three zeros counted with multiplicity, so its zeros are $0$ (double) and $l$ (simple): $\Delta>0$ on $(l,\infty)$ and $\Delta<0$ on $(0,l)$.  Therefore the minimum of $\sum_ie^{k\xi_i}$ on $X$ is attained only at the permutations of $x^-(w')$ if $k>l$ and of $x^+(w)$ if $k<l$, and $U_k=\frac1{2k}\log(\frac13\sum_ie^{k\xi_i})$ gives the claim.

Let $k=\infty>l$, and let $\mathsf M=\max_ix_i$.  The other two entries $x_j,x_{j'}$ have product $1/\mathsf M$ and lie in $[\mathsf M^{-2},\mathsf M]$; at fixed product $x_j^l+x_{j'}^l$ is a strictly convex function of $\log x_j$, maximal exactly at the endpoints.  So $U_l(x)\le B_l(\log\mathsf M)$, with equality if and only if $x$ is a permutation of $x^-(\log\mathsf M)$.  Hence $w'\le\log\mathsf M$ and $U_\infty(x)=\frac12\log\mathsf M\ge\frac12w'=B_\infty(w')$, with the same equality case.
\end{proof}

\subsection{The outer ranges}

\begin{lemma}[Passage to the product formula]\label{lem:supportpf}
Let $0<s\le\infty$, $c\in\mathbb R$, $0<\kappa<\frac16$, and suppose that $\mathsf g_s(\mu)\ge c+\kappa\log|\cJ(\mu)|$ for every $\mu\in\mathbb C\smallsetminus\{0,1\}$ with $\cJ(\mu)\ne0$, with equality exactly when $\cJ(\mu)=J_0$, for one $J_0\in\{1,-1\}$.  Then $G_s(\lambda)\ge c$ for every algebraic $\lambda\ne0,1$ that is not a primitive sixth root of unity, with equality if and only if $\cJ(\lambda)=J_0$, and $c$ is isolated in the set of values of $G_s$.
\end{lemma}

\begin{proof}
Let $K=\mathbb Q(\lambda)$, so $\cJ(\lambda)\in K^\times$.  At a finite place $g_{s,v}(\lambda)=\frac16\log^+|\cJ(\lambda)|_v\ge\kappa\log|\cJ(\lambda)|_v$, with equality if and only if $|\cJ(\lambda)|_v=1$.  Summing with the weights $n_v$, the product formula for $\cJ(\lambda)$ and $\sum_{v\mid\infty}n_v=1$ give $G_s(\lambda)\ge c$, with equality if and only if $|\cJ(\lambda)|_v=1$ at the finite places and $\cJ(\sigma_v\lambda)=J_0$ at the infinite places, that is, if and only if $\cJ(\lambda)=J_0$ (if $\cJ(\lambda)=J_0$, every conjugate has $\cJ=J_0$, a unit).  For the isolation, the function $\mathsf R(\mu)=\mathsf g_s(\mu)-c-\kappa\log|\cJ(\mu)|$ is continuous and non-negative on $\{\mu:\cJ(\mu)\ne0\}$ and vanishes exactly on the finite set $\cJ^{-1}(J_0)$; and $\mathsf g_s\ge0$ and $\mathsf g_s(\mu)\ge\frac16\log|\cJ(\mu)|-C_s$ with $C_s=(\frac14+\frac1s)\log3$ (and $C_\infty=\frac14\log3$), because $\mathsf g_s(\mu)\ge\frac12\log\max_ix_i-\frac1s\log3$ and $R^2=\sum_ix_i^2-\sum_{i<j}x_ix_j\le3\max_ix_i^2$.  These are the properties of the function $R$ and the finite-place inequality used in the proof of Theorem~\ref{thm:second}(3), with $\gamma$, $\kappa_\tau$, $\log3$ and $\cJ=1$ replaced by $c$, $\kappa$, $C_s$ and $\cJ=J_0$ (at a finite place $|x-J_0|_v\le\max(1,|x|_v)$ for $J_0=\pm1$); that proof gives $\varepsilon>0$ with $G_s(\lambda)\ge c+\varepsilon$ whenever $\cJ(\lambda)\ne0,J_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transition} for $0<s\le6$ and $8\le s\le\infty$]
Let $k=s/2$, $\mu\in\mathbb C\smallsetminus\{0,1\}$ with $\cJ(\mu)\ne0$, and $(t,u)\in\mathcal A$ its parameters.

\emph{$0<k\le3$.}  By Lemma~\ref{lem:angular}(a), $U_k(t,u)\ge U_k(t,1)$, with equality only for $u=1$.  By Lemma~\ref{lem:radial}, $\varphi_+(t)=U_k(t,1)$ is strictly convex with $\kappa=\varphi_+'(0)\in(0,\frac16)$, so by~\eqref{eq:endpoints} $\mathsf g_s(\mu)\ge A_s+\kappa t=A_s+\kappa\log|\cJ(\mu)|$, with equality if and only if $(t,u)=(0,1)$, that is, by Lemma~\ref{lem:triples}(c), if and only if $\cJ(\mu)=1$: at $t=0$, $u=1$ gives $\cos\arg\cJ=1$, and conversely $\cos\arg\cJ=1$ at $t=0$ gives $(1-u)(\frac2{27}(1+u)-1)=0$, so $u=1$.  Lemma~\ref{lem:supportpf} with $J_0=1$ gives (2) and (3) with the value $A_s$.  If $\cJ(\lambda)=-1$ then every conjugate has parameters $(0,-1)$ (at $t=0$, $\cos\arg\cJ=-1$ gives $(1+u)(1+\frac2{27}(1-u))=0$) and finite terms $0$, so $G_s(\lambda)=B_s$ by~\eqref{eq:endpoints}; since equality holds only at $\cJ=1$, $B_s>A_s$.

\emph{$4\le k\le\infty$.}  We show $U_k(t,u)\ge U_k(t,-1)$, with equality only for $u=-1$.  For $k=4$ this is Lemma~\ref{lem:angular}(c).  For $k>4$ let $x=x(t,u)$ and $x(t,-1)=x^-(w_t)$; by Lemma~\ref{lem:shapes} with $l=4$, $U_k(x)\ge B_k(w')$ with $B_4(w')=U_4(x)\ge U_4(t,-1)=B_4(w_t)$, so $w'\ge w_t$ and $U_k(x)\ge B_k(w_t)=U_k(t,-1)$; equality forces $U_4(t,u)=U_4(t,-1)$, hence $u=-1$.  By Lemma~\ref{lem:radial}, $\varphi_-(t)=U_k(t,-1)$ is strictly convex with $\kappa=\varphi_-'(0)\in(0,\frac16)$, so $\mathsf g_s(\mu)\ge B_s+\kappa\log|\cJ(\mu)|$, with equality if and only if $(t,u)=(0,-1)$, that is, if and only if $\cJ(\mu)=-1$.  Lemma~\ref{lem:supportpf} with $J_0=-1$ gives (2) and (3) with the value $B_s$, and, as above, $A_s>B_s$.

\emph{The crossing point.}  Let $\Delta(\kappa)=(\rho_+^{2\kappa}+2\rho_+^{-\kappa})-(2\rho_-^{\kappa}+\rho_-^{-2\kappa})$, so that $A_s-B_s$ has the sign of $\Delta(s/2)$ for $0<s<\infty$.  Its four exponents $2a,-a,b,-2b$ are distinct, $\Delta(0)=\Delta'(0)=0$, and by the two cases just proved $\Delta(3)<0<\Delta(4)$.  By the count of zeros in the proof of Lemma~\ref{lem:shapes}, $\Delta$ has exactly one zero $K$ in $(0,\infty)$, and $\Delta<0$ on $(0,K)$, $\Delta>0$ on $(K,\infty)$.  So $s_*=2K\in(6,8)$ is the unique point with $A_{s_*}=B_{s_*}$, and $A_s<B_s$ for $s<s_*$, $A_s>B_s$ for $s_*<s<\infty$.  Finally $A_\infty>B_\infty$, since $\rho_+^2>1.69>1.47>\rho_-$: the cubic $x^3-x-1$ is negative at $1.3$ and $x^3-x^2-1$ is positive at $1.47$.
\end{proof}

\subsection{The crossing}

Let $K=s_*/2$ and $h_*=A_K(a)=B_K(b)$.  For $x\in K'^\times$, $K'$ a field with an absolute value $|\cdot|$, put
\begin{equation}\label{eq:auxL}
L(x)=10^{-6}\Bigl[65863\log|x|+\sum_{j=1}^4\eta_j\Bigl(\log|P_j(x)|-\frac{\deg P_j}2\log|x|\Bigr)\Bigr],
\end{equation}
with $(P_j,\eta_j)=(X-1,41)$, $(X+1,32)$, $(X^4-X^2+1,25)$, $(X^2+X+1,9)$, and $L(x)=-\infty$ if some $P_j(x)=0$.  If $|\cdot|$ is archimedean, the elementary bound $|P_j(x)|\le\|P_j\|_1\max(1,|x|)^{\deg P_j}$, with $\|P_j\|_1$ the sum of the absolute values of the coefficients, gives $L(x)\le10^{-6}(65863\log|x|+89+96|\log|x||)$, as $\sum_j\eta_j\log\|P_j\|_1=73\log2+34\log3<89$ and $\sum_j\eta_j\deg P_j/2=95.5$; if it is ultrametric, $L(x)\le10^{-6}(65863\log|x|+95.5|\log|x||)$.  For $\mu\in\mathbb C$ with parameters $(t,u)$, $L(\cJ(\mu))$ is a function of $t$ and $\cos\arg\cJ(\mu)$, hence of $(t,u)$ by Lemma~\ref{lem:triples}(c): for $J=e^{t+i\theta}$ and $c=\cos\theta$, $|J-1|^2/|J|=2(\cosh t-c)$, $|J+1|^2/|J|=2(\cosh t+c)$, $|J^4-J^2+1|^2/|J|^4=|(J+J^{-1})^2-3|^2=(4c^2-3)^2+(24-16c^2)\sinh^2t+16\sinh^4t$ and $|J^2+J+1|^2/|J|^2=4c^2+4\sinh^2t+4c\cosh t+1$, as one checks from $J+J^{-1}=2c\cosh t+2i\sin\theta\sinh t$.

For $0<k<\infty$ and $(t,u)\in\mathbb R\times[-1,1]$ write $d_k(t,u)=\partial_tU_k(t,u)$.  The derivative $d_k(t,u)$ is non-decreasing in $k$: in the notation of the proof of Lemma~\ref{lem:radial}, $d_k=\frac16-E_k(1/v)/(2M)$, and the $k$-derivative of $E_k(1/v)$ is the covariance of $\log v$ and $1/v$ for the weights $v^k$, which is non-positive.  Put $K_0=3.232936039$, $K_L=3.232936038$, $K_V=3.232936041$, and for a cell $[l,r]=[i/1000,(i+1)/1000]$, $3232\le i<4000$, call it a \emph{crossing cell} if $i<3250$ and an \emph{upper cell} otherwise.

\begin{lemma}[Finite inputs]\label{lem:certificates}
The following inequalities hold.
\begin{enumerate}[label=(C\arabic*)]
\item $U_{K_L}(0,1)<U_{K_L}(0,-1)$, $U_{K_V}(0,1)>U_{K_V}(0,-1)$, and $0.130300397<U_{K_0}(0,1)<0.130300399$.
\item For every $(t,u)\in[-\frac15,\frac15]\times[-1,1]$, with $J=e^{t+i\theta}$, $\cos\theta=u+\frac{2e^t}{27}(1-u^2)$,
\[
U_{K_0}(t,u)\ \ge\ U_{K_0}(0,1)+L(J)+10^{-6}\bigl(300t^2+\tfrac14\bigr).
\]
\item Let $D_{\mathrm c}=[0.065863,0.065930]$.  For every crossing cell $[l,r]$, every $u\in\{1,-1\}$ and every $\delta\in D_{\mathrm c}$: $U_l(\pm\frac15,u)-U_r(0,-1)\mp\frac\delta5>0.000110$, $d_r(-\frac15,u)<0.065863-0.0001$ and $d_l(\frac15,u)>0.065930+0.0001$.  For every upper cell $[l,r]$, with $D=[d_l(0,-1),d_r(0,-1)]$, every $v=j/20$, $-4\le j\le4$, every $t\in\{v-\frac1{40},v+\frac1{40}\}$ and every $\delta\in D$: $U_l(v,1)+\min\bigl(d_l(v,1)(t-v),d_r(v,1)(t-v)\bigr)-U_r(0,-1)-\delta t>0$; moreover $d_r(-\frac15,1)<d_l(0,-1)-0.0001$ and $d_l(\frac15,1)>d_r(0,-1)+0.0001$.  Finally $d_{3.25}(0,-1)/d_{K_L}(0,-1)<1.001$, $d_4(0,-1)<0.069$, $U_4(0,-1)<0.142$, $d_{K_V}(0,1)<0.065$, $d_{K_V}(0,-1)<0.068$, $B_{K_V}(0.34)<0.116$ and $B_{K_L}(0.42)>0.145$.
\end{enumerate}
\end{lemma}

\begin{proof}[Computation]
The ancillary script \texttt{transition\_interval.py} (Python with mpmath) verifies these inequalities in interval arithmetic with outward rounding at $160$ bits.  The roots $y_i(u)$ and $p(t,u)$ are enclosed by intervals whose endpoints are checked to give opposite signs of the defining monotone functions; the double roots at $u=\pm1$ are exact; all rational inputs are exact fractions; and every inequality is decided on interval endpoints.  For (C2) the rectangle $[-\frac15,\frac15]\times[-1,1]$ is bisected, in $t$ if twice its $t$-width exceeds its $u$-width and in $u$ otherwise, until each rectangle $[a,b]\times[x,y]$ passes the following test.  Let $m=(a+b)/2$; let $\mathrm{low}$ be the minimum over $u\in\{x,y\}$ and $v\in\{a,b\}$ of $10^6\bigl(U_{K_0}(m,u)-U_{K_0}(0,1)+d_{K_0}(m,u)(v-m)\bigr)-65863v-300v^2$; let $T=\max(-a,b)$, $c_{\mathrm l}=x+\frac{2e^a}{27}(1-x^2)$, $c_{\mathrm r}=y+\frac{2e^b}{27}(1-y^2)$, $\mathcal C=\{c_{\mathrm l},c_{\mathrm r}\}$, with $0$ added if $c_{\mathrm l}\le0\le c_{\mathrm r}$; and let $\mathrm{aux}=\frac12(41\log V_1+32\log V_2+25\log V_3+9\log V_4)$ with $V_1=2(\cosh T-c_{\mathrm l})$, $V_2=2(\cosh T+c_{\mathrm r})$, $V_3=\max_{C\in\mathcal C}[(4C^2-3)^2+(24-16C^2)\sinh^2T+16\sinh^4T]$ and $V_4=\max_{C\in\mathcal C}[4C^2+4\sinh^2T+4\max(C,C\cosh T)+1]$.  The rectangle passes if $\mathrm{low}-\mathrm{aux}>\frac14$.  The bisection ends with $1{,}109$ rectangles in the tree, of which $555$ are leaves, at depth at most $16$, with $914$ evaluations of $(U_{K_0},d_{K_0})$; the script writes the leaves with their margins.  The tests of (C3) are evaluated as stated, with the interval of $\delta$ entering through its endpoints.  The script also prints $d_{K_L}(0,-1)>0.067$, which the proof does not use.

That a passing rectangle satisfies (C2) on it is proved as follows.  For fixed $t\in[a,b]$, $e^t<\frac{27}4$, so every $u\in[-1,1]$ is admissible, and Lemma~\ref{lem:angular}(b) gives $U_{K_0}(t,u)\ge\min(U_{K_0}(t,x),U_{K_0}(t,y))$ for $u\in[x,y]$.  For $u\in\{x,y\}$, Lemma~\ref{lem:radial} gives $U_{K_0}(t,u)\ge U_{K_0}(m,u)+d_{K_0}(m,u)(t-m)$, and $10^6(U_{K_0}(m,u)-U_{K_0}(0,1)+d_{K_0}(m,u)(t-m))-65863t-300t^2$ is concave in $t$, so it is at least its minimum over $t\in\{a,b\}$.  Hence $10^6(U_{K_0}(t,u)-U_{K_0}(0,1))-65863t-300t^2\ge\mathrm{low}$ on the rectangle.  On the other hand $c=\cos\theta$ is non-decreasing in $t$ and increasing in $u$ there (its $u$-derivative is $1-\frac{4e^t}{27}u>0$), so $c\in[c_{\mathrm l},c_{\mathrm r}]$, $\cosh t\le\cosh T$, $\sinh^2t\le\sinh^2T$; the expression for $|J^4-J^2+1|^2/|J|^4$ is increasing in $\sinh^2t$ and convex in $c^2$, and that for $|J^2+J+1|^2/|J|^2$ is at most $4c^2+4\sinh^2T+4\max(c,c\cosh T)+1$, a convex function of $c$; so $V_j\ge|P_j(J)|^2/|J|^{\deg P_j}$ for each $j$, and $10^6L(J)-65863t\le\mathrm{aux}$.  Subtracting gives (C2) on the rectangle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transition} for $6<s<8$]
Let $3<k<4$.  By (C1) and the proof for the outer ranges, $K_L<K<K_V$, which gives the enclosure of $s_*$ in~(1).  The functions $U_k$, $d_k$ and $B_k(w)$ are non-decreasing in $k$.  Since $0\le\partial_kU_k\le\log3/(2k^2)<0.053$ for $k>3.22$ and $|K-K_0|<2\cdot10^{-9}$, one has $|h_*-U_{K_0}(0,1)|<1.1\cdot10^{-10}$ and $|U_K(t,u)-U_{K_0}(t,u)|<1.1\cdot10^{-10}$; so $h_*\in(0.1303003,0.1303005)$ by (C1), and, as $0.25\cdot10^{-6}-2.2\cdot10^{-10}>0.2\cdot10^{-6}$, (C2) gives, for $|t|\le\frac15$,
\begin{equation}\label{eq:centralK}
U_K(t,u)\ \ge\ h_*+L(J)+10^{-6}(300t^2+0.2).
\end{equation}

\emph{Tails.}  Let $[l,r]$ be a crossing cell, $k\in[l,r]$, $u\in\{1,-1\}$, $\delta\in D_{\mathrm c}$, and $t\ge\frac15$.  By convexity in $t$ (Lemma~\ref{lem:radial}) and monotonicity in $k$, $U_k(t,u)\ge U_l(\frac15,u)+d_l(\frac15,u)(t-\frac15)$, and $B_k(b)=U_k(0,-1)\le U_r(0,-1)$; so (C3) gives $U_k(t,u)>B_k(b)+\delta t+0.00011+0.0001(t-\frac15)$.  For $t\le-\frac15$ the same argument with $d_k(-\frac15,u)\le d_r(-\frac15,u)<\delta-0.0001$ and $t+\frac15\le0$ gives $U_k(t,u)>B_k(b)+\delta t+0.00011+0.0001(|t|-\frac15)$.  If $e^t\le\frac{27}4$, Lemma~\ref{lem:angular}(b) extends this bound to every $u$.  If $e^t>\frac{27}4$, the admissible $u$ form an interval $[-1,u_0]$ with $p(t,u_0)=2R$, and at $u_0$, $U_k\ge U_3=\frac16\log(1+\frac23e^t)$ (as $S_3=pR^2+3$), which is at least $0.142+0.07t+0.001$ for $t\ge\log\frac{27}4$ (at $t=\log\frac{27}4$ it is $\frac16\log5.5>0.2841$, and its derivative exceeds $\frac16\cdot\frac{13.5}{16.5}>0.07$), while $B_k(b)+\delta t+0.00011+0.0001|t|<0.142+0.0661t+0.00011$ by (C3); so Lemma~\ref{lem:angular}(b) again gives the bound for every admissible $u$.  So for all admissible $(t,u)$ with $|t|\ge\frac15$,
\begin{equation}\label{eq:tails}
U_k(t,u)\ >\ B_k(b)+\delta t+0.00011+0.0001\bigl(|t|-\tfrac15\bigr)\qquad(k\in[l,r],\ \delta\in D_{\mathrm c}).
\end{equation}
The right side is at least $B_k(b)+\delta t+1.001\cdot10^{-6}(89+96|t|)+1.6\cdot10^{-6}$ for $|t|\ge\frac15$.

\emph{The auxiliary function at the places.}  At a finite place of a number field and for $0<r'\le1.001$, $\frac16\log^+|x|_v\ge r'L_v(x)$ for $x\in K^\times$, by the ultrametric bound on $L$: if $|x|_v\ge1$ the right side is at most $1.001\cdot10^{-6}(65863+95.5)\log|x|_v<\frac16\log|x|_v$, and if $|x|_v<1$ it is negative.  If $\lambda$ is algebraic and $\cJ(\lambda)$ is a root of none of $X,P_1,\dots,P_4$, then $\sum_vn_vL_v(\cJ(\lambda))=0$ by the product formula.

\emph{$k=K$.}  By~\eqref{eq:centralK} and~\eqref{eq:tails} with $\delta=0.065863$ and the archimedean bound on $L$, $U_K(t,u)\ge h_*+L(J)+\eta_0$ for all admissible $(t,u)$, with $\eta_0=1.6\cdot10^{-7}$.

\emph{$3<k<K$.}  Let $x=x(t,u)$.  By Lemma~\ref{lem:shapes} with $l=K$, $U_k(x)\ge\phi(U_K(x))$, $\phi=A_k\circ A_K^{-1}$.  We show $\phi(h)\ge A_k(a)+\varrho(h-h_*)$ for all $h>0$, with $\varrho=A_k'(a)/A_K'(a)$.  Here $A_\kappa'(w)=(e^{3\kappa w}-1)/(e^{3\kappa w}+2)$, so $\log A_\kappa'(w)=F(3\kappa w)$ with $F(y)=\log\frac{e^y-1}{e^y+2}$, and $\varrho_1(w)=\log(A_k'(w)/A_K'(w))$ has derivative $(f(3kw)-f(3Kw))/w$, where $f(y)=yF'(y)=3y/(e^y+1-2e^{-y})$.  The numerator of $f'$, $\mathsf N(y)=e^y+1-2e^{-y}-y(e^y+2e^{-y})$, has $\mathsf N(0)=0$ and $\mathsf N'(y)=-y(e^y-2e^{-y})$, so $\mathsf N>0$ on $(0,\frac12\log2]$, $\mathsf N$ decreases afterwards to $-\infty$, and $f$ increases strictly up to a point $y_0$ and decreases strictly afterwards.  For $y<y_0<(K/k)y$ the function $f(y)-f((K/k)y)$ is strictly increasing in $y$, and it is negative for $(K/k)y\le y_0$ and positive for $y\ge y_0$; so $\varrho_1'$ changes sign once, from negative to positive, and $\varrho_1$ decreases and then increases, with $\varrho_1(0^+)=\log(k/K)$ and $\varrho_1(\infty)=0$.  Moreover $A_\kappa'(a)/\kappa=3a\,\psi(3\kappa a)$ with $\psi(y)=(e^y-1)/(y(e^y+2))$, and $\frac d{dy}\log\psi(y)=(f(y)-1)/y<0$ for $y\ge2$, since $3y<e^y+1-2e^{-y}$ there; as $9a>2$ (because $\rho_+>e^{2/9}$, the cubic $x^3-x-1$ being negative at $e^{2/9}$: $e^{2/3}<1.95$ and $e^{2/9}>1.24$), $A_k'(a)/k\ge A_K'(a)/K$, that is $\log\varrho=\varrho_1(a)\ge\log(k/K)=\varrho_1(0^+)$.  So $a$ lies in the increasing part of $\varrho_1$, $\varrho_1\le\varrho_1(a)$ on $(0,a]$ and $\varrho_1\ge\varrho_1(a)$ on $[a,\infty)$.  Since $\phi'(A_K(w))=e^{\varrho_1(w)}$, $\phi'\le\varrho$ on $(0,h_*]$ and $\phi'\ge\varrho$ on $[h_*,\infty)$, and integrating gives the tangent inequality.  Since $0<\varrho<1$ ($A_\kappa'(a)$ increases with $\kappa$), the case $k=K$ gives $U_k(t,u)\ge A_k(a)+\varrho L(J)+\varrho\eta_0$ for all admissible $(t,u)$, and $\varrho\ge k/K>0.9$.

\emph{$K<k\le3.25$.}  By Lemma~\ref{lem:shapes} with $l=K$, $U_k(x)\ge F(U_K(x))$, $F=B_k\circ B_K^{-1}$, with $F(h_*)=B_k(b)$ and $F'(h_*)=\varrho=B_k'(b)/B_K'(b)$.  Here $B_\kappa'(w)=(E-1)/(2E+1)$ with $E=e^{3\kappa w}$, increasing in $\kappa$, so $\varrho\ge1$; and since $U_\kappa(t,-1)=B_\kappa(w_t)$ with $w_t$ independent of $\kappa$, $\varrho=d_k(0,-1)/d_K(0,-1)\le d_{3.25}(0,-1)/d_{K_L}(0,-1)<1.001$ by (C3).  Let $|t|\le\frac15$ and $D'=\min\{U_K(t,u)-h_*,\ 0.068|t|+0.00015\}$.  By Lemma~\ref{lem:angular}(b) and Lemma~\ref{lem:radial} at $k=K$, $U_K(t,u)\ge\min(U_K(t,1),U_K(t,-1))\ge h_*+\min(d_K(0,1)t,d_K(0,-1)t)\ge h_*-0.068|t|$, as $0<d_K(0,\pm1)<0.068$ by (C3); so $|D'|\le0.068|t|+0.00015$ and $h_*+D'\in[0.116,0.145]$.  By (C3), $B_K^{-1}([0.116,0.145])\subseteq[0.34,0.42]$.  For $w\in[0.34,0.42]$ and $\kappa\in[K,3.25]$, $E\ge e^{3.29}>26$ and $3\kappa w<4.1$; $\partial_w\log B_\kappa'(w)=9\kappa/(2E-1-1/E)$, whose $\kappa$-derivative is $\frac9{2E-1-1/E}\bigl(1-3\kappa w\frac{2E+1/E}{2E-1-1/E}\bigr)$, of absolute value less than $\frac9{50}\cdot3.3<0.65$; with $|k-K|<0.018$, $B_k'/B_K'\le0.5/0.47<1.07$ and $B_K'>0.47$, $|F''|\le1.07\cdot0.65\cdot0.018/0.47<0.03$ on $[0.116,0.145]$.  Taylor's theorem gives
\[
U_k(t,u)\ge F(h_*+D')\ge B_k(b)+\varrho D'-0.015(0.068|t|+0.00015)^2\ge B_k(b)+\varrho D'-0.000139t^2-10^{-9}.
\]
By~\eqref{eq:centralK}, and because $0.068|t|+0.00015\ge10^{-6}(65863|t|+89+96|t|+300t^2+0.2)\ge L(J)+10^{-6}(300t^2+0.2)$ for $|t|\le\frac15$, $D'\ge L(J)+10^{-6}(300t^2+0.2)$.  With $\varrho\ge1$ this gives $U_k(t,u)\ge B_k(b)+\varrho L(J)+1.9\cdot10^{-7}$.  For $|t|\ge\frac15$, \eqref{eq:tails} with $\delta=0.065863\varrho\in D_{\mathrm c}$ and $\varrho L(J)\le\delta t+1.001\cdot10^{-6}(89+96|t|)$ gives $U_k(t,u)\ge B_k(b)+\varrho L(J)+1.6\cdot10^{-6}$.

\emph{Conclusion for $3<k\le3.25$.}  Let $c_k=\gamma_{2k}$ (which is $A_k(a)$ for $k\le K$ and $B_k(b)$ for $k\ge K$).  We have shown $U_k(t,u)\ge c_k+\varrho L(J)+\eta_k$ for all admissible $(t,u)$, with $0<\varrho<1.001$ and $\eta_k>0$.  Let $\lambda$ be algebraic, $\lambda\ne0,1$, $\cJ(\lambda)\ne0$.  If $\cJ(\lambda)$ is a root of none of $P_1,\dots,P_4$, summing over the places with the finite-place inequality and $\sum_vn_vL_v=0$ gives $G_s(\lambda)\ge c_k+\eta_k$.  If $\cJ(\lambda)=1$ or $-1$, then $G_s(\lambda)=A_s$ or $B_s$, as in the proof for the outer ranges.  If $\cJ(\lambda)$ is a root of $X^4-X^2+1$ or $X^2+X+1$, it is a root of unity, so $t=0$ at every infinite place, the finite terms vanish, and $\cos\arg\cJ\in\{\pm\frac{\sqrt3}2,-\frac12\}$ forces $u\ne\pm1$ by Lemma~\ref{lem:triples}(c); by Lemma~\ref{lem:angular}(b), $U_k(0,u)>\min(A_s,B_s)$, so $G_s(\lambda)>\gamma_s$, and there are only finitely many such $\lambda$.  So equality in (2) holds exactly as stated, and every value of $G_s$ in $(\gamma_s,\gamma_s+\eta_k)$ is $A_s$, $B_s$ or one of the finitely many values just described, which gives (3).

\emph{$3.25\le k<4$.}  Let $\kappa=d_k(0,-1)\in(0,\frac16)$; we show $U_k(t,u)\ge B_k(b)+\kappa t$ for all admissible $(t,u)$, with equality only at $(0,-1)$.  Let $[l,r]$ be the upper cell containing $k$ and $\varphi_+(t)=U_k(t,1)$.  For $v=j/20$ and $t\in[v-\frac1{40},v+\frac1{40}]$, convexity and monotonicity in $k$ give $\varphi_+(t)\ge U_l(v,1)+\min(d_l(v,1)(t-v),d_r(v,1)(t-v))$, a concave function of $t$, while $B_k(b)+\kappa t\le U_r(0,-1)+\max(d_l(0,-1)t,d_r(0,-1)t)$, a convex one; by (C3) the difference is positive at both ends of the interval, hence on it, so $\varphi_+(t)>B_k(b)+\kappa t$ on $[-0.225,0.225]$.  For $t\ge0.225$, $\varphi_+'(t)\ge\varphi_+'(\frac15)\ge d_l(\frac15,1)>\kappa$, and for $t\le-0.225$, $\varphi_+'(t)\le d_r(-\frac15,1)<\kappa$; so $\varphi_+(t)>B_k(b)+\kappa t$ for all $t$.  The minus endpoint satisfies $U_k(t,-1)\ge B_k(b)+\kappa t$ by Lemma~\ref{lem:radial}, with equality only at $t=0$.  If $e^t>\frac{27}4$, at the endpoint $u_0$ with $p=2R$, $U_k\ge\frac16\log(1+\frac23e^t)\ge0.142+0.07t>U_4(0,-1)+d_4(0,-1)t\ge B_k(b)+\kappa t$ by (C3).  Lemma~\ref{lem:angular}(b) gives the claim, and Lemma~\ref{lem:supportpf} with $J_0=-1$ gives (2) and (3).
\end{proof}

\begin{remark}[The two orbits]\label{rem:transition}
(i) Numerically $\rho_+=1.32471795\ldots$ (the plastic number), $\rho_-=1.46557123\ldots$, $s_*=6.46587207858\ldots$ and $\gamma_{s_*}=0.13030039786\ldots$; $A_\infty=0.28119957\ldots$ and $B_\infty=0.19112254\ldots$.  These digits are computer-assisted; the proof uses only the inequalities of Lemma~\ref{lem:certificates} and the hand estimates in the text.

(ii) The points with $\cJ=1$ have $\{|\lambda|,|1-\lambda|\}=\{1,\tau\}$ or $|\lambda|=|1-\lambda|=\tau^{-1}$ (Remark~\ref{rem:second}(ii)), so their triangle $0,1,\lambda$ has two equal shorter sides; the points with $\cJ=-1$ have parameters $(0,-1)$, and their triangle has two equal longer sides.  Below $s_*$ the height $G_s$ is smallest, off the primitive sixth roots of unity, at the first kind of triangle, and above $s_*$ at the second.  At $s=\infty$ the theorem is Zagier's theorem for the Weil height on $x+y+z=0$~\cite[\S3B, Thm.~1$'$]{Zagier}, and at $s=1$ it is Theorem~\ref{thm:second}.
\end{remark}

\section{Fields with a product formula}
\label{sec:pff}

The chart law and the packing of four-line defects use the number field only through the product formula and through the existence of an infinite place.  This section carries them over to the fields with a product formula of Chen and Moriwaki~\cite[\S3.1]{ChenMoriwaki} (in the language of Gubler~\cite[Defs.~2.1 and~2.3]{GublerM}, the $M$-fields with a positive measure, defined at every place, that satisfy the product formula; for the toric heights of Remark~\ref{rem:roof} over such fields see~\cite[Def.~0.5.1 and Thm.~4.2.5]{BGPS}), on which elements of absolute value $1$ at every place need not be roots of unity.

\subsection{Setting}
\label{subsec:pffsetting}

Let $K$ be a field, $(\Omega,\mathcal A,\nu)$ a measure space, and $(|\cdot|_\omega)_{\omega\in\Omega}$ absolute values on $K$, such that for every $a\in K^\times$ the function $\omega\mapsto\log|a|_\omega$ is measurable and $\nu$-integrable and
\begin{equation}\label{eq:pff}
\int_\Omega\log|a|_\omega\,d\nu(\omega)=0 .
\end{equation}
Let $\Omega_\infty\subseteq\Omega$ be the set of $\omega$ at which $|\cdot|_\omega$ is archimedean.  We assume that $\Omega_\infty\in\mathcal A$, that for $\omega\in\Omega_\infty$ there are a field embedding $\sigma_\omega:K\to\mathbb C$ and $\varepsilon_\omega\in(0,1]$ with $|a|_\omega=|\sigma_\omega(a)|^{\varepsilon_\omega}$ for $a\in K$, that $\omega\mapsto\varepsilon_\omega$ is measurable on $\Omega_\infty$, and that
\[
A=\int_{\Omega_\infty}\varepsilon_\omega\,d\nu(\omega)<\infty .
\]
For a proper adelic curve in the sense of Chen and Moriwaki these conditions hold automatically~\cite[\S3.1, Props.~3.1.1 and~3.1.2]{ChenMoriwaki}: $\Omega_\infty=\{\omega:|2|_\omega>1\}$, $\varepsilon_\omega=\log|2|_\omega/\log2$ on it, and $A\le\int_\Omega|\log|2|_\omega|\,d\nu/\log2$.
We call $\mathscr S=(K,\Omega,\nu,(|\cdot|_\omega))$ a \emph{field with a product formula}.  A number field $K$ is one, with $\Omega$ its set of places, $\nu(\{v\})=n_v$, the absolute values of the Conventions, $\varepsilon_v=1$, and $A=\sum_{v\mid\infty}n_v=1$.

Let $z_1,\dots,z_M\in K^n$ span $K^n$, $\ell_i=Kz_i$, and let $m$ lie in the base polytope; charts, $d_B$, chart laws, active charts $\ch_m$ and the maximum-entropy chart law $c^*$ are as in Sections~\ref{sec:chart} and~\ref{sec:vis}, and $\beta(m)=H(c^*)+\sum_im_i\log m_i$.  For $\omega\in\Omega$ put $x_\omega=(\log|d_B|_\omega)_{B\in\ch}$, and $T_\omega=\varepsilon_\omega/2$ if $\omega\in\Omega_\infty$, $T_\omega=0$ otherwise.  A \emph{local position} at $\omega\in\Omega_\infty$ is a Hermitian norm $\|\cdot\|$ on $\mathbb C^n$, with local term
\[
\Phi_\omega(\|\cdot\|)=\varepsilon_\omega\Bigl(\sum_im_i\log\|\sigma_\omega z_i\|-\log\|e_1\wedge\dots\wedge e_n\|\Bigr),
\]
the determinant norm being that of~\S\ref{subsec:positions}.  At $\omega\notin\Omega_\infty$ a local position is a \emph{split norm} on $K^n$: for a basis $f_1,\dots,f_n$ of $K^n$ and $b\in\mathbb R^n$, $\|\sum_ja_jf_j\|=\max_j|a_j|_\omega e^{b_j}$.  The basis $(f_j)$ is then orthogonal for the norm, the determinant norm $\|e_1\wedge\dots\wedge e_n\|=\prod_je^{b_j}/|\det(f_1,\dots,f_n)|_\omega$ does not depend on the orthogonal basis, by the computation of~\S\ref{subsec:positions}, which uses only the ultrametric inequality, and $\Phi_\omega(\|\cdot\|)=\sum_im_i\log\|z_i\|-\log\|e_1\wedge\dots\wedge e_n\|$.  Let $\iota_\omega=\inf\Phi_\omega$, the infimum over the local positions at $\omega$.

\begin{lemma}[The local chart law]\label{lem:pffchart}
For every $\omega\in\Omega$,
\[
\iota_\omega=\max_{c\in\cl(m)}\bigl[\ip c{x_\omega}+T_\omega H(c)\bigr]+T_\omega\sum_im_i\log m_i .
\]
\end{lemma}

\begin{proof}
Let $\omega\in\Omega_\infty$.  The proof of Theorem~\ref{thm:chart}(b) uses only that the vectors span the space, so it applies to $\sigma_\omega z_1,\dots,\sigma_\omega z_M\in\mathbb C^n$ and the ordinary absolute value; multiplying by $\varepsilon_\omega$, and using $\varepsilon_\omega\log|\sigma_\omega d_B|=\log|d_B|_\omega$ and $\varepsilon_\omega\max_c[\ip cy+\frac12H(c)]=\max_c[\ip c{\varepsilon_\omega y}+\frac{\varepsilon_\omega}2H(c)]$, gives the formula.  Let $\omega\notin\Omega_\infty$.  For a split norm with orthogonal basis $(f_j)$ and a chart $B$, writing $z_i=\sum_ja_{ji}f_j$, the ultrametric inequality applied to the expansion of $\det(a_{ji})_{i\in B}$ gives $|d_B|_\omega\|e_1\wedge\dots\wedge e_n\|=|\det(a_{ji})_{i\in B}|_\omega\prod_j\|f_j\|\le\prod_{i\in B}\max_j|a_{ji}|_\omega\|f_j\|=\prod_{i\in B}\|z_i\|$; averaging $\log$ of this over $B$ with the weights of $c\in\cl(m)$ gives $\Phi_\omega\ge\ip c{x_\omega}$.  Conversely let $a\in\mathbb R^M$ and let $B^*$ be a chart maximizing $\log|d_B|_\omega+a_B$, $a_B=\sum_{i\in B}a_i$.  Take the split norm with orthogonal basis $(z_i)_{i\in B^*}$ and $\|z_i\|=e^{-a_i}$ for $i\in B^*$.  For $j\notin B^*$, Cramer's rule gives $z_j=\sum_{i\in B^*}\pm(d_{B^*-i+j}/d_{B^*})z_i$, and the maximality of $B^*$ gives $|d_{B^*-i+j}/d_{B^*}|_\omega\le e^{a_i-a_j}$, so $\|z_j\|\le e^{-a_j}$.  As $\|e_1\wedge\dots\wedge e_n\|=e^{-a_{B^*}}/|d_{B^*}|_\omega$, $\Phi_\omega\le\max_B(\log|d_B|_\omega+a_B)-\ip ma$.  The infimum over $a$ of the right side is $\max_{c\in\cl(m)}\ip c{x_\omega}$, by linear programming duality as in the proof of Theorem~\ref{thm:chart}(a).
\end{proof}

By the lemma, $\omega\mapsto\iota_\omega$ is a continuous function of $(x_\omega,T_\omega)$, hence measurable, and $|\iota_\omega|\le\max_B|\log|d_B|_\omega|+T_\omega(\log|\ch|+\sum_i|m_i\log m_i|)$, which is integrable.  We define the \emph{capacity over $\mathscr S$} as
\[
\capa_{\mathscr S}(\ell;m)=\int_\Omega\iota_\omega\,d\nu(\omega).
\]
For a number field it is $\capa(\ell;m)$: at the finite places $\iota_v=\max_c\ip c{x_v}=\inf\Phi_v$ by Theorem~\ref{thm:chart}(a), at the infinite places both infima equal the formula of Theorem~\ref{thm:chart}(b), and $\capa=\sum_vn_v\inf\Phi_v$ by Theorem~\ref{thm:chart}(c).

\subsection{The floor and the six-chart test}

\begin{lemma}[Six-chart completeness]\label{lem:sixcomplete}
Let $K$ be any field and $z_1,\dots,z_M$, $m$ as above.  If the cross-ratio $\lambda_Q$ of every six-chart set $Q$ of active charts is a primitive sixth root of unity, then every torus-invariant monomial $\prod_{B\in\ch_m}d_B^{k_B}$ of active charts, $k\in\mathbb Z^{\ch_m}$ with $\sum_Bk_B\mathbf 1_B=0$, is a root of unity.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:sixcomplete} is the case $\mathbb P=(K,K^\times)$, $\mathbb P'=(K,\mu(K))$ of the confinement theorem of Pendavingh and van Zwam~\cite[Thm.~2.27 and Cor.~2.28]{PendavinghvanZwam}, applied to the matrix $A$ below, whose non-degenerate cross ratios are the $\lambda_Q$; for completeness we include a direct proof.  Lemma~\ref{lem:active} and its proof hold over any field.  Let $A_0=[\,\mathrm I\mid A\,]$, listing $B_0$ first, be as there; its maximal minors are $d_B/d_{B_0}$ on the active charts and $0$ on the other $n$-sets.  A row scaling by a diagonal matrix $\operatorname{diag}(r)$ and a column scaling by $\operatorname{diag}(s)$ multiply the maximal minor on $B$ by $\det\operatorname{diag}(r)\prod_{i\in B}s_i$.  Neither these factors nor the factor $d_{B_0}^{-1}$ change the torus-invariant monomials, since $\sum_Bk_B\mathbf 1_B=0$ implies $\sum_Bk_B=0$ (every chart has $n$ elements), nor the cross-ratios $\lambda_Q$, which are ratios of products of minors on complementary charts.  So we may replace the $z_i$ by the columns of any such scaling of $A_0$.  If $\lambda_Q$ is a primitive sixth root of unity, so is $1-\lambda_Q$, and by Lemma~\ref{lem:sixchart}(a) the ratio of any two of the three matching products of $Q$ is $\pm$ a product of powers of $\lambda_Q$ and $1-\lambda_Q$, hence a root of unity.

\emph{Cycles.}  Let $G$ be the bipartite graph of the proof of Proposition~\ref{prop:sixtest}, with an edge $\{i,j\}$ when $A_{ij}\ne0$.  For a simple cycle with rows $i_1,\dots,i_h$, columns $j_1,\dots,j_h$, and entries $a_t=A_{i_tj_t}$, $b_t=A_{i_{t+1}j_t}$, the alternating product $\prod_ta_t/\prod_tb_t$ is a root of unity.  For a chordless cycle this follows from part~(i) of that proof: if $\det S=0$ the product is $\pm1$, and otherwise it is $\pm$ the ratio of two matching products of a six-chart set.  A chord splits a cycle into two shorter simple cycles whose alternating products multiply to the alternating product of the cycle, the entry of the chord occurring once in a numerator and once in a denominator (part~(ii) of that proof); induction on the length gives the claim for all simple cycles.

\emph{Entries.}  Choose a spanning forest of $G$ and $r\in(K^\times)^{B_0}$, $t\in(K^\times)^{E_0}$ with $r_iA_{ij}t_j=1$ on its edges (fix a root in each tree and solve along the paths).  Put $A'=\operatorname{diag}(r)A\operatorname{diag}(t)$; then $[\,\mathrm I\mid A'\,]=\operatorname{diag}(r)A_0\operatorname{diag}(r^{-1},t)$ is a scaling of $A_0$.  The alternating product of a cycle does not change under scalings, as every row and every column of the cycle occurs once in the numerator and once in the denominator.  For an edge $\{i,j\}$ outside the forest, the forest path from $j$ to $i$ and the edge form a simple cycle whose alternating product for $A'$ is $A'^{\pm1}_{ij}$; so every non-zero entry of $A'$ is a root of unity.

\emph{Minors.}  We show by induction on $h$ that every non-zero $h\times h$ minor of $A'$ is a root of unity, the case $h=1$ being the last step.  Let $h\ge2$ and let $S$ be the submatrix of $A'$ on rows $R\subseteq B_0$ and columns $C'\subseteq E_0$, $|R|=|C'|=h$, with $\det S\ne0$.  Expanding along a row, there are $i\in R$, $j'\in C'$ with $\det S^i_{j'}\ne0$, where $S^i_{j'}$ deletes row $i$ and column $j'$; likewise, if $h\ge3$, there are $i'\in R\smallsetminus\{i\}$, $j\in C'\smallsetminus\{j'\}$ with $\det S^{ii'}_{jj'}\ne0$, and for $h=2$ we take the remaining row and column, with $\det S^{ii'}_{jj'}=1$ the empty minor.  Put $C=(B_0\smallsetminus R)\cup(C'\smallsetminus\{j,j'\})$ and $D=\{i,i',j,j'\}$.  By Laplace expansion along the identity columns, the maximal minors of $[\,\mathrm I\mid A'\,]$ on the six sets $C\cup\{x,y\}$, $\{x,y\}\subset D$, are, up to sign, $\det S^{ii'}_{jj'}$ (for $\{i,i'\}$), $\det S$ (for $\{j,j'\}$), $\det S^i_j$, $\det S^{i'}_{j'}$, $\det S^i_{j'}$ and $\det S^{i'}_j$, and the products on complementary pairs are $X=\det S\cdot\det S^{ii'}_{jj'}$, $Y=\det S^i_j\det S^{i'}_{j'}$ and $Z=\det S^i_{j'}\det S^{i'}_j$.  The columns of $C$ are independent, since $\det S^{ii'}_{jj'}\ne0$, so the three-term relation of Lemma~\ref{lem:sixchart}(a), which uses only this, gives $X=\pm Y\pm Z$.  Here $X\ne0$, and $\det S^{ii'}_{jj'}$ and the non-zero $(h-1)$-minors are roots of unity by induction.  If $Y=0$ or $Z=0$, then $\det S=\pm Z/\det S^{ii'}_{jj'}$ or $\pm Y/\det S^{ii'}_{jj'}$ is a root of unity.  Otherwise the six sets are active charts and form a six-chart set, so $X/Y$ is a root of unity, and so is $\det S=(X/Y)\,Y/\det S^{ii'}_{jj'}$.

\emph{Conclusion.}  Every maximal minor of $[\,\mathrm I\mid A'\,]$ is $\pm$ a square minor of $A'$, or $1$; so the non-zero ones are roots of unity, and so is every torus-invariant monomial of active charts.
\end{proof}

\begin{theorem}[The floor over a field with a product formula]\label{thm:pff}
Let $\mathscr S$ be a field with a product formula, with archimedean mass $A$, and let the lines and $m$ be as above.  For $\omega\in\Omega$ put
\[
D_\omega=\max_{c\in\cl(m)}\bigl[\ip{c-c^*}{x_\omega}-T_\omega\KL(c\|c^*)\bigr]\ \ge0 .
\]
\begin{enumerate}[label=(\arabic*)]
\item $\omega\mapsto D_\omega$ is integrable, and $\capa_{\mathscr S}(\ell;m)=\frac A2\beta(m)+\int_\Omega D_\omega\,d\nu$.
\item Suppose $A>0$.  Then $\int_\Omega D_\omega\,d\nu=0$ if and only if every torus-invariant monomial of active charts is a root of unity.
\item Let $p_{\min}=\min_{B\in\ch_m}c^*_B$ and $\gamma$ be as in Theorem~\ref{thm:second}.  If $\capa_{\mathscr S}(\ell;m)>\frac A2\beta(m)$, then
\[
\capa_{\mathscr S}(\ell;m)-\tfrac A2\beta(m)\ \ge\ 3A\,p_{\min}\,\gamma .
\]
For number fields, $A=1$, and equality holds in the cases of Theorem~\ref{thm:packing}(3); so the constant $3$ cannot be increased.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Proposition~\ref{prop:visB}(1), $H(c)-H(c^*)=-\KL(c\|c^*)$ for $c\in\cl(m)$, so by Lemma~\ref{lem:pffchart}, $\iota_\omega=\ip{c^*}{x_\omega}+T_\omega\beta(m)+D_\omega$; $D_\omega\ge0$ by $c=c^*$.  This shows that $D_\omega$ is measurable and integrable.  Integrating, $\int_\Omega\ip{c^*}{x_\omega}\,d\nu=\sum_Bc^*_B\int_\Omega\log|d_B|_\omega\,d\nu=0$ by~\eqref{eq:pff}, and $\int_\Omega T_\omega\,d\nu=A/2$.

(2) The local identity of Proposition~\ref{prop:visA}(1), whose proof is local, gives $D_\omega=\min_{a\in\mathbb R^M}\Dv_\omega(c^*,x_\omega+U^{\mathsf T}a)$, with $\rho=1/T_\omega$ if $T_\omega>0$; by the proof of Proposition~\ref{prop:visA}(3), $D_\omega=0$ if and only if $\ip k{x_\omega}=\log|d^k|_\omega$ vanishes for every $k$ in the lattice of torus-invariant exponents.  If every $d^k$ is a root of unity, every $D_\omega$ vanishes.  Conversely, if $\int D_\omega\,d\nu=0$, then $D_\omega=0$ for almost every $\omega$, and $\nu(\Omega_\infty)>0$ because $A>0$; so $D_{\omega_0}=0$ for some $\omega_0\in\Omega_\infty$.  Then $x_{\omega_0}$ lies in the span of the all-ones vector and the incidence vectors, and, as in the lower bound of Proposition~\ref{prop:sixtest}, for every six-chart set $Q$ the three numbers $|P_k|_{\omega_0}$ are equal.  As $(P_1,P_2,P_3)=P_2(1-\lambda_Q,1,\lambda_Q)$ and $\varepsilon_{\omega_0}>0$, $|\sigma_{\omega_0}\lambda_Q|=|1-\sigma_{\omega_0}\lambda_Q|=1$, so $\sigma_{\omega_0}\lambda_Q=e^{\pm i\pi/3}$ and $\sigma_{\omega_0}(\lambda_Q^2-\lambda_Q+1)=0$.  As $\sigma_{\omega_0}$ is injective, $\lambda_Q$ is a primitive sixth root of unity, and Lemma~\ref{lem:sixcomplete} applies.

(3) If $A=0$ there is nothing to prove.  Let $A>0$.  By (1) and (2) some torus-invariant monomial of active charts is not a root of unity, and by Lemma~\ref{lem:sixcomplete} there is a six-chart set $Q$ whose cross-ratio $\lambda=\lambda_Q\in K\smallsetminus\{0,1\}$ is not a primitive sixth root of unity.  Fix $\omega$ and $a\in\mathbb R^M$, and $y=x_\omega+U^{\mathsf T}a$.  The first step of the proof of Theorem~\ref{thm:packing}(1), with $p=c^*$ and $\theta_Q=p_{\min}$, which uses only the concavity of $q\mapsto\Dv_\infty(q,y)$ and the affinity of $q\mapsto\Dv_{\mathrm f}(q,y)$, gives $\Dv_\omega(c^*,y)\ge6p_{\min}\Dv^Q_\omega(u_Q,y|_Q)$.  By Proposition~\ref{prop:visA}(1) and the computation in the proof of Lemma~\ref{lem:sixchart}(b), the minimum over $a$ of the right side is $6p_{\min}$ times $T_\omega\log\bigl(\frac13\sum_k(|P_k|_\omega/|P_1P_2P_3|_\omega^{1/3})^{1/(2T_\omega)}\bigr)$ for $\omega\in\Omega_\infty$, which is $\frac{\varepsilon_\omega}2\mathsf g_1(\sigma_\omega\lambda)$ because $|\cdot|_\omega=|\sigma_\omega(\cdot)|^{\varepsilon_\omega}$, and $\frac12\log\max N_\omega(\lambda)$ otherwise, $N_\omega(\lambda)$ being the multiset of the numbers $1,|\lambda|_\omega,|1-\lambda|_\omega$ divided by $|\lambda(1-\lambda)|_\omega^{1/3}$.  By Lemma~\ref{lem:support}, $\mathsf g_1(\sigma_\omega\lambda)\ge\gamma+\kappa_\tau\log|\sigma_\omega\cJ(\lambda)|$; the proof of Lemma~\ref{lem:locterms}(c) uses only the ultrametric inequality, so $\log\max N_\omega(\lambda)=\frac16\log^+|\cJ(\lambda)|_\omega\ge\kappa_\tau\log|\cJ(\lambda)|_\omega$ for $\omega\notin\Omega_\infty$.  Since $\cJ(\lambda)\in K^\times$,
\[
\int_\Omega D_\omega\,d\nu\ \ge\ 3p_{\min}\Bigl[\int_{\Omega_\infty}\varepsilon_\omega\bigl(\gamma+\kappa_\tau\log|\sigma_\omega\cJ(\lambda)|\bigr)d\nu+\int_{\Omega\smallsetminus\Omega_\infty}\kappa_\tau\log|\cJ(\lambda)|_\omega\,d\nu\Bigr]=3p_{\min}A\gamma
\]
by~\eqref{eq:pff}.  For a number field $\capa_{\mathscr S}=\capa$, and Theorem~\ref{thm:packing}(3) gives the equality cases.
\end{proof}

\begin{remark}[The hypothesis $A>0$]\label{rem:pffA}
Without an archimedean place, (2) fails.  Let $K=\mathbb C(t)$, $\Omega=\mathbb P^1(\mathbb C)$ with the counting measure, and $|f|_\alpha=e^{-\operatorname{ord}_\alpha f}$; the product formula is the vanishing of the degree of a principal divisor, and $A=0$.  For the lines spanned by $(1,0),(0,1),(1,1),(1,-1)$ with the weights $\frac12$, all $d_B$ are non-zero constants, so $x_\alpha=0$ and $D_\alpha=0$ at every place, but the torus-invariant monomial $d_{12}d_{34}/(d_{13}d_{24})=2$ is not a root of unity.
\end{remark}

\subsection{Additive relations among marked monomials}

Let $f=(f_1,\dots,f_N)\in(K^\times)^N$, $u_1,\dots,u_N\in\mathbb Z^r$, let $\bar m$ lie in the relative interior of $\operatorname{conv}\{u_i\}$, let $p$ be the probability vector of maximal entropy among those with $\sum_ip_iu_i=\bar m$, which has all $p_i>0$ by the argument of Proposition~\ref{prop:visB}(1), and let $\rho>0$.  For $\omega\in\Omega$ put $x_\omega=(\log|f_i|_\omega)_i$, $T_\omega=\varepsilon_\omega/\rho$ if $\omega\in\Omega_\infty$ and $T_\omega=0$ otherwise, and
\[
\mathcal D_\omega=\inf_{a\in\mathbb R^r}\Dv_\omega\bigl(p,x_\omega+U^{\mathsf T}a\bigr),
\]
where $\Dv_\omega(p,y)=T_\omega\log\sum_ip_ie^{y_i/T_\omega}-\sum_ip_iy_i$ if $T_\omega>0$, $\Dv_\omega(p,y)=\max_iy_i-\sum_ip_iy_i$ if $T_\omega=0$, and $(U^{\mathsf T}a)_i=\ip{u_i}a$.  Then $0\le\mathcal D_\omega\le2\max_i|x_{\omega,i}|$, and $\mathcal D_\omega$ is measurable, being the infimum over $a\in\mathbb Q^r$ of measurable functions; so $\int\mathcal D_\omega\,d\nu$ is defined.  A \emph{triple} is $C=(M_1,M_2,M_3)$ with $M_j=c_jf^{b_j}$, $c_j\in K^\times$, $b_j\in\mathbb Z_{\ge0}^N$, such that $\sum_ib_{j,i}=l_C>0$ and $\sum_ib_{j,i}u_i$ do not depend on $j$, and $M_1+M_2=M_3$; put $q_C=(b_1+b_2+b_3)/(3l_C)$, a probability vector.  For $w\in K\smallsetminus\{0,1\}$ and $0<s\le\infty$ put
\[
\mathfrak h_s(w)=\int_{\Omega_\infty}\varepsilon_\omega\,\mathsf g_s(\sigma_\omega w)\,d\nu+\int_{\Omega\smallsetminus\Omega_\infty}\log\max N_\omega(w)\,d\nu\ \ge0 ;
\]
the integrands are measurable, being continuous functions of $\varepsilon_\omega$, $\log|w|_\omega$ and $\log|1-w|_\omega$, and $\mathfrak h_s(w)$ is finite, since $0\le\varepsilon_\omega\mathsf g_s(\sigma_\omega w)\le\log\max N_\omega(w)\le\frac43(|\log|w|_\omega|+|\log|1-w|_\omega|)$;
for a number field $\mathfrak h_s=G_s$.

\begin{theorem}[Additive triples]\label{thm:additive}
In this setting:
\begin{enumerate}[label=(\arabic*)]
\item If every triple $C$ in a finite family has coefficients with $|c_{C,j}|_\omega=1$ for every $\omega$, and $\lambda_C\ge0$ satisfy $\sum_C\lambda_Cq_C\le p$ coordinatewise, then
\[
\int_\Omega\mathcal D_\omega\,d\nu\ \ge\ \sum_C\frac{\lambda_C}{l_C}\,\mathfrak h_{\rho/l_C}\bigl(M_{C,1}/M_{C,3}\bigr).
\]
\item If $A>0$, $0<s\le\infty$, and $w\in K\smallsetminus\{0,1\}$ is not a primitive sixth root of unity, then $\mathfrak h_s(w)\ge A\gamma_s$, with $\gamma_s$ as in Theorem~\ref{thm:transition}.
\item Suppose $A>0$, that the coefficients of the triples of a finite family are roots of unity, and that the vectors $b_{C,1}-b_{C,3}$ and $b_{C,2}-b_{C,3}$ span the $\mathbb Q$-vector space $\mathcal K=\{k\in\mathbb Q^N:\sum_ik_i=0,\ \sum_ik_iu_i=0\}$.  Then $\int_\Omega\mathcal D_\omega\,d\nu=0$ if and only if $f^k$ is a root of unity for every $k\in\mathcal K\cap\mathbb Z^N$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Fix $\omega$ and $y=x_\omega+U^{\mathsf T}a$.  For $T_\omega>0$ the function $q\mapsto\Dv_\omega(q,y)$ is concave on probability vectors, and for $T_\omega=0$ it is affine for the maximum over all indices; it is non-negative.  As $\sum_C\lambda_Cq_C\le p$, $p=\sum_C\lambda_Cq_C+(1-\sum_C\lambda_C)p'$ with $p'$ a probability vector when $\sum_C\lambda_C<1$, so $\Dv_\omega(p,y)\ge\sum_C\lambda_C\Dv_\omega(q_C,y)$.  Fix a triple of degree $l$ and let $Y_j=\ip{b_j}y=\log|f^{b_j}|_\omega+\ip{\bar u}a$, with $\bar u=\sum_ib_{j,i}u_i$ the common total label.  Regarding $b_j$ as a list of $l$ indices with repetition, Jensen's inequality for the exponential within each list gives, for $T_\omega>0$, $\sum_iq_{C,i}e^{y_i/T_\omega}\ge\frac13\sum_je^{Y_j/(lT_\omega)}$, and $\sum_iq_{C,i}y_i=\frac1{3l}\sum_jY_j$; for $T_\omega=0$, $\max_iy_i\ge\max_jY_j/l$.  The term $\ip{\bar u}a$ is common to the three $Y_j$ and cancels, and $|c_j|_\omega=1$, so, with $\mathsf N_j=|M_j|_\omega/|M_1M_2M_3|_\omega^{1/3}$,
\[
\Dv_\omega(q_C,y)\ \ge\ \frac1l\cdot lT_\omega\log\Bigl(\frac13\sum_j\mathsf N_j^{1/(lT_\omega)}\Bigr)\quad(T_\omega>0),\qquad \Dv_\omega(q_C,y)\ge\frac1l\log\max_j\mathsf N_j\quad(T_\omega=0).
\]
Dividing $M_1,M_2,M_3$ by $M_3$ shows that $\{\mathsf N_j\}=N_\omega(w)$ for $w=M_1/M_3$, as $M_2/M_3=1-w$.  For $\omega\in\Omega_\infty$, $lT_\omega=l\varepsilon_\omega/\rho$ and $\mathsf N_j=\mathsf N_j'^{\,\varepsilon_\omega}$ with $\{\mathsf N'_j\}=N(\sigma_\omega w)$, so the first bound is $\frac{\varepsilon_\omega}l\mathsf g_{\rho/l}(\sigma_\omega w)$.  Taking the infimum over $a$ and integrating gives~(1).

(2) The proofs of Theorem~\ref{thm:transition}(2) give, for every $\mu\in\mathbb C\smallsetminus\{0,1\}$ with $\cJ(\mu)\ne0$, an inequality $\mathsf g_s(\mu)\ge\gamma_s+\kappa\log|\cJ(\mu)|$ with $0<\kappa<\frac16$ if $s\notin(6,8)$ or $3.25\le s/2<4$, and $\mathsf g_s(\mu)\ge\gamma_s+\varrho L(\cJ(\mu))$ with $0<\varrho<1.001$ if $3<s/2\le3.25$, together with the corresponding non-negative finite-place bounds $\frac16\log^+|x|_\omega-\kappa\log|x|_\omega$ and $\frac16\log^+|x|_\omega-\varrho L_\omega(x)$ for every non-archimedean absolute value.  Let $\omega\in\Omega_\infty$; then $\varepsilon_\omega\log|\sigma_\omega x|=\log|x|_\omega$ and $\varepsilon_\omega L(\sigma_\omega x)=L_\omega(x)$.  If $\cJ(w)$ is a root of none of $X,P_1,\dots,P_4$, integrating these inequalities and using~\eqref{eq:pff} for $\cJ(w)$ and the $P_j(\cJ(w))$ gives $\mathfrak h_s(w)\ge A\gamma_s$.  If $\cJ(w)$ is a root of one of $P_1,\dots,P_4$, it is a root of unity; then $|\sigma_\omega\cJ(w)|=1$, so the parameter $t$ of $\sigma_\omega w$ is $0$, and $\mathsf g_s(\sigma_\omega w)\ge\min_uU_{s/2}(0,u)=\gamma_s$ by Lemma~\ref{lem:angular} and the proofs for the outer ranges; the finite terms are non-negative, so again $\mathfrak h_s(w)\ge A\gamma_s$.

(3) If every $f^k$, $k\in\mathcal K\cap\mathbb Z^N$, is a root of unity, then $\ip k{x_\omega}=0$ for all such $k$ and every $\omega$; the real orthogonal complement of the span of the all-ones vector and the vectors $(u_{i,j})_i$ is spanned by $\mathcal K\cap\mathbb Z^N$, as in the proof of Proposition~\ref{prop:visA}(3), so some $x_\omega+U^{\mathsf T}a$ is constant and $\mathcal D_\omega=0$.  Conversely let $\int\mathcal D_\omega\,d\nu=0$, and let $C$ be a triple of the family.  As all $p_i>0$, $\lambda_C=\min_ip_i/\max_iq_{C,i}>0$ is admissible in~(1) for the family $\{C\}$, so $\mathfrak h_{\rho/l_C}(w)=0$ for $w=M_{C,1}/M_{C,3}$.  By~(2), $w$ is a primitive sixth root of unity, and so is $1-w=M_{C,2}/M_{C,3}$.  Hence $f^{b_{C,1}-b_{C,3}}=w\,c_{C,3}/c_{C,1}$ and $f^{b_{C,2}-b_{C,3}}=(1-w)\,c_{C,3}/c_{C,2}$ are roots of unity.  If $k\in\mathcal K\cap\mathbb Z^N$, some multiple $nk$, $n\ge1$, is an integral combination of these differences, so $f^{nk}$, and hence $f^k$, is a root of unity.
\end{proof}

For the six-chart sets of Theorem~\ref{thm:pff}, the three matching products are a triple with coefficients $\pm1$, of degree $2$ in the chart volumes, and $q_C$ is uniform on the six charts; so the proof of Theorem~\ref{thm:pff}(3) is the case $s=1$ of~(1) and~(2) with $\lambda_C=6p_{\min}$.

\begin{remark}[Coefficients of absolute value one]\label{rem:additivecounter}
In (3) the hypothesis that the coefficients be roots of unity cannot be weakened to $|c_{C,j}|_\omega=1$ for every $\omega$, which suffices for (1).  Let $F$ be $\mathbb Q$ or $\mathbb Q(\zeta)$, $\zeta=e^{i\pi/3}$, embedded in $\mathbb C$, and let $K=F(t)$ with the following places: for each prime $\mathfrak p$ of $F$, the Gauss norm $|\sum_ja_jt^j|_{\mathfrak p}=\max_j|a_j|_{\mathfrak p}$, with the absolute value and the weight $n_{\mathfrak p}$ of the Conventions; for each irreducible $P\in\mathcal O_F[t]$, one in each class of associates, with coefficients without common prime factor and with Mahler measure $\mathrm M(P)>1$, the absolute value $e^{-\operatorname{ord}_P}$ with weight $\log\mathrm M(P)$, where $\log\mathrm M(P)=\frac1{2\pi}\int_0^{2\pi}\log|P(e^{i\theta})|\,d\theta$; and for each $\theta\in[0,2\pi)$ with $e^{i\theta}$ transcendental, $|f|_\theta=|f(e^{i\theta})|$, with the measure $d\theta/2\pi$.  The ring $\mathcal O_F$ is a principal ideal domain, so every $f\in K^\times$ is $c\prod_PP^{e_P}$ with $c\in F^\times$; by Gauss's lemma the Gauss norms of the $P$ are $1$, and by Jensen's formula $\frac1{2\pi}\int\log|P(e^{i\theta})|\,d\theta=\log\mathrm M(P)$; so~\eqref{eq:pff} follows from the product formula of $F$, whose only archimedean place is the given embedding with weight $1$.  The places with $\mathrm M(P)=1$ would have weight $0$, and are omitted.  For $F=\mathbb Q$ this is the field with a product formula attached by Burgos Gil, Philippon and Sombra to $\mathbb P^1_{\mathbb Z}$ with its canonical metric~\cite[\S1]{BPSFG} (see also~\cite[\S3.2.5]{ChenMoriwaki}, a special case of their~\S3.2.6, and the explicit description of Hajli~\cite[\S4.2]{Hajli}).  Here $A=1$, and $|t|_\omega=|\zeta|_\omega=1$ at every place.  Take $F=\mathbb Q(\zeta)$, $N=2$, $f=(1,t)$, $u_1=u_2=0$, $p=(\frac12,\frac12)$, and the triple $M_1=f_2=t$, $M_2=(-\zeta t)f_1$, $M_3=(\zeta^{-1}t)f_1$: as $1-\zeta=\zeta^{-1}$, $M_1+M_2=M_3$, the coefficients have absolute value $1$ at every place, and $b_1-b_3=(-1,1)$ spans $\mathcal K$.  Since $x_\omega=0$ at every place, $\int\mathcal D_\omega\,d\nu=0$, but $f_2/f_1=t$ has infinite order.
\end{remark}

\begin{remark}[Invariant ratios of a reductive group]\label{rem:literaltorsion}
On the field $K=\mathbb Q(t)$ of Remark~\ref{rem:additivecounter} ($F=\mathbb Q$), let $\mathrm{SL}_2$ act on $V=M_2\oplus M_2$ by $g(X,Y)=(gX,gY)$, with the Hermitian norm $\|(X,Y)\|^2=\sum|X_{jk}|^2+\sum|Y_{jk}|^2$ at the places $\theta$ and the maximum of the absolute values of the entries elsewhere, and let $v_a=(\mathrm I,a\mathrm I)$.  The orbits $\mathrm{SL}_2v_a=\{(X,aX):\det X=1\}$ are closed and the stabilizers of the $v_a$ are trivial, and the invariant $\det(Xe_1,Ye_2)/\det X$ takes the value $a$ on $v_a$.  Since $|t|_\omega=1$ at every place, $\|gv_t\|_\omega=\|gv_1\|_\omega$ for every place $\omega$ and every $g$ in $\mathrm{SL}_2$ of $\mathbb C$ at the places $\theta$, and of an algebraically closed complete extension of $(K,|\cdot|_\omega)$ at the others: the two sides are $(1+|a|^2)^{1/2}$, respectively $\max(1,|a|_\omega)$, times the norm of $g$, at $a=1$ and $a=t$.  So no criterion that depends on the vector only through the functions $g\mapsto\|gv\|_\omega$ can say that the invariant ratios are roots of unity: $1$ is one and $t$ is not.  This concerns $\mathrm{SL}_2$ without the torus of column scalings.  For line configurations that torus is part of the problem: the columns $e_1,e_2,ae_1,ae_2$ of $v_a$ have the torus-invariant monomial $d_{12}d_{34}/(d_{14}d_{23})=-1$ for every $a$, a root of unity, in agreement with Theorem~\ref{thm:pff}(2).
\end{remark}

\section{A degree bound below an auxiliary minimum}
\label{sec:degree}

Let $g:\mathbb C\to\mathbb R$ be continuous with $g(\bar z)=g(z)$ and $g(z)=\log|z|+c_g+o(1)$ as $|z|\to\infty$, for a constant $c_g$.  For $r>0$ let $\omega_g(r)=\sup\{|g(z)-g(z')|:|z-z'|\le r\}$; it is finite and tends to $0$ with $r$, since $g$ is uniformly continuous on compact sets and $g(z)-\log|z|$ converges at infinity while $\log|z|$ is uniformly continuous on $|z|\ge1$.  For a primitive irreducible polynomial $P\in\mathbb Z[X]$ with leading coefficient $a_P>0$, degree $d_P$ and roots $\alpha$, put
\[
h_g(P)=\frac1{d_P}\Bigl(\log a_P+\sum_{P(\alpha)=0}g(\alpha)\Bigr),
\]
and let $h_g(\alpha)=h_g(P)$ for every root $\alpha$ of $P$.  Put
\begin{equation}\label{eq:Eg}
E_g=\sup\Bigl\{\inf_{z\in\mathbb C}\Bigl(g(z)-\frac1m\log|R(z)|\Bigr):\ m\ge1,\ 0\ne R\in\mathbb Z[X],\ \deg R\le m\Bigr\}.
\end{equation}
For $0<s\le\infty$, the function $\mathsf g_s(z)+\frac13\log|z(1-z)|$, that is $\frac1s\log\frac{1+|z|^s+|1-z|^s}3$ for $s<\infty$ and $\log\max(1,|z|,|1-z|)$ for $s=\infty$, satisfies these hypotheses, and for an algebraic number $\lambda\ne0,1$ with minimal polynomial $P$, made primitive with positive leading coefficient, $h_g(P)=G_s(\lambda)$: removing the centring $-\frac13\log|\lambda(1-\lambda)|_v$ at every place, which sums to $0$ by the product formula, leaves $\frac1{d_P}\sum_\alpha g(\alpha)$ at the infinite places and $\sum_{v\nmid\infty}n_v\log\max(1,|\lambda|_v)=\frac1{d_P}\log a_P$ at the finite places, by Gauss's lemma.  In particular $\hat h_4(\lambda)=\log\frac32+h_g(P)$ for $s=1$.

\begin{theorem}[Simultaneous degree bound]\label{thm:degree}
Let $g$ be as above, and let $\mathcal P$ be a finite set of distinct primitive irreducible polynomials $P\in\mathbb Z[X]$ with positive leading coefficients, of total degree $N=\sum_{P\in\mathcal P}d_P$.  For $0<r\le1$,
\[
\sum_{P\in\mathcal P}d_P\bigl(E_g-h_g(P)\bigr)\ \le\ N\omega_g(r)+\log\frac1r .
\]
In particular $E_g<\infty$.
\end{theorem}

\begin{proof}
Fix $m$ and $R$ in~\eqref{eq:Eg} with $b=\inf_z(g(z)-\frac1m\log|R(z)|)>-\infty$, and write $R=c\prod_QQ^{e_Q}$ with $c\in\mathbb Z\smallsetminus\{0\}$ and distinct primitive irreducible $Q$ with positive leading coefficients.  We use Jensen's formula in the form $\frac1{2\pi}\int_0^{2\pi}\log|\alpha+re^{i\vartheta}-\beta|\,d\vartheta=\log\max(r,|\alpha-\beta|)$, and write $\operatorname{av}F(\alpha)=\frac1{2\pi}\int_0^{2\pi}F(\alpha+re^{i\vartheta})\,d\vartheta$.  Let $P\in\mathcal P$.  For $Q\ne P$, $\sum_{P(\alpha)=0}\operatorname{av}\log|Q|(\alpha)\ge\sum_{P(\alpha)=0}\log|Q(\alpha)|=\log|\operatorname{Res}(P,Q)|-\deg Q\log a_P\ge-\deg Q\log a_P$, as the resultant is a non-zero integer.  For $Q=P$, the roots of $P$ are simple and $r\le1$, so $\operatorname{av}\log|P|(\alpha)=\log a_P+\sum_{P(\beta)=0}\log\max(r,|\alpha-\beta|)\ge\log r+\log|P'(\alpha)|$, and $\prod_{P(\alpha)=0}P'(\alpha)=\pm a_P^{2-d_P}\operatorname{disc}(P)$, with $\operatorname{disc}(P)$ a non-zero integer (equal to $1$ if $d_P=1$); so $\sum_{P(\alpha)=0}\operatorname{av}\log|P|(\alpha)\ge d_P\log r-(d_P-2)\log a_P$.  With $e_P$ the exponent of $P$ in $R$ (possibly $0$), $\log|c|\ge0$, $a_P\ge1$ and $\deg R\le m$,
\[
\begin{aligned}
\sum_{P(\alpha)=0}\operatorname{av}\log|R|(\alpha)\ &\ge\ -(\deg R-e_Pd_P)\log a_P-e_P(d_P-2)\log a_P+e_Pd_P\log r\\
&\ge\ -m\log a_P+e_Pd_P\log r .
\end{aligned}
\]
Since the $P\in\mathcal P$ are distinct, $\sum_Pe_Pd_P\le\deg R\le m$, and $\log r\le0$; so the sum over all roots of all $P\in\mathcal P$ is at least $-m\sum_P\log a_P+m\log r$.  On the other hand $\operatorname{av}g(\alpha)\le g(\alpha)+\omega_g(r)$, and averaging $b\le g-\frac1m\log|R|$ over the circles gives
\[
Nb\ \le\ \sum_P\Bigl(\sum_{P(\alpha)=0}g(\alpha)\Bigr)+N\omega_g(r)+\sum_P\log a_P+\log\frac1r=\sum_Pd_Ph_g(P)+N\omega_g(r)+\log\frac1r .
\]
Taking the supremum over $(m,R)$ gives the inequality.  For $\mathcal P=\{X\}$ and $r=1$ it gives $E_g\le g(0)+\omega_g(1)$.
\end{proof}

\begin{corollary}\label{cor:degree}
(1) For every $\delta>0$ the algebraic numbers $\alpha$ with $h_g(\alpha)\le E_g-\delta$ are finite in number, and the sum of the degrees of their minimal polynomials is at most $\log(1/r)/(\delta-\omega_g(r))$ for every $0<r\le1$ with $\omega_g(r)<\delta$; in particular the essential minimum $\inf\{T:\{\alpha:h_g(\alpha)\le T\}\text{ is infinite}\}$ of $h_g$ is at least $E_g$.

(2) Let $0<s\le\infty$, $g$ the function above for $G_s$, $E_s=E_g$, $\beta=\min(1,s)$.  For every finite set $\mathcal S$ of algebraic numbers $\lambda\ne0,1$ with pairwise distinct minimal polynomials of total degree $N$,
\[
\sum_{\lambda\in\mathcal S}[\mathbb Q(\lambda):\mathbb Q]\,\bigl(E_s-G_s(\lambda)\bigr)\ \le\ \frac{1+\log(2N)}\beta ,
\]
and the minimal polynomials of all $\lambda$ with $G_s(\lambda)\le E_s-\delta$ have total degree $N$ with $\beta\delta N\le1+\log(2N)$.
\end{corollary}

\begin{proof}
(1) Theorem~\ref{thm:degree}, applied to any finite set of minimal polynomials of such $\alpha$, gives $\delta N\le N\omega_g(r)+\log(1/r)$ for its total degree $N$.  As $\omega_g(r)\to0$, there are finitely many such polynomials, each with finitely many roots.

(2) For $1\le s\le\infty$, $g(z)$ is the logarithm of the $\ell^s$-norm of $(1,|z|,|1-z|)$ minus a constant; this norm is at least $1$, and it changes by at most $\|(0,|z|-|z'|,|1-z|-|1-z'|)\|_s\le2|z-z'|$, so $\omega_g(r)\le2r$.  For $0<s<1$, $|x^s-y^s|\le|x-y|^s$ for $x,y\ge0$ and $1+|z|^s+|1-z|^s\ge1$ give $\omega_g(r)\le\frac2sr^s$.  In both cases $\omega_g(r)\le Cr^\beta$ with $C\beta=2$.  With $r=(2N)^{-1/\beta}\le1$, $N\omega_g(r)\le1/\beta$ and $\log(1/r)=\beta^{-1}\log(2N)$.
\end{proof}

\begin{remark}[The essential minimum]\label{rem:BMQS}
Burgos Gil, Menares, Qu and Sombra prove a duality formula for the essential minimum of the heights of the form $h_g$~\cite[Thm.~6.5 and Prop.~6.9]{BMQS}, which identifies it with $E_g$; with this identification Theorem~\ref{thm:degree} bounds the total degree-weighted distance of distinct algebraic numbers below the essential minimum by $O(\log N)$, and by~\cite[Cor.~6.7]{BMQS} the values of $h_g$, already on the algebraic integers, are dense above it, so that the set of limit points of the values of $G_s$ is $[E_s,\infty)$.  We do not use these statements elsewhere.  For the stable Faltings height of elliptic curves, Burgos Gil, Menares and Rivera-Letelier proved that at least two values lie below the essential minimum and computed the essential minimum to five decimal places~\cite{BMRL}.
\end{remark}

\section{The temperature threshold for real points, and a rigidity theorem}
\label{sec:rigidity}

\begin{proposition}[Real configurations below the threshold]\label{prop:realLorentz}
Let $v$ be an infinite place, $0<T<\frac12$, $k\ge4$, and let $z_1,\dots,z_k$ be pairwise independent vectors of $\mathbb R^2\subseteq K_v^2$.  Then the chart polynomial $Q_T$ of Proposition~\ref{prop:temp} has at least two positive eigenvalues.
\end{proposition}

So the second assertion of Proposition~\ref{prop:temp}(b), which gives one such configuration, holds for every configuration of $k\ge4$ distinct points of $\mathbb P^1(\mathbb R)$.

\begin{proof}
By Cauchy interlacing it suffices to treat $k=4$, as in the proof of Proposition~\ref{prop:temp}(b).  Write $z_i=r_i(\cos\phi_i,\sin\phi_i)$ with $r_i\ne0$ and, after renumbering, $0\le\phi_1<\phi_2<\phi_3<\phi_4<\pi$; the $\phi_i$ are distinct modulo $\pi$ since the $z_i$ are pairwise independent.  Then $|d_{ij}|=|r_ir_j|\sin(\phi_j-\phi_i)$ for $i<j$, and the Pl\"ucker relation $d_{12}d_{34}-d_{13}d_{24}+d_{14}d_{23}=0$, in which the products $d_{12}d_{34}$, $d_{13}d_{24}$, $d_{14}d_{23}$ all have the sign of $r_1r_2r_3r_4$, the sines being positive, gives $B=A+C$ for $A=|d_{12}d_{34}|$, $B=|d_{13}d_{24}|$, $C=|d_{14}d_{23}|$, all positive.  Let $\alpha=1/T>2$ and $a=A^{\alpha/2}$, $b=B^{\alpha/2}$, $c=C^{\alpha/2}$.  By the formula in the proof of Proposition~\ref{prop:temp}(b),
\[
\det\mathsf N^{(T)}=a^4+b^4+c^4-2a^2b^2-2b^2c^2-2c^2a^2=(b-a-c)(b+a+c)(b-a+c)(b+a-c).
\]
Since $\alpha/2>1$, the function $x\mapsto x^{\alpha/2}$ is strictly superadditive on $(0,\infty)$, so $b=(A+C)^{\alpha/2}>a+c$, and all four factors are positive.  As in the proof of Proposition~\ref{prop:temp}(b), a symmetric $4\times4$ matrix of trace $0$ and positive determinant has exactly two positive eigenvalues.
\end{proof}

For four labels, a symmetric matrix with zero diagonal and positive off-diagonal entries has at most one positive eigenvalue exactly when the square roots of the three products of opposite entries satisfy the triangle inequalities; in the language of Baker, Huh, Kummer and Lorscheid, the Lorentzian polynomials with support $U_{2,4}$ are the weak $\mathbb T_2$-representations of $U_{2,4}$~\cite[Prop.~3.3]{BHKL}.  Ptolemy's theorem shows that a real configuration is a $\mathbb T_1$-representation with equality in every quartet, so its $1/T$-th powers violate the $\mathbb T_2$-inequalities when $T<\frac12$.  The hypothesis that the points be real cannot be dropped: four points of $\mathbb P^1(\mathbb C)$ whose vectors $n(u_i)$ of~\S\ref{subsec:Einf} are the vertices of a regular tetrahedron have equal chordal distances $\delta_{ij}$, so $(\delta_{ij}^{1/T})$ is a positive multiple of $J-\mathrm I$, with $J$ the all-ones matrix, which has exactly one positive eigenvalue for every $T>0$.

\subsection{Weights from successive distances}

Let $F$ be $\mathbb R$ or $\mathbb C$ with a Euclidean or Hermitian norm on $F^q$, or a non-archimedean local field with the maximum norm on $F^q$, and $q\ge2$.  For an ordered basis $Z=(v_1,\dots,v_q)$ of $F^q$ let $l_i(Z)$ be the square of the distance of $v_i$ to the span of $v_1,\dots,v_{i-1}$.  Let $g\ge0$ be a measurable function on $[0,\infty)^q$, integrable on bounded boxes, such that $\int_{\{\sum_iy_i/l_i<1\}}g\,dy>0$ for every $l\in(0,\infty)^q$, and put
\[
W(Z)=\int_{\{y\in[0,\infty)^q:\ \sum_iy_i/l_i(Z)<1\}}g(y)\,dy
\]
for an ordered basis $Z$, and $W(Z)=0$ for an ordered list of $q$ dependent vectors.  For an ordered list $\mathbf z=(z_1,\dots,z_M)$ of vectors of $F^q$ put
\[
P_{g,\mathbf z}(u)=\sum_{E\subseteq\{1,\dots,M\},\ |E|=q}W(\mathbf z_E)\prod_{i\in E}u_i,
\]
with $\mathbf z_E$ the subfamily on $E$ in the order of the list.  A homogeneous multiaffine polynomial of degree $q$ with non-negative coefficients whose support is the set of bases of a matroid is \emph{Lorentzian} if and only if each of its quadratic partial derivatives $\partial^\alpha P$, $\alpha$ a $(q-2)$-subset of the variables, has at most one positive eigenvalue~\cite[Thm.~2.25 and the paragraph after it]{BrandenHuh}.  The support of $P_{g,\mathbf z}$ is the set of bases of the matroid of $\mathbf z$ when $\mathbf z$ spans $F^q$; otherwise $P_{g,\mathbf z}=0$, which we count as Lorentzian.  For a symmetric $4\times4$ matrix $\mathsf N\ge0$ with zero diagonal let $\mathsf a,\mathsf b,\mathsf c$ be the square roots of the three products of opposite entries, $\mathsf N_{12}\mathsf N_{34}$, $\mathsf N_{13}\mathsf N_{24}$, $\mathsf N_{14}\mathsf N_{23}$, and $\theta(\mathsf N)=(2\max(\mathsf a,\mathsf b,\mathsf c)-\mathsf a-\mathsf b-\mathsf c)_+/(\mathsf a+\mathsf b+\mathsf c)$ ($0$ if $\mathsf a+\mathsf b+\mathsf c=0$).

\begin{theorem}[Rigidity of successive-distance weights]\label{thm:rigidity}
In this setting the following are equivalent:
\begin{enumerate}[label=(\arabic*)]
\item for every ordered list $\mathbf z$ of $q+2$ vectors of $F^q$ and every $(q-2)$-subset $\alpha$ of its labels, the quadratic form $\partial^\alpha P_{g,\mathbf z}$ in the four remaining variables has at most one positive eigenvalue;
\item there are $c>0$ and $\beta>0$ with $W(Z)=c|\det Z|^\beta$ for every ordered basis $Z$, and $\beta\le2$ if $F$ is $\mathbb R$ or $\mathbb C$;
\item $P_{g,\mathbf z}$ is Lorentzian for every ordered list $\mathbf z$.
\end{enumerate}
Moreover:
\begin{enumerate}[label=(\arabic*),resume]
\item If $F$ is $\mathbb R$ or $\mathbb C$, then (2) holds if and only if $g(y)=c'\prod_iy_i^{\beta/2-1}$ for almost every $y$, for some $c'>0$ and $0<\beta\le2$.
\item Let $0\le\Theta<1$ and suppose that $\theta(\partial^\alpha P_{g,\mathbf z})\le\Theta$ for every list $\mathbf z$ of $q+2$ vectors and every $(q-2)$-subset $\alpha$.  Put $\mathsf D=4\operatorname{artanh}\Theta$ and $\mathsf E_q=\binom q2+3(q-1)+7$.  Then there is $\beta>0$ with
\[
\bigl|\log W(Z)-\log W(\mathrm I)-\beta\log|\det Z|\bigr|\ \le\ \mathsf E_q\mathsf D
\]
for every ordered basis $Z$, and if $F$ is $\mathbb R$ or $\mathbb C$, $(\beta-2)\log2\le(4\mathsf E_q+1)\mathsf D$.
\end{enumerate}
\end{theorem}

For $\Theta=0$, (5) is the implication from (1) to (2).

\begin{proof}
\emph{Four labels.}  Let $\mathsf N$ be as above.  If its entries are positive, a positive diagonal congruence makes opposite entries equal (solve three linear equations for the logarithms of the four diagonal factors), with the values $\mathsf a,\mathsf b,\mathsf c$; the resulting matrix has the eigenvectors $(1,1,1,1)$, $(1,1,-1,-1)$, $(1,-1,1,-1)$, $(1,-1,-1,1)$, with eigenvalues $\mathsf a+\mathsf b+\mathsf c$, $\mathsf a-\mathsf b-\mathsf c$, $-\mathsf a+\mathsf b-\mathsf c$, $-\mathsf a-\mathsf b+\mathsf c$, so by Sylvester's law of inertia $\mathsf N$ has at most one positive eigenvalue if and only if $\theta(\mathsf N)=0$.  If the two entries in one pair of opposite positions vanish and the other four entries are positive, say $\mathsf N_{13}=\mathsf N_{24}=0$, then $\mathsf N$ is the matrix of a bipartite graph, with eigenvalues $\pm\sigma_1,\pm\sigma_2$ for the singular values $\sigma_1\ge\sigma_2$ of $\bigl(\begin{smallmatrix}\mathsf N_{12}&\mathsf N_{14}\\ \mathsf N_{32}&\mathsf N_{34}\end{smallmatrix}\bigr)$; it has at most one positive eigenvalue if and only if this matrix is singular, that is, if and only if $\mathsf a=\mathsf c$, that is, $\theta(\mathsf N)=0$.  In this case $\mathsf b=0$, $\theta(\mathsf N)=|\mathsf a-\mathsf c|/(\mathsf a+\mathsf c)$, and $\theta(\mathsf N)\le\Theta$ if and only if the two non-zero products of opposite entries have a ratio in $[e^{-\mathsf D},e^{\mathsf D}]$, as $(1+\Theta)/(1-\Theta)=e^{\mathsf D/2}$; the same holds for the other pairs of opposite positions.  For every $\mathsf N$, the formula for $\det\mathsf N$ in the proof of Proposition~\ref{prop:temp}(b) reads $\det\mathsf N=-(\mathsf a+\mathsf b+\mathsf c)(-\mathsf a+\mathsf b+\mathsf c)(\mathsf a-\mathsf b+\mathsf c)(\mathsf a+\mathsf b-\mathsf c)$; if $\theta(\mathsf N)>0$ exactly one factor is negative, so $\det\mathsf N>0$, and $\mathsf N$, being non-zero with trace $0$, has two positive eigenvalues.  So a residual matrix with at most one positive eigenvalue has $\theta=0$.

\emph{(5).}  Assume the hypothesis of (5), which holds with $\Theta=0$ under (1), by the preceding paragraph.  Let $L=\log W$ on ordered bases.  The numbers $l_i(Z)$, and hence $W(Z)$, do not change when $Z$ is multiplied on the right by an upper unitriangular matrix, or when a column is multiplied by a scalar of absolute value $1$.  The map $Z\mapsto l(Z)$ is continuous on ordered bases, and $W$ is a continuous function of $l\in(0,\infty)^q$, by dominated convergence; and if $l_1\to0$ with the other $l_i$ bounded, $W\to0$, since the region lies in $\{y_1<l_1\}$ and $g$ is integrable on bounded boxes.

\emph{Adjacent interchanges.}  Let $Z=(v_1,\dots,v_q)$ and let $Z'$ be obtained by interchanging $v_i$ and $v_{i+1}$.  In the list $(v_1,\dots,v_{i-1},v_i,v_{i+1},v_i,v_{i+1},v_{i+2},\dots,v_q)$, with $\alpha$ the labels other than the four middle ones, the residual matrix has $\mathsf N_{13}=\mathsf N_{24}=0$, $\mathsf N_{12}=\mathsf N_{34}=\mathsf N_{14}=W(Z)$ and $\mathsf N_{23}=W(Z')$; so $|L(Z')-L(Z)|\le\mathsf D$.  Since a permutation is a product of at most $\binom q2$ adjacent transpositions, permuting the columns changes $L$ by at most $\binom q2\mathsf D$.

\emph{Rectangles.}  For $i<j$ and scalars $a,b\ne0$, the list obtained from $Z$ by replacing $v_i$ by $v_i,av_i$ and $v_j$ by $v_j,bv_j$, with $\alpha$ the other labels, has residual matrix with $\mathsf N_{12}=\mathsf N_{34}=0$ and the products $W(Z)W(Z_{a,b})$ and $W(Z_{a,1})W(Z_{1,b})$ of opposite entries, where $Z_{a,b}$ has $av_i$ and $bv_j$ in place of $v_i$ and $v_j$; so $|L(Z)+L(Z_{a,b})-L(Z_{a,1})-L(Z_{1,b})|\le\mathsf D$.

\emph{Scales.}  In the positions $i,i+1$, $\bigl(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}1&0\\-1/a&1\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\bigr)=\bigl(\begin{smallmatrix}0&a\\-1/a&0\end{smallmatrix}\bigr)$, and right multiplication by it followed by the interchange of the two columns gives the columns $av_i,-v_{i+1}/a$.  A lower unitriangular factor is an interchange, an upper unitriangular factor and an interchange.  So multiplying $v_i$ by $a$ and $v_{i+1}$ by $1/a$ changes $L$ by at most $3\mathsf D$, and multiplying the columns by $s_1,\dots,s_q$ changes $L$ by at most $3(q-1)\mathsf D$ from the value with $s_1\cdots s_q,1,\dots,1$.  For $x$ in the group $\Gamma=\log|F^\times|$ put $f(x)=L(\operatorname{diag}(a,1,\dots,1))-L(\mathrm I)$ with $\log|a|=x$, which does not depend on the choice of $a$.  The rectangle test at the positions $1,2$ and two such scale moves give $|f(x+y)-f(x)-f(y)|\le7\mathsf D$.  Then $\varphi(x)=\lim_n2^{-n}f(2^nx)$ exists, is additive and satisfies $|f-\varphi|\le7\mathsf D$, since $|2^{-n-1}f(2^{n+1}x)-2^{-n}f(2^nx)|\le2^{-n-1}7\mathsf D$.  If $F$ is $\mathbb R$ or $\mathbb C$, $\Gamma=\mathbb R$ and $f$ is continuous, so $\varphi$ is bounded on $[-1,1]$, hence linear; if $F$ is non-archimedean, $\Gamma$ is cyclic and $\varphi$ is linear.  So $\varphi(x)=\beta x$.  As $x\to-\infty$ in $\Gamma$, $W(\operatorname{diag}(a,1,\dots,1))\to0$, so $f(x)\to-\infty$ and $\beta>0$.

\emph{All bases.}  Let $Z$ be an ordered basis.  Eliminating as follows, $Z=U_1MU_2$ with $U_1,U_2$ upper unitriangular and $M$ a permutation matrix times a diagonal matrix: let $r$ be the last row in which the first column of $Z$ is non-zero; subtract multiples of row $r$ from the rows above it (left multiplication by an upper unitriangular matrix) and multiples of the first column from the later columns (right multiplication by one) to make the first column and row $r$ vanish outside their common entry, and continue with the other rows and columns, whose operations remain upper unitriangular in the original indexing.  Then $L(Z)=L(U_1M)$; writing $M=\Pi D$ with $\Pi$ a permutation matrix and $D$ diagonal, $U_1M=U_1D'\Pi$ with $D'=\Pi D\Pi^{-1}$, so $|L(U_1M)-L(U_1D')|\le\binom q2\mathsf D$; and $U_1D'=D'U'$ with $U'$ upper unitriangular, so $L(U_1D')=L(D')$.  Finally $|L(D')-L(\operatorname{diag}(\det D',1,\dots,1))|\le3(q-1)\mathsf D$ and $|L(\operatorname{diag}(\det D',1,\dots,1))-L(\mathrm I)-\beta\log|\det D'||\le7\mathsf D$, and $|\det D'|=|\det Z|$.  This is the first inequality of (5).

\emph{The exponent at infinity.}  Let $F$ be $\mathbb R$ or $\mathbb C$ and take the list $e_3,\dots,e_q,e_1,e_2,e_1+e_2,e_1-e_2$, with $\alpha=\{e_3,\dots,e_q\}$.  The absolute values of the determinants of the six bases are $1$ for the pairs other than $\{e_1,e_2\}$ and $\{e_1+e_2,e_1-e_2\}$, and $1$ and $2$ for these two.  By the first inequality, $\mathsf a\ge W(\mathrm I)2^{\beta/2}e^{-\mathsf E_q\mathsf D}$ for the pair of opposite entries $\{e_1,e_2\},\{e_1+e_2,e_1-e_2\}$, and the two other values are at most $W(\mathrm I)e^{\mathsf E_q\mathsf D}$.  As $\theta\le\Theta$ means $\mathsf a\le e^{\mathsf D/2}(\mathsf b+\mathsf c)$ when $\mathsf a$ is the largest of $\mathsf a,\mathsf b,\mathsf c$, and this holds trivially otherwise, $2^{\beta/2}e^{-\mathsf E_q\mathsf D}\le2e^{\mathsf D/2}e^{\mathsf E_q\mathsf D}$, which is the second inequality of (5).

\emph{(1)$\Rightarrow$(2).}  By (5) with $\Theta=0$, $W(Z)=W(\mathrm I)|\det Z|^\beta$ and, at infinity, $\beta\le2$.

\emph{(2)$\Rightarrow$(3).}  Let $\mathbf z$ be an ordered list, $\alpha$ a $(q-2)$-subset of its labels with $\mathbf z_\alpha$ independent (otherwise $\partial^\alpha P_{g,\mathbf z}=0$), and $\pi$ the projection of $F^q$ onto $F^q/\operatorname{span}(\mathbf z_\alpha)\cong F^2$.  As in the proof of Lemma~\ref{lem:sixchart}(a), $|\det(\mathbf z_\alpha,z_a,z_b)|=|\kappa|\,|\det(\pi z_a,\pi z_b)|$ with $\kappa\ne0$, so $\partial^\alpha P_{g,\mathbf z}=c|\kappa|^\beta\sum_{a<b}|\det(\pi z_a,\pi z_b)|^\beta u_au_b$, the sum over the remaining labels.  Labels with $\pi z_a=0$ give zero rows.  For the others this is the chart polynomial of Proposition~\ref{prop:temp} at $T=1/\beta$, except that some of the vectors $\pi z_a$ may be proportional; the proof of Proposition~\ref{prop:temp} applies verbatim, the chordal distance $\delta_{ab}$ of proportional vectors being $0$: at infinity $\delta_{ab}=\frac12|n_a-n_b|$ with possibly equal points $n_a$ of $S^2$, and $\beta\le2$; at a finite place $\delta$ is still ultrametric and $\mathbf 1[\delta_{ab}^\beta\le r]$ is still an equivalence relation.  So $\partial^\alpha P_{g,\mathbf z}$ has at most one positive eigenvalue, and $P_{g,\mathbf z}$ is Lorentzian.

\emph{(3)$\Rightarrow$(1)} holds by the definition.

\emph{(4).}  Assume (2) and let $F$ be $\mathbb R$ or $\mathbb C$.  Multiplying the columns of a fixed basis $Z_0$ by positive reals $t_i$ multiplies $l_i$ by $t_i^2$, so every $l\in(0,\infty)^q$ occurs, and $W$, which depends only on $l$, is $W(l)=C\prod_il_i^{\beta/2}$ with $C>0$.  For $\tau\in(0,\infty)^q$, by Fubini's theorem, $\int g(y)e^{-\ip\tau y}dy=\int_0^\infty e^{-\zeta}\,W\bigl((\zeta/\tau_i)_i\bigr)\,d\zeta=C\,\Gamma(1+q\beta/2)\prod_i\tau_i^{-\beta/2}$, while $\int\prod_iy_i^{\beta/2-1}e^{-\ip\tau y}dy=\Gamma(\beta/2)^q\prod_i\tau_i^{-\beta/2}$.  So the finite measures $e^{-\sum_iy_i}g(y)\,dy$ and $c'e^{-\sum_iy_i}\prod_iy_i^{\beta/2-1}dy$, $c'=C\Gamma(1+q\beta/2)/\Gamma(\beta/2)^q$, have the same integrals of $e^{-\ip ny}$ for all $n\in\mathbb Z_{\ge0}^q$; in the coordinates $x_i=e^{-y_i}\in(0,1]$ these are their moments, polynomials are dense in the continuous functions on $[0,1]^q$, and the measures coincide, so $g=c'\prod_iy_i^{\beta/2-1}$ almost everywhere.  Conversely, for this $g$ the Dirichlet integral gives $W(Z)=c'\Gamma(\beta/2)^q\Gamma(1+q\beta/2)^{-1}\prod_il_i(Z)^{\beta/2}$, and $\prod_il_i(Z)=|\det Z|^2$ by the Gram--Schmidt process; so (2) holds if $\beta\le2$.
\end{proof}

For real vectors, the implication (2)$\Rightarrow$(3) at an infinite place, and the sufficiency half of Proposition~\ref{prop:temp} for real configurations, also follow from a theorem of Anari, Liu, Oveis Gharan and Vinzant: raising the coefficients of a homogeneous multiaffine strongly log-concave polynomial to a power $\alpha\in[0,1]$ preserves strong log-concavity~\cite[Thm.~1.7 and Cor.~1.8]{ALOV}, and $\sum_E|\det\mathbf z_E|^2u^E$ is the determinantal polynomial of the Gram matrix.  Proposition~\ref{prop:realLorentz} shows that for real configurations of at least four pairwise independent vectors in the plane no exponent $\alpha>1$ preserves it.

\begin{remark}\label{rem:bipyramid}
In (1) the lists are arbitrary; a single list whose sublists of $q+2$ vectors pass need not give a Lorentzian polynomial.  Let $q=2$, $F=\mathbb C$, and let $z_1,\dots,z_5\in\mathbb C^2$ be unit vectors whose points $n(z_i)\in S^2$ (\S\ref{subsec:Einf}) are the two poles and three equally spaced points of the equator, so that the chordal distances are $1$ between the poles, $\sqrt3/2$ on the equator and $\sqrt2/2$ between a pole and the equator, and let $W(Z)=|\det Z|^\beta$, $\beta>2$.  Any four of the points are affinely independent, so the matrix $(|n_a-n_b|^2)$ of four of them is negative definite on the vectors with coordinate sum $0$, and by continuity the same holds for $(\delta_{ab}^\beta)$ for $\beta$ close to $2$; so the sublists of four vectors have one positive eigenvalue.  On the vectors constant on the poles and on the equator, in orthonormal coordinates, the form of all five has determinant $2(\frac34)^{\beta/2}-6(\frac12)^\beta$ and positive trace; the determinant vanishes at $\beta=2$ and has positive derivative there, so for $\beta$ slightly above $2$ the form has two positive eigenvalues.
\end{remark}

\section{Arithmetic large deviations}
\label{sec:ldp}

This section counts Galois orbits of algebraic points of the projective line, and of configurations built from them, with weights given by heights and by the chart free energies of Section~\ref{sec:chart}, and determines the exponential rates.

\subsection{States of Galois orbits}
\label{subsec:states}

For $z\in\mathbb P^1(\mathbb C)$ let $\tilde z\in\mathbb C^2$ be a lift of norm $1$, and put $[z,w]=|\det(\tilde z,\tilde w)|\in[0,1]$, the chordal distance $\delta$ of Section~\ref{sec:onelaw}, so that $[z,w]=\frac12|n(\tilde z)-n(\tilde w)|$ in the notation of~\S\ref{subsec:Einf}; put $\mathsf K(z,w)=\log[z,w]$.  For a Borel probability measure $\mu$ on $\mathbb P^1(\mathbb C)$ put $U_\mu(z)=\int\mathsf K(z,w)\,d\mu(w)\in[-\infty,0]$ and $I(\mu)=\int U_\mu\,d\mu\in[-\infty,0]$.  Let $\omega$ be the normalized rotation-invariant measure, the image of the normalized area of $S^2$ under $n^{-1}$; then $U_\omega=-\frac12$ and $I(\omega)=-\frac12$, since $\int_{S^2}\log|x-y|\,d\sigma(y)=\log2-\frac12$ for the normalized area $\sigma$, and squared chordal distance to a fixed point is uniformly distributed on $[0,1]$ under $\omega$.  For $\mathsf K_T=\max(\mathsf K,-T)$, $U_\mu=\inf_TU^T_\mu$ and $I=\inf_TI_T$ with $U^T_\mu$, $I_T$ the corresponding integrals; $I_T$ is weakly continuous, so $I$ is weakly upper semicontinuous, and $(\mu,z)\mapsto U_\mu(z)$ is upper semicontinuous.  For a signed measure $\lambda$ of mass $0$ with finite energy, $I(\lambda)\le0$, with equality only for $\lambda=0$: for smooth $\lambda$, $\Delta U_\lambda=2\pi\lambda$ and $-I(\lambda)=\frac1{2\pi}\int|\nabla U_\lambda|^2$, and the general case follows by smoothing with rotation-invariant kernels (in spherical harmonics $-I(\lambda)=\sum_{n\ge1}c_n\|\lambda_n\|^2$ with $c_n>0$, and a rotation-invariant probability kernel multiplies $\lambda_n$ by a factor of modulus at most $1$ that tends to $1$).

A \emph{closed point} of $\mathbb P^1_{\mathbb Q}$ is a $\operatorname{Gal}(\Qbar/\mathbb Q)$-orbit $O$ in $\mathbb P^1(\Qbar)$; we fix $\Qbar\subset\mathbb C$.  Its degree is $d=|O|$, its \emph{orbit measure} is $\mu_O=\frac1d\sum_{z\in O}\delta_z$, and its height $h(O)$ is the height of any $z=(x:y)\in O$ with the Euclidean norm at the infinite places and the maximum norm at the finite places, $h(z)=\sum_{v\mid\infty}n_v\log\|(x,y)\|_{2,v}+\sum_{v\nmid\infty}n_v\log\max(|x|_v,|y|_v)$, $\|\cdot\|_{2,v}$ the Euclidean or Hermitian norm, which is $\ge0$.  Let $F_O$ be the primitive irreducible integral binary form vanishing on $O$, defined up to sign.

A \emph{moving state} is a pair $(\mu,h)$ of a probability measure $\mu$ on $\mathbb P^1(\mathbb C)$ invariant under complex conjugation and a real number $h\ge0$ such that
\begin{equation}\label{eq:moving}
\begin{gathered}
rh+\int\log|P(\tilde z)|\,d\mu(z)\ge0\quad\text{for every non-zero }P\in\mathbb Z[X,Y]\text{ homogeneous of degree }r\ge1,\\
S(\mu,h)=h+\tfrac12I(\mu)\ge0 .
\end{gathered}
\end{equation}
Here $|P(\tilde z)|$ does not depend on the choice of the unit lift.  Let $\mathcal X$ be $\mathbb P^1_{\mathbb Q}$ with a finite set of closed points removed.  An \emph{orbit state} is $(\mu_O,h(O))$ for a closed point $O$ of $\mathcal X$; we put $S(\mu_O,h(O))=0$.  The domain $\mathfrak D$ is the set of moving states and orbit states, inside the space $\mathfrak P=\mathcal P(\mathbb P^1(\mathbb C))\times[0,\infty)$ with the product of the weak topology and the usual topology; $\mathfrak P$ is Polish.  A family of probability measures $(\Pi_N)$ on $\mathfrak P$ satisfies a \emph{large deviation principle} (LDP) at speed $a_N\to\infty$ with good rate function $R:\mathfrak P\to[0,\infty]$ if $R$ is lower semicontinuous with compact sublevel sets, $\limsup a_N^{-1}\log\Pi_N(F)\le-\inf_FR$ for closed $F$ and $\liminf a_N^{-1}\log\Pi_N(G)\ge-\inf_GR$ for open $G$.

\begin{lemma}[Orbits]\label{lem:orbits}
Let $O$ be a closed point of degree $d$.
\begin{enumerate}[label=(\alph*)]
\item $\frac1d\log|F_O(\tilde w)|=h(O)+U_{\mu_O}(w)$ for $w\in\mathbb P^1(\mathbb C)$, and the coefficients of $F_O$ have absolute value at most $2^de^{dh(O)}$.
\item $rh(O)+\int\log|P(\tilde z)|\,d\mu_O\ge0$ for every non-zero integral form $P$ of degree $r\ge1$ not vanishing on $O$, and $2d(d-1)h(O)+\sum_{z\ne z'\in O}\mathsf K(z,z')\ge0$.
\item Let $O_n$ be distinct closed points with $(\mu_{O_n},h(O_n))\to(\mu,h)$.  Then $(\mu,h)$ is a moving state.  The set of moving states with $h\le H$ is closed, $S$ is upper semicontinuous on it, and every orbit state is an isolated point of $\mathfrak D$; $\mathfrak D\cap\{h\le H\}$ is compact.
\item The number of closed points of degree at most $N$ and height at most $H$ is at most $\exp(N(N+1)H+O(N^2))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $F_O=c\prod_{z\in O}\ell_z$ with $\ell_z(X,Y)=\det((X,Y),\tilde z)$, so that $|\ell_z(\tilde w)|=[w,z]$.  For $O$ not containing $\infty=(1:0)$, $F_O=a_0\prod_z(X-\alpha_zY)$ with $\alpha_z$ the affine coordinates, $|c|=|a_0|\prod_z\|(\alpha_z,1)\|_2$, and by Gauss's lemma $\log|a_0|=d\sum_{v\nmid\infty}n_v\log\max(1,|\alpha|_v)$ for $\alpha\in O$; so $\log|c|=dh(O)$, and similarly if $\infty\in O$.  The coefficients of $\prod_z\ell_z$ have absolute value at most $\binom dj\le2^d$.

(b) The resultant of $F_O$ and $P$ is $\pm c^r\prod_{z\in O}P(\tilde z)$, a non-zero integer, and the discriminant of $F_O$ is $\pm c^{2d-2}\prod_{\{z,z'\}}\det(\tilde z,\tilde z')^2$, a non-zero integer.

(c) By (a) and Northcott's theorem, $d_n=\deg O_n\to\infty$.  A form $P$ vanishes on at most finitely many $O_n$, and $z\mapsto\log|P(\tilde z)|$ is upper semicontinuous and bounded above, so (b) gives the first condition of~\eqref{eq:moving} in the limit.  For each $T$, (b) gives $\iint\mathsf K_T\,d\mu_{O_n}^{\otimes2}\ge-2(1-1/d_n)h(O_n)-T/d_n$, so $I_T(\mu)\ge-2h$, and $I(\mu)\ge-2h$ by monotone convergence.  The same arguments show that limits of moving states are moving states and that $S$ is upper semicontinuous.  A moving state has $I(\mu)>-\infty$, so $\mu$ has no atoms, and since $I$ is upper semicontinuous a limit of moving states with bounded heights has no atoms; so no sequence of moving states, or of other orbit states, converges to an orbit state.  Compactness follows from that of $\mathcal P(\mathbb P^1(\mathbb C))$.

(d) By (a) a primitive form of degree $d\le N$ and height $\le H$ has at most $(2^{d+1}e^{dH}+1)^{d+1}$ choices of coefficients.
\end{proof}

\begin{lemma}[Rings]\label{lem:ring}
Let $z\in\mathbb P^1(\mathbb C)$, $0<t<1$, and let $\rho_{z,t}$ be the rotation-invariant probability measure on the circle $\{z':[z,z']=t\}$.  For every $w$,
\[
\int\mathsf K(z',w)\,d\rho_{z,t}(z')=\log\max\bigl(\sqrt{1-t^2}\,[z,w],\ t\sqrt{1-[z,w]^2}\bigr)\ \ge\ \mathsf K(z,w)+\tfrac12\log(1-t^2).
\]
\end{lemma}

\begin{proof}
After a unitary change of coordinates $z=0$ in the affine coordinate, the circle is $|z'|=\varrho$ with $\varrho=t/\sqrt{1-t^2}$, and $\mathsf K(z',w)=\log|z'-w|-\frac12\log(1+|z'|^2)-\frac12\log(1+|w|^2)$.  The circle mean of $\log|z'-w|$ is $\log\max(\varrho,|w|)$, and $[0,w]=|w|/\sqrt{1+|w|^2}$; substituting gives the two branches, and the maximum selects the branch with $|w|\ge\varrho$ exactly when $\sqrt{1-t^2}[0,w]\ge t\sqrt{1-[0,w]^2}$.
\end{proof}

For a smooth conjugation-invariant probability measure $\nu$ on $\mathbb P^1(\mathbb C)$ and $b\in\mathbb R$ put $W=b+U_\nu$, which is continuous, and for $d\ge1$ let
\[
\mathcal B_d(W)=\Bigl\{F\in\mathbb R[X,Y]_d:\ \|F\|_{W}=\sup_z|F(\tilde z)|e^{-dW(z)}\le1\Bigr\},
\]
a symmetric convex body in the space $\mathbb R[X,Y]_d\cong\mathbb R^{d+1}$ of real binary forms of degree $d$ with its coefficient coordinates; $\|FG\|_W\le\|F\|_W\|G\|_W$ for the corresponding degrees.

\begin{lemma}[Volume]\label{lem:volume}
$\lim_{d\to\infty}d^{-2}\log\operatorname{vol}\mathcal B_d(W)=b+\frac12I(\nu)$.
\end{lemma}

\begin{proof}
For points $z_0,\dots,z_d$ the determinant of the rows $(\tilde x_i^{d-j}\tilde y_i^je^{-dW(z_i)})_{0\le j\le d}$, $\tilde z_i=(\tilde x_i,\tilde y_i)$, has modulus $\prod_{i<j}[z_i,z_j]\,e^{-d\sum_iW(z_i)}$ (the homogeneous Vandermonde determinant); let $V_d$ be its maximum over $(z_i)$.  We claim $d^{-2}\log V_d\to\sup_\sigma(\frac12I(\sigma)-\int W\,d\sigma)=-b-\frac12I(\nu)$.  The last equality holds because $\frac12I(\sigma)-\int W\,d\sigma=-b-\frac12I(\nu)+\frac12I(\sigma-\nu)$, with equality exactly at $\sigma=\nu$.  The lower bound: for independent $z_i$ with law $\nu$, the expectation of $\log$ of the modulus is $\binom{d+1}2I(\nu)-d(d+1)\int W\,d\nu$.  The upper bound: with $\sigma_d$ the empirical measure, $d^{-2}\log$ of the modulus is at most $\frac12\iint\mathsf K_T\,d\sigma_d^{\otimes2}$ (using $\mathsf K_T\le0$) ${}+\frac{T}{2d}\cdot\frac{d+1}d-\frac{d+1}d\int W\,d\sigma_d$, so $\limsup d^{-2}\log V_d\le\sup_\sigma(\frac12I_T(\sigma)-\int W\,d\sigma)$; maximizers $\sigma^T$ have a weakly convergent subsequence with limit $\sigma$, and $I_T(\sigma^T)\le I_{T'}(\sigma^T)\to I_{T'}(\sigma)$ for $T'\le T$, so the limit as $T\to\infty$ is at most $\frac12I(\sigma)-\int W\,d\sigma$.

Now let $\Phi$ be the real linear map $F\mapsto(\operatorname{Re}(\zeta_iF(\tilde z_i))e^{-dW(z_i)})_{0\le i\le d}$ for points $z_i$ and phases $|\zeta_i|=1$ maximizing $|\det\Phi|$.  Writing $\operatorname{Re}(\zeta v)=\frac12(\zeta v+\bar\zeta\bar v)$, using $\overline{F(\tilde z)}=F(\overline{\tilde z})$ for real $F$ and $W(\bar z)=W(z)$, and expanding by multilinearity, $\det\Phi$ is $2^{-d-1}$ times a sum of $2^{d+1}$ terms, each of modulus at most $V_d$, and the coefficient of $\prod_i\zeta_i$ is $2^{-d-1}$ times the complex determinant; averaging over the phases, $2^{-d-1}V_d\le|\det\Phi|\le V_d$.  By the maximality and Cramer's rule, the basis $L_i$ with $\Phi(L_i)=e_i$ satisfies $|\operatorname{Re}(\zeta L_i(\tilde z))|e^{-dW(z)}\le1$ for all $z,\zeta$, so $\|L_i\|_W\le1$.  Hence $\Phi^{-1}([-\frac1{d+1},\frac1{d+1}]^{d+1})\subseteq\mathcal B_d(W)\subseteq\Phi^{-1}([-1,1]^{d+1})$, and $\log\operatorname{vol}\mathcal B_d(W)=-\log V_d+O(d\log d)$.
\end{proof}

\begin{lemma}[Integral covering]\label{lem:covering}
Let $\nu$, $b$ and $W$ be as above, and suppose that $b+\frac12I(\nu)>0$ and that there is $\eta>0$ with
\begin{equation}\label{eq:strict}
rb+\int\log|P(\tilde z)|\,d\nu(z)\ \ge\ r\eta\quad\text{for every non-zero integral form }P\text{ of degree }r\ge1 .
\end{equation}
Then the covering radius $\rho_d$ of $\mathbb Z[X,Y]_d$ in $(\mathbb R[X,Y]_d,\|\cdot\|_W)$ satisfies $\rho_d\le Ce^{-c'd}$ for some $C,c'>0$, and for every $F_0\in\mathbb Z[X,Y]_d$
\begin{equation}\label{eq:count}
\log\#\bigl(\mathcal B_d(W)\cap(F_0+2\mathbb Z[X,Y]_d)\bigr)=d^2\bigl(b+\tfrac12I(\nu)+o(1)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{A small section.}  By Lemma~\ref{lem:volume} for $W-\epsilon$, with $\epsilon>0$ such that $b-\epsilon+\frac12I(\nu)>0$, $\operatorname{vol}\mathcal B_k(W-\epsilon)>2^{k+1}$ for some $k$, and Minkowski's theorem gives a non-zero integral form $s$ of degree $k$ with $\|s\|_W\le e^{-\epsilon k}<1$.

\emph{Rounding at the roots of one factor.}  Let $p$ be a primitive irreducible integral form of degree $r$, $z$ a root of $p$ with $z\ne\infty$ (the case $z=\infty$ is the same with the roles of the coordinates exchanged), $L=\mathbb Q(z)$ and $\mathfrak a=(z,1)\mathcal O_L$.  The values $G(z,1)$ of the forms $G\in\mathbb Z[X,Y]_d$ are $\mathbb Z+\mathbb Zz+\dots+\mathbb Zz^d$; with $D\ge1$ an integer such that $D\mathcal O_L\subseteq\mathbb Z+\dots+\mathbb Zz^{r-1}$, $Dz^j\mathcal O_L\subseteq\mathbb Zz^j+\dots+\mathbb Zz^{j+r-1}$, so the values contain $D\mathfrak a^{d-r+1}$.  In the Minkowski space of $L$ rescale the coordinate of each embedding $\sigma$ by $\|(\sigma z,1)\|_2^{-d}e^{-dW(\sigma z)}$; the rescaled value of $G$ at $\sigma$ is $G(\widetilde{\sigma z})e^{-dW(\sigma z)}$ for the unit lift, up to a phase.  The norm of $\mathfrak a$ is $\prod_{v\nmid\infty}\max(1,|z|_v)^{-[L_v:\mathbb Q_v]}$, so the rescaled lattice $\Lambda$ of $D\mathfrak a^{d-r+1}$ has
\[
\begin{aligned}
\tfrac1r\log\operatorname{covol}\Lambda&=-d\Bigl(h(z)+\frac1r\sum_\sigma W(\sigma z)\Bigr)+O_z(1)\\
&=-d\Bigl(b+\frac1r\int\log|p(\tilde w)|\,d\nu(w)\Bigr)+O_z(1)\ \le\ -d\eta+O_z(1),
\end{aligned}
\]
by Lemma~\ref{lem:orbits}(a) integrated against $\nu$ and by~\eqref{eq:strict}.  By Minkowski's theorem $\Lambda$ has a non-zero vector $x$ of sup-norm $O(e^{-d\eta})$, and as $\Lambda$ is an $\mathcal O_L$-module, $x\omega_1,\dots,x\omega_r$, for a fixed integral basis $(\omega_i)$, are $r$ independent vectors of sup-norm $O(e^{-d\eta})$; so the covering radius of $\Lambda$ is $O(e^{-d\eta})$.  Thus for every real form $G$ of degree $d$ there is $G'\in\mathbb Z[X,Y]_d$ with $|(G-G')(\widetilde{\sigma z})|e^{-dW(\sigma z)}=O(e^{-d\eta})$ at all roots $\sigma z$ of $p$.

\emph{Interpolation.}  Choose $w_1,w_2,\dots\in\mathbb P^1(\mathbb C)$ such that the empirical measures of $w_1,\dots,w_n$ converge weakly to $\nu$ and $\frac1n\sum_{j\le n}\mathsf K(\sigma z,w_j)\to U_\nu(\sigma z)$ at the roots of $p$; independent samples from $\nu$ have both properties almost surely, by the strong law of large numbers applied to a countable dense set of continuous functions and to the integrable functions $\mathsf K(\sigma z,\cdot)$.  Then $\frac1n\sum_{j\le n}\mathsf K(\cdot,w_j)\le U_\nu+o(1)$ uniformly on $\mathbb P^1(\mathbb C)$: for each $T$, $\frac1n\sum_j\mathsf K_T(\cdot,w_j)\to U^T_\nu$ uniformly, the functions $\mathsf K_T(z,\cdot)$ forming an equicontinuous family, and $U^T_\nu$ decreases to the continuous function $U_\nu$ as $T\to\infty$, uniformly by Dini's theorem.  For each root $\sigma z$ let $Q_\sigma=\prod_{\tau\ne\sigma}\ell_{\tau z}\cdot\prod_{j\le d-r+1}\ell_{w_j}$, with $\ell$ as in the proof of Lemma~\ref{lem:orbits}; it vanishes at the other roots, and
\[
\frac{\|Q_\sigma\|_W}{|Q_\sigma(\widetilde{\sigma z})|e^{-dW(\sigma z)}}=e^{o(d)},
\]
since, with $\kappa_d=d-r+1$, the numerator is at most $\sup_w\exp\bigl(\kappa_d(U_\nu(w)+o(1))-dW(w)\bigr)$ and the denominator is $\exp\bigl(\kappa_d(U_\nu(\sigma z)+o(1))-dW(\sigma z)+O(1)\bigr)$, and both are $e^{-db+o(d)}$.  So $E=\sum_\sigma(G-G')(\widetilde{\sigma z})Q_\sigma/Q_\sigma(\widetilde{\sigma z})$, made real by averaging with its complex conjugate, has $E(\widetilde{\sigma z})=(G-G')(\widetilde{\sigma z})$ and $\|E\|_W=O(e^{-d\eta+o(d)})$, and $G-G'-E$ vanishes at the roots of $p$, so it is divisible by $p$ in $\mathbb R[X,Y]$.

\emph{All factors.}  Apply this successively to the irreducible factors $p_1,\dots,p_m$ of $s$, with multiplicity: $G=G'_1+E_1+p_1H_1$, then $H_1=G'_2+E_2+p_2H_2$, and so on.  The error at each step is bounded by the covering radius of the corresponding evaluation lattice, whatever the size of $H_{i-1}$, and multiplying by the previously processed factors costs a fixed factor.  So $G=G'+E+sH$ with $G'$ integral, $\|E\|_W\le C_1e^{-c_1d}$ and $H$ real of degree $d-k$.  Rounding $H$ to an integral form $H'$ with $\|H-H'\|_W\le\rho_{d-k}$ gives $\rho_d\le C_1e^{-c_1d}+\|s\|_W\rho_{d-k}$, and as $\|s\|_W<1$ and the $\rho_j$, $j<k$, are finite, $\rho_d\le Ce^{-c'd}$.

\emph{The count.}  The coset $F_0+2\mathbb Z[X,Y]_d$ has covering radius at most $2\rho_d<1$ for large $d$ and covolume $2^{d+1}$, so by tiling with a fundamental domain contained in $2\rho_d\mathcal B_d(W)$, its number of points in $\mathcal B_d(W)$ lies between $2^{-d-1}(1-2\rho_d)^{d+1}\operatorname{vol}\mathcal B_d(W)$ and $2^{-d-1}(1+2\rho_d)^{d+1}\operatorname{vol}\mathcal B_d(W)$; Lemma~\ref{lem:volume} gives~\eqref{eq:count}.
\end{proof}

The argument is, on $\mathbb P^1$ with the metric $e^{-W}$, Zhang's construction of small sections and the positivity of heights on their zero loci in his arithmetic Nakai--Moishezon theorem~\cite[\S4, Cor.~4.8]{ZhangPositive}: condition~\eqref{eq:strict} says that every closed point has height at least $\eta$ for this metric, and~\eqref{eq:count} is the corresponding count.  A covering radius $e^{o(d)}$ would already give~\eqref{eq:count} after a change of $b$ by $o(1)$.

\begin{theorem}[An arithmetic large deviation principle on the line]\label{thm:ldpline}
Let $c>0$, $f$ continuous on $\mathbb P^1(\mathbb C)$, $E(\mu,h)=ch+\int f\,d\mu$, $\gamma>0$, and for $N\ge1$ let
\[
Z_N=\sum_{O}e^{-\gamma N^2E(\mu_O,h(O))},\qquad \Pi_N=Z_N^{-1}\sum_Oe^{-\gamma N^2E(\mu_O,h(O))}\delta_{(\mu_O,h(O))},
\]
the sums over the closed points $O$ of $\mathcal X$ of degree at most $N$.
\begin{enumerate}[label=(\arabic*)]
\item For $N\ge2$, $Z_N<\infty$ if and only if $\gamma c>1+1/N$.
\item If $\gamma c>1$, then $(\Pi_N)$, defined for $N\ge2$ with $N>1/(\gamma c-1)$, so that $Z_N<\infty$ by (1), satisfies an LDP at speed $N^2$ with the good rate function
\[
R(\mu,h)=\sup_{\mathfrak D}(S-\gamma E)-\bigl(S(\mu,h)-\gamma E(\mu,h)\bigr)\quad\text{on }\mathfrak D,\qquad R=+\infty\text{ off }\mathfrak D,
\]
and $N^{-2}\log Z_N\to\sup_{\mathfrak D}(S-\gamma E)$.
\end{enumerate}
\end{theorem}

The removal of finitely many closed points in the definition of $\mathcal X$ only removes finitely many isolated points of $\mathfrak D$.  Continuous functions of the orbit measure can be added to $E$, and the LDP for their images follows by contraction.

\begin{proof}
\emph{Local upper bound at a moving state.}  Let $(\mu,h)$ be a moving state, $0<t<1$, let $\nu$ be the average of $\rho_{z,t'}$ over $z\sim\mu$ and over $t'\in[t/2,t]$ with a smooth density that is positive on $(t/2,t)$ and vanishes to infinite order at $t/2$ and $t$, which is a smooth conjugation-invariant probability measure, and let $b=h+\delta$ with $\delta>-\frac12\log(1-t^2)$.  By Lemma~\ref{lem:ring}, $U_\nu\ge U_\mu+\frac12\log(1-t^2)$, $I(\nu)\ge I(\mu)+\log(1-t^2)$, and, factoring $P$ into unit linear forms with a scalar of modulus at least $1$, $\int\log|P|\,d\nu\ge\int\log|P|\,d\mu+\frac r2\log(1-t^2)$; so~\eqref{eq:strict} holds with $\eta=\delta+\frac12\log(1-t^2)$, $b+\frac12I(\nu)\ge S(\mu,h)+\eta>0$, and $W-h-U_\mu\ge\eta$.  By upper semicontinuity of $(\sigma,w)\mapsto U_\sigma(w)$ and compactness, there is a neighbourhood $\mathcal N$ of $(\mu,h)$ such that $h'+U_{\sigma}(w)<W(w)$ for all $w$ and $(\sigma,h')\in\mathcal N$; by Lemma~\ref{lem:orbits}(a) the forms $F_O$ of closed points of degree $d$ with state in $\mathcal N$ lie in $\mathcal B_d(W)$, and by~\eqref{eq:count} there are at most $e^{d^2(b+\frac12I(\nu)+o(1))}$ of them.  As $t\to0$ and $\delta\to0$, $\nu\to\mu$, and $\limsup I(\nu)\le I(\mu)$ by upper semicontinuity, so $b+\frac12I(\nu)\to S(\mu,h)$.  So for every $\epsilon>0$ there is a neighbourhood $\mathcal N$ with at most $e^{d^2(S(\mu,h)+\epsilon)}$ closed points of degree $d$ in it, for large $d$.

\emph{Local lower bound.}  With $(\nu,b)$ as above, take the forms of $\mathcal B_d(W)$ in the class modulo $2$ of a form whose dehomogenization is monic and irreducible of degree $d$ over $\mathbb F_2$; they have odd leading coefficient and are irreducible over $\mathbb Q$ after removal of their content, and by~\eqref{eq:count} and the coefficient bound of Lemma~\ref{lem:orbits}(a) they give $e^{d^2(b+\frac12I(\nu)+o(1))}$ closed points of degree $d$ (a closed point is counted once for each odd $n$ with $nF_O\in\mathcal B_d(W)$, and $|n|=e^{O(d)}$, since forms in $\mathcal B_d(W)$ have coefficients at most $e^{O(d)}$ and $F_O$ has a coefficient of absolute value at least $1$; in the upper bound the $2^{d+1}$ classes modulo $2$ cost $e^{O(d)}$).  For such a point with state $(\sigma,g)$, $g+U_\sigma\le W=b+U_\nu$, and integrating against $\nu$, $g+\int U_\sigma\,d\nu\le b+I(\nu)$, so that, for its limit states,
\[
S(\sigma,g)\ \le\ b+\tfrac12I(\nu)+\tfrac12I(\sigma-\nu),
\]
which is strictly smaller than $b+\frac12I(\nu)$ unless $\sigma=\nu$, and then $g\le b$ with equality only for $g=b$.  The states of these points have bounded heights, and by the local upper bound and compactness, those outside a neighbourhood of $(\nu,b)$ number at most $e^{d^2(b+\frac12I(\nu)-\epsilon')}$ for some $\epsilon'>0$.  So every neighbourhood of $(\nu,b)$ contains $e^{d^2(b+\frac12I(\nu)+o(1))}$ closed points of degree $d$, for all large $d$; letting $t,\delta\to0$, every neighbourhood of a moving state $(\mu,h)$ contains $e^{d^2(S(\mu,h)-\epsilon)}$ closed points of degree $d$ for large $d$, and at least one, since every neighbourhood of $(\mu,h)$ contains a neighbourhood of some $(\nu,b)$ with $b+\frac12I(\nu)>0$; finitely many removed points do not change this.

\emph{Other points of $\mathfrak P$.}  An orbit state has a neighbourhood containing no other state of bounded height, by Lemma~\ref{lem:orbits}(c).  A point of $\mathfrak P$ outside $\mathfrak D$ has a neighbourhood containing only finitely many orbit states, since otherwise a sequence of distinct orbit states would converge to it, and its limit would be a moving state.

\emph{Tails.}  Since $f$ is bounded, Lemma~\ref{lem:orbits}(d) bounds the contribution of the states with $h\ge H$ by $\sum_{j\ge H}e^{N(N+1)(j+1)+O(N^2)-\gamma N^2(cj-\|f\|_\infty)}$, which for $\gamma c>1$ and large $N$ is $e^{-N^2(\gamma c-1)H/2}$ times $e^{O(N^2)}$.

\emph{Normalization and the LDP.}  For a moving state $(\mu,h)$ and $d\le N$, $d^2S(\mu,h)\le N^2S(\mu,h)$ as $S\ge0$, and $E$ is continuous on $\mathfrak P$.  Covering $\mathfrak D\cap\{h\le H\}$ by finitely many of the neighbourhoods above gives $\limsup N^{-2}\log(Z_N\Pi_N(F))\le\sup_F(S-\gamma E)$ for closed $F$, after the tails; the local lower bound at $d=N$, and the single closed point of an orbit state, give $\liminf N^{-2}\log(Z_N\Pi_N(G))\ge\sup_{G\cap\mathfrak D}(S-\gamma E)$ for open $G$.  With $F=G=\mathfrak P$ this gives the limit of $N^{-2}\log Z_N$, and then the two bounds.  The function $S-\gamma E$ is upper semicontinuous on the closed set $\mathfrak D$ (orbit states being isolated), and $S-\gamma E\le(1-\gamma c)h+\gamma\|f\|_\infty$, as $I\le0$; so $R$ is lower semicontinuous with compact sublevel sets.

\emph{Summability at fixed $N$.}  By Lemma~\ref{lem:orbits}(a), a form with coefficients of absolute value at most $\mathsf R$ has $e^{dh}\le\mathsf R\,e^{O(d)}$, and conversely $h\ge d^{-1}\log\mathsf R-\log2$ if some coefficient has absolute value $\mathsf R$.  So the closed points of degree $d$ with largest coefficient in $[\mathsf R,2\mathsf R)$ contribute at most $O_d(\mathsf R^{d+1-\gamma cN^2/d})$, and the sum over dyadic $\mathsf R$ converges for every $d\le N$ if $\gamma c>(N+1)/N$.  Conversely for $d=N$ the primitive forms in such a shell with a fixed irreducible reduction modulo $2$, whose number is $\gg_N\mathsf R^{N+1}$ (the primitive vectors have positive density, by M\"obius inversion over odd common divisors), have $h\le N^{-1}\log\mathsf R+O_N(1)$ and contribute $\gg_N\mathsf R^{N+1-\gamma cN}$; so $Z_N=\infty$ if $\gamma c\le1+1/N$.
\end{proof}

\begin{remark}[Two false neighbours]\label{rem:ldpline}
(i) The Euclidean norm at the infinite places in the height, matching the chordal kernel, cannot be replaced by the maximum norm: with the Weil height, roots of unity of growing order have height $0$ and orbit measures tending to the normalized arc length $\mathsf m$ on the unit circle, for which $I(\mathsf m)=-\log2$, so their limit would have $S<0$, contradicting Lemma~\ref{lem:orbits}(c); in the normalization above they have height $\frac12\log2$ and lie on $S=0$.  (ii) The conditions of~\eqref{eq:moving} on the forms $P$ cannot be dropped: for the arc length $\mathsf m_\varrho$ on the circle $|z|=\varrho<1$, $I(\mathsf m_\varrho)=\log\varrho-\log(1+\varrho^2)$, and for $-\frac12I(\mathsf m_\varrho)<h<-\log\varrho+\frac12\log(1+\varrho^2)$ the pair $(\mathsf m_\varrho,h)$ has $S>0$ but fails the condition for $P=X$; likewise for $\omega$ the conditions force $h\ge\frac12$, while $S(\omega,h)>0$ for $h>\frac14$.
\end{remark}

\subsection{Chart free energies}
\label{subsec:freeenergy}

For lines $z_1,\dots,z_M$ spanning $K^n$, $m$ in the base polytope and $T>0$, put
\[
C_T(\ell;m)=\sum_vn_v\max_{c\in\cl(m)}\Bigl\{\ip c{x_v}+T_v\Bigl(H(c)+\sum_im_i\log m_i\Bigr)\Bigr\},\qquad T_v=T\ (v\mid\infty),\quad T_v=0\ (v\nmid\infty),
\]
so that $C_{1/2}(\ell;m)=\capa(\ell;m)$ by Theorem~\ref{thm:chart}.

\begin{lemma}[Analyticity]\label{lem:analytic}
For fixed lines and fixed $m$, $T\mapsto C_T(\ell;m)$ is real analytic on $(0,\infty)$.
\end{lemma}

\begin{proof}
The finite terms do not depend on $T$.  At an infinite place, the maximizer of the strictly concave function $c\mapsto\ip c{x_v}+TH(c)$ on $\cl(m)$ is unique and positive on the active charts, by the argument of Proposition~\ref{prop:visB}(1) (the derivative of $H$ in the direction of a law positive on $\ch_m$ is $+\infty$ where a coordinate vanishes).  So it is an interior critical point on the affine span of $\cl(m)$, where the Hessian is the restriction of $-T\operatorname{diag}(1/c_B)$, which is negative definite; by the analytic implicit function theorem the maximizer, and hence the maximum, depends analytically on $T$, and uniqueness identifies the local solutions.
\end{proof}

\subsection{Four lines}
\label{subsec:quartet}

For $z\in\mathbb P^1(\Qbar)\smallsetminus\{0,1,\infty\}$ consider the lines spanned by $(1,0),(0,1),(1,1),(z,1)$ (or $(1,0)$ for $z=\infty$), with the weights $\frac12$, and write $C_T(z)$ for their chart free energy; $C_{1/2}(z)=\frac12\hat h_4(z)$ by Theorem~\ref{thm:four}, since $\hat h_4=2\capa(\ell;\frac12,\frac12,\frac12,\frac12)$.  Put $a=1/(2T)$, $u(z)=\frac12\log(1+|z|^2)$ and $\psi(z)=\log\frac{1+|z|+|1-z|}2$.  Let $C_*=\frac12\log\frac32$, let $\gamma_1=\log\frac{2+\tau}{3\tau^{1/3}}$ be the constant of Theorem~\ref{thm:second} (the value $\gamma_s$ of Theorem~\ref{thm:transition} at $s=1$), and let $\mathcal X=\mathbb P^1_{\mathbb Q}\smallsetminus\{0,1,\infty\}$ in Theorem~\ref{thm:ldpline}.

\begin{theorem}[Four lines]\label{thm:quartet}
\begin{enumerate}[label=(\arabic*)]
\item For the closed point of $z$, with orbit measure $\mu$ and height $h$,
\begin{equation}\label{eq:quartetCT}
C_T(z)=\frac12h+\int\Bigl[T\log\frac{1+|w|^a+|1-w|^a}2-\frac12u(w)\Bigr]d\mu(w),
\end{equation}
and the bracket extends continuously to $\mathbb P^1(\mathbb C)$.  So Theorem~\ref{thm:ldpline} applies to $E=C_T$, with $c=\frac12$, for every $\gamma>2$, and $C_T$ extends continuously to $\mathfrak P$ by~\eqref{eq:quartetCT}.
\item The orbit state of the primitive sixth roots of unity has $C_{1/2}=C_*$, and every other state of $\mathfrak D$ has $C_{1/2}\ge C_*+\gamma_1/2$.  For $\gamma>2+(2C_*+\frac12\log2)/(\gamma_1/2)$, the $\Pi_N$-probability of the states other than the sixth roots, for $E=C_{1/2}$, is at most $\exp\bigl(-N^2[(\gamma-2)\gamma_1/2-2C_*-\frac12\log2+o(1)]\bigr)$.
\item The number $\gamma_*=\sup S/(C_{1/2}-C_*)$, the supremum over the moving states, satisfies $2<\gamma_*<\infty$ and is attained, and the pressure $\mathcal P(T)=\lim_NN^{-2}\log\sum_Oe^{-\gamma_*N^2C_T(\mu_O,h(O))}$, the sum over the closed points of $\mathcal X$ of degree at most $N$, has unequal one-sided derivatives at $T=\frac12$.
\item For $4\le\gamma\le5$ put $k=\gamma/2$, $b=(\gamma-2)/12$, $s=b/k$, $f=\frac12(-s-(1-s)\log(1-s))$, $A=-\frac k2-6kf$, $U=-\frac k2-k[\frac s2(\log s-1)+5f-2s\log2]$, $c=-\log2-2U$ and $S_0=2c+\log2+2(A-6bU)$.  Then $\gamma_*$ is the unique root in $(4,5)$ of $S_0-\gamma(c-C_*)=0$, and $4.4959192193<\gamma_*<4.4959192194$.  For $4\le\gamma\le5$ the maximum of $S-\gamma(C_{1/2}-C_*)$ over the moving states is attained exactly at one state, whose capacity is $c$ and whose orbit measure is the image under $\pi(v)=4v^2/(1+v^2)^2$ of $k$ times the normalized area outside the six open caps of normalized area $s$ centred at $0,\infty,1,-1,\mathrm i,-\mathrm i$.
\end{enumerate}
\end{theorem}

The values in~(4) are computer-assisted: the ancillary script \texttt{quartet\_equilibrium.py} encloses $S_0-\gamma(c-C_*)$ at $\gamma=4$ and $5$, $S_0$ at $\gamma=5$ and the root, by interval arithmetic.  The angular part of~(4) is an instance of the equilibrium of the logarithmic energy on the sphere in the field of finitely many point charges, which is uniform outside spherical caps for small charges~\cite{BDSW}; what is specific here is the coefficient $\gamma_*$ at which the moving states and the sixth roots of unity have equal pressure.

\begin{proof}
(1) With the vectors $\infty=(1,0)$, $0=(0,1)$, $1=(1,1)$, $z=(z,1)$, the products of determinants on the three pairs of complementary charts have absolute values $|1-z|$, $|z|$ and $1$.  As in the proof of Lemma~\ref{lem:sixchart}(b), the chart laws are $c_B=\alpha_k/2$ on the matchings, with $H(c)=H(\alpha)+\log2$, and $\sum_im_i\log m_i=-2\log2$.  At an infinite place the Gibbs formula gives $T\log\frac{1+|\sigma z|^a+|1-\sigma z|^a}2$, and at a finite place $\frac12\log\max(1,|z|_v,|1-z|_v)=\frac12\log^+|z|_v$.  Since $\sum_{v\nmid\infty}n_v\log^+|z|_v=h-\int u\,d\mu$, this is~\eqref{eq:quartetCT}.  As $w\to\infty$ the bracket tends to $0$, since $Ta=\frac12$.

(2) The first statement is Theorem~\ref{thm:four}(3) and Theorem~\ref{thm:second}(1) for the orbit states, and for moving states it follows by continuity of $C_{1/2}$ on $\mathfrak P$, since by the local lower bound in the proof of Theorem~\ref{thm:ldpline} every moving state is a limit of orbit states.  Since $\frac{1+|w|+|1-w|}2\ge\max(1,|w|)\ge\bigl(\frac{1+|w|^2}2\bigr)^{1/2}$, the bracket of~\eqref{eq:quartetCT} at $T=\frac12$ is at least $-\frac14\log2$, so $h\le2C_{1/2}+\frac12\log2$, and $S\le h$ as $I\le0$.  So for a state other than the sixth roots, the rate of Theorem~\ref{thm:ldpline} is at least $-\gamma C_*-S+\gamma C_{1/2}\ge(\gamma-2)C_{1/2}-\gamma C_*-\frac12\log2\ge(\gamma-2)\gamma_1/2-2C_*-\frac12\log2$, and these states form a closed set, the orbit state of the sixth roots being isolated.

(3) The pair $(\omega,\frac12)$ is a moving state: for an integral form $P=c\prod_j\ell_{w_j}$ of degree $r$, with $|c|\ge1$ as in the proof of Theorem~\ref{thm:ldpline}, $\frac r2+\int\log|P|\,d\omega\ge\frac r2+\sum_jU_\omega(w_j)=0$; and $S(\omega,\frac12)=\frac14$.  For the unit lift $(\alpha,\beta)$ of $w$, $\psi(w)-u(w)=\log\frac{|\alpha|+|\beta|+|\alpha-\beta|}2$, and under $\omega$ the numbers $|\alpha|^2$, $|\beta|^2$, $|\alpha-\beta|^2/2$ are uniform on $[0,1]$, so the mean of $\frac{|\alpha|+|\beta|+|\alpha-\beta|}2$ is $\frac{2+\sqrt2}3$.  At $(\omega,\frac12)$, $C_{1/2}=\frac14+\frac12\int(\psi-u)\,d\omega$, so by Jensen's inequality $S-2(C_{1/2}-C_*)=-\frac14-\int(\psi-u)\,d\omega+\log\frac32\ge-\frac14+\log\frac32-\log\frac{2+\sqrt2}3=-\frac14+\log\frac{9}{4+2\sqrt2}>0$, because $e^{1/4}<1.3<9/(4+2\sqrt2)$; so $\gamma_*>2$.  On the moving states $C_{1/2}-C_*\ge\gamma_1/2$ by (2), $S$ is upper semicontinuous and $C_{1/2}$ is continuous, and $S/(C_{1/2}-C_*)\le(2C_{1/2}+\frac12\log2)/(C_{1/2}-C_*)$ tends to $2$ as $h\to\infty$, since $C_{1/2}\ge\frac12h-\frac14\log2$; so the supremum is attained, at bounded height, and finite.

By Theorem~\ref{thm:ldpline}, $\mathcal P(T)=\sup_{\mathfrak D}(S-\gamma_*C_T)$.  At $T=\frac12$ the supremum $-\gamma_*C_*$ is attained by the orbit state of the sixth roots and by the maximizing moving states, and not by other orbit states.  For a fixed $w$, by the envelope theorem, $\partial_T$ of the bracket of~\eqref{eq:quartetCT} is $H(p_w)-\log2$, with $p_w$ the matching law proportional to $(|1-w|^a,|w|^a,1)$; dividing the three numbers by their maximum shows that this is a continuous bounded function of $(w,T)$ near $T=\frac12$.  Its maximum $\log\frac32$ is attained exactly when $|w|=|1-w|=1$, that is at the two primitive sixth roots, so the branch of the sixth roots has $T$-derivative $-\gamma_*\log\frac32$, and a maximizing moving state, which has no atoms, has $T$-derivative $-\gamma_*\int(H(p_w)-\log2)\,d\mu>-\gamma_*\log\frac32$.  The heights of the states that are within $1$ of the supremum near $T=\frac12$ are bounded, so we may restrict to a compact set of states, on which $S-\gamma_*C_T$ is upper semicontinuous in the state and continuously differentiable in $T$, with a derivative continuous in both.  For such a supremum of branches, the right derivative at $T=\frac12$ is the largest derivative of the branches attaining the supremum, and the left derivative the smallest: testing a branch gives one inequality, and maximizers at $T\to\frac12^\pm$ have limit points among the maximizers at $\frac12$, which gives the other.  So $\mathcal P'(\frac12^-)=-\gamma_*\log\frac32<\mathcal P'(\frac12^+)$.

(4) \emph{The cover.}  The map $\pi$ has degree $4$ and is invariant under the group $\mathcal G$ generated by $v\mapsto-v$ and $v\mapsto1/v$; $1-\pi(v)=(1-v^2)^2/(1+v^2)^2$ and $\psi(\pi(v))=2\log(1+|v|^2)-2\log|1+v^2|$.  Since $\pi(v)-\pi(v')=4(v^2-v'^2)(1-v^2v'^2)/((1+v^2)^2(1+v'^2)^2)$,
\[
\log|\pi(v)-\pi(v')|-\psi(\pi(v))-\psi(\pi(v'))=\log4+\sum_{g\in\mathcal G}\mathsf K(v,gv').
\]
Let a state $(\mu,h)$ of the four-line problem be given, and let $\nu$ be the $\mathcal G$-invariant lift of $\mu$ that distributes the mass of a point equally over its fibre.  With $\mathsf K(w,w')=\log|w-w'|-u(w)-u(w')$ the identity gives $I(\mu)=\log4+4I(\nu)+2\int(\psi-u)\,d\mu$, and~\eqref{eq:quartetCT} at $T=\frac12$ gives $2C_{1/2}=h+\int(\psi-u)\,d\mu$, so
\begin{equation}\label{eq:quartetS}
S=2C_{1/2}+\log2+2I(\nu).
\end{equation}
For a closed point with orbit measure $\mu_\alpha$ and form $F$, Lemma~\ref{lem:orbits}(a) gives $\frac1r\int\log|F|\,d\mu=h(\alpha)+\int U_\mu\,d\mu_\alpha$, and $U_\mu(w)=\log4+4U_\nu(v_w)+\psi(w)-u(w)+\int(\psi-u)\,d\mu$ for any preimage $v_w$ of $w$; with $h(\alpha)+\int(\psi-u)\,d\mu_\alpha=\hat h_4(\alpha)$ (with the value $0$ at $\alpha\in\{0,1,\infty\}$, where both sides are $0$ in homogeneous coordinates) the condition of~\eqref{eq:moving} for $F$ becomes
\begin{equation}\label{eq:quartettest}
2C_{1/2}+\hat h_4(\alpha)+\log4+4\int U_\nu(v_w)\,d\mu_\alpha(w)\ \ge\ 0 .
\end{equation}
The preimages of $0$, $1$ and $\infty$ are the six points $\{0,\infty\}$, $\{1,-1\}$ and $\{\mathrm i,-\mathrm i\}$, the vertices of an octahedron, and summing~\eqref{eq:quartettest} for $\alpha=0,1,\infty$ gives $C_{1/2}\ge-\log2-\frac13\sum_pU_\nu(p)$, the sum over the six vertices.

\emph{The relaxed problem.}  Consider the problem of maximizing $S-\gamma(C-C_*)$, with $S$ given by~\eqref{eq:quartetS}, over the $\mathcal G$-invariant probability measures $\nu$ and the numbers $C\ge-\log2-\frac13\sum_pU_\nu(p)$; it contains the moving states.  As $\gamma>2$, the optimal $C$ is the lower bound, and the objective is a constant plus $J(\nu)=2I(\nu)+4b\sum_pU_\nu(p)$.  Let $\nu_0$ be $k$ times the normalized area outside the six open caps of normalized area $s$ about the vertices; its mass is $k(1-6s)=1$, the caps are disjoint because $s\le\frac1{10}<\frac12(1-2^{-1/2})$, and $\nu_0$ is invariant under $\mathcal G$ and under complex conjugation.  Integrating Lemma~\ref{lem:ring} over the squared chordal radius, which is uniformly distributed, the integral of $\mathsf K(\cdot,w)$ over a cap of area $s$ about $p$ is at least $s\,\mathsf K(p,w)+f$, with equality for $w$ outside the cap; its value at $w=p$ is $\frac s2(\log s-1)$.  With $U_\omega=-\frac12$ and $ks=b$ this gives
\begin{equation}\label{eq:caps}
U_{\nu_0}(w)+b\sum_p\mathsf K(w,p)\ \le\ A,\quad\text{with equality outside the open caps,}
\end{equation}
and, since $\sum_{p'\ne p}\mathsf K(p,p')=-2\log2$ for a vertex $p$ (chordal distances $1$ to the antipode and $2^{-1/2}$ to the four others), $U_{\nu_0}(p)=U$ at every vertex and $I(\nu_0)=A-6bU$.  For every $\nu$ with finite energy, $J(\nu)-J(\nu_0)=4\int\bigl(U_{\nu_0}+b\sum_p\mathsf K(\cdot,p)\bigr)d(\nu-\nu_0)+2I(\nu-\nu_0)<0$ unless $\nu=\nu_0$, by~\eqref{eq:caps} and the negativity of $I$ on measures of mass $0$.  So $\nu_0$ is the unique maximizer, with $C=c$ and $S=S_0$.

\emph{All conditions.}  We show that $(\mu_0,h_0)$, $\mu_0=\pi_*\nu_0$ and $h_0=2c-\int(\psi-u)\,d\mu_0$, is a moving state.  The tests for $\alpha=0,1,\infty$ hold with equality, by the symmetry.  For any other closed point $\alpha$, $\hat h_4(\alpha)\ge\log\frac32$ by Theorem~\ref{thm:four}(3), so by~\eqref{eq:quartettest} it suffices that $4(U-\min U_{\nu_0})\le\log\frac32$.  Inside a cap $U_{\nu_0}$ is superharmonic, so its minimum is attained outside the caps, where by~\eqref{eq:caps} $U_{\nu_0}\ge A-b\log\max_w\prod_p[w,p]$; for $w=(x_1,x_2,x_3)\in S^2$ the product of the six chordal distances to the vertices $\pm e_j$ is $\frac18\prod_j(1-x_j^2)^{1/2}\le\frac18(\frac23)^{3/2}$ by the inequality of arithmetic and geometric means.  As $U-A=\frac k2H_2(s)+2b\log2$, with $H_2$ the binary entropy,
\[
4(U-\min U_{\nu_0})\ \le\ \gamma H_2(s)+4b\bigl[\tfrac32\log\tfrac23-\log2\bigr]=:\mathrm{Pen}(\gamma).
\]
Here $s=\frac16-\frac1{3\gamma}$, and $6\,\mathrm{Pen}'(\gamma)=-\log(s(1-s)^5)+3\log\frac23-2\log2$, which is positive for $s\le\frac1{10}$ since $s(1-s)^5$ increases on $(0,\frac16)$ and the value at $s=\frac1{10}$ is positive; so $\mathrm{Pen}(\gamma)\le\mathrm{Pen}(5)<0.33<\log\frac32$ (the value at $s=\frac1{10}$ and $\mathrm{Pen}(5)$ are also enclosed by the ancillary script).  Every integral form is a product of irreducible forms and an integer, and the conditions of~\eqref{eq:moving} add, so they all hold.  Finally $S_0$ is non-increasing in $\gamma$, as for the maximizers $(S',C')$ and $(S'',C'')$ at $\gamma'<\gamma''$, adding $S'-\gamma'C'\ge S''-\gamma'C''$ and $S''-\gamma''C''\ge S'-\gamma''C'$ gives $C'\ge C''$ and then $S'\ge S''$; and $S_0(5)>0.09$; so $S_0>0$, and $h_0=S_0-\frac12I(\mu_0)>0$.

\emph{The coefficient.}  For $4\le\gamma\le5$ the maximum of $S-\gamma(C_{1/2}-C_*)$ over the moving states is therefore $\Lambda(\gamma)=S_0-\gamma(c-C_*)$, attained only at $(\mu_0,h_0)$.  As a maximum of affine functions of $\gamma$ with slopes at most $-\gamma_1/2$, $\Lambda$ is strictly decreasing, and $\gamma_*$ is the zero of $\Lambda$, since $\gamma_*$ is characterized by $\max(S-\gamma_*(C_{1/2}-C_*))=0$.  The script gives $\Lambda(4)>0.0118>0>-0.0108>\Lambda(5)$ and the enclosure of the root.
\end{proof}

The corner in~(3) requires the coefficient $\gamma_*$: for $\gamma>\gamma_*$ the supremum near $T=\frac12$ is attained only by the orbit state of the sixth roots, whose branch $-\gamma C_T$ is real analytic in $T$ by Lemma~\ref{lem:analytic}, and for $2<\gamma<\gamma_*$ only by a single moving state: the proof of~(4) applies verbatim for every $2<\gamma\le5$ (the caps are disjoint as $s\le\frac1{10}$, $\mathrm{Pen}$ is increasing, and $S_0$ is non-increasing with $S_0(5)>0$), so at $T=\frac12$ the supremum is attained at exactly one state, and by the one-sided-derivative argument in the proof of~(3) $\mathcal P$ is differentiable at $T=\frac12$.  By Lemma~\ref{lem:analytic} no single configuration has a non-analytic free energy at $T=\frac12$; the corner is a property of the counting problem.

\subsection{Two polygons}
\label{subsec:polygons}

Let $q\ge2$ have at least two distinct prime factors, and for $w\in\Qbar^\times$ with $w^q\ne1$ consider the $2q$ lines of $\Qbar^2$ spanned by $(\zeta,1)$ and $(w\zeta,1)$, $\zeta\in\mu_q$, with the weights $\frac1q$; write $C_T(w)$ for their chart free energy and $a=1/(2T)$.  For $s\in\mathbb R$ and $\theta\in\mathbb R$ put
\[
B_a(s,\theta)=\sum_{l=0}^{q-1}\bigl[2\cosh s-2\cos(\theta+2\pi l/q)\bigr]^a,\qquad D_a=B_a(0,0),\qquad F_a(s,\theta)=T\log\frac{D_a+B_a(s,\theta)}q ,
\]
and write $\mathbf E_\infty\varphi(w)=\sum_{v\mid\infty}n_v\varphi(\log|\sigma_vw|,\arg\sigma_vw)$.  Call $w$ \emph{allowed} if $w^q\ne1$.

\begin{theorem}[Two polygons]\label{thm:polygons}
\begin{enumerate}[label=(\arabic*)]
\item $C_T(w)=\frac12\sum_{v\nmid\infty}n_v\bigl|\log|w|_v\bigr|+\mathbf E_\infty F_a(w)$, and $C_{1/2}(w)-\log2=\frac12\sum_{v\nmid\infty}n_v|\log|w|_v|+\mathbf E_\infty\log\cosh(s/2)$, $s=\log|\sigma_vw|$.  The allowed $w$ with $C_{1/2}(w)=\log2$ are exactly the allowed roots of unity.
\item Let $1\le j\le q-1$.  For $a$ in a sufficiently small neighbourhood of $j$, the minimum of $C_T$ over the allowed $w$ is attained exactly at the $w$ with $w^q=-1$ if $\sin(\pi a)<0$, exactly at the $w$ with $w^q=e^{\pm i\pi/3}$ if $\sin(\pi a)>0$, and at every allowed root of unity if $a=j$; and $T\mapsto\min_wC_T(w)$ has unequal one-sided derivatives at $T=1/(2j)$.
\item If $b_N/N^2\to\infty$, then $-b_N^{-1}\log\sum_{O}e^{-b_NC_T(O)}\to\inf_wC_T(w)$ (the minimum of~(2) when $a$ is near $j$), the sum over the closed points $O$ of allowed $w$ of degree at most $N$.
\end{enumerate}
\end{theorem}

In particular, through $T=\frac12$ the order of $w^q$ at the minimum changes from $2$ to $6$ as $T$ increases.  The minimum in (2) is the limit of free energies at speed $b_N\gg N^2$ of (3), not the free energy of a fixed configuration, which is analytic by Lemma~\ref{lem:analytic}.

\begin{proof}
(1) \emph{Infinite places.}  For an embedding with $|w|=e^s$, divide the vectors of the second polygon by $e^{s/2}$; this changes the local term by $\frac1q\cdot q\cdot\frac s2$ and the vector $x$ by a vector of the form $(\sum_{i\in B}a_i)_B$.  The new determinants are $\zeta-\zeta'$ in each polygon and $e^{-s/2}(\zeta-w\zeta')$ between them, and $|\zeta-w\zeta'|^2e^{-s}=2\cosh s-2\cos(\theta+\arg(\zeta'/\zeta))$.  The rotations by $\mu_q$ permute each polygon, and the two polygons now have equal internal sums, so the Gibbs law proportional to $|d_B|^{2a}$ on all pairs has all marginals equal to $\frac1q$; hence it is the maximizer over $\cl(m)$, and the local maximum is $T\log\sum_B|d_B|^{2a}=T\log(q(D_a+B_a))$.  With $T\sum_im_i\log m_i=-2T\log q$ and the shift $\frac s2$, the local term is $F_a(s,\theta)+\frac s2$.  \emph{Finite places.}  Every determinant has $\log|d_B|_v\le\log^+|w|_v$.  A cyclic matching $\{(\zeta_l,w\zeta_{l+i})\}_l$, with the uniform law on its $q$ pairs, is a chart law attaining this bound for every pair: this is clear if $|w|_v\ne1$, and if $|w|_v=1$ choose $i$ with $w\zeta_{l+i}/\zeta_l$ not congruent to $1$, which is possible because $\mu_q$ has at least two residues modulo the prime, as $q$ is not a prime power.  So the local term is $\log^+|w|_v$.  Summing, with $\sum_{v\mid\infty}n_v\log|w|_v=-\sum_{v\nmid\infty}n_v\log|w|_v$ and $\log^+x-\frac12\log x=\frac12|\log x|$, gives the formula.  At $T=\frac12$, $D_1=2q$ and $B_1=2q\cosh s$, and $\frac12\log\frac{2q+2q\cosh s}q=\log2+\log\cosh\frac s2$.  The last statement follows from Kronecker's theorem~\cite[Satz~I, p.~173]{Kronecker}.

(2) \emph{The circle.}  For $s=0$, $B_a(0,\theta)$ depends only on $x=2-2\cos(q\theta)\in[0,4]$, and for $0<a<q$
\begin{equation}\label{eq:polyidentity}
B_a(0,\theta)-D_a=\frac{a\sin\pi a}\pi\,L_a(x),\qquad L_a(x)=\int_0^\infty t^{a-1}\log\Bigl(1+\frac x{P(t)}\Bigr)dt,\quad P(t)=2\bigl(\mathrm T_q(1+\tfrac t2)-1\bigr),
\end{equation}
$\mathrm T_q$ the Chebyshev polynomial.  Indeed $\prod_l(t+2-2\cos(\theta+2\pi l/q))=2\mathrm T_q(1+\frac t2)-2\cos q\theta=P(t)+x$; for $0<a<1$ the identity $y^a=\frac{\sin\pi a}\pi\int_0^\infty t^{a-1}\frac y{t+y}\,dt$, summed over the $q$ numbers $y_l=2-2\cos(\theta+2\pi l/q)$, gives $B_a(0,\theta)=\frac{\sin\pi a}\pi\int_0^\infty t^{a-1}\bigl(q-t\frac{P'(t)}{P(t)+x}\bigr)dt$, and subtracting the case $x=0$ and integrating by parts gives~\eqref{eq:polyidentity}, the boundary terms vanishing as $P(t)\sim q^2t$ at $0$ and $P(t)\sim t^q$ at $\infty$; both sides are analytic in $a$ for $0<\operatorname{Re}a<q$.  The function $L_a$ is increasing in $x$, $L_a(0)=0$, and at $a=j$ the right side of~\eqref{eq:polyidentity} vanishes.  Off the circle, $B_a(s,\theta)$ is strictly increasing in $|s|$, and the finite terms are non-negative.

\emph{$\sin\pi a<0$.}  Then $F_a(0,\cdot)$ is decreasing in $x$, so $C_T(w)\ge F_a(0,4)$, with equality if and only if $|w|_v=1$ at every place and $x=4$ at every infinite place, that is, if and only if $w^q=-1$.

\emph{$\sin\pi a>0$.}  Write $\varphi_a(x)=F_a(0,\theta)$, $X=2\cosh(qs)-2\cos(q\theta)=|1-w^q|^2/|w|^q\ge x$, and let $\lambda_a$ be the derivative of $\varphi_a$ with respect to $\log x$ at $x=1$; $\lambda_a>0$ and $\lambda_a\to0$ as $a\to j$.  We show that for $a$ close to $j$ on this side,
\begin{equation}\label{eq:polytangent}
F_a(s,\theta)\ \ge\ \varphi_a(1)+\lambda_a\log X\quad\text{for all }(s,\theta),\ \text{with equality only for }s=0,\ x=1,\qquad\lambda_a<\frac1{2q}.
\end{equation}
As functions of $\xi=\log x$, the quotients $(\varphi_a(e^\xi)-\varphi_a(1))/\lambda_a$ converge, as $a\to j$, in $C^2$ on every compact subinterval of $(-\infty,\log4]$, to $\ell(\xi)=(L_j(e^\xi)-L_j(1))/(\partial_\xi L_j(e^\xi)|_{\xi=0})$, which is strictly convex since $\partial_\xi^2\log(1+e^\xi/P)=e^\xi P/(P+e^\xi)^2>0$; and they are bounded below by $-\mathsf A$ for a fixed $\mathsf A$, since $\varphi_a$ is increasing in $x$ and $(\varphi_a(0)-\varphi_a(1))/\lambda_a$ converges.  Choose $0<\epsilon<1$ with $\log(2\epsilon)<-\mathsf A$.  On $[\log\epsilon,\log4]$ the approximants are strictly convex for $a$ close to $j$, by the $C^2$ convergence, with value $0$ and derivative $1$ at $\xi=0$, so they are at least $\xi$; for $x<\epsilon$ they are at least $-\mathsf A>\log x$.  This gives~\eqref{eq:polytangent} on the circle.  For $0<|s|\le s_0$, with $2\cosh(qs_0)-2\le\epsilon$: if $x<\epsilon$, then $X<2\epsilon$ and $F_a(s,\theta)\ge\varphi_a(x)\ge\varphi_a(1)-\lambda_a\mathsf A>\varphi_a(1)+\lambda_a\log X$; if $x\ge\epsilon$, then $\log(X/x)\le C_\epsilon s^2$ with $C_\epsilon=O(q^2/\epsilon)$, while $F_a(s,\theta)-F_a(0,\theta)\ge c_0s^2$ uniformly in $\theta$ and in $a$ near $j$, since one of the $q$ terms of $B_a$ has base bounded away from $0$; so $F_a(s,\theta)\ge\varphi_a(1)+\lambda_a\log x+c_0s^2>\varphi_a(1)+\lambda_a\log X$ once $\lambda_aC_\epsilon<c_0$.  For $s_0\le|s|\le R_0$, at $a=j$ the function $F_j(0,\cdot)$ is constant, so $F_j(s,\theta)-\varphi_j(1)$ has a positive lower bound there, which persists for $a$ near $j$ by uniform continuity, while $\lambda_a\log X\le\lambda_a\log(2\cosh(qR_0)+2)\to0$.  For $|s|\ge R_0$, $F_a(s,\theta)=\frac{|s|}2+O(1)$ and $\log X\le q|s|+\log4$, so~\eqref{eq:polytangent} holds for $R_0$ large, as $\lambda_aq<\frac12$.

Given~\eqref{eq:polytangent}, $\mathbf E_\infty\log X=-\sum_{v\nmid\infty}n_v\log(|1-w^q|_v^2/|w|_v^q)\ge-q\sum_{v\nmid\infty}n_v|\log|w|_v|$ by the product formula, so $C_T(w)\ge\varphi_a(1)+(\frac12-\lambda_aq)\sum_{v\nmid\infty}n_v|\log|w|_v|\ge\varphi_a(1)$, with equality if and only if $w$ is a root of unity with $|1-w^q|=1$ at every embedding, that is, $w^q=e^{\pm i\pi/3}$.  At $a=j$, $F_j(0,\cdot)$ is constant on the circle and every allowed root of unity attains the minimum.

\emph{The corner.}  Near $a=j$ the minimum is $\varphi_a(4)$ on one side and $\varphi_a(1)$ on the other, and $\varphi_a(4)-\varphi_a(1)=T\log\frac{2D_a+\epsilon_aL_a(4)}{2D_a+\epsilon_aL_a(1)}$ with $\epsilon_a=a\sin(\pi a)/\pi$; its $a$-derivative at $j$ is $T\epsilon'_j(L_j(4)-L_j(1))/(2D_j)\ne0$, since $\epsilon'_j=j\cos(\pi j)\ne0$ and $L_j(4)>L_j(1)$.  So the two branches cross transversally, the minimum is the smaller of the two, and as $T=1/(2a)$ has non-zero derivative, its one-sided $T$-derivatives at $1/(2j)$ differ.

(3) For every $\epsilon>0$ some closed point $O_\epsilon$ has $C_T(O_\epsilon)<\inf C_T+\epsilon$, and it is counted once $N\ge\deg O_\epsilon$; this gives the lower bound for the sum.  By (1), $F_a(s,\theta)\ge\frac{|s|}2-C_1$, so $C_T(w)\ge h(w)-C_1$ with $h(w)$ the Weil height, and the closed points of degree at most $N$ with $C_T\le m+j+1$ number at most $e^{O(N^2(1+j))}$; as $N^2/b_N\to0$, the contribution of the points with $C_T\ge m+\epsilon$, $m=\inf C_T$, is $e^{-b_N(m+\epsilon)+o(b_N)}$.
\end{proof}

If $q$ is a prime power the finite-place step fails: for $w$ a root of unity of order a power of the prime dividing $q$, all the points have the same residue at a place above that prime.

\subsection{Cooling at a torsion minimum}
\label{subsec:cooling}

Continue with the two polygons at $T=\frac12$, and put $\mathsf E(w)=C_{1/2}(w)-\log2$, given by Theorem~\ref{thm:polygons}(1).  Let $\mathsf m$ be the normalized arc length on the unit circle, $h(w)$ the Weil height and $W_1$ the Kantorovich distance on $\mathcal P(\mathbb P^1(\mathbb C))$ for the chordal distance.

\begin{lemma}[Transport to the circle]\label{lem:transport}
For $w\in\Qbar^\times$ of degree $d\ge2$ with orbit measure $\mu_w$,
\[
W_1(\mu_w,\mathsf m)\ \le\ \frac1d+\Bigl(\frac{2h(w)+(\log d+2)/d}2\Bigr)^{1/2} .
\]
\end{lemma}

\begin{proof}
Let $\lambda$ be the average over the conjugates $w_i$ of the normalized arc length on the circle of radius $1/d$ about $w_i$; as $[z,z']\le|z-z'|$ in the affine coordinate, $W_1(\mu_w,\lambda)\le1/d$.  Let $F=\mathsf A\prod_i(X-w_iY)$ be the primitive integral form, $\mathsf A>0$.  For the affine kernel, the mean of $\log|z-z'|$ over two circles is at least $\log|w_i-w_j|$ for $i\ne j$ and equals $\log\frac1d$ for $i=j$, so the affine energy of $\lambda$ is at least $d^{-2}\sum_{i\ne j}\log|w_i-w_j|-\frac{\log d}d\ge-\frac{2(d-1)\log\mathsf A}{d^2}-\frac{\log d}d$, as the discriminant $\mathsf A^{2d-2}\prod_{i\ne j}(w_i-w_j)$ is a non-zero integer.  The affine potential of $\mathsf m$ is $\log^+|z|$, a $1$-Lipschitz function, and $\frac1d\sum_i\log^+|w_i|=h(w)-\frac1d\log\mathsf A$ by Gauss's lemma, so $\int\log^+|z|\,d\lambda\le h(w)-\frac1d\log\mathsf A+\frac1d$.  For the signed measure $\lambda-\mathsf m$ of mass $0$, the affine and chordal energies agree, and so $-I(\lambda-\mathsf m)\le2h(w)+(\log d+2)/d$.  If $\varphi$ is $1$-Lipschitz for the chordal distance, $|\nabla\varphi|\le\frac12$ on the unit sphere, and with $\Delta U_{\lambda-\mathsf m}=2\pi(\lambda-\mathsf m)$ the Cauchy--Schwarz inequality gives $|\int\varphi\,d(\lambda-\mathsf m)|\le\frac1{2\pi}\cdot\frac12(4\pi)^{1/2}\|\nabla U\|_2=(-I(\lambda-\mathsf m)/2)^{1/2}$.  By Kantorovich duality the lemma follows.
\end{proof}

\begin{theorem}[Cooling]\label{thm:cooling}
Let $0<\mathsf a<1$, $\gamma_N=N^{\mathsf a}$ and $\mathsf B_N=N^2/\gamma_N$.  For the closed points $O$ of allowed $w$ of degree at most $N$, with weights $e^{-\gamma_NN^2\mathsf E(O)}$, record $(\mu_O,\nu_O,\mathsf e_O)$, with $\nu_O=\frac1d\sum_i\delta_{\gamma_N\log|w_i|}$ over the conjugates and $\mathsf e_O=\gamma_N^2\mathsf E(O)$, in $\mathcal P(\mathbb P^1(\mathbb C))\times\mathcal P_1(\mathbb R)\times[0,\infty)$, with $W_1$ on $\mathcal P_1(\mathbb R)$.  These laws satisfy an LDP at speed $\mathsf B_N$ with the good rate function
\[
R(\mathsf m,\nu,\mathsf e)=\frac16+\mathsf e-\frac14\iint|y-y'|\,d\nu(y)\,d\nu(y')\qquad\text{if }\int y\,d\nu=0\text{ and }\int y^2\,d\nu\le8\mathsf e,
\]
$R(\mu_O,\delta_0,0)=\frac16$ for every closed point $O$ of an allowed root of unity, and $R=+\infty$ elsewhere.  The contracted rate of $\mathsf e$ is $(\sqrt{\mathsf e}-1/\sqrt6)^2$, and $R$ vanishes exactly at $(\mathsf m,\nu_{\mathrm u},\frac16)$, with $\nu_{\mathrm u}$ the uniform law on $[-2,2]$.
\end{theorem}

\begin{proof}
\emph{Energy.}  For the primitive polynomial $F=\mathsf A\prod_{i\le d}(X-w_i)$, $\mathsf A>0$, with constant term of absolute value $\mathsf C$ and $s_i=\log|w_i|$, Gauss's lemma for $F$ and for its reverse gives $\sum_{v\nmid\infty}n_v\log^+|w|_v=\frac1d\log\mathsf A$ and $\sum_{v\nmid\infty}n_v\log^+|1/w|_v=\frac1d\log\mathsf C$, so by Theorem~\ref{thm:polygons}(1)
\begin{equation}\label{eq:coolE}
\mathsf E=\frac{\log(\mathsf A\mathsf C)}{2d}+\frac1d\sum_i\log\cosh\frac{s_i}2,\qquad\sum_is_i=\log(\mathsf C/\mathsf A).
\end{equation}
So bounded $\mathsf e$ forces $\log(\mathsf A\mathsf C)\le2d\mathsf e/\gamma_N^2$ and $|\int y\,d\nu_O|\le2\mathsf e/\gamma_N\to0$; and as $\log\cosh(s/2)\ge c\min(s^2,|s|)$, the second moments of $\nu_O$ on bounded sets are at most $8\mathsf e+o(1)$ and the first moments outside them $O(\mathsf e/\gamma_N)$, so the family is uniformly integrable, and its limits satisfy $\int y\,d\nu=0$, $\int y^2\,d\nu\le8\mathsf e$ (by $\log\cosh(s/2)=s^2/8+O(s^4)$).  The orbit measures of unbounded degree with bounded $\mathsf e$, so that $\mathsf E=\mathsf e/\gamma_N^2\to0$, tend to $\mathsf m$ by Lemma~\ref{lem:transport} and $h(w)=O(\sqrt{\mathsf E}+\mathsf E)$, which follows from~\eqref{eq:coolE}; bounded degrees and bounded $\mathsf E$ give finitely many closed points, and among them $\mathsf E=0$ exactly at the roots of unity.

\emph{Upper count.}  Fix $d\le N$ and $\mathsf E\le1$.  Record $d$, $\mathsf A$ and the roots, sorted by $s_i$, rounded to relative polar precision $\epsilon=N^{-6}$; since $|s_i|=O(d)$ there are $e^{O(N\log N)}$ cells, which is $o(\mathsf B_N)$ in the exponent as $\mathsf a<1$.  For an occupied cell with representative $F$ we bound the number of integral polynomials in it by
\begin{equation}\label{eq:coolcount}
\log\#\ \le\ \frac14\sum_{i,j}|s_i-s_j|+O(d^2\mathsf E+d\log N).
\end{equation}
Every polynomial $G$ of the cell lies in the real convex body $K_F=\{G:|G(z)|\le\mathsf A\prod_i(|z-w_i|+c_1\epsilon|w_i|)\ \forall z\in\mathbb C\}$, for a fixed constant $c_1$.  \emph{Volume.}  Evaluating at $d+1$ points on circles of logarithmic radii $s_1,\dots,s_d,0$, at independent uniform angles, the expected logarithm of the Vandermonde determinant is $\frac12\sum_{i\ne j}\max(t_i,t_j)$ by Jensen's formula, and the angular mean of $\log(|z-w_i|+c_1\epsilon|w_i|)$ on the circle of logarithmic radius $t$ is at most $\max(t,s_i)+O(\sqrt\epsilon)$; choosing angles at least as good as the mean and passing to real rows as in the proof of Lemma~\ref{lem:volume}, $\log\operatorname{vol}K_F\le(d+1)\log\mathsf A+\frac12\sum_{i,j}\max(s_i,s_j)+\frac12\sum_is_i+O(d)$, and with $\max(x,y)=\frac{x+y}2+\frac{|x-y|}2$, \eqref{eq:coolE} and $\sum_is_i=\log(\mathsf C/\mathsf A)$ this is at most $\frac14\sum_{i,j}|s_i-s_j|+O(d^2\mathsf E+d)$.  \emph{The lattice.}  Let $u$ be a non-zero integral linear functional on the coefficients and $\mathsf L=\sup_{K_F}|u|$.  If $\mathsf L<1$ then $u(F)=0$, and $Q(z)=u_x\bigl((F(x)-F(z))/(x-z)\bigr)$ is a non-zero integral polynomial of degree $<d$ (otherwise $u$ would vanish on all polynomials of degree $<d$, and with $u(F)=0$ on all of degree $d$); applying $u$ to the real and imaginary parts of $c_1\epsilon|w_i|F(x)/(x-w_i)$, which lie in $K_F$, the multiset of the $w_i$ being stable under conjugation, gives $|Q(w_i)|\le2\mathsf L/(c_1\epsilon|w_i|)$, and the non-zero integer $\operatorname{Res}(F,Q)$ gives $\mathsf L\ge c_1\epsilon/(2\mathsf A)$.  So every non-zero integral functional $u$ has $\sup_{K_F}|u|\ge c_1\epsilon/(2\mathsf A)$.  To compare $K_F$ with an ellipsoid, put $\Phi_F(z)=\mathsf A\prod_i(|z-w_i|+c_1\epsilon|w_i|)$, which is positive on $\mathbb C$ as $w\ne0$, so that $K_F=\{G:\sup_z|G(z)|/\Phi_F(z)\le1\}$, the quotient extending continuously to $z=\infty$ with value $|g_d|/\mathsf A$, $g_d$ the leading coefficient.  Choose points $z_0,\dots,z_d$ of $\mathbb P^1(\mathbb C)$, with $G(\infty)/\Phi_F(\infty)$ read as $g_d/\mathsf A$, and phases $|\zeta_i|=1$ maximizing $|\det\Psi|$ for the real linear map $\Psi(G)=(\operatorname{Re}(\zeta_iG(z_i))/\Phi_F(z_i))_{0\le i\le d}$.  Exactly as in the proof of Lemma~\ref{lem:volume}, Cramer's rule and the maximality give $\Psi^{-1}(\frac1{d+1}Q)\subseteq K_F\subseteq\Psi^{-1}(Q)$ for the cube $Q=[-1,1]^{d+1}$, so the ellipsoid $\mathcal E=\Psi^{-1}(B)$, $B$ the Euclidean unit ball, satisfies $(d+1)^{-1}\mathcal E\subseteq K_F\subseteq(d+1)^{1/2}\mathcal E$.  In the coordinates given by $\Psi$, $\mathcal E$ is the unit ball, the lattice is $\Lambda=\Psi(\mathbb Z^{d+1})$, its dual vectors are the $v$ with $v\circ\Psi$ integral, and the length of such a $v\ne0$ is $\sup_{\mathcal E}|v\circ\Psi|\ge(d+1)^{-1/2}\sup_{K_F}|v\circ\Psi|\ge l:=c_1\epsilon/(2(d+1)^{1/2}\mathsf A)$.  Now use the transference estimate, with $\mathsf D=d+1$ and $t=4\sqrt{\mathsf D}/l$: the dual vectors with $jl\le|v|<(j+1)l$ number at most $(2j+3)^{\mathsf D}$, since the balls of radius $l/2$ about them are disjoint, so $\sum_{v\ne0}e^{-\pi t^2|v|^2}\le\sum_{j\ge1}(2j+3)^{\mathsf D}e^{-16\pi\mathsf Dj^2}<\frac12$; by Poisson summation $\sum_{x\in\Lambda}e^{-\pi|x+y|^2/t^2}\ge t^{\mathsf D}/(2\operatorname{covol}\Lambda)$ for every $y$, while the part of this sum with $|x+y|>R$ is at most $e^{-\pi R^2/(2t^2)}\sum_xe^{-\pi|x+y|^2/(2t^2)}\le e^{-\pi R^2/(2t^2)}\cdot\frac32(\sqrt2\,t)^{\mathsf D}/\operatorname{covol}\Lambda$, which is smaller for $R^2=2t^2(\mathsf D\log2+\log3)/\pi$.  So every $y$ is within $R=O(\mathsf D/l)$ of $\Lambda$, and, as $\mathcal E\subseteq(d+1)K_F$, the covering radius of $\mathbb Z^{d+1}$ for the norm of $K_F$ is at most $(d+1)R=O((d+1)^{5/2}\mathsf A/\epsilon)$.  The translates of a fundamental domain of $\mathbb Z^{d+1}$ contained in that multiple of $K_F$, one for each integral $G\in K_F$, are disjoint and lie in $(1+O((d+1)^{5/2}\mathsf A/\epsilon))K_F$; this gives~\eqref{eq:coolcount}, with $\log\mathsf A\le2d\mathsf E$ (by~\eqref{eq:coolE}, as $\mathsf C\ge1$) and $\log(1/\epsilon)=6\log N$.  \emph{The exponent.}  Dividing~\eqref{eq:coolcount} by $\mathsf B_N=N^2/\gamma_N$ and using $d\le N$, the local upper exponent at a state $(\mathsf m,\nu,\mathsf e)$ is at most $\frac14\iint|y-y'|\,d\nu\,d\nu$; the weight contributes $-\mathsf e$.  For the tail, $\frac1d\sum_i|s_i|=O(\sqrt{\mathsf E}+\mathsf E)$ makes the normalized counts on shells of $\mathsf e$ with $\mathsf E\le1$ at most $O(\sqrt{\mathsf e+1}+(\mathsf e+1)/\gamma_N)+o(1)$, and for $\mathsf E>1$ Lemma~\ref{lem:orbits}(d) bounds the logarithm of the count by $O(N^2(1+\mathsf E))=o(\mathsf B_N\mathsf e)$; with the factor $e^{-\mathsf B_N\mathsf e}$ this is exponential tightness.

\emph{Lower count.}  Let $\nu$ be a law on $[-R_1,R_1]$ with mean $0$ and $\int y^2\,d\nu=8\mathsf e>0$.  Put $K_0=\lceil\gamma_N\log^2N\rceil$, let $d$ be the largest multiple at most $N$ of the least power of $2$ exceeding $K_0$, let $y_1\ge\dots\ge y_d$ be the averages of the decreasing quantile function of $\nu$ over the intervals $[\frac{i-1}d,\frac id]$, and $b_j=\gamma_N^{-1}\sum_{i\le j}y_i\ge0$.  Count the monic polynomials $z^d+\sum_{j\ge1}a_jz^{d-j}$ with constant term $1$, with $a_j=0$ for the $K_0$ indices next to each end, $|a_j|\le4e^{b_j}$ otherwise, congruent to $(z+1)^d$ modulo $2$ (compatible with the zeros, since $2^m\mid d$ with $2^m>K_0$ makes the binomial coefficients of those indices even) and with $F(1)\equiv2$ modulo $4$; the polynomials $F(z+1)$ are Eisenstein at $2$, so the $F$ are irreducible.  Their number is at least $\exp(\sum_jb_j-O(d+R_1K_0^2/\gamma_N))=\exp\bigl(\frac1{4\gamma_N}\sum_{i,j}|y_i-y_j|-o(\mathsf B_N)\bigr)$, by sorting and $\sum_iy_i=0$.  For $|z|\ge\exp((R_1+1)/\gamma_N)$ the terms other than $z^d$ have total relative size at most $4de^{-K_0/\gamma_N}<1$, and likewise for the reverse polynomial, so the scaled radial marks are bounded; Jensen's formula and the coefficient bounds give $\frac1d\sum_i\max(t,\gamma_Ns_i)\le\frac1d\sum_i\max(t,y_i)+\frac{\gamma_N}d\log(4d+4)$ for every $t$, so every limit of the radial laws is dominated by $\nu$ in the convex order.  The Gini mean difference is strictly increasing in the convex order: for a centred law with decreasing quantile function $Q$, $\int_0^pQ=\inf_t(pt+\int(y-t)_+\,d\nu)$, and $\frac14\iint|y-y'|=\frac12\int_0^1(1-2p)Q(p)\,dp=\int_0^1\bigl(\int_0^pQ\bigr)dp$, so domination with equal Gini difference forces equal laws.  So by the upper count and compactness the counted polynomials concentrate near $\nu$, where~\eqref{eq:coolE} and the bounded marks give the energy $\mathsf e$.  General centred laws with $\int y^2\,d\nu\le8\mathsf e$ are reached by truncating, recentring and adding a vanishing symmetric mass far out to supply the missing second moment; $\mathsf m$ with $\mathsf e=0$ is reached by roots of unity of growing order, and each allowed root of unity of bounded degree is its own state, with rate $\frac16$ relative to the normalization below.

\emph{Optimization.}  By Cauchy--Schwarz, $\frac12\int_0^1(1-2p)Q(p)\,dp\le\frac12(\frac13)^{1/2}(\int Q^2)^{1/2}\le(2\mathsf e/3)^{1/2}$, with equality exactly for a centred uniform law; $\max_{\mathsf e}((2\mathsf e/3)^{1/2}-\mathsf e)=\frac16$, at $\mathsf e=\frac16$, where the law is uniform on $[-2,2]$.  So $\mathsf B_N^{-1}\log$ of the partition function tends to $\frac16$, which gives $R$, and $\inf_\nu R=\frac16+\mathsf e-(2\mathsf e/3)^{1/2}=(\sqrt{\mathsf e}-1/\sqrt6)^2$.
\end{proof}

The speed $\mathsf B_N=N^{2-\mathsf a}$ needs $\mathsf a<1$ twice: the cell count $e^{O(N\log N)}$ and the cost $O(R_1K_0^2/\gamma_N)$ of the forced zeros must be $o(\mathsf B_N)$.  A Gaussian radial law with variance $8\mathsf e$ has $\frac14\iint|y-y'|=(2\mathsf e/\pi)^{1/2}<(2\mathsf e/3)^{1/2}$; it is not the typical law.

\subsection{Strong cooling in every rank}
\label{subsec:strongcooling}

For a rational $m$ in the base polytope of a matroid $\mathfrak M$ of rank $n$ on $\{1,\dots,M\}$, and $T>0$, consider the configurations $Z$ of $M$ lines spanning $\Qbar^n$ whose matroid of active charts is $\mathfrak M$, modulo $\GL_n$ and column scaling, with a constructible set $\Sigma$ of such configurations, defined over $\mathbb Q$ and stable under the action of $\operatorname{Gal}(\Qbar/\mathbb Q)$, fixed.  Choose a list of rational chart laws $c_1,\dots,c_J$ containing the vertices of $\cl(m)$ and, for a rational law $p_0$ positive on the active charts and a large integer $L$, the laws $p_0+u/L$ for the exponent vectors $u$ of the fundamental cycle monomials (which have zero marginals), with $Lc_{jB}\in\mathbb Z$, and put $Y_j=\prod_Bd_B^{Lc_{jB}}$, $y=[Y_1:\dots:Y_J]\in\mathbb P^{J-1}$, which is invariant under $\GL_n$ and column scaling, as every $c_j$ has marginals $m$.  By the proof of Lemma~\ref{lem:sixcomplete}, after scaling a spanning forest the entries of the normalized active representation are cycle monomials, $\prod_Bd_B^{u_B}=Y_{p_0+u/L}/Y_{p_0}$, so $Z\mapsto y$ is injective on normalized configurations (of their active part; the statement below concerns the points $y$); let $\mathcal U$ be the image of $\Sigma$, a constructible subset of the projective torus.  Put
\[
f_T(y)=\max_{\alpha\in\Delta_J}\Bigl\{\sum_j\frac{\alpha_j}L\log\frac{|Y_j|}{\max_i|Y_i|}+T\Bigl(H\Bigl(\sum_j\alpha_jc_j\Bigr)+\sum_im_i\log m_i\Bigr)\Bigr\},
\]
with $\alpha_j=0$ where $Y_j=0$; it is continuous on $\mathbb P^{J-1}(\mathbb C)$ (near a point where the $Y_j$, $j\in Z_0$, vanish, a maximizer there stays admissible nearby, which gives lower semicontinuity; at nearby points the maximizing $\alpha$ give mass tending to $0$ to $Z_0$, as the other terms are bounded, which gives upper semicontinuity).  Since $\{\sum_j\alpha_jc_j\}=\cl(m)$ and at a finite place the maximum over $\cl(m)$ is attained at a vertex, $C_T=h_{\max}(y)/L+\int f_T\,d\mu_y$, with $h_{\max}$ the Weil height and $\mu_y$ the orbit measure.

\begin{proposition}[Strong cooling, conditional]\label{prop:strongcooling}
Assume the following approximation statement, which is~\cite[Thm.~2.10.3]{Szachniewicz} (Theorem~A there), restated with $\varepsilon\to0$: \emph{$(\mathrm{Sz})$ for a normal, generically smooth arithmetic variety $\mathcal Z$ over $\mathbb Z$, that is, an integral scheme projective over $\operatorname{Spec}\mathbb Z$ whose generic fibre $\mathcal Z_{\mathbb Q}$ is smooth over $\mathbb Q$, with $\dim\mathcal Z\ge2$, every real linear functional on the arithmetic $\mathbb R$-divisors of $C^0$-type of $\mathcal Z$ that is non-negative on effective ones, vanishes on principal ones and takes $(\operatorname{div}2,0)$ to $\log2$ is, on any finite list of arithmetic $\mathbb R$-divisors of $C^0$-type, a limit of normalized heights of closed points of $\mathcal Z_{\mathbb Q}$ outside any given proper closed subset of $\mathcal Z_{\mathbb Q}$.}  Let $b_N/N^2\to\infty$, and weight the closed points of $\mathcal U$ of degree at most $N$ by $e^{-b_NC_T}$.  Let $\mathfrak D_\infty$ consist of the closed points of $\mathcal U$ with their orbit measures and heights, and of the pairs $(\mu,h)$, $\mu$ a conjugation-invariant probability measure on $Z(\mathbb C)$ and $h\ge0$, for the integral subvarieties $Z\subseteq\mathbb P^{J-1}_{\mathbb Q}$ of positive dimension with $Z\cap\mathcal U$ dense in $Z$, such that
\begin{equation}\label{eq:strongdomain}
rh+\int\log\frac{|P(Y)|}{\|Y\|_\infty^r}\,d\mu\ \ge\ 0
\end{equation}
for every integral homogeneous polynomial $P$ of degree $r>0$ not vanishing on $Z$.  Put $\mathcal C(\mu,h)=h/L+\int f_T\,d\mu$ and $C_0=\inf_{\mathfrak D_\infty}\mathcal C$.  Then the laws of $(\mu_y,h(y))$ satisfy an LDP at speed $b_N$ with rate $\mathcal C-C_0$ on $\mathfrak D_\infty$ and $+\infty$ elsewhere.
\end{proposition}

\begin{proof}
\emph{Necessity of~\eqref{eq:strongdomain}.}  For a sequence of distinct closed points of bounded height converging to $(\mu,h)$, choose an integral subvariety $Z$ of least dimension containing infinitely many of them and pass to those; they eventually avoid every proper closed subset of $Z$.  For $P$ not vanishing on $Z$ and a point $y$ with $P(Y)\ne0$, the product formula gives $\sum_vn_v\log|P(Y)|_v=0$, while $\sum_vn_v\log\|Y\|_v=h_{\max}(y)$ for the maximum norms and $|P(Y)|_v\le\|Y\|_v^r$ at the finite places; so $rh_{\max}(y)+\int\log(|P(Y)|/\|Y\|_\infty^r)\,d\mu_y\ge0$; truncating the logarithm and passing to the limit gives~\eqref{eq:strongdomain}.

\emph{Sufficiency under $(\mathrm{Sz})$.}  Let $(\mu,h)$ satisfy~\eqref{eq:strongdomain} on $Z$.  Take a normal projective model $\mathcal Z$ over $\mathbb Z$ with smooth generic fibre and a proper birational map $\pi$ to the closure of $Z$ (resolve the singularities of $Z$ over $\mathbb Q$, take a projective model over $\mathbb Z$ and normalize it); then $\dim\mathcal Z=\dim Z+1\ge2$, and on the span of the pull-back of $\overline L_0=\overline{\mathcal O(1)}$, with the maximum metric, and of the archimedean metric changes $(0,2g)$, $g$ continuous and conjugation-invariant on $Z(\mathbb C)$, pulled back by $\pi$, put $\ell(t\overline L_0+(0,2g))=th+\int g\,d\mu$.  For a big class $x=t\,\pi^*\overline L_0+(0,2g)$ of this span, its generic fibre is big, so $t>0$; for rational $t'>t$ the class $x'=x+(t'-t)\pi^*\overline L_0$ is big as well, since $\pi^*\overline L_0$ is effective (a coordinate $Y_i$ not vanishing on $Z$ has maximum norm at most $1$ at every place).  For large $n$ with $nt'\in\mathbb Z$ there is a non-zero integral section $s$ of $\pi^*\mathcal O(nt')$ with $\log(|s|/\|Y\|_\infty^{nt'})\le ng$ on $\mathcal Z(\mathbb C)$.  Let $\hat Z$ be the closure of $Z$ in $\mathbb P^{J-1}_{\mathbb Z}$.  As $\pi$ is proper and birational, $\pi_*\mathcal O_{\mathcal Z}$ is a coherent $\mathcal O_{\hat Z}$-algebra equal to $\mathcal O_{\hat Z}$ on a dense open set, so its conductor $\mathfrak c=\{a\in\mathcal O_{\hat Z}:a\,\pi_*\mathcal O_{\mathcal Z}\subseteq\mathcal O_{\hat Z}\}$ is a non-zero ideal sheaf; by Serre's theorem $\mathfrak c(k)$ is generated by its global sections for some $k$, and we fix one, $\mathsf c$, not vanishing on $Z$: a homogeneous form of degree $k$ with $\mathsf c\cdot\pi_*\mathcal O_{\mathcal Z}(m)\subseteq\mathcal O_{\hat Z}(m+k)$ for all $m$.  Then $\mathsf cs\in H^0(\hat Z,\mathcal O_{\hat Z}(nt'+k))$, and for $nt'+k$ large, $H^1(\mathbb P^{J-1}_{\mathbb Z},\mathcal I_{\hat Z}(nt'+k))=0$ by Serre vanishing, so $\mathsf cs$ is the restriction of an integral homogeneous polynomial $P$ of degree $r=nt'+k$, not vanishing on $Z$, with $\log(|P(Y)|/\|Y\|_\infty^r)\le ng+\log\sup_{Z(\mathbb C)}(|\mathsf c(Y)|/\|Y\|_\infty^k)$.  By~\eqref{eq:strongdomain}, $rh+n\int g\,d\mu+O(1)\ge0$ with $O(1)$ independent of $n$; dividing by $n$ and letting $n\to\infty$ gives $\ell(x')=t'h+\int g\,d\mu\ge0$, and letting $t'\downarrow t$ gives $\ell(x)\ge0$.  Fix $C$ so large that $\mathsf B=\pi^*\overline L_0+(0,2C)$ is big: integral forms of degree $n$ in the standard monomials of $Z$, with coefficients at most $e^{n(C-1)}$, give $e^{cn^{\dim Z+1}}$ distinct sections of sup-norm at most $1$.  If the class of $x$ in the span is effective, $x+\epsilon\mathsf B$ is big for every $\epsilon>0$ (effective plus big is big, and the arithmetic volume depends only on the class~\cite[Def.~2.5.1(4)]{Szachniewicz}), so $\ell(x)\ge0$; in particular $\ell$ vanishes on the principal classes of the span.

\emph{The order unit.}  For every continuous arithmetic divisor $x=(D,g_D)$ of $\mathcal Z$ there is $\lambda>0$ with $\lambda\mathsf B-x$ effective.  Indeed, fix an ample line bundle $\mathcal A$ on $\mathcal Z$ with a continuous metric.  Changing $x$ by a principal divisor, write $D=\sum_ia_iD_i$ with $D_i$ effective Cartier~\cite[Lemma~2.3.6]{Szachniewicz}, and put $D'=\sum_{a_i>0}\lceil a_i\rceil D_i\ge D$.  For large $m$, $\mathcal A^{\otimes m}(-D')$ has a non-zero global section, so, as $D'-D\ge0$, $m\overline{\mathcal A}-x+(0,2c_1)$ is effective up to a principal divisor for a constant $c_1$.  As $\pi^*\mathcal O(1)$ is big on the generic fibre, Kodaira's lemma gives a non-zero section of $\pi^*\mathcal O(j)\otimes\mathcal A^{-1}$ over $\mathbb Q$ for some $j$, and an integer multiple of it is integral, so $j\pi^*\overline L_0-\overline{\mathcal A}+(0,2c_2)$ is effective for a constant $c_2$.  For $\lambda\ge mj$ with $\lambda C\ge c_1+mc_2$,
\[
\lambda\mathsf B-x=(\lambda-mj)\,\pi^*\overline L_0+m\bigl(j\pi^*\overline L_0-\overline{\mathcal A}+(0,2c_2)\bigr)+\bigl(m\overline{\mathcal A}-x+(0,2c_1)\bigr)+\bigl(0,2(\lambda C-c_1-mc_2)\bigr)
\]
is a sum of effective classes, and by linearity the same holds for real combinations.  Let $V$ be the real vector space of continuous arithmetic divisors of $\mathcal Z$ modulo principal ones, $\mathsf K\subseteq V$ the cone of classes of effective divisors, and $V_0\subseteq V$ the image of the span, on which $\ell$ is well defined by the preceding paragraph.  Then $q(x)=\inf\{\ell(w):w\in V_0,\ w-x\in\mathsf K\}$ is finite for every $x\in V$ (the set is non-empty by the order unit, and $q(x)\ge-q(-x)$ because $\ell\ge0$ on $V_0\cap\mathsf K$), sublinear, and equal to $\ell$ on $V_0$.  By the Hahn--Banach theorem $\ell$ extends to a linear $\tilde\ell\le q$ on $V$, and for $x\in\mathsf K$, $\tilde\ell(-x)\le q(-x)\le\ell(0)=0$.  So $\tilde\ell$ is non-negative on effective divisors and vanishes on principal ones, and $\tilde\ell(\operatorname{div}2,0)=\tilde\ell(0,2\log2)=\ell(0,2\log2)=\log2$, since $\widehat{\operatorname{div}}(2)=(\operatorname{div}2,-2\log2)$ is principal.
Applying $(\mathrm{Sz})$, on $\mathcal Z$, to $\tilde\ell$ and to finite lists of tests, increasing along a countable dense family and avoiding successively the previously chosen points and a proper closed subset containing the exceptional locus of $\pi$ and the complement of a dense open subset of $Z\cap\mathcal U$ (for a closed point $x$ of the generic fibre of $\mathcal Z$, $h_{\pi^*\overline L_0}(x)=h_{\max}(\pi(x))$ and $h_{(0,2g\circ\pi)}(x)=\int g\,d\mu_{\pi(x)}$, by the definition of the height~\cite[Defs.~2.4.1 and~2.4.2]{Szachniewicz}, since the local equations of $\pi^*\overline L_0$ are pulled back from $\mathbb P^{J-1}_{\mathbb Z}$ and $\pi_*\mu_x=\mu_{\pi(x)}$; outside the exceptional locus $\pi$ is injective on closed points), gives closed points $x_n$ of $\mathcal Z_{\mathbb Q}$ whose images $\pi(x_n)$ are distinct closed points of $\mathcal U$ converging to $(\mu,h)$.  Polynomial tests vanishing on a proper closed subset of $Z$ show that such subsets have $\mu$-measure $0$.

\emph{The LDP.}  In a fixed chart each coordinate of $y$ has height at most $h_{\max}(y)$, so by Lemma~\ref{lem:orbits}(d) the closed points of degree at most $N$ and height at most $H$ number $e^{O(N^2(1+H))}=e^{o(b_N)}$; as $f_T$ is bounded, the tail is exponentially negligible at speed $b_N$, and on compact sets the multiplicity is $e^{o(b_N)}$.  Every open set meeting $\mathfrak D_\infty$ contains closed points arbitrarily close to any of its states, available at all large degree cutoffs, which gives the lower bound; the upper bound follows from the necessity of~\eqref{eq:strongdomain} and compactness.  Under $(\mathrm{Sz})$, $\mathfrak D_\infty$ is the closure of the set of states of closed points of $\mathcal U$: by the sufficiency, every element is a limit of such states, and by the necessity, every limit of distinct ones lies in $\mathfrak D_\infty$.  So $\mathcal C-C_0$, which is continuous with $\mathcal C\ge h/L-\|f_T\|_\infty$, is a good rate.
\end{proof}

For $Z=\mathbb P^1$ the condition $S\ge0$ of~\eqref{eq:moving} is implied by the conditions on the forms, by Zhang's inequality for successive minima~\cite[Thm.~5.2]{ZhangPositive} (for a pair satisfying only the conditions on the forms, the smoothing $(\nu,b)$ of the proof of Theorem~\ref{thm:ldpline} satisfies~\eqref{eq:strict}, so every point has height at least $\eta>0$ for the semipositive metric $e^{-W}$, whose height of $\mathbb P^1$ is $b+\frac12I(\nu)$; Zhang's inequality gives $b+\frac12I(\nu)\ge\eta$, and $t,\delta\to0$ gives $S(\mu,h)\ge0$); so~\eqref{eq:strongdomain} is not weaker than~\eqref{eq:moving}.  Proposition~\ref{prop:strongcooling} is a statement at speeds $b_N\gg N^2$; it is not a large deviation principle at the speed $N^2$ of Theorem~\ref{thm:ldpline}.

\subsection{Many distinct points}
\label{subsec:distinct}

For $M\ge3$ distinct points $z_1,\dots,z_M$ of $\mathbb P^1(K)$, $K$ a number field, with the weights $\frac2M$, write $C=\capa(\ell;\frac2M,\dots,\frac2M)$.  At each embedding $\sigma$ there is $g_\sigma\in\SL_2(\mathbb C)$, unique up to $\mathrm U(2)$, such that the orthogonal projections $P_i$ onto the lines $g_\sigma\sigma z_i$ satisfy $\sum_iP_i=\frac M2\mathrm I$ (the balanced frame: it exists by Lemma~\ref{lem:complex}(b), since with weights $\frac2M<1$ no line is tight, and it is unique modulo $\mathrm U(2)$ because $\sum_i\log\|e^{tY}gz_i\|$ is strictly convex in $t$ for $Y\ne0$, the $M\ge3$ distinct points not all lying on the two eigenlines of $Y$); let $\sigma_\sigma$ be the empirical measure of the $M$ lines in this frame, modulo $\mathrm U(2)$, and $\rho_M=\frac1{[K:\mathbb Q]}\sum_\sigma\delta_{\sigma_\sigma}$, a probability law on the compact space $\mathfrak B$ of balanced probability measures modulo $\mathrm U(2)$ with the quotient distance of $W_1$.  For a probability measure $\sigma$ put $\mathcal D(\sigma)=-I(\sigma)$; then $\mathcal D(\sigma)-\frac12=-I(\sigma-\omega)\ge0$.

\begin{theorem}[Many distinct points]\label{thm:distinct}
\begin{enumerate}[label=(\arabic*)]
\item For $M\ge3$, $\Delta_M=(1-\frac1M)C+\frac{\log M}{2M}-\log(1-\frac1M)-\frac12\ge0$, and
\begin{equation}\label{eq:shapeW1}
\int W_1(\sigma,\omega)\,d\rho_M(\sigma)\ \le\ M^{-1/2}+(\Delta_M/2)^{1/2}=:v_M .
\end{equation}
\item The infimum of $C$ over all number fields and all configurations of $M$ distinct points tends to $\frac12$ as $M\to\infty$.
\item For a random embedding and four distinct uniformly random labels, and $0<s<1$, the chordal $W_1$-distance of the law of the cross-ratio from the law of the cross-ratio of four independent $\omega$-distributed points is at most $6/M+6s^2+16v_M/s^2$; the latter law has no atoms.
\end{enumerate}
\end{theorem}

The lower half of (2), $\liminf\inf C\ge\frac12$, is Theorem~\ref{thm:onelaw} with Theorem~\ref{thm:Einf} and Remark~\ref{rem:Einf}: $C\ge\frac12\log\frac{2(M-1)}M+E_\infty(M)$, and $E_\infty(M)\to\frac12(1-\log2)$.  The upper half needs fields of growing degree: over a fixed number field the infimum tends to infinity (Remark~\ref{rem:ldpfalse}(iii)).

\begin{proof}
(1) Let $g$ be a position, scaled so that $\Delta_g(K^2)=0$, which does not change $J_g$, and let $h_i=\Delta_g(\ell_i)$, so that $J_g=\frac2M\sum_ih_i$.  For $i\ne j$ the product formula gives $h_i+h_j=\sum_vn_v\bigl(-\log\frac{|\det(g_vz_i,g_vz_j)|_v}{\|g_vz_i\|_v\|g_vz_j\|_v}\bigr)$, a sum of non-negative terms (Hadamard's inequality, which holds at every place by~\S\ref{subsec:positions}), so $J_g\ge\mathbf E_\infty\mathcal D_{\mathrm{off}}(g_v)$, with $\mathcal D_{\mathrm{off}}(g)=\frac1{M(M-1)}\sum_{i\ne j}\log\frac1{[gz_i,gz_j]}$ after writing the Hermitian norm at $v$ as the standard one composed with $g\in\SL_2(\mathbb C)$ up to a scalar.  As $\det g=1$, $\mathcal D_{\mathrm{off}}(g)$ is a constant plus $\frac2M\sum_i\log\|gz_i\|$, which is convex along the curves $e^{tY}g$, $Y$ Hermitian of trace $0$, with derivative $\frac2M\tr\bigl((\sum_iP_i)Y\bigr)$ at $t=0$; so its minimum is attained exactly at the balanced frames.  Taking the infimum over the positions, $C\ge\mathbf E_\infty\mathcal D_{\mathrm{off}}$ with $\mathcal D_{\mathrm{off}}$ evaluated in the balanced frames.  Replace each point by its ring of chordal radius $r=M^{-1/2}$ (Lemma~\ref{lem:ring}), giving a balanced measure $\sigma_r$ at each embedding; Lemma~\ref{lem:ring} applied twice off the diagonal, and its diagonal value $\log r+\frac12\log(1-r^2)$, give $\mathcal D(\sigma_r)\le(1-\frac1M)\mathcal D_{\mathrm{off}}+\frac{\log M}{2M}-\log(1-\frac1M)$.  So $\mathbf E_\infty(\mathcal D(\sigma_r)-\frac12)\le\Delta_M$, and $\mathcal D(\sigma_r)-\frac12=-I(\sigma_r-\omega)\ge0$; the Dirichlet bound of Lemma~\ref{lem:transport}, Jensen's inequality over the embeddings and $W_1(\sigma,\sigma_r)\le r$ give~\eqref{eq:shapeW1}.

(3) Couple four independent labels with four independent $\omega$-points through an optimal coupling in each balanced frame; passing to distinct labels costs $6/M$ in total variation.  The probability that two of the four $\omega$-points are at chordal distance less than $s$ is at most $6s^2$, as the squared chordal distance is uniform on $[0,1]$.  On the complement the pair of determinant products defining the cross-ratio has norm at least $s^2$; aligning unit lifts by their phases, the Euclidean displacement of a lift is at most $\sqrt2$ times the chordal one, and by multilinearity the pair changes by at most four times the sum of the four chordal displacements, which gives the bound with~\eqref{eq:shapeW1}.  Conditionally on three distinct $\omega$-points the fourth is $\omega$-distributed, and its cross-ratio with them is its image under a M\"obius transformation, so the law has no atoms.

(2) \emph{Realization.}  Let $F$ be a totally imaginary number field and $\sigma_v$ smooth balanced conjugation-compatible probability measures at its infinite places, $\overline{\mathcal D}=\sum_{v\mid\infty}n_v\mathcal D(\sigma_v)$; for $\sigma_v=\omega$, $\overline{\mathcal D}=\frac12$.  For a position $g$ with standard infinite frames and determinant-one finite frames, and an algebraic line $x$, put $H'(x)=h_g(x)+\mathbf E_\infty U_{\sigma_v}(x_v)$, the expectation over the embeddings extending those of $F$.  First, for every $\epsilon>0$ only finitely many lines have $H'(x)<-\overline{\mathcal D}/2-\epsilon$: for lists of distinct such lines in common fields, the pair inequality of~(1) before balancing and the identity $\mathcal D(\lambda)+2\int U_{\sigma_v}\,d\lambda\ge-\mathcal D(\sigma_v)$, valid for every probability measure $\lambda$ since $-I(\lambda-\sigma_v)\ge0$, give $2\liminf\operatorname{avg}H'\ge-\overline{\mathcal D}$ after truncation.  Next, given $\delta>0$, raise the absolute minimum of $H'$ to $-\overline{\mathcal D}/2-\delta$ by finitely many changes of finite frames: if the current lower bound is $l<-\overline{\mathcal D}/2-\delta$, choose $0<u<\delta/3$; the lines with $H'<l+2u$ are finitely many; at a large prime at which the frames are standard, choose at each place above it a primitive row functional whose kernel avoids the reductions of these lines (the number of forbidden directions does not depend on the prime), complete it to a unimodular pair, and stretch by $\operatorname{diag}(e^{s'},e^{-s'})$ after adjoining a root of the prime, with total weighted stretch $s'\in[u/2,u]$; the exceptional lines gain at least $u/2$ and the others lose at most $u$, so the lower bound rises by $u/2$.  Then, with $b=\overline{\mathcal D}/2+2\delta$ and $W_v=b+U_{\sigma_v}$, the covering argument of Lemma~\ref{lem:covering}, carried out over the resulting field (the lattice of forms integral in the finite frames has the covolume of the standard one, the frames having determinant one, so Lemma~\ref{lem:volume}, in its complex form at each infinite place (the same proof without the passage to real rows, the real Jacobian of a complex linear map being $|\det|^2$), gives $\frac1{[F:\mathbb Q]d^2}\log$ of the volume of the product body tending to $b-\overline{\mathcal D}/2=2\delta>0$, and Minkowski gives the small section; the evaluations of integral forms at a root line $x$ of relative degree $r$ contain $\mathfrak b\,\mathfrak a^{d-r+1}$ for a fixed ideal $\mathfrak b$ and the ideal $\mathfrak a$ generated by the coordinates of $x$ in the finite frames, and the covolume bound is $e^{-d(H'(x)+b)}\le e^{-d\delta}$), gives for large $d$ a binary form $P$ of degree $d$, integral in the finite lattices and irreducible over the field (by a monic irreducible reduction at a good prime), with $\log|P(\tilde z)|_v\le dW_v(z)$ at the infinite places.  Integrating against $\sigma_v$, with the finite scalars of the factorization of $P$ of absolute value at most $1$, gives $\bar h_g+\mathbf E_\infty\int U_{\sigma_v}\,d\lambda_v\le b-\overline{\mathcal D}$ for the mean height $\bar h_g$ of the roots and their empirical measures $\lambda_v$; for roots $x_i\ne x_j$ the pair inequality of~(1) before balancing gives $h_g(x_i)+h_g(x_j)\ge\mathbf E_\infty(-\mathsf K(x_{i,v},x_{j,v}))$, so $2\bar h_g\ge\mathbf E_\infty\mathcal D_{\mathrm{off}}(\lambda_v)$, with $\mathcal D_{\mathrm{off}}(\lambda_v)=\frac1{d(d-1)}\sum_{i\ne j}(-\mathsf K(x_{i,v},x_{j,v}))\ge0$.  Let $\lambda_{v,r}$ be $\lambda_v$ with each atom replaced by its ring of chordal radius $r=d^{-1/2}$.  As in~(1), $\mathcal D(\lambda_{v,r})\le\mathcal D_{\mathrm{off}}(\lambda_v)+\epsilon_d$ with $\epsilon_d=\frac{\log d}{2d}-\log(1-\frac1d)\to0$, and $|\int U_{\sigma_v}d\lambda_{v,r}-\int U_{\sigma_v}d\lambda_v|\le\varpi_v(r)$, with $\varpi_v$ the modulus of continuity of the continuous function $U_{\sigma_v}$ for the chordal distance.  Hence
\[
\mathbf E_\infty\Bigl[\tfrac12\mathcal D(\lambda_{v,r})+\int U_{\sigma_v}d\lambda_{v,r}\Bigr]\ \le\ \bar h_g+\mathbf E_\infty\int U_{\sigma_v}d\lambda_v+o_d(1)\ \le\ b-\overline{\mathcal D}+o_d(1)\ =\ -\tfrac12\overline{\mathcal D}+2\delta+o_d(1).
\]
Since $-I(\lambda-\sigma)=\mathcal D(\lambda)+2\int U_\sigma\,d\lambda+\mathcal D(\sigma)$ for probability measures of finite energy, the mean signed energy of the smeared measures relative to the $\sigma_v$ is $\mathbf E_\infty[-I(\lambda_{v,r}-\sigma_v)]=\mathbf E_\infty[\mathcal D(\lambda_{v,r})+2\int U_{\sigma_v}d\lambda_{v,r}]+\overline{\mathcal D}\le4\delta+o_d(1)$.  By the Dirichlet bound of Lemma~\ref{lem:transport} and Jensen's inequality, $\mathbf E_\infty W_1(\lambda_v,\sigma_v)\le d^{-1/2}+(2\delta+o_d(1))^{1/2}$, so the $\lambda_v$ approach the $\sigma_v$ as $d\to\infty$ and then $\delta\to0$.  As the $\sigma_v$ are smooth, the $U_{\sigma_v}$ are $\kappa$-Lipschitz for the chordal distance for some $\kappa$, so $\mathbf E_\infty\int U_{\sigma_v}d\lambda_v\ge-\overline{\mathcal D}-\kappa\,\mathbf E_\infty W_1(\lambda_v,\sigma_v)$, and the inequality $\bar h_g+\mathbf E_\infty\int U_{\sigma_v}d\lambda_v\le b-\overline{\mathcal D}$ gives $\limsup_d2\bar h_g\le2b+2\kappa(2\delta)^{1/2}=\overline{\mathcal D}+4\delta+2\kappa(2\delta)^{1/2}$, hence $\limsup2\bar h_g\le\overline{\mathcal D}$ in the successive limit.  Taking $d=M-3$ and adding the points $0,1,\infty$, at cost $o_M(1)$, gives configurations of $M$ distinct points, over fields of degree at most $[F:\mathbb Q](M-3)!$, with capacity at most $\overline{\mathcal D}+o(1)$; for $\sigma_v=\omega$ this is $\frac12+o(1)$.
\end{proof}

\begin{theorem}[A shape and capacity large deviation principle]\label{thm:shapeldp}
Count the configurations of $M$ distinct labelled points of $\mathbb P^1(\Qbar)$ modulo $\mathrm{PGL}_2(\Qbar)$, once per Galois orbit of the labelled tuple, whose \emph{joint degree}, the degree of the field generated by their cross-ratios, is at most $N=N_M\ge M!$, each with weight $e^{-\gamma MN^2C}$.  For fixed $\gamma>\frac12$ the partition sum converges for all large $M$, and for $0<\gamma\le\frac12$ it diverges.  For $\gamma>\frac12$ the laws of $(\rho_M,C)$ satisfy, as $M\to\infty$, an LDP at speed $\gamma MN^2$ with the good rate function $R(\rho,c)=c-\frac12$ on the set of pairs with $\rho$ invariant under conjugation and $c\ge\int\mathcal D\,d\rho$, and $R=+\infty$ elsewhere.  In particular the contracted rate of the shape law $\rho$ is $\int\mathcal D\,d\rho-\frac12$, which vanishes only at $\delta_\omega$.
\end{theorem}

Here the logarithm of the number of configurations at bounded capacity is $o(MN^2)$, so the rate is the excess of the capacity over its limiting infimum on the closure of the realized states; the theorem is a statement about the energy landscape of the capacity of distinct points, not about an entropy at speed $MN^2$.  A balanced shape with an atom of mass $\frac12$ has $\mathcal D=+\infty$ and is excluded by the condition $c\ge\int\mathcal D\,d\rho$.

\begin{proof}
\emph{Domain.}  By the proof of Theorem~\ref{thm:distinct}(1), $C\ge\mathbf E_\infty\mathcal D_{\mathrm{off}}$, and with $\mathsf K_T=\max(\mathsf K,-T)$, $\mathcal D_{\mathrm{off}}\ge\frac M{M-1}(\mathcal D_T(\lambda)-T/M)$ for the empirical measure $\lambda$, with $\mathcal D_T=-I_T$ continuous; letting $M\to\infty$ and then $T\to\infty$ gives $c\ge\int\mathcal D\,d\rho$ for every limit, $\mathcal D$ being lower semicontinuous and unitarily invariant.  \emph{Realization.}  By the proof of Theorem~\ref{thm:distinct}(2), every law $\rho$ of finite energy is a limit of realizable shape laws with capacities tending to $\int\mathcal D\,d\rho$: approximate $\rho$ by finitely supported laws with rational masses on conjugate pairs of smooth balanced measures (realized over the field of a root of $X^{2b}+2$ for $b$ pairs), smoothed by rotation-invariant rings, which preserves balance, with convergence of the energies by Lemma~\ref{lem:ring}; a prescribed excess $c-\int\mathcal D\,d\rho$ is added by mixing a vanishing mass of two equal concentrated antipodal caps, which preserves balance since $P(\tilde z)+P(\tilde z^\perp)=\mathrm I$, and whose self-energy tends to infinity continuously as the caps shrink.  \emph{Counting.}  In a field of degree $\mathsf D$, the points of $\mathbb P^r$ in a fixed affine chart with Weil height at most $H$ number at most $e^{\mathsf D(r+O(1))(H+O(1))}$: the denominator ideal has norm at most $e^{\mathsf DH}$ and there are at most $e^{2\mathsf DH}\zeta(2)^{\mathsf D}$ such ideals; binning the maximum over the coordinates at each embedding in integer steps gives $e^{O(\mathsf D(H+1))}$ bins; and in a bin the rescaled points lie in the unit cube of the Minkowski space at mutual distance at least $e^{-(H+1)}$ (as $\log N\mathfrak d+\sum_\sigma n_\sigma\le\mathsf DH$, two distinct rescaled points $x,x'$ have $|N(x-x')|e^{-\sum_\sigma(n_\sigma+1)}\ge e^{-\mathsf D(H+1)}$), which gives $e^{\mathsf D(H+O(1))}$ choices per coordinate.  An element of relative degree $l$ and height $h$ has a minimal polynomial whose coefficient point has height at most $l(h+\log2)$, so one extension step costs $\mathsf Dl^2(h+O(1))+O(\mathsf Dl(h+1))$.  For a configuration of capacity at most $H$, choose near-optimal determinant-one positions; at most one line has negative height, since the pair sums are non-negative, and its absolute value is at most $\frac{M(H+1/M)}{2(M-2)}$; three lines of height $O(H+1)$ serve as a frame, and the cross-ratios with a fourth label have height at most the sum of the four heights plus $O(1)$, so the coordinate heights $H_i$ satisfy $\sum_iH_i=O(M(H+1))$ and $\max_iH_i\le MH/2+O(H+1)$.  Adjoining the coordinates successively, with degrees $\mathsf D'=\mathsf Dl\le N$, $\sum\mathsf D'\le2N$ and $\sum\mathsf Dl^2=\sum\mathsf D'^2/\mathsf D\le N^2+2N$ (as $\mathsf D'^2/\mathsf D\le\mathsf D'^2-\mathsf D^2+\mathsf D$ for $\mathsf D'\ge\mathsf D$), with $e^{O(M(\log M+H+1))}$ choices of frame, order and bins and $N^M$ degree lists, the logarithm of the count up to capacity $H$ is at most $(N^2+2N)(MH/2+O(H+1))+O(NM(H+1)+M\log(MN))$.  At fixed $H$ this is $o(MN^2)$: half of the coordinates have bounded height, their joint field has degree tending to infinity by Northcott's theorem as they are distinct, and if the degree at the start of the remaining steps is at least $\mathsf B_0$, those steps cost at most $\frac{2N^2}{\mathsf B_0}(MH/2+O(H+1))$.  \emph{Conclusion.}  For $\gamma>\frac12$ the count against $e^{-\gamma MN^2H}$ converges on height shells for large $M$ and is exponentially tight at speed $\gamma MN^2$, and the multiplicity at bounded capacity is negligible; with the domain, the realization for all large $M$ and compactness of $\mathfrak B$ this gives the LDP, the infimum of the capacity being $\frac12$ by Theorem~\ref{thm:distinct}(2).  For $\gamma\le\frac12$, fix $M-1$ rational points including $0,1,\infty$ and move one point $z$; standard positions give $C\le\frac2Mh(z)+O_M(1)$, and the primitive coefficient shells of degree $N$ in the proof of Theorem~\ref{thm:ldpline}(1) give divergence.
\end{proof}

\begin{remark}[False neighbours]\label{rem:ldpfalse}
(i) In Theorem~\ref{thm:quartet}(3) the coefficient $\gamma_*$ cannot be replaced by another $\gamma>2$ (see the remark after Theorem~\ref{thm:quartet}), and the minimum in Theorem~\ref{thm:polygons}(2) is a minimum over $w$, not the free energy of one configuration.  (ii) In Theorem~\ref{thm:polygons} the hypothesis that $q$ have two prime factors is used at the finite places (see the end of~\S\ref{subsec:polygons}).  (iii) Over a fixed number field $K$, the infimum of $C$ over $M$ distinct points of $\mathbb P^1(K)$ tends to infinity: in a lattice frame at a prime $\mathfrak p$ with $N\mathfrak p+1<M$, at least $M^2/(N\mathfrak p+1)-M$ ordered pairs of points have the same reduction, each costing at least $\log N\mathfrak p/[K:\mathbb Q]$ in the pair identity of the proof of Theorem~\ref{thm:distinct}(1), and summing over the primes with $N\mathfrak p<M/2$ gives $C\ge\frac12-o(1)+(1-o(1))\log M/[K:\mathbb Q]$.  So Theorem~\ref{thm:distinct}(2) needs fields of growing degree, and Theorem~\ref{thm:shapeldp} needs $N_M/\log M\to\infty$.  (iv) The near-minimizers in Theorem~\ref{thm:distinct}(2) are not roots of unity: the $M$-th roots of unity are balanced, with $\mathcal D_{\mathrm{off}}=\log2-\frac{\log M}{M-1}$, so their capacity is at least $\log2-o(1)>\frac12$.  (v) In Theorem~\ref{thm:cooling} the typical radial law is uniform, not Gaussian (see the remark after it).
\end{remark}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic), ChatGPT/Codex (OpenAI) and Gemini (Google)
as research and software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup

\end{document}